\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype,booktabs,array}
\usepackage[a4paper,top=28mm,bottom=28mm,left=30mm,right=30mm]{geometry}
\usepackage{xcolor}
\usepackage{tikz}
\definecolor{EPIblue}{RGB}{23,67,103}
\definecolor{EPIgreen}{RGB}{0,90,83}
\definecolor{EPIochre}{RGB}{154,69,21}
\usepackage[bookmarksnumbered,bookmarksopen,bookmarksopenlevel=1,
            colorlinks,linkcolor=EPIblue,citecolor=EPIgreen,urlcolor=EPIgreen]{hyperref}
\usepackage{bookmark}
\hypersetup{bookmarksdepth=2}

\newcommand{\guide}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\examplemark}{\llap{\textcolor{EPIochre}{\rule[-.25ex]{1.9pt}{1.95ex}}\hspace{5pt}}}
\newcommand{\raystep}[2]{\par\medskip\noindent\examplemark
  \hypertarget{ex-#1}{\strut}\hyperlink{ex-index}{\textbf{#2.}}\enspace}
\newcommand{\rayref}[2]{\hyperlink{ex-#1}{#2}}

\hypersetup{pdfauthor={Han Zhou},pdftitle={Exact Plane Interpolation I: SHGH at and near the Ten-Point Nagata Direction},pdfsubject={Plane interpolation at ten very general points},pdfkeywords={SHGH conjecture, Nagata conjecture, fat points, Coble surfaces, Lean 4}}
\allowdisplaybreaks[2]

\newtheorem{introresult}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\PP}{\mathbb P}
\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\FF}{\mathbb F}
\newcommand{\one}{\mathbf{1}}
\newcommand{\calO}{\mathcal O}
\newcommand{\Sym}{\operatorname{Sym}}
\numberwithin{equation}{section}
\title[Exact Plane Interpolation I: ten points]{Exact Plane Interpolation I:\\
SHGH at and near the Ten-Point Nagata Direction}
\author{Han Zhou}
\address{Independent researcher}
\email{hanzhou092@gmail.com}
\date{1 January 2027}
\newcommand{\seriesheading}[3]{\par\medskip\noindent
  \hypertarget{series-#1}{\strut}\bookmark[level=3,dest=series-#1]{#2}%
  \textbf{#2#3}\enspace}
\newcommand{\seriesguide}[2]{\seriesheading{#1}{#2}{.}}
\newcommand{\seriesquestion}[2]{\seriesheading{#1}{#2}{}}
\AddToHook{cmd/@settitle/before}{\global\topskip=14pt\relax}
\begin{document}
{\setbox0=\hbox{\small$\Delta\PP^2$}}
\begin{abstract}
For ten very general points of the complex projective plane, we prove
the homogeneous Segre--Harbourne--Gimigliano--Hirschowitz (SHGH)
conjecture in every degree. More generally, let $\mathbf m$ be a positive
integral multiplicity vector, $R=\|\mathbf m\|_2$ and
$u_*=(1,\ldots,1)/\sqrt{10}$. If $\|\mathbf m/R-u_*\|_2\le
3\cdot10^{-6}$, then SHGH holds without correction in every degree.
The same conclusion holds up to chordal distance $4.25\cdot10^{-4}$
if the mean multiplicity is at least $500\,000$ or $R$ is an integer.
For every real unit vector $u$ in this larger closed ball, the class
$H-\sum_i u_iE_i$ on the blow-up is strictly nef.
The large-scale argument gives an independent proof of Nagata's
inequality for ten points.

Our running example is the ample class of degree $6663$ with
multiplicity $2107$ at each of the ten points. It has no sections, while its double has $1078$.
Starting from a marked Coble surface, we smooth two curves
simultaneously.
We then move the marked points along an arc with different orders
of contact with the two loci where the curve classes have sections.
This imposes two restrictions on a single residual section. An
elliptic period controls the first restriction. Moving a simple zero
on a genus-two curve makes the second transverse to the subspace
left by the first.
\end{abstract}
\maketitle
\raggedbottom
\pdfbookmark[1]{Contents}{contents}
{\small
\tableofcontents
\par\noindent\textbf{Reading guide.}\enspace
Section~\ref{sec:proof-overview} outlines the ten-point proof.
See the \hyperlink{epiproofmap}{proof map} on page~\pageref{epi-map-page}
or follow the \rayref{index}{running example}.
Section~\ref{sec:overview} surveys the series.
The ten-point proof resumes in Section~\ref{sec:geom} and uses
no results from Parts~II--V.\par}
\clearpage

\section{Exact interpolation at ten points}\label{sec:intro}
Can a nonzero plane form of degree $6663$ vanish to order at least
$2107$ at each of ten very general points? The number of coefficients
agrees exactly with the number of conditions,
\[
          \binom{6665}{2}=10\binom{2108}{2}=22\,207\,780 .
\]
We prove, as SHGH predicts, that these conditions are independent.
Why does doubling the degree and multiplicities give $1078$ sections?
If we scale both by $1078$ instead, does moving one unit of
multiplicity between two points lower the dimension by one?

In degree $6663$ we reduce the problem to two restrictions on a
$90$-dimensional space of sections. The first leaves a $52$-plane.
Why are the $52$ conditions from the second independent on that plane?

Let $X_n$ be the blow-up of $\PP^2_{\CC}$ at an ordered tuple of
$n$ very general points $x_1,\ldots,x_n$, $H$ the pullback of a line, and $E_i$
the exceptional divisors. We write
\[
 D(d;\mathbf m)=dH-\sum_{i=1}^n m_iE_i,\qquad
 K=-3H+\sum_{i=1}^nE_i,\qquad \mathsf{j}(k)=k(k+1)/2 .
\]
Since $X_n$ is rational, $\operatorname{Pic}(X_n)$ is the
N\'eron--Severi lattice $\operatorname{NS}(X_n)$, with real span
$\operatorname{NS}(X_n)_{\RR}$. A marking tracks $H$ and the ordered
$E_i$ as the surface varies. A degree-$d$ curve with actual multiplicities
$m_i$ has strict transform of class $D(d;\mathbf m)$. We write $[G]$
for the class of a curve $G$, omitting brackets when the meaning
is clear. Unless stated otherwise, $n=10$
and $X=X_{10}$. We write $h^i_{X_n}(d;\mathbf m)$ for $h^i_{X_n}(D)$
and use superscripts for repeated entries. Our example is
\[
 D_\circ=D(d_\circ;m_\circ^{10}),\qquad(d_\circ,m_\circ)=(6663,2107).
\]

\guide{Exact interpolation}
For $d\in\ZZ_{\ge0}$ and $\mathbf m\in\ZZ^n_{\ge0}$, the jet evaluation map
\[
 H^0(\PP^2,\calO(d))\longrightarrow
 \bigoplus_{i=1}^n \calO(d)_{x_i}/
                 \mathfrak m_{x_i}^{\,m_i}\calO(d)_{x_i}
\]
has kernel $H^0(X_n,\calO(D))$. The $i$th summand has dimension
$\mathsf{j}(m_i)$. We call the system \emph{exact} if the map has
maximal rank, equivalently if
\begin{equation}\label{eq:expected}
 h^0_{X_n}(D)=[\chi(D)]_+
  =\left[\mathsf{j}(d+1)-\sum_{i=1}^{n}\mathsf{j}(m_i)\right]_+ .
\end{equation}
Here $[x]_+=\max(x,0)$ and $\chi(D)=1+(D^2-KD)/2$ is the source
dimension minus the target dimension. Since $K-D$ has negative
degree, $h^2(D)=0$, so exactness is equivalent to
$h^1(D)=[-\chi(D)]_+$. We use vector-space dimensions throughout.
In projective terms \eqref{eq:expected} reads
$\dim|D|=\max\{-1,\chi(D)-1\}$, with $\dim\varnothing=-1$.
We call an integral multiplicity vector $\mathbf m$ \emph{exact} if
\eqref{eq:expected} holds for every $d\ge0$.

By semicontinuity, $h^0$ of each integral class is minimal on a dense
open set of ordered configurations. Intersecting these sets over all
classes and permutations lets us use different degenerations for the
same very general points.

\guide{The weight sphere}
Each nonzero vector $\mathbf m$ has a scale $R=\|\mathbf m\|_2$
and a direction $u=\mathbf m/R$. The \emph{weight sphere} and
its equal direction are
\[
 \Omega_n=\{u\in\RR^n_{>0}:\|u\|_2=1\},\qquad
 e_n=\one/\sqrt n,\qquad \one=(1,\ldots,1).
\]
Positive multiplicities give $u\in\Omega_n$, nonnegative ones
$u\in\overline{\Omega}_n$. We use chordal distance $\|u-v\|_2$.
Parts~IV and~V denote $u$ by $w$.

We call a point $u\in\Omega_n$
\emph{exact at every integral scale} if $Ru$ is exact for every
$R>0$ with $Ru\in\ZZ^n$. The scale itself need not be integral.
At ten points we call $u_*=e_{10}$ the \emph{Nagata direction}.
The classes $D_\circ$ and $2D_\circ$ have this direction at
scales $2107\sqrt{10}$ and $4214\sqrt{10}$.

\guide{When SHGH requires a correction}
The count in \eqref{eq:expected} can fail even for conics.
For $D=D(2;2,2,0^8)$ the two double points give six conditions.
Yet $|D|$ contains $2C$, where $C$ is the strict transform of the
joining line. Since $C^2=-1$ and $DC=-2$, this is its only member.

More generally, suppose $|D|\ne\varnothing$ and a smooth rational
curve $C$ of square $-1$ satisfies $DC=-a$ with $a\ge2$. Writing
a member as $qC+Z$ with $C$ absent from $Z$ gives
$-a=-q+ZC\ge-q$. Thus $aC$ is fixed. For $D'=D-a[C]$,
adjunction gives
\[
 h^0(D')=h^0(D),\qquad \chi(D')=\chi(D)+\binom a2 .
\]
Thus $|D|$ is \emph{special}, meaning $h^0(D)>[\chi(D)]_+$.
For $\chi(D)\le0$ this follows from nonemptiness. Otherwise
$D'$ has nonnegative degree, so $h^0(D')\ge\chi(D')>\chi(D)$.

We call a smooth rational curve of square $-1$ \emph{exceptional}.
The Segre--Harbourne--Gimigliano--Hirschowitz conjecture (SHGH)
\cite{Gim,Har,Hir,Seg} predicts the converse at very general points.
Every special system should be $(-1)$-special, with $DC\le-2$ for some
exceptional $C$ \cite[Conjecture~1.1]{CM}. By the calculation
above, \eqref{eq:expected} excludes $DC\le-2$ in a nonempty system.
Thus SHGH needs no correction in Theorems~\ref{thm:all} and~\ref{thm:open}.

The Nagata direction is uniformly separated from the walls
$D(1;u)C=0$ of the $(-1)$-curves. On both balls in Theorem~\ref{thm:open} we have $\max_i u_i<1/3$.
For $HC>0$, adjunction gives $\sum_i E_iC=3HC-1$, so $D(1;u)C>0$.
Also $D(1;u)E_i=u_i>0$. If $|D|\ne\varnothing$ and $R>0$,
nefness in Theorem~\ref{thm:open} gives $d\ge R$, hence $DC>0$.

\guide{Previous results on SHGH}
For $n\le9$ the conjecture with arbitrary multiplicities goes back
to Castelnuovo. Ciliberto and Miranda \cite[Corollary~1.12]{CM}
give a proof. With no restriction on $n$, Dumnicki and Jarnicki
\cite[Corollary~26 of the preprint]{DJ} proved the SHGH criterion
for multiplicities at most $11$. For quasi-homogeneous systems
with multiplicities $(a,m^{n-1})$ and arbitrary $a$, Ciliberto and
Miranda \cite{CMdeg} treated $m\le3$. Dumnicki \cite[Theorem~4]{DumQ}
treated $7\le m\le10$ and gives references for $4\le m\le6$.
For $\max_i m_i\le b$, Alexander and Hirschowitz
\cite[Theorem~1.1]{AH} proved maximal rank for $d\ge d_0(b)$,
uniformly in $n$.

For homogeneous systems with $n\ge10$, SHGH predicts
\eqref{eq:expected} in every degree \cite[Conjecture~1.3]{CM}.
The Alexander--Hirschowitz theorem on double points
\cite{AHdouble} gives the case $m=2$.
Ciliberto and Miranda \cite{CMdeg,CMhom} proved the formula for
$m\le12$ and Dumnicki \cite[Theorem~32]{Dum} for $m\le42$.
Using Evain's differential Horace method, Ro\'e \cite{Roe}
proved the formula whenever $n\ge4m^2$.

At ten points Ciliberto and Miranda \cite[Theorem~0.1]{CM}
proved the homogeneous formula for $d/m\ge174/55$.
Pokora and Szemberg \cite[Theorem~A]{PS} improved Petrakiev's
emptiness bound $d/m<2280/721$ \cite{P} to $d/m<86580/27379$.
Nagata's inequality \cite{OA,T} now gives emptiness for
$d/m\le\sqrt{10}$.

For which $n$ does \eqref{eq:expected} hold for every degree $d$
and every common multiplicity $m$?
For $n=k^2$ with $k\ge4$, Nagata \cite{Nag} proved emptiness
for $m>0$ and $d\le km$ (see also \cite[Theorem~3]{Ev05}).
Evain proved maximal rank in all degrees, first for powers of
four \cite{Ev99} and then for all such squares \cite{Ev}.
Buckley and Zompatori \cite[Theorem~1]{BZ} proved that if the
formula holds for all $d,m$ at $n_1$ and at $n_2$ points, it also
holds at $n_1n_2$ points. Retaining residual points in a four-point
degeneration gives the formula for all $n\ge36$, including
nonsquares \cite[Theorem~1.1]{Z36}.

Ten is the first case beyond the classical range. The usual
degeneration into smaller groups does not reduce it to $n\le9$.

\clearpage
\subsection{Changing the scale and the direction}\label{sec:intro-1}
Theorem~\ref{thm:all} proves exactness at $u_*=e_{10}$ for every
integral scale. Theorem~\ref{thm:open} lets all ten multiplicities vary.

\begin{introresult}[Homogeneous SHGH for $n=10$]\label{thm:all}
For $D=D(d;m^{10})$ with $d,m\in\ZZ_{\ge0}$,
\[
 h^0_X(d;m^{10})=
 \left[\binom{d+2}{2}-10\binom{m+1}{2}\right]_+ .
\]
If $\chi(D)=0$, the evaluation map is an isomorphism.
\end{introresult}

\raystep{square}{The square evaluation map for $D_\circ$}
Since $D_\circ^2=1079$ and $KD_\circ=1081$, we have $\chi(D_\circ)=0$.
By Theorem~\ref{thm:all} the jet map is an isomorphism, so
$H^i(X,\calO(D_\circ))=0$ for every $i$. Lowering one multiplicity
by one projects the target onto a quotient of codimension $2107$
and leaves exactly $2107$ sections. On the ray itself we get
\[
        h^0_X(kD_\circ)=\frac{(k-1)(1079k-2)}2\qquad(k\ge1).
\]
Thus $h^0_X(2D_\circ)=1078$. For comparison, the smaller class
$D(19;6^{10})$ has square one and canonical intersection three.
The corresponding formula is $(k-1)(k-2)/2$, so even its double
has no sections.

\guide{Why degree $6663$}
For equal multiplicities the map is square precisely when
\[
                 (2d+3)^2-10(2m+1)^2=-9 .
\]
Multiplication by $19+6\sqrt{10}$ preserves this norm and the
two odd parities. For instance it takes $351+111\sqrt{10}$ to
$13\,329+4215\sqrt{10}$, so $(174,55)$ leads to $(6663,2107)$.
Iteration gives square evaluation maps with $d/m\to\sqrt{10}$.

Since $D_\circ^2>0$, the slope $d_\circ/m_\circ$ exceeds $\sqrt{10}$.
It lies between the Pokora--Szemberg and Ciliberto--Miranda bounds, as
$55d_\circ-174m_\circ=-153$ and $27379d_\circ-86580m_\circ=2217$.
The refinement in \cite[Proposition~12.2]{P} requires $3\nmid d$,
whereas $3\mid d_\circ$. Even ampleness of $D_\circ$
(Section~\ref{sec:large}) does not settle the question.

\guide{Relation to Nagata's conjecture}
Nagata proved his inequality for a square number of points \cite{Nag}.
OpenAI proved it for all $n\ge10$ \cite{OA}, using interpolation on
the normal ruled surface of a smooth plane cubic and the asymptotics
of theta functions as the cubic acquires a node. See Tevelev
\cite{T} for an exposition.

The entire argument in Part~I is independent of OpenAI's proof.
We use neither Nagata's inequality nor any other result of~\cite{OA}.
On a deformation of a marked Coble surface, an elliptic curve and a
genus-two curve on the same fiber give large-scale interpolation near
$u_*$ (Proposition~\ref{prop:asymptotic}). Taking $u=u_*$ gives
Nagata's inequality for ten points (Corollary~\ref{cor:nef}).

Here a Coble surface is a smooth rational surface with
$|-K|=\varnothing$ and $|-2K|\ne\varnothing$. We call it
\emph{unnodal} if it contains no smooth rational $(-2)$-curve.
A nonzero class of square zero is \emph{null} or \emph{isotropic}.
A class is \emph{strictly nef} if it has positive intersection
with every irreducible curve.

\guide{Varying the multiplicities}
Write $m=R/\sqrt{10}$ for the root mean square of the ten multiplicities.
The Nagata direction $u_*$ gives the null ray spanned by $D(1;u_*)$.
The distance $\|u-u_*\|_2$ is independent of $d$ and determines
\[
 K\cdot D(1;u)=\sum_i u_i-3
       =\sqrt{10}-3-\frac{\sqrt{10}}2\|u-u_*\|_2^2 .
\]
The positive-degree null rays in $K^\perp=\{D:K\cdot D=0\}$
form the eight-sphere cut out by $\sum_i u_i=3$ on the unit sphere.
For ten very general points,
de Fernex proved that every such ray is nef
\cite[Corollary~4.3 and its proof]{dF}. Ciliberto, Miranda and
Ro\'e give an elementary proof \cite[Proposition~8]{CMRquad}.
The \hyperlink{coble-limit}{limit-set argument} in
\cite[Theorem~4.1.2(1), p.~35]{Zth} also applies to an unnodal
Coble surface, as we explain after Lemma~\ref{lem:projection}.
For irrational nef rays see \cite{CMRirr,LUD,MMSZ}.

At $u_*$ the canonical intersection attains its maximum
$\sqrt{10}-3>0$. Thus $D(1;u_*)$ lies in the open half-space
$K^+=\{D:K\cdot D>0\}$. On a Coble surface the effective
divisor $J$ of class $-2K$ meets $D(1;u_*)$ negatively. We deform
away from that surface to reach a nine-dimensional neighborhood
of $u_*$. To describe its size put
\begin{equation}\label{eq:radii}
 r_{\mathrm{all}}=3\cdot10^{-6},\qquad
 r_{\mathrm{eff}}=4.25\cdot10^{-4}.
\end{equation}

\begin{introresult}[Quantitative neighborhoods]\label{thm:open}
For a positive integral vector $\mathbf m$ put
$R=\|\mathbf m\|_2$, $u=\mathbf m/R$ and $M=\sum_i m_i/10$.
The vector $\mathbf m$ is exact if it satisfies either row of the table.
\[
\begin{array}{l|l}
\text{distance from the Nagata direction} &\text{scale}\\ \hline
\|u-u_*\|_2\le r_{\mathrm{all}} & \text{all scales}\\
\|u-u_*\|_2\le r_{\mathrm{eff}} & M\ge 500\,000
\end{array}
\]
In the second row $R\ge 1\,581\,139$ suffices.
For every real unit vector $u$ with $\|u-u_*\|_2\le r_{\mathrm{eff}}$,
the class $D(1;u)$ is strictly nef. For integral $R$ the second
row holds without the lower bound on $M$.
\end{introresult}

The two radii serve different purposes. The first gives an open set
on which every integral system can be used in a collision. For the
nef assertion it suffices to work with arbitrarily large multiples,
so the second radius applies. Strictness at its boundary uses
an additional arithmetic argument in Section~\ref{sec:effective-5}.

For example, $(11\,396^9,11\,395)$ has norm $36\,037$.
Its distance from the Nagata direction is between the two radii,
as one sees from $10R^2-(\sum_i m_i)^2=9$. Since $R$ is integral, Theorem~\ref{thm:open}
applies although the mean is below $500\,000$.

\raystep{transfer}{Moving one unit at fixed total}
Take $k=h^0_X(2D_\circ)=1078$. In $kD_\circ$ replace two
multiplicities $v=2107k$ by $v+1,v-1$. The perturbed direction has
squared chordal distance $2-2\sqrt{10}\,v/\sqrt{10v^2+2}$
from $u_*$, less than $r_{\mathrm{all}}^2$. By the first row of
Theorem~\ref{thm:open} the new system is exact. One more condition
therefore lowers the dimension by one.

\par\penalty-600\relax
\pdfbookmark[2]{Running example in degree 6663}{example-guide}
\par\medskip\noindent\hypertarget{ex-index}{\textbf{Following the example.}}\enspace
The short rule in the margin marks each step. Its heading links
back here. Sections~\ref{sec:geom}--\ref{sec:criteria} follow
$D_\circ$ through the two restrictions. Section~\ref{sec:small}
treats $2D_\circ$. Appendix~\ref{app:effective} returns to
$1078D_\circ$ and moves $1000$ units.
\begin{center}\small
\renewcommand{\arraystretch}{1.25}
\newcommand{\nextcalc}{\enspace{\color{EPIgreen}$\cdot$}\enspace}
\begin{tabular}{@{}ll@{}}
\toprule
Section & $D_\circ=D(6663;2107^{10})$ and its multiples\\
\midrule
1 & \rayref{square}{The evaluation map}\nextcalc
    \rayref{transfer}{One transfer}\\
2 & \rayref{curves}{Fixed curves on $Y$}\nextcalc
    \rayref{arc}{Independent normal directions}\\
3--4 & \rayref{division}{Residual section}\nextcalc
    \rayref{deficits}{The $90$ conditions}\nextcalc
    \rayref{why195}{Why $195$?}\nextcalc \rayref{powers}{Both residuals}\\
5--8 & \rayref{slow}{Elliptic jets}\nextcalc
    \rayref{zero}{The moving zero}\nextcalc
    \rayref{lower}{Lower test}\nextcalc \rayref{upper}{Upper test}\\
9--11 & \rayref{strip}{The two multiples in the strip}\nextcalc
    \rayref{period}{Period}\nextcalc \rayref{residual}{The drop from $90$ to $0$}\\
12--13 & \rayref{tail}{The next Pell step}\nextcalc
    \rayref{proposal}{The finite choice}\nextcalc \rayref{matrix}{The matrix for $2D_\circ$}\\
A--B & \rayref{replay}{Verification}\nextcalc
      \rayref{effective}{Two angular bounds}\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Two restrictions on one residual section}\label{sec:proof-overview}
Blowing up the ten nodes of a rational sextic gives a Coble
surface $X_0$. The sextic transform $J=-2K$ meets $D(1;u_*)$
negatively. To test which sections survive a deformation,
we first smooth the divisors
\[
      11J+(H-E_1)+\sum_{i=2}^{10}E_i,\qquad J+E_1 .
\]
By Proposition~\ref{prop:pair} their smoothings on the same
fiber $Y$ are a genus-two curve $G_f$ and an elliptic curve
$G_s$ meeting transversely at one point. The marked deformation
realizes all eleven normal coordinates, ten for $G_f$ and one
for $G_s$, with a further parameter preserving the pair.

\pagebreak[3]
Let $t$ parametrize an arc meeting the loci of effectivity of
$G_f$ and $G_s$ with contact orders $q$ and $p$, respectively.
For $a,b$ as in Section~\ref{sec:comparison}, put $N=\max(qa,pb)$.
Consider a section $\bar s\in H^0(Y,D)$ that lifts along the arc
modulo $t^{N+1}$. If $W_{f,a-1}=W_{s,b-1}=0$,
Lemma~\ref{lem:symbols} shows that $\bar s$ vanishes to order at
least $a$ along $G_f$ and at least $b$ along $G_s$. Thus
$\bar s=\tau_{a,b}v$, where $\tau_{a,b}$ is the canonical section of
$aG_f+bG_s$ and $v$ is a section of $T=D-aG_f-bG_s$.
The two initial forms require the same residual section $v$ to satisfy
\[
         v|_{G_s}\in B_s,\qquad v|_{G_f}\in B_f .
\]
For $i=f,s$ the subspace $B_i\subset H^0(G_i,T|_{G_i})$ depends
on the normal direction. In Proposition~\ref{prop:link}, $a,b$ fix
the sum $\chi(T)-\chi(D)$ of the two codimensions and $p/q$
determines the split. Section~\ref{sec:residual} chooses all
three parameters as the weights vary.

For $D_\circ$ the comparison bounds force $b=195$ once $a=80$.
The \rayref{why195}{calculation at the start of Section~\ref*{sec:residual}}
shows why changing the speed cannot compensate for a different $b$.

Section~\ref{sec:ell} computes the elliptic restriction by degeneration
to a two-gon. Let $H_0$ be the image on $G_f$ of the sections that
pass this first test. If $B_f$ has codimension $e_f$, the map
$H_0\to H^0(G_f,T|_{G_f})/B_f$ must have rank $\min(\dim H_0,e_f)$.
In Section~\ref{sec:fast} we fix $H_0$ before moving a simple zero.
This reduces the prescribed rank to two dimension calculations,
one for a line bundle and one after adding a point.
Sections~\ref{sec:first-rank} and~\ref{sec:dual} carry them out.

\guide{The two restrictions in degree $6663$}
For $D_\circ$ we take $a=80$ and $b=195$. Restriction to
$G_f$ is injective on the space left by the elliptic test, so
we can identify that space with $H_0$. The dimensions are
\[
 \underbrace{90}_{h^0(Y,T)}
 \quad\xrightarrow[-38]{\ G_s\ }\quad
 \underbrace{52}_{\dim H_0}
 \quad\xrightarrow[-52]{\ G_f\ }\quad 0 .
\]
The first restriction leaves a specific $52$-plane in a space of
dimension $261$. A subspace of codimension $52$ could contain that
entire plane. Figure~\ref{fig:jets} shows how moving the zero makes
$B_f$ complementary to it. The \rayref{residual}{calculation in
Section~\ref*{sec:criteria}} verifies both drops.

\guide{From large scales to the Nagata inequality}
To deduce the ten-point inequality (Corollary~\ref{cor:nef}), we
need only large-scale interpolation for equal multiplicities.
If $\sum_i m_i>\sqrt{10}\,d$ for
a plane curve of positive degree $d$, adding the ten cyclic
permutations of its class gives an effective class of negative
square with equal multiplicities. Its large multiples contradict
Proposition~\ref{prop:asymptotic}. Irrationality excludes equality.
Varying the direction gives a nine-dimensional open set of strictly
nef null rays (Corollary~\ref{cor:boundary}).

\guide{From large scales to every integral scale}
The checks for small multiplicities enter here. The large-scale proof also
uses exact machine checks in Lemmas~\ref{lem:incidence}, \ref{lem:projection}
and~\ref{lem:cusp}, in Section~\ref{sec:ell-6} and for \eqref{eq:rotations}.
For a common multiplicity $m>0$, nefness gives emptiness below the
Nagata slope. For $d-\sqrt{10}m>\sqrt{10}-3$, $D-K$ is nef
and big, so Kawamata--Viehweg vanishing gives $H^1(D)=0$.
Only the strip
\[
                    0<d-\sqrt{10}m<\sqrt{10}-3
\]
remains. It contains at most one integral degree for each $m$.
It contains both $D_\circ$ and $2D_\circ$. Sections~\ref{sec:finiteperiod}--\ref{sec:small}
treat the following cases.
\begin{center}\small
\begin{tabular}{@{}lrl@{}}
\toprule
Common multiplicity $m$ & Pairs in the strip & Test\\
\midrule
$1\le m<60\,000$ & $9\,237$ & Arithmetic criteria\\
Within the same range & $495$ & Cyclic matrices\\
Within the same range & $4$ & Translated tests\\
$m\ge60\,000$ & & Uniform inequalities\\
\bottomrule
\end{tabular}
\end{center}
The table counts each of the $9\,736$ finite pairs once.
Appendix~\ref{app:replay} gives a matrix check for all $1\,328$ pairs
with $m\le8183$, including $829$ covered by the arithmetic criteria.

\clearpage
\begingroup
\pdfbookmark[3]{Proof dependencies}{epimapbookmark}%
\phantomsection\label{epi-map-page}%
\noindent\hypertarget{epiproofmap}{\textbf{Proof dependencies.}}\enspace
Solid arrows show the main steps. Dashed arrows
lead to the linked comparison.\par
\smallskip
\newcommand{\mapgo}[2]{\hyperref[#1]{\textcolor{EPIblue}{#2}}}
\newcommand{\mapsec}[1]{\mapgo{#1}{\S\ref*{#1}}}
\newcommand{\maprange}[2]{\mapgo{#1}{\S\S\ref*{#1}}--\mapgo{#2}{\ref*{#2}}}
\newcommand{\mapthm}[1]{\mapgo{#1}{\textbf{Theorem~\ref*{#1}}}}
\newcommand{\mapprop}[1]{\mapgo{#1}{Prop.~\ref*{#1}}}
\newcommand{\mapdot}{\enspace{\color{EPIgreen}$\cdot$}\enspace}
\noindent\makebox[\linewidth][c]{%
\begin{tikzpicture}[x=1mm,y=-.90mm,
  font=\fontsize{9.2}{10.8}\selectfont,
  base/.style={align=center,inner xsep=0pt,inner ysep=0pt,outer sep=0pt,
      minimum height=10.35mm,draw=EPIblue!52!white,line width=.43pt,
      fill=EPIblue!3!white},
  unit/.style={base,text width=46.4mm},
  pair/.style={base,text width=71.6mm},
  wide/.style={base,text width=97.0mm},
  result/.style={draw=EPIgreen!85!black,fill=EPIgreen!5!white,line width=.65pt},
  prime/.style={base,result,text width=112mm},
  link/.style={draw=EPIblue!82!black,line width=.56pt,line cap=round,line join=round},
  arrow/.style={link,->,>=stealth,shorten >=.3pt}]
\node[pair] (geo) at (36,0)
  {\mapsec{sec:geom}\mapdot Marked smoothing\\
   Two curves on one surface};
\node[pair] (cmp) at (112,0)
  {\mapsec{sec:comparison}\mapdot Linked comparison\\
   One residual space (\mapprop{prop:link})};
\draw[arrow] (geo.east)--(cmp.west);
\node[unit] (powers) at (23.4,18)
  {\mapsec{sec:residual}\mapdot \mapprop{prop:params}\\
   Powers and speed};
\node[unit] (slow) at (74,18)
  {\mapsec{sec:ell}\mapdot \mapprop{prop:elliptic}\\
   The elliptic test fixes $H_0$};
\node[unit] (fast) at (124.6,18)
  {\maprange{sec:first-rank}{sec:dual}\mapdot Genus-two tests\\
   $W_1(L)$ and $W_1(L(Q))$};
\draw[link,densely dashed] (cmp.south)--(112,9);
\draw[link,densely dashed] (23.4,9)--(124.6,9);
\foreach \i/\x in {powers/23.4,slow/74,fast/124.6}
  \draw[arrow,densely dashed] (\x,9)--(\i.north);
\node[unit] (zero) at (124.6,36)
  {\mapsec{sec:fast}\mapdot Moving a simple zero\\
   Two ranks imply \mapprop{prop:fast}};
\node[wide] (large) at (48.7,36)
  {\mapsec{sec:large}\mapdot Large-scale exactness (\mapprop{prop:asymptotic})\\
   Apply \mapprop{prop:link} near the Nagata direction};
\draw[arrow] (fast.south)--(zero.north);
\draw[arrow] (zero.west)--(large.east);
\draw[arrow] (slow.south)--(74,30.25);
\draw[arrow] (powers.south)--(23.4,30.25);
\node[unit,result] (nag) at (23.4,54)
  {\mapgo{cor:nef}{\textbf{Corollary~\ref*{cor:nef}}}\\Ten-point Nagata};
\node[wide,result] (iso) at (99.3,54)
  {\mapsec{sec:large-2}\mapdot \mapgo{cor:boundary}{\textbf{Corollary~\ref*{cor:boundary}}}\\
   Strict nefness in the interior via \mapprop{prop:nefbridge}};
\draw[arrow] (23.4,41.75)--(nag.north);
\draw[arrow] (74,41.75)--(74,48.25);
\node[unit] (strip) at (23.4,72)
  {\mapsec{sec:strip}\mapdot Critical strip\\
   At most one degree per $m$};
\node[unit] (rank) at (74,72)
  {\maprange{sec:finiteperiod}{sec:criteria}\mapdot Rank criteria\\
   Period tests in \maprange{sec:finiteperiod-2}{sec:finiteperiod-3}};
\node[unit] (period) at (124.6,72)
  {\mapsec{sec:ell-6}\mapdot The period\\
   Product over the nine nodes};
\draw[arrow] (nag.south)--(strip.north);
\node[pair] (checks) at (36,90)
  {\maprange{sec:tail}{sec:small}\mapdot Uniform tail\\
   and finite checks};
\node[pair] (asym) at (112,90)
  {\mapsec{sec:effective-period}\mapdot Unequal $m_i$\\
   One congruence or two choices of powers};
\draw[arrow] (strip.south)--(23.4,84.25);
\draw[link] (rank.south)--(74,81);
\draw[arrow] (74,81)-|(58,84.25);
\draw[arrow] (74,81)-|(90,84.25);
\draw[arrow] (period.south)--(124.6,84.25);
\node[pair,result] (all) at (36,108)
  {\mapthm{thm:all}\\Homogeneous SHGH for $n=10$};
\node[pair,result] (core) at (112,108)
  {\maprange{sec:effective-1}{sec:effective-5}\mapdot \mapthm{eff:core}\\
   Unequal $m_i$ at the two radii};
\draw[arrow] (checks.south)--(all.north);
\draw[arrow] (asym.south)--(core.north);
\node[prime] (cap) at (74,126)
  {\mapthm{thm:open}\mapdot Exact interpolation on two neighborhoods\\
   Strict nefness up to the rim by the latitude argument in \mapsec{sec:effective-5}};
\foreach \i/\x in {all/36,core/112}
  \draw[arrow] (\i.south)--(\x,120.25);
\end{tikzpicture}}\par
\smallskip
\noindent\footnotesize
\mapsec{sec:effective-period} uses only the trace tests of \maprange{sec:finiteperiod-2}{sec:finiteperiod-3} from the middle column.
Both branches use \mapprop{prop:link}. The translated projection in
\mapsec{sec:residual-4} serves both \mapsec{sec:criteria-2}
and \mapsec{sec:effective-4}.\par
\endgroup
\clearpage

\guide{Notation for the comparison}
We keep the marking as the surface varies. The same class can
have different spaces of sections on the three surfaces. The
last column gives the main references.
\begin{center}\small
\renewcommand{\arraystretch}{1.21}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}l>{\raggedright\arraybackslash}p{.634\linewidth}r@{}}
\toprule
Symbols & Meaning & Section\\
\midrule
$X,\ X_0,\ Y$ & The very general blow-up, the marked Coble
surface and the fiber carrying both smooth curves. & \ref{sec:geom}\\
$G_f,\ G_s,\ P$ & The fast curve of genus two, the slow elliptic
curve and their unique intersection. & \ref{sec:geom}\\
$M_i,\ V_i$ & The conormal line $\calO_{G_i}(-G_i)$ and
an extension of $M_i$ by $\calO_{G_i}$ for $i=f,s$. & \ref{sec:comparison}\\
$a,\ b,\ z=p/q$ & The powers to be removed and the ratio of
the slow to the fast order of contact. & \ref{sec:comparison}\\
$T,\ t_i,\ H_i$ & The residual class $D-aG_f-bG_s$, its degree
$TG_i$ and the space $H^0(G_i,T|_{G_i})$. & \ref{sec:comparison}\\
$L_i,\ W_{i,j}$ & The line $\calO_{G_i}(D)$ and the sections of
$\Sym^j V_i\otimes L_i$ satisfying the jets in \eqref{eq:profiles}. & \ref{sec:comparison}\\
$B_f,\ B_s$ & The images in $H_f,H_s$ of the top quotient maps
on $W_{f,a}$ and $W_{s,b}$. & \ref{sec:comparison}\\
$\mathcal R,\ H_0$ & The residual sections satisfying the slow
condition and their image in $H_f$. The fast test must have
maximal rank on this image. & \ref{sec:comparison}\\
$e,\ x,\ e_f,\ e_s$ & The signed intersections $DG_f,-DG_s$
and the expected codimensions in \eqref{eq:deficits}, whose sum is
$\delta=\chi(T)-\chi(D)$. & \ref{sec:comparison}\\
$F,\ F_1$ & The null classes $D(15;9,4^9)$ and $D(3;0,1^9)$
used for the residual coordinates. & \ref{sec:residual}\\
$\ell,\ s,\ \kappa$ & The coordinates $TF_1/3$, $TF/3$ and $KT$.
The subscript $s$ in the comparison denotes the slow curve. & \ref{sec:residual}\\
$T_z,\ \tau_0,\ R_z$ & The reciprocal speed $1/z$, the nominal ratio
$b/a$ and $z\tau_0^2$. We write $\tau$ for $b/a$ when no
perturbation is involved. & \ref{sec:residual-2}, \ref{sec:fast-1}\\
$\Delta^0,\ \Delta_L,\ \Delta_Q$ & The nominal offset, the offset
after perturbation for $L=L_f$ and that for $L(Q)$. At the same
slopes $\Delta_Q=\Delta_L+1$. & \ref{sec:residual-2}, \ref{sec:fast-4}\\
$W_0(L),\ W_1(L)$ & For a fast extension with its distinguished
direction these are $W_{f,a}$ and $W_{f,a-1}$. We also use
bundles with a direction specified only on $3P$. & \ref{sec:fast-1}\\
$Q,\ K_0$ & The moving point of $G_f$ and the number
$a-e_f$ of coefficients recovered in the limit of the images. & \ref{sec:root-2}\\
\bottomrule
\end{tabular*}
\end{center}
In the angular bounds $R=\|\mathbf m\|_2$ and $m=R/\sqrt{10}$ is
the root mean square. When the multiplicities are equal we use $m$ for
their common value. For unequal multiplicities $M=\sum_i m_i/10$ denotes
the arithmetic mean. In the individual curve calculations
$M$ denotes the relevant conormal bundle $M_i$, and $U$ in
Section~\ref{sec:ell} is the nonsplit $V_s$.

\par\medskip
\noindent\textbf{Reading on.}\enspace
For the ten-point proof, go directly to
\hyperref[sec:geom]{Section~\ref*{sec:geom} on page~\pageref*{sec:geom}}.
Section~\ref{sec:overview} places the geometry and the method in the series.
\clearpage
\begingroup
\AddToHookNext{shipout/before}{\hypersetup{pdflinkmargin=0.5pt}}
\subsection{Overview of the series}\label{sec:overview}
Part~I proves \hyperref[thm:all]{homogeneous SHGH at ten points} and
\hyperref[thm:open]{exactness in nearby directions}. Using Part~II's
\hyperlink{series-replace}{gluing theorem}, Part~III gives
\hyperlink{series-every-count}{open sets of exactness at every integral scale} for $n\ge10$.
Part~IV proves \hyperlink{series-plane}{de Fernex's strong $\Delta$-conjecture} for $n\ge5\cdot10^{13}$
and \hyperlink{series-shgh}{corrected SHGH on open sets of asymptotically full measure}.
For large $n$, Part~V finds a
\hyperlink{series-fullcones}{sharp half-space where the nef cone, the closed positive cone and the closed cone of curves agree}
and proves \hyperlink{series-surfaces}{uniform interpolation on polarized surfaces}.

The proofs in Parts~I--V are independent of OpenAI's proof of
Nagata's conjecture \cite{OA}. We have drawn on ideas of OpenAI and
later authors to simplify our arguments and computations. For example,
Part~V uses both branches at a node to bound the initial exponents of
sections, following separate work of OpenAI and of Ito on
Seshadri constants cited in \cite[Section~3.1]{V}.

\seriesguide{geometric-input}{Part I. From one ray to a neighborhood}
Strictness in Nagata's inequality for each curve gives no uniform
radius about $e_{10}$. Smoothing two divisors together gives an
elliptic curve and a genus-two curve whose normal directions we
can prescribe independently (Section~\ref{sec:geom}). Varying the
powers and contact orders then gives room for all nine weight
parameters (Section~\ref{sec:weightmap}). Counting sections on the
special fiber alone does not tell us which ones lift. Our
\emph{exact degeneration} tests the restrictions of one residual
section to both curves (Section~\ref{sec:proof-overview}).
Part~II tests the same outer
section in every Taylor degree \cite[Section~5]{II}.
Part~III varies several curves together and uses the pole
filtration on their normalizations \cite[Section~3]{III}.

\seriesquestion{questions}{What survives when the number of points changes?}
On an open set $U\subset\Omega_n$ we ask for two forms of exactness.
At \emph{large scale}, each compact $Q\subset U$ admits a threshold
$R_Q$ such that every integral list with $u\in Q$ and $R\ge R_Q$
is exact. At \emph{every integral scale}, we require exactness for
all integral lists with $u\in U$, including the primitive list on
each ray that has one. Theorem~\ref{thm:open} gives both kinds of
neighborhoods of $e_{10}$. Its two radii have different uses in
Parts~III and~IV.

\seriesguide{replace}{Part II. Replacing a point by several points}
Replacing a weight $a$ by a block
$av$ with $v\in\Omega_s$ gives a homeomorphism
\[
  \Omega_r\times\Omega_s\longrightarrow\Omega_{r+s-1},\qquad
  ((u_1,\ldots,u_{r-1},a),v)\longmapsto(u_1,\ldots,u_{r-1},av).
\]
The norm of the block recovers $a$.
Biran's deformation to the normal cone glues nef classes in
these coordinates \cite[Theorem~2.A and Section~5.2]{Bir}.
Part~II proves that the map also transports open sets of
large-scale exactness \cite[Theorem~B]{II}.

The sum of squares is preserved, but what happens to the
linear term of the jet length? Four double points impose
twelve conditions, a quadruple point only ten. On the attached
plane the quartics double at four general marks restrict to a
three-dimensional space on the attaching line. Membership
in that space accounts for the two extra conditions. For
simultaneous replacements with general identifications of
the attaching lines, Part~II computes the dimension of
matching sections by a maximum over subsets of the attaching
lines \cite[Theorem~3.1]{II}. The quartet calculation in
\cite[Proposition~3.3]{Z36} is the case of equal multiplicities
\cite[Example~4.6]{II}.

At four points there is no open set of exact directions.
To vary the four multiplicities, Part~II uses exact degeneration
and the first obstruction to lifting. It deduces large-scale exactness
from nefness on a relatively open set and explicit intersection inequalities
\cite[Theorems~9.2 and~11.1]{II}.

\clearpage
\seriesguide{every-count}{Part III. Open cones for ten or more points}
Replacing one point by ten adds nine. The smaller ball of
Theorem~\ref{thm:open} starts the induction. Four families at
$11,13,15,17$ points supply the eight remaining residues, since a
four-point collision allows one further weight to vary from zero.
For every $n\ge10$ this gives a nonempty open set of large-scale
exactness in $\Omega_n$. All its real directions are strictly nef.
Deleting a locally finite set leaves exactness at every integral
scale \cite[Theorems~A, B and Corollary~C]{III}.

For $2\le n\le9$, corrected SHGH holds for all lists
\cite[Corollary~1.12]{CM}. An open set of exactness would require
an open set of nef null directions. The polyhedral del Pezzo nef cones
give only finitely many for $2\le n\le8$, and at nine points all are
rational \cite[Lemma~4.4 and Proposition~4.5]{II}. Thus ten is sharp for $n\ge2$.

The extra point may stand for an exact list. For $q\ge1$ there is an
open set in $\Omega_{10q+1}$ where exactness survives appending
$q$ independent exact lists, each of jet length at most a small fixed
multiple of the squared norm of the first $10q+1$ multiplicities
\cite[Corollary~9.1]{III}.
Part~IV uses this to restore small multiplicities along several exceptional
curves at once \cite[Proposition~12.3]{IV}.

Insertion usually changes the center. For example inserting
$e_{10}$ into one entry of $e_{10}$ gives nine weights
$1/\sqrt{10}$ and ten weights $1/10$. To prescribe a center
for larger numbers of points we also need estimates in directions
transverse to a coordinate face. Part~III obtains an explicit
$z\in\Omega_{10}$, distinct from $e_{10}$, such that
\[
 D\bigl(1;\sqrt{1-X^2-Y^2}\,x,X,Y\bigr)\quad\text{is nef}
\]
for $x\in\Omega_{10}$ within $0.00030$ of $z$ and independently
$0\le X\le 0.0015$, $0\le Y\le 0.0085$. The classes are
strictly nef after omitting zero weights. A change of marking
gives a neighborhood in which one weight varies about $1/2$
\cite[Theorem~D and Corollary~E]{III}.
These estimates use only the first marked family.
Using both curves, \cite[Proposition~11.1]{III} yields the
following estimate for Part~V. For ten positive real weights with
$\max m_i\le1.00562\min m_i$, the class
$D(\|\mathbf m\|_2;\mathbf m)$ is strictly nef \cite[Lemma~2.4]{IV}.

\seriesguide{plane}{Part IV. The de Fernex cap}
For $n\ge5\cdot10^{13}$ every nonzero nonnegative
integral list is exact if
\[
 u\cdot e_n\ge1-\max\{0.58/n,\,6\cdot10^{-17}\}.
\]
The proof uses the larger ball of Theorem~\ref{thm:open} and
the transverse estimate with $X=0$. The region contains a ball
of fixed radius and the closed de Fernex cap
$\sum_i u_i\ge\sqrt{n-1}$. On this cap every ray is nef and
no rational ray contains a nonzero effective divisor
\cite[Theorem~A and Corollary~8.2]{IV}.
This proves the $\Delta$-conjecture and de Fernex's strong
$\Delta$-conjecture \cite[Conjectures~3.2.4 and~3.2.9]{CHMR}
in this range. By convexity and duality, the nef cone, the closed
positive cone and the closed cone of curves agree on
$(K_{X_n}-(\sqrt{n-1}-3)H)D\ge0$. In particular, we obtain
de Fernex's cone equality \cite[Proposition~3.4]{dF} without
assuming the $(-1)$-Rays Conjecture.

Part~IV groups comparable multiplicities in intervals, allowing exceptions
\cite[Theorem~C]{IV}. Its test on upper tails $\{i:w_i\ge t\}$ of the
reference weights permits independent integral multiplicities in
$[sw_i,Dsw_i]$ for every $s>0$.
One may use any number of groups of size at least
$\lceil\Lambda(D)\rceil$ and largest-to-smallest ratio at most $D$.
For the optimal tail threshold $\Lambda_*(D)$,
$\Lambda_*(D)/D^2$ tends to a finite positive limit
\cite[Theorem~8.6 and Corollary~8.7]{IV}.
Away from the cap a few large weights may carry a fixed fraction
of the squared norm. Two successive collisions complete such a
list with smaller weights.

Normalize spherical area by $\sigma_n(\Omega_n)=1$. Let $\mathcal G_n$
be the largest open subset of $\Omega_n$ with exactness at every integral
scale. The cap has vanishing area, yet $\mathcal G_n$ misses only a fraction
\[
 p_n:=1-\sigma_n(\mathcal G_n)\sim 2\sqrt{2/\pi}\, n^{3/2}2^{-n/2}.
\]
The line caps $u_i+u_j>1$ give this asymptotic with exponentially
small relative error. Conics come next. Part~IV separates exceptional
contributions through degree twenty \cite[Theorem~B and Sections~14--16]{IV}.

\clearpage
\seriesquestion{shgh}{How much of SHGH does area measure?}
For $(9,9,1^{63})$ in degree sixteen the doubled line through the
first two points accounts for the one-dimensional kernel. Thus corrected
SHGH holds although exactness fails. Let $\mathcal C_n$ be the corresponding
largest open set for the corrected formula, applied separately to each
$(d,\mathbf m)$. Writing $\mathcal N_n$ for the nef directions, we have
$\mathcal G_n=\mathcal C_n\cap\operatorname{int}\mathcal N_n$.
Restricting to large scales preserves this identity and, for $n\ge2$,
the area of each region \cite[Proposition~14.1]{IV}. For $n\ge10$,
large-scale exactness on an open set implies strict nefness throughout.
For a region where correction changes the answer see
\cite[Proposition~18.4]{IV}. The missed fraction
$p_n^{\mathrm{corr}}:=1-\sigma_n(\mathcal C_n)$ satisfies
\[
 \lim_n(p_n^{\mathrm{corr}})^{2/n}=1-\theta_*<1/401 .
\]
Here $\theta_*$ is the infimum of $1$ and $d^2/\|\mathbf m\|_2^2$
over nonexceptional negative integral curves of positive degree
for all $n$. The limit vanishes exactly under weak SHGH, which
says that every negative integral curve is exceptional. The bound
$\theta_*>400/401$ proves this conjecture \cite[Conjecture~0.1]{dFN}
through plane degree twenty for all $n$ \cite[Theorems~D and~15.4]{IV}.
Let $r_n$ be the part of $p_n$ left after discarding every $u$
with $D(1;u)C<0$ for some exceptional curve $C$. Then
$\limsup_n(p_n^{\mathrm{corr}}-r_n)^{2/n}<1/486$
\cite[Theorem~17.6]{IV}. If $\theta_*<1$, the finite curve
tests in Part~V determine the leading coefficient after
correction \cite[Theorem~16.6]{V}.

Full SHGH at $r\ge7$ points reduces to the corrected formula
near a single direction at $r+1$ points, obtained by normalizing
the positive, coprime multiplicities of an exceptional curve. For $r=10$ take
$(4,1^{10})/\sqrt{26}$. The formula holds on the ray itself
\cite[Theorem~E]{IV}.
If full SHGH fails for any number of points,
the fraction $P_n(1/n)$ within $1/n$ of the complement of the
large-scale corrected region satisfies \cite[Theorem~18.8]{IV}
\[
                  \liminf_n nP_n(1/n)^{2/n}\ge 2\mathrm e/\pi .
\]
For an uncorrected test, normalize $(\sqrt{m_i(m_i+1)})_i$ to
length one. Full SHGH for all $n$ is equivalent to
exactness whenever the three largest normalized entries sum
to at most one \cite[Theorem~18.2]{IV}.

Among degree-$d$ systems in standard form with nonnegative square
at $\lfloor d^{2/3}\rfloor$ points, maximize the rank defect
(the smaller of the kernel and cokernel dimensions).
Twice this maximum divided by $d^2$ differs by $O(d^{-2/3})$
from $(1-\sqrt{\theta_*})/(1+\sqrt{\theta_*})$, the supremum
of divisor volumes on the standard part of the projectivized
null cone in plane degree one \cite[Theorems~19.1 and~19.2]{IV}.

The same limit holds unconditionally for the largest error in
the corrected dimension over \emph{all} numbers of points and multiplicity vectors in
degree $d$, with the same normalization. Thus weak SHGH is equivalent
to uniformly subquadratic error. With the canonical term, injectivity tests in one degree bound
the threshold for full SHGH from both sides with vanishing error \cite[Theorems~19.5--19.7]{IV}.

\seriesguide{fullcones}{Part V, Theorem A. Where the three cones agree}
Let $\pi:X\to Y$ blow up $n$ very general points on a smooth
complex projective surface $Y$. Write $H$ for an ample real class of square
one on $Y$ and for its pullback. Part~V answers Di Sciullo's question
\cite[Problem~5.1]{DS}. For $n\ge n_0(Y,H)$ the nef cone, the closed
positive cone and the closed cone of curves agree on $(K_X-sH)D\ge0$
if and only if
\[
   s\ge s_n:=K_YH+\sqrt{(K_YH)^2-K_Y^2+n-1}.
\]
The bound on $n$ is uniform on compact sets of such $H$ \cite[Theorem~A]{V}.

For the line class on $\PP^2$ this gives $s_n=\sqrt{n-1}-3$.
On the null sphere $D=H-\sum_j u_jE_j$, $\|u\|_2=1$, the inequality
$K_XD\ge s_n$ becomes $\sum_j u_j\ge\sqrt{n-1}$, precisely the cap
of Part~IV. On the wall $u_i=0$ the only point of this cap has
$u_j=1/\sqrt{n-1}$ for all $j\ne i$.

When the Picard number of $Y$ exceeds one, the class pulled back
from $Y$ can also vary. On the null sphere $HD=1$, $D^2=0$, write
$D=H+t-\sum_j w_jE_j$ with $t\in H^\perp$ on $Y$. Then
\[
   -t^2+\|w\|_2^2=1,\qquad K_XD=K_YH+K_Yt+\sum_j w_j .
\]
On the wall $DE_i=w_i=0$ the sum has $n-1$ terms. By the Hodge
index theorem the linear part on this wall has squared norm
$(K_YH)^2-K_Y^2+n-1$. Thus $K_XD$ attains its maximum $s_n$
there at a unique point $D_i$, where the cap is tangent to the wall.
For $s<s_n$ the cap crosses
into $DE_i<0$, giving non-nef null classes. For $0<\varepsilon<s_n-s$
the half-space also contains $D_i+\varepsilon E_i$, which lies in the closed
cone of curves and has square $-\varepsilon^2$. Both inclusions are strict.
Every negative integral curve $\Gamma$ satisfies
\[
          K_X\Gamma+\sqrt{-\Gamma^2}\le s_nH\Gamma .
\]
Only the $E_i$ attain equality, with a uniform improvement
for other curves. On a wider cut the negative part in the Zariski
decomposition is precisely the excess exceptional divisor
\cite[Propositions~2.4 and~2.5]{V}. Part~V measures the
$(\rho(Y)+n-2)$-dimensional locus of projective null rays near which
the cones agree and gives a Cartier version for integral projective
surfaces
\cite[Proposition~2.2, Theorems~2.3, 10.1 and Corollary~10.2]{V}.

\seriesguide{surfaces}{Part V, Theorem B. Uniform interpolation}
Let $\mathcal A$ be a family of ample line bundles on $Y$ such that the
classes $A/\sqrt{A^2}$ have compact closure. For each $A\in\mathcal A$
and $n\ge n_0(Y,\mathcal A)$, choose the very general points after fixing $A$.
Then \cite[Theorem~B]{V} gives
\[
 h^0\left(d\pi^*A-\sum_i m_iE_i\right)=
 \left[h^0(Y,dA)-\sum_i\mathsf j(m_i)\right]_+
\]
in every degree $d\ge0$ and at every integral scale within a fixed
angle of the equal direction. At equal weights the Nagata--Biran--Szemberg
equality $\varepsilon(A;n)=\sqrt{A^2/n}$ holds with the same threshold
for all $A\in\mathcal A$.
Both theorems complete a big nef class to square zero by further
blow-ups, using a flag in the ample case and degeneration along
null curves at the boundary \cite[Theorems~2.1 and~4.4]{V}.
For exactness we combine completion on ruled surfaces with two
collisions from Part~IV. The half-weight estimate of Part~III
enters the explicit counts \cite[Section~B.2]{V}. If every one-point
list is exact for $(Y,A)$, every exact plane list transfers directly
\cite[Proposition~18.1]{V}.

Let $p_n(Y,A)$ be the fraction of $\Omega_n$ missed by the largest
open set of exactness for $A$ at every integral scale. Then
$p_n(Y,A)^{2/n}\to1-\theta_A$, where $\theta_A$ is the infimum over
all finite weight lists of the squared ratio of the weighted Seshadri
constant to its volume bound. If $\theta_A<12/13$, the four lists
$(1),(1,1),(2,1),(3,1)$ determine both $\theta_A$ and the leading
coefficient of $p_n(Y,A)$
\cite[Theorem~12.3 and Corollary~12.4]{V}. For a fibration with connected fibers and general
fiber $F$ with $A^2\ge2(AF)^2$, the caps $u_i>AF/\sqrt{A^2}$
give the leading area with exponentially small relative error.
Requiring strict nefness preserves the rate and leading term.
The proof uses the strict form of insertion \cite[Proposition~2.1]{II} and
the ten-point bound \cite[Lemma~2.4]{IV}. See
\cite[Corollary~5.3, Theorems~9.4, 11.1 and Section~12]{V}.

After keeping the closed exceptional inequalities, the
remaining missed area detects all new nonexceptional
negative curves as the polarization varies. For a prime curve
$C$ on $Y$ put $Q=\sum_i\nu_i^2$ for its multiplicities at
very general points. The infimum $\theta_*(Y)$ of $1$ and all $C^2/Q$ with
$Q>0$ and nonexceptional strict transform, over all $n$,
is recovered from the supremum of the volumes of the associated
square-zero divisors satisfying the exceptional inequalities
\cite[Theorems~13.1 and~13.3]{V}.

The strict transform of $C$ has negative square exactly when $C^2/Q<1$.
The cap $u\cdot\nu>AC/\sqrt{A^2}$ that it excludes for $A$ is
nonempty precisely when $(AC)^2/(A^2Q)<1$. The Hodge index theorem
gives $C^2/Q\le (AC)^2/(A^2Q)$, with equality in the plane.

On a product of two curves of positive genus, take the exterior
product $A$ of line bundles of degrees $1$ and $3$. Both fibers through
the $i$th mark have strict transforms of square $-1$ and positive genus.
Since $A^2=6$, the fiber of $A$-degree one excludes $u_i>1/\sqrt6$,
whereas the other excludes no direction. Here $\theta_*(Y)=0$
and $\theta_A=1/6$ \cite[Sections~1.3 and~13.6]{V}.

On an integral complex surface the cap and rate theorems extend to
$H^0(Y,\mathcal F(dP))$ for a fixed rank-one torsion-free sheaf if
each $H^0(Y,dP)$ is finite-dimensional for $d\ge0$ and a finite subsystem of
$|bP|$ has two-dimensional image for some $b>0$ \cite[Theorem~15.1]{V}.
Even on a product of curves, an ample imposed divisor can give
a rank defect in every sufficiently large degree \cite[Section~11.3]{V}.

\seriesguide{uniformity}{One open set for several polarizations}
For any such family $\mathcal A$ of ample line bundles,
\cite[Theorem~B]{V} gives a common open set of exactness at every
integral scale. Its relative area is at least $1-e^{-cn}$ for all large $n$.
For normalized big nef classes in a compact set the cap, rate
and threshold for prescribed multiplicities are uniform. Minimizing curve
degrees over the closure of a given family gives the leading term
when the rate is positive \cite[Theorems~5.2 and~9.2]{V}. For ample
bundles on a smooth surface the common exact and common strictly
nef regions differ by an area smaller than every fixed exponential.
Requiring both preserves the leading term \cite[Corollary~9.5]{V}.

The very general points are chosen after the line bundle.
On a smooth surface the same marks can serve all representatives
of an ample numerical class on a nonempty open set for all
large $n$ precisely when $q(Y)=h^1(Y,\mathcal O_Y)=0$.
If $q(Y)>0$, each choice of $n\ge3$ distinct marks gives
arbitrarily large square systems in every nonempty open
region for which some twist fails \cite[Theorem~14.1]{V}.
In the plane the Picard variety is trivial and one choice of marks
works for all integral systems. On every smooth projective $Y$,
for each representative, jets in degree $d$ approximate the
weighted nef region for fixed $n$ to within $O(1/d)$ in
Hausdorff distance. The
bound $h^1=O(d^{3/2})$ for integral curves and effective
nef divisors holds uniformly in the number of points
and the representative, with degree measured by a fixed
very ample class \cite[Theorems~14.2 and~14.4]{V}.

\seriesguide{clusters}{Prescribed infinitely near points}
On a smooth polarized surface take a very general realization
of a fixed proximity diagram. Its centers may be infinitely
near. The nonnegative multiplicities are \emph{consistent} if each
is at least the sum of the multiplicities at points proximate to that
center. For a consistent integral list $b\ne0$ put
$\widehat\varepsilon_A(b)$ equal to its weighted Seshadri
constant divided by the volume bound. Add $n$ positive integral
multiplicities $\mathbf m$ at very general ordinary points, with
$\max m_i/\min m_i$ bounded by a fixed constant. Put
$\xi=\|b\|_2/\|(b,\mathbf m)\|_2$. For fixed $v<1$ and sufficiently
large $n$, under $\xi^2\le v$, exactness at all integral
scales is equivalent to
\[
                        \xi\le\widehat\varepsilon_A(b).
\]
The rank tests keep the jet conditions at the prescribed centers
\cite[Proposition~7.1 and Corollary~7.5]{V}.

On each face of the consistency cone, Part~V computes the
exponential rate of the missed area using open sets in the
full cone. It gives the leading coefficient when this rate
is positive and a bound smaller than every
fixed exponential otherwise
\cite[Theorems~5.1 and~9.2]{V}. In the plane the $2/N$ power
of the missed fraction tends to $1/2$, with $N$ the dimension
of the span of the face including the ordinary multiplicities.

For a point and a free point infinitely near to it, both of multiplicity
$q$, and $h^2$ ordinary points of multiplicity $m$, assume $h\ge2$, $m\ge1$ and $q\ge h(m+1)$.
Surjectivity for $d\ge2q-1$ proves the Greuel--Lossen--Shustin
prediction for this family in its range $d>2q+m$ \cite[Section~16.1]{V}.
For the relative interpolation problem of Cook, Harbourne,
Migliore and Nagel, the source is $H^0(\PP^2,\mathcal I_Z(d))$
with $Z$ any fixed zero-dimensional scheme. Exactness holds
on open sets of area tending to one. Through exceptional degree
twenty the missed fraction has the same asymptotic terms
as for $Z=\varnothing$
\cite[Corollary~16.5]{V}.

\endgroup
\clearpage
\section{Simultaneous smoothing of the two marked curves}\label{sec:geom}
We need two smooth curves on one marked surface and independent
control of the deformations along which their sections lift.
We start by blowing up the ten nodes of a rational sextic.
The choice of sextic makes the resulting Coble surface $X_0$
unnodal, as we check in Lemma~\ref{lem:projection}. A quadratic
pencil on the normalization pairs the contacts of two divisors
with the sextic. Differentiating the matching conditions for
these pairs gives the required rank before we smooth the curves.

\guide{Cohomology jump loci}
Let $\pi:\mathcal Y\to S$ be a proper flat family of marked surfaces
and let $\mathcal L$ be a line bundle on $\mathcal Y$. We use the
\emph{degree-zero cohomology jump locus}
\[
 V^0_1(\mathcal L/S)=
 \{s\in S\mid h^0(\mathcal Y_s,\mathcal L_s)\ge 1\}.
\]
We give it the determinantal scheme structure of
\cite[Definition--Proposition 2.2 and Corollaries 2.3--2.5]{BW}.
For a local finite free model $F^\bullet$ of $R\pi_*\mathcal L$,
its ideal is generated by the minors of size $\operatorname{rk}F^0$
of $d^{-1}\oplus d^0$. In a model starting in degree zero these
are the maximal column minors of $d^0$. At the points used below
$h^0=1$ and $h^2=0$. Splitting off identity maps leaves
$\calO_S\to\calO_S^{h^1}$, so the entries of one
column generate the ideal, including on infinitesimal bases.
Indeed, over a local Artin base a lift of a generator on the
closed fiber must be represented in degree zero by a unit.
The column kills such a unit precisely when all its entries
vanish. In particular, a tangent vector belongs to the jump
locus exactly when the section lifts over the corresponding
dual numbers.
For a marked divisor class $A$ write $V(A)$ for this locus with
$\mathcal L=\calO_{\mathcal Y}(A)$. Intersections of these
loci are scheme-theoretic.

\begin{proposition}[A simultaneous marked smoothing]\label{prop:pair}
There is a marked one-parameter family of plane blow-ups through
$X_0$ whose geometric generic fiber $Y$ contains smooth curves
$G_f$ and $G_s$ with classes
\[
 [G_f]=D(67;23,21^9),\qquad [G_s]=D(6;1,2^9),
\]
meeting transversely in one point $P$. Their data are
\[
\begin{array}{c|rrr}
 &g&G_i^2&KG_i\\ \hline
 G_f&2&-9&11\\
 G_s&1&-1&1
\end{array}.
\]
On the marked base $V([G_f])$ and $V([G_s])$ are smooth of
codimensions ten and one and meet transversely at $Y$. Thus a
deformation of $Y$ realizes, independently, all conormal extensions
of $M_i=\calO_{G_i}(-G_i)$ by $\calO_{G_i}$.
After fixing four of the marks as a projective frame, the
common locus in the resulting slice is a smooth curve.
Inside $V([G_s])$ there is a
smooth ten-dimensional germ on which the obstruction to lifting the
section cutting out $G_f$ induces an isomorphism of the tangent
space with $H^1(G_f,\calO_{G_f}(G_f))$. The
semistable limits of $G_f,G_s$ have dual graphs consisting of
two loops of lengths $16,6$ meeting at one vertex and one loop
of length $2$, respectively.
\end{proposition}

The marked slice has dimension twelve. A curve of simultaneous
smoothings uses one parameter, leaving room for precisely the
eleven independent normal directions, ten for $G_f$ and one
for $G_s$. The rank calculation below shows that the two
classes realize this count. It gives the arc of
Section~\ref{sec:comparison}. We also record the loop
lengths because they determine the degenerations used for the
elliptic period in Section~\ref{sec:ell} and the pole bounds in
Section~\ref{sec:first-rank}.

\begin{samepage}
\raystep{curves}{Fixed curves for $D_\circ$}
On $X_0$ the sextic transform satisfies $D_\circ J=-2162$.
On $Y$ the same class has
\[
          D_\circ G_f=67d_\circ-212m_\circ=-263,\qquad
          D_\circ G_s=6d_\circ-19m_\circ=-55 .
\]
Both curves must occur in every member of $|D_\circ|$ on $Y$.
Thus $D_\circ$ fails to be nef on $Y$ even though it is ample
on $X$. To establish
emptiness there we must determine which sections on $Y$ can
extend when the points move.\par
\end{samepage}

The first three lemmas supply the incidence, the intersection
bound and the ruled component. We then construct the family and
identify its independent directions. From now on $h(D)=h^0_Y(D)$.
The subscripts $f,s$ refer to the fast and slow normal parameters
of Section~\ref{sec:comparison}.

\subsection{The marked sextic}\label{sec:geom-1}
The smoothing requires twelve pairs of contacts whose quotient
values can be varied independently. We first arrange the pairs
over a finite field, then use the same Jacobian both to lift them
and to test independence.

\begin{lemma}[Incidence with a quadratic pencil]\label{lem:incidence}
There are a ten-nodal rational sextic, a line through its
first node and a degree-two map from its normalization to
$\PP^1$ with the following properties. The twenty branches
at the nodes and the four residual intersections with the
line form twelve unramified fibers. One fiber consists of
the two branches at the first node. Alternating the remaining
pairs with the node identifications gives two paths between
the residual intersections, through seven and two nodes.
On the incidence space of marked sextics, lines through the
first node and quadratic pencils, the twelve differences of
quotient values, in local coordinates, have independent
differentials at this configuration.
\end{lemma}
\begin{proof}
In a normalization coordinate $t$ set $\iota(t)=2/t$ and take
the line $L$ given by the second plane coordinate vanishing.
For parameters $v_0,\ldots,v_{10}$ use the following binary
sextics, giving coefficients in increasing powers of $t$ and
homogenizing in degree six.
\[
\begin{aligned}
 X_1&=(v_0,v_1,v_2,v_3,0,0,1),\\
 X_2&=(0,16,8v_7,4v_6,2v_5,v_4,0),\\
 X_3&=(0,1,v_8,v_9,v_{10},0,0).
\end{aligned}
\]
Write $V=(X_1,X_2,X_3)$. The first node is the image of
$0,\infty$. We describe a simple solution of the other incidence
equations over $\FF_{13}[\theta]/(\theta^2-2)$, denoting
$a+b\theta$ by $(a,b)$. Start with the coefficient vector
\[
               (7,4,6,3,4,12,7,10,1,7,8).
\]
The extra contacts with $L$ are $(5,4),(5,6),(5,7),(5,9)$.
Index the nine remaining node pairs by $0,\ldots,8$ in row
order, omitting the distinguished node. We retain these indices
whenever we return to this incidence calculation. They are
independent of the final labels of the exceptional divisors.
\[
\begin{array}{ccc}
 (0,2),(3,3)&(0,6),(10,5)&(0,7),(10,8)\\
 (0,11),(3,10)&(2,5),(10,6)&(2,8),(10,7)\\
 (3,5),(6,10)&(3,8),(6,3)&(8,5),(8,8).
\end{array}
\]
The 22 distinct parameters form eleven free $\iota$-orbits.
Starting at the first or second extra contact, apply $\iota$,
switch branches whenever a node is reached, and repeat. The two
paths back to $L$ visit respectively
\[
                 (7,2,0,8,3,1,6),\qquad (5,4).
\]
In particular all 24 contacts, including $0,\infty$, are
unramified for the quotient $\pi(t)=[t^2+2:t]$.

The script \texttt{verify-ten-incidence.py} checks this incidence
and the root test below. For the indicated pairs $(s,t)$
the images agree and the ten node images are distinct.
The determinant of the rows $V(s),V'(s),V'(t)$ is nonzero,
using the reversed sextics for the derivative at infinity.
The six roots of $X_2$ are simple and the four extra contacts
avoid every node. These tests also certify the degree and
birationality. The integral image has at least ten singular
points by the transverse branches, so its degree is at least
six by the plane genus formula. The product of its degree
and the generic degree of the map is six minus the degree
of the common divisor of the three sextics. Thus there is no base point,
the degree is six, and the ten ordinary nodes exhaust the
singularities.

Use one variable per free orbit, taking the first parameter
encountered in the displayed order, first the extra contacts
and then the node pairs read by rows. Substitute $2/t$ for
its partner. In these eleven variables and the eleven $v_i$,
impose $X_2=0$ at the four extra contacts and, at each other
node $(s,t)$, impose
\[
 X_j(s)X_2(t)-X_j(t)X_2(s)=0\qquad(j=1,3).
\]
Here $X_2$ is a unit at both branches. With coefficient columns
first, the Jacobian determinant is $1+2\theta$ modulo 13.
One may compute each column by taking a difference of step 13
modulo $13^2$ and dividing by 13. The first Newton correction
gives coefficient vector
\[
              (7,4,19,55,4,116,150,49,1,85,125)\pmod{169}.
\]
Multivariate Hensel lifting in the unramified quadratic
extension gives a characteristic-zero solution. It is isolated
with invertible Jacobian in this algebraic system, hence defined
over a number field. We fix an embedding in $\CC$. The open
incidence properties persist.

To interpret this determinant, first let all 22 contact parameters
vary independently of the eleven coefficients. With the pencil fixed,
the 22 incidence equations have invertible derivative in the contact
parameters. The four line contacts give four nonzero scalar blocks,
and the nine nodes give two-by-two blocks whose columns are the two
branch tangents up to nonzero factors. Thus the coefficients are
local coordinates on this eleven-dimensional incidence space.

Consider a tangent vector on which all eleven differences of quotient
values vanish to first order. Since the quotient is unramified at
both contacts of each pair, the velocity of the second contact is
then the differential of $t\mapsto 2/t$ applied to the first velocity.
Substituting these velocities into the linearized incidence equations
gives precisely the square Jacobian computed above. Its kernel is
zero. Thus the eleven differences have independent differentials
on the incidence space.

The twelfth difference, for the first node, vanishes identically
in these variations. Varying the pencil to $[t^2+2:t+\epsilon]$
gives the reciprocal quotient coordinate the values $\epsilon/2$
and $0$ at $0$ and $\infty$, respectively. This adds one to the
rank regardless of the variations of the other eleven differences.
We obtain twelve independent differences on the space of
marked sextics, lines through the first node and quotient
pencils. Indeed the displayed variations give such families,
and changing frames or transporting the normalization
coordinate only changes the zero-error differential by
invertible row factors.
\end{proof}

\subsection{Root test and projection}\label{sec:geom-2}
We use a test modulo twice the Picard group to exclude
$(-2)$-curves. Adjunction will then place the projections of all
effective classes in a single closed cone.

\begin{lemma}[Unnodality and projection]\label{lem:projection}
On the blow-up $X_0$ of the nodes in Lemma~\ref{lem:incidence}
there is no smooth rational curve of square $-2$.
For every effective class $D$ the projection
$P_D=D+(KD)K$ onto $K^\perp$ is zero or has nonnegative square
and positive plane degree. The projection assertion holds on
the geometric generic fiber of any marked deformation of $X_0$.
\end{lemma}
\begin{proof}
Blow up the ten nodes to get $X_0$. The strict transform of the sextic
$J\simeq\PP^1$ has class $-2K$ and square $-4$.
For a root $D(e;b_i)\in K^\perp$ of square $-2$, write $I$
for the indices of odd $b_i$. Since $\sum b_i^2=e^2+2$,
reduction modulo four gives $|I|\equiv e^2+2\pmod 4$.
Thus $|I|=2,6,10$ for even $e$ and $|I|=3,7$ for odd $e$.
The set $I$ also determines the parity of $e$, so it specifies
the class modulo twice the Picard group. Each representative
below satisfies $\sum b_i=3e$ and has square $-2$.
\[
\begin{array}{c|l}
 |I| & \text{representative}\\ \hline
 2&E_i-E_j\quad (I=\{i,j\})\\
 3&H-\sum_{i\in I}E_i\\
 6&2H-\sum_{i\in I}E_i\\
 7&3H-\sum_{i\in I}E_i-2E_j\quad(j\notin I)\\
 10&4H-\sum_i E_i-2E_j .
\end{array}
\]
Compare the $496$ classes in \cite[Theorem~3.2]{CD}.
Distinctness of the ten ordinary marks treats the $\binom{10}2=45$
exceptional differences. Neither sign is effective. In the
other rows it suffices to exclude the positive-degree sign.

\guide{Testing one representative in each parity class}
The remaining $451$ systems give square matrices. To specify
the minors we sort the nodes in $X_1=1$ lexicographically
by $(a,b,c,d)$ when $(X_2,X_3)=(a+b\theta,c+d\theta)$,
using the representatives $0,\ldots,12$.
We number all ten from one for this test only and take the first
available $j$ in each of the last two rows of the table. For
multiplicity $c$ at $(a,b)$ the Taylor rows have indices $i+j<c$.
The entry on $x^k y^l$ is
$\binom{k}{i}\binom{l}{j}a^{k-i}b^{l-j}$,
with value zero when an exponent is insufficient. The
columns are ordered by increasing $k$, then increasing $l$.
In degrees
$1,2,3,4$ respectively, $117,210,120,1$ of the
$120,210,120,1$ determinants are units modulo 13.
For the triples $(1,3,10),(1,4,9),(2,9,10)$ the same determinants
on the corrected nodes modulo 169, divided by 13, are
$6,6,6\theta$ modulo 13. All are therefore nonzero on the lift.
In particular all $\binom{10}{3}=120$ line determinants are
nonzero in characteristic zero. No three of the lifted marks
are collinear. Any four therefore form a projective frame, a
condition that persists in a neighborhood.

\guide{Why the finite test excludes every $(-2)$-curve}
Suppose there were a smooth rational curve $A$ of square
$-2$. Adjunction gives $KA=0$, so $A$ is disjoint from $J$.
We will produce an effective class among the two signs of
its table representative. Choose the sign $\alpha$ with
$A\alpha\ge0$. By parity, $Z=(A+\alpha)/2$ is integral and
lies in $K^\perp$. Moreover
\[
                   Z^2=ZA=-1+A\alpha/2\ge-1 .
\]
The square is even since $K$ is characteristic, so $Z^2\ge0$.
Writing $Z=D(d;c_i)$, we have $d\ge-2$ because the degree of
$A$ is nonnegative and $|H\alpha|\le4$. The inequalities
$d^2\ge\sum c_i^2\ge|\sum c_i|=3|d|$ leave only $Z=0$ or
$d\ge3$. In the first case $A=-\alpha$ already contradicts
the test. In the second, Serre duality identifies the duals of
$H^2(Z)$ and $H^2(Z+K)$ with $H^0(K-Z)$ and $H^0(-Z)$,
respectively. Both vanish by negative plane degree.
Since $KZ=0$ and $X_0$ is rational, Riemann--Roch gives
$\chi(Z)=\chi(Z+K)=1+Z^2/2$. Thus
$h^0(Z)+h^0(Z+K)\ge 2+Z^2$.

Let $b$ cut out $J$. Since $A\simeq\PP^1$ and $KA=0$,
$\calO_A(-K)$ is trivial. Disjointness makes $b|_A$ a nonzero
constant in the square of a trivialization. Choose its square root
$\gamma$ over the algebraically closed field. The map
\[
 H^0(Z)\oplus H^0(Z+K)\longrightarrow H^0(A,\calO_A(Z)),
             \qquad (u,v)\longmapsto u|_A-\gamma v|_A
\]
has nonzero kernel. Indeed, $\deg\calO_A(Z)=ZA=Z^2\ge0$,
so the target has dimension $1+Z^2$, strictly less than
the lower bound for the dimension of the source.
For a nonzero kernel pair the section $u^2-bv^2$ of $2Z$
vanishes on $A$. If it were identically zero then both entries
would be nonzero and $2\operatorname{ord}_J u=1+2\operatorname{ord}_J v$.
This is impossible. Removing $A$ from the divisor of that section
makes $2Z-A=\alpha$ effective, a contradiction. Thus $X_0$ is
unnodal.

\guide{Projection of effective classes}
Since $K^2=9-10=-1$, the class $P_D=D+(KD)K$ satisfies
$KP_D=0$ and $D-P_D\in\RR K$. Thus $P_D$ is the orthogonal projection
of $D$ onto $K^\perp$ for the intersection form, and $P_D^2=D^2+(KD)^2$.
A class of positive plane degree is \emph{future causal} if its square
is nonnegative, \emph{future timelike} if positive and \emph{future null} if zero. For an integral curve
$A\ne J$ on $X_0$ put $\kappa_A=KA=-JA/2\le0$. By adjunction,
$P_A^2=2p_a(A)-2+\kappa_A(\kappa_A-1)$.
This is nonnegative if $\kappa_A\le-1$, since $p_a(A)=h^1(A,\calO_A)\ge0$.

Suppose $\kappa_A=0$, so $P_A=A$. If $A^2<0$, adjunction gives
$p_a(A)=1+A^2/2<1$. Thus $p_a(A)=0$ and $A^2=-2$.
For the normalization $\nu:\widetilde A\to A$, take Euler characteristics
in $0\to\calO_A\to\nu_*\calO_{\widetilde A}\to\mathcal Q\to0$.
Since $\mathcal Q$ has finite support,
\[
  0=p_a(A)=g(\widetilde A)+\sum_{x\in A}\delta_x(A),
  \qquad \delta_x(A)=\operatorname{length}_{\calO_{A,x}}\mathcal Q_x .
\]
All terms are nonnegative, so $g(\widetilde A)=0$ and all $\delta_x(A)$ vanish.
Thus $\mathcal Q=0$ and $\nu$ is an isomorphism. This gives a smooth
rational $(-2)$-curve on the unnodal $X_0$, a contradiction.
Hence $P_A^2=A^2\ge0$.

It remains to check the sign of the plane degree. Since
$HK=-3$ and $\kappa_A\le0$, we have $HP_A=HA-3\kappa_A\ge HA$.
If the blow-down maps $A$ onto a plane curve, then $HA>0$.
If it contracts $A$, then $A=E_i$ for some $i$, so $KE_i=-1$ and $HP_A=3$.
Thus $P_A$ is future causal for every prime $A\ne J$, while
$P_J=0$ because $J=-2K$.

For an effective divisor $D=\sum_A n_A A$ we have
$P_D=\sum_A n_A P_A$. Each summand lies in the closed cone
$\{D(d;\mathbf m):d\ge\|\mathbf m\|_2\}$, which is convex by
the triangle inequality. The sum has positive plane degree
as soon as one summand is nonzero. This proves the assertion
on $X_0$. By semicontinuity of $h^0$, each marked integral
class effective on the geometric generic fiber is effective
on $X_0$, with the same numerical projection. On either
surface every future null $U\in K^\perp$ is therefore nef.
Indeed $UD=UP_D$ since $UK=0$, and $UP_D\ge0$ by
Cauchy--Schwarz in the multiplicity coordinates.
\end{proof}
\par\medskip\noindent\hypertarget{coble-limit}{\textbf{The null sphere and the limit set.}}\enspace
In $K^\perp$ of signature $(1,9)$ the future timelike rays model
$\mathbb H^9$. Its ideal boundary is the eight-sphere of future null
rays. At ten very general points these rays are nef by de Fernex
(Section~\ref{sec:intro-1}). For an unnodal Coble surface we adapt
the limit-set argument in \cite[Theorem~4.1.2(1)]{Zth}.

By Cantat--Dolgachev \cite[Theorem~3.5 and Remark~3.6]{CD}
the action of $\operatorname{Aut}(X_0)$ on the Picard lattice contains $\Gamma=W_{10}(2)$,
the finite-index kernel of reduction modulo two in $W_{10}$.
The ten single-node deletions of $T_{2,3,7}$ give nine finite diagrams and one
affine diagram $\widetilde E_8$ \cite[Proposition~3.1.13]{Zth}.
Thus the reflection simplex has only one ideal vertex, so $W_{10}$
and $\Gamma$ have finite covolume. The limit set of any interior $\Gamma$-orbit
is therefore the entire ideal boundary
\cite[Chapter~12]{Ratcliffe}.

For an ample class $A$, the projection $P_A=A+(AJ/4)J$ has
positive square. Since $J$ is irreducible with $J^2=-4$, we have
$P_AJ=0$ and $P_AC>0$ for every other integral curve $C$.
Every ray in the orbit of $[P_A]$ is nef, so its ideal
limits are nef by closedness.

For the passage from $X_0$ to ten very general points we can instead
use Lemma~\ref{lem:projection} directly. On the irreducible space
of ordered distinct marks, effectivity of each fixed integral class
is closed by semicontinuity. Outside the union of the proper such
loci every effective class $D$ is effective also on $X_0$. Thus
$UD=UP_D\ge0$ for every future null $U\in K^\perp$.
Only integral classes are counted, so one marking works for the
whole real sphere. The converse specialization would not follow
from semicontinuity.

\subsection{The ruled component}\label{sec:geom-3}
We realize the pencil geometrically on a second component.
The normal sequence along a transverse disk identifies the
direction of the disk with a pencil and determines the twists on
both components.

\begin{lemma}[The normal pencil]\label{lem:normal}
Let $J$ be the strict transform of a ten-nodal rational
sextic on the blow-up of its nodes. For any base-point-free
quadratic pencil on $J\simeq\PP^1$, a transverse disk can
be chosen so that the normal bundle of $J$ in the total
space is balanced, $N\simeq\calO_J(-2)^{\oplus2}$, and
$H^0(N(2))\to H^0(\calO_J(2))$ has the given pencil as image.
After blowing up $J$ with exceptional component $W$, the
pullback of $D$ twisted by $-(KD)W$ restricts as in
\eqref{eq:old}.
\end{lemma}
\begin{proof}
Work over the smooth 20-dimensional space of ordered distinct
plane points. Near this configuration the locus supporting the
nodal sextic is smooth of codimension three. Indeed in the
incidence with projective sextics, of ambient dimension
$20+27$, the ten value conditions have independent derivatives
in the sextic coefficients. In a common affine chart even
the polynomials of degree at most three suffice. Evaluation at
the nodes is injective by B\'ezout ($20>18$), hence bijective
by dimension. The twenty
gradient conditions then have invertible derivative in the
point coordinates by the Hessians. The resulting smooth
incidence of dimension 17 projects immersively. With the nodes
fixed, the variation of a sextic restricts to a section of
$\calO_J(J)=\calO_{\PP^1}(-4)$ and therefore to zero. It is
then a multiple of the original sextic, which represents zero
in the projective tangent space.

The only member of $|J|$ is $J$ itself, since $J$ is irreducible
of negative square. Thus the proper projection of the closed
incidence with prescribed double points has a singleton fiber,
reduced by the tangent calculation. It is finite locally on
the base. The fiber algebra is generated by $1$ as a vector
space, so Nakayama's lemma makes the map from the local base
ring onto the finite algebra surjective. This gives a local
closed immersion. Its normal space identifies with
$H^1(J,\calO_J(-4))$ by the obstruction to lifting the curve.
Indeed local equation lifts differ by a normal cocycle,
and its vanishing is equivalent to a first-order embedded
lift. Such a lift has the given marked line bundle by
$H^1(X_0,\calO_{X_0})=0$, hence lies in the incidence.
The target has dimension three.

Blow up this locus in the base. A point over the given sextic
specifies a normal direction, hence a projective extension
class for the normal sequence along a transverse disk
\[
      0\longrightarrow\calO_J(-4)\longrightarrow N
                    \longrightarrow\calO_J\longrightarrow0 .
\]
Indeed local lifts of the disk tangent in $N$ differ by the
same obstruction cocycle. Let $Q_0,Q_1$ span the prescribed
base-point-free pencil. Pulling back the Euler sequence by
$[Q_0:Q_1]$ and twisting by $\calO_J(-2)$ gives
\[
 0\longrightarrow\calO_J(-4)
 \xrightarrow{\,(-Q_1,Q_0)\,}\calO_J(-2)^{\oplus2}
 \xrightarrow{\,(Q_0,Q_1)\,}\calO_J\longrightarrow0 .
\]
Its class is nonzero since $1$ does not lift. Choose the disk
tangent mapping to this class. The two extensions are then
isomorphic with both ends fixed. This gives the splitting type
of $N$ and, after twisting by two, precisely the required image
on sections.

The same argument works over the dual numbers. Lift the two
forms to a basis of any first-order deformation of the pencil.
They still generate $\calO_J(2)$, and the Euler row still
recovers their span. Its class deforms the chosen normal
direction since $H^1(\calO_J(-4))$ commutes with this scalar
extension. If the projective class were constant, rescaling one
end by a unit would identify the sequence with the constant
extension. The image on sections after twisting by two would
then be constant as well. The differential from pencils to
projective extension classes is therefore injective. Both
spaces have dimension two, since pencils form an open subset
of $\operatorname{Gr}(2,3)$ and $h^1(\calO_J(-4))=3$.
Thus both tangent directions of the pencil are available on the
exceptional base divisor. For Lemma~\ref{lem:incidence} take
the pencil of $\pi$.

Blow up the pulled-back family along the relative strict
sextic over the exceptional base divisor $h=0$. The local
ideal has the form $(u,h)$, so the surface family is flat
with seam equation $uv=h$. The central union is $X_0\cup_J W$
where $W=\PP_{\mathrm{lines}}(N)\simeq J\times\PP^1$.
The subline $\calO_J(-4)$ gives the graph of $\pi$ up to an
automorphism on the second factor. The normal bundle of the
exceptional divisor $W$ is the tautological subline. In these
coordinates it is
$\operatorname{pr}_1^*\calO_J(-2)\otimes
 \operatorname{pr}_2^*\calO_{\PP^1}(-1)=\calO_W(-2,-1)$.
Thus twisting the pullback of a marked class $D$ by $-(KD)W$
gives restrictions
\begin{equation}\label{eq:old}
          R_D=D+2(KD)K,\qquad \calO_W(0,KD),
\end{equation}
respectively. Indeed, $W|_{X_0}=J=-2K$ gives the first
formula. On $W$ the pullback is $\calO_W(DJ,0)$ and the twist
contributes $\calO_W(2KD,KD)$. The first degree cancels
because $DJ=-2KD$.
\end{proof}

\subsection{Simultaneous sections and smoothing}\label{sec:geom-4}
We now pass from the contact calculation to simultaneous
smoothing. The restriction sequence on the union computes the
two obstruction spaces. Their joint differential can already
be tested while the surface remains reducible.

\begin{proof}[Proof of Proposition~\ref{prop:pair}]
Apply Lemma~\ref{lem:normal} with the marked incidence of
Lemma~\ref{lem:incidence}.
For $G_f,G_s$ the two old divisors are respectively the
strict transform of $L$ with $\sum_{i>1}E_i$ added, and $E_1$.
Their seam contacts form $r_i=KG_i$ simple pairs over distinct
quotient values, with $r_f=11$ and $r_s=1$. For each pair
use the bridge $\PP^1\times\{\pi(t)\}$ on $W$. This gives
connected matching divisors by the two paths above and the
pair $0,\infty$. Figure~\ref{fig:loops} shows the matching. In each path from
$L$ back to $L$, switching branches at a node amounts to
crossing its exceptional component. Passing to the other
point of a pair amounts to crossing a bridge.

To see why the matching is unique up to scale, restrict first
to the seam. A section on $W$ restricts there to a pullback by
$\pi$ of a form of degree $r_i$. This restriction is injective,
and vanishing at one point of a pair forces vanishing at the
other. For $R_{G_f}$ the nine exceptional curves are fixed,
leaving the pencil of lines through the first node. Choose a
branch on a fixed exceptional curve whose partner is a residual
contact with $L$. The moving line must contain that contact,
so it is $L$. For $R_{G_s}$ there is already a unique section
up to scale. In each case the chosen old section and the bridge
section have the same zero divisor on $J$, so one scalar
suffices to match them.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1mm,y=1mm,font=\small,line join=round,
 old/.style={circle,fill=EPIblue,inner sep=1.9pt},
 bridge/.style={draw=EPIochre,fill=white,line width=.8pt,inner sep=1.85pt},
 slot label/.style={font=\footnotesize,inner sep=1pt,text=EPIblue},
 walk/.style={->,>=stealth,shorten >=6pt,draw=black!80,line width=.62pt}]
\coordinate (L) at (59,0);
\foreach \i/\x/\y in {1/54/6,2/48.6/9,3/41.7/10.7,4/34/11.4,
                         5/26/11.3,6/18/9.9,7/10.8/6.3}{
  \coordinate (a\i) at (\x,\y);
  \pgfmathtruncatemacro{\rev}{16-\i}
  \coordinate (a\rev) at (\x,-\y);}
\coordinate (a8) at (7,0);
\foreach \i/\x/\y in {1/66/8.6,2/80/8.6,3/87/0,4/80/-8.6,5/66/-8.6}
  \coordinate (b\i) at (\x,\y);
\draw[black!70,semithick] (L) \foreach \i in {1,...,15}{--(a\i)} --cycle
                         (L) \foreach \i in {1,...,5}{--(b\i)} --cycle;
\draw[walk] (a2)--(a3);
\draw[walk,shorten >=15pt] (b1)--(b2);
\foreach \i in {1,3,...,15} \node[bridge] at (a\i) {};
\foreach \i in {1,3,5} \node[bridge] at (b\i) {};
\foreach \i/\side in {2/above,4/above,6/above,8/left,10/below,12/below,14/below}{
 \node[old] at (a\i) {};
 \node[slot label,\side=4pt] at (a\i) {$\i$};}
\foreach \i/\side in {2/above,4/below}{
 \node[old] at (b\i) {};
 \node[slot label,\side=4pt] at (b\i) {$\i$};}
\node[circle,draw,fill=white,inner sep=1.45pt] at (L) {$L$};
\node at (32,0) {$16$ edges};
\node at (73,0) {$6$ edges};
\draw[black!28] (94,-16)--(94,16);
\draw[black!70,semithick] (106,0) to[bend left=53] (133,0)
                           (106,0) to[bend right=53] (133,0);
\node[old] at (106,0) {};
\node[left=2.5pt] at (106,0) {$E_1$};
\node[bridge] at (133,0) {};
\node at (119.5,0) {$2$ edges};
\node[font=\small\itshape] at (46,-20) {Fast curve $G_f$};
\node[font=\small\itshape] at (119.5,-20) {Slow curve $G_s$};
\end{tikzpicture}
\caption{Dual graphs of the two limits. Solid discs represent
exceptional curves, hollow squares bridges. On each fast loop
start at the strict transform of $L$ and follow the arrow.
The numbers are edge distances from $L$. The first marked
slot on the long loop is at distance $2$. It carries node $7$
of Lemma~\ref{lem:incidence}.}
\label{fig:loops}
\end{figure}

\guide{The obstruction spaces}
Write $S$ for the local deformation base with seam
parameter $h$, and $\mathcal L_i$ for the twisted line bundles.
Their separate restrictions have no higher cohomology. On
$X_0$ the disjoint exceptional summands have restriction of
degree $-1$, leaving the pencil or the trivial line. On $W$
use the two factors. Write $Z=X_0\cup_J W$ and
$\mathcal L_{i,0}=\mathcal L_i|_Z$. The normalization sequence,
with the inclusions of the components understood, is
\[
 0\longrightarrow\mathcal L_{i,0}\longrightarrow
 \calO_{X_0}(R_{G_i})\oplus\calO_W(0,r_i)
 \xrightarrow{\,\partial_i\,}\calO_J(2r_i)\longrightarrow0 .
\]
Here $\partial_i$ is the difference of the two restrictions
in the given identification on $J$. Since $H^1(J,\calO_J(2r_i))=0$,
we get $H^2(Z,\mathcal L_{i,0})=0$ and
\[
 H^1(Z,\mathcal L_{i,0})=\operatorname{coker}\bigl(
 H^0(X_0,\calO_{X_0}(R_{G_i}))\oplus H^0(W,\calO_W(0,r_i))
             \xrightarrow{\,H^0(\partial_i)\,} H^0(J,\calO_J(2r_i))\bigr).
\]
The restriction of the matched section to $J$ vanishes
precisely at the $2r_i$ simple contacts. Evaluation there has
kernel the span of this restriction and is onto, by the
restriction sequence with kernel sheaf $\calO_J$. We may
therefore compute the cokernel using just the contact fibers.
In frames pulled back from the quotient the second summand
fills the pair diagonals, since evaluation of forms of degree
$r_i$ at the $r_i$ distinct quotient values is onto. Subtracting
the two values in each pair identifies the quotient with
$r_i$ scalars. An old section with all these differences zero
matches a section on $W$ after adjustment by a multiple of the
matched section. By uniqueness the kernel on the old side is
thus one-dimensional. The image has dimension $2-1=1$ in the
fast case and $1-1=0$ in the slow case.
The obstruction dimensions are thus $11-1=10$ and $1-0=1$.

\guide{Differentiating the matching condition}
Consider a tangent vector to $h=0$ over the dual numbers.
Vanishing of $H^1$ on each component lets us lift the two
sections separately. Their difference along the moving seam is
$\epsilon c_i$. Changing either lift changes $c_i$ by the image
of $H^0(\partial_i)$. Thus its class in this cokernel is exactly
the obstruction to gluing the lifts, including any variation of
the identification along $J$.

Use a target coordinate at a common quotient value $y$ and write
$P_i$ for the polynomial defining the bridges. A simple contact
$t$ of the old section lifts to a zero $t(\epsilon)$.
Evaluating the difference there kills the old section and gives
\[
 c_i(t)=-\dot P_i(y)-P_i'(y)\,
      \left.\frac{d}{d\epsilon}\right|_0
          \pi_\epsilon(t(\epsilon)).
\]
We use quotient frames at the two points. A change of their
first-order identifications contributes a multiple of $P_i(y)=0$.
The first term cancels in the pair difference and $P_i'(y)$ is
a unit common to the pair. Thus the twelve differentials in
Lemma~\ref{lem:incidence} give precisely the eleven fast and one
slow differences up to invertible row factors. Varying the old
line alone spans the one-dimensional image already divided out
in the fast case. The remaining variations of the marked sextic
and the pencil therefore surject onto the two obstruction spaces
together.

\guide{A transverse smoothing}
Proper flat cohomology and base change \cite{Stacks} give
the finite free models above, compatible with pullback to the dual
numbers. For the twisted bundles $\mathcal L_i$ the defining columns
$f_i$ of $V^0_1(\mathcal L_i/S)$ have heights $10$ and $1$.
On a tangent vector $v$ the column becomes $\epsilon\,df_i(v)$
over $\CC[\epsilon]/(\epsilon^2)$, so $df_i(v)$ is exactly
the obstruction to lifting the central generator. Thus $(h,f_f,f_s)$ form part
of a regular coordinate system. The joint locus is smooth
and transverse to $h=0$. Indeed the differential of the eleven
entries of the two columns is onto already on $\ker(dh)$,
so adjoining $dh$ gives twelve independent differentials. On each individual locus the
generator gives a relative Cartier divisor, as its central
section is a nonzero divisor on both components.

Choose a smooth algebraic curve germ in the joint locus
transverse to $h=0$. Use coordinates $uv=h$ with $w$ along
the seam. The equation $g_i(u,v,w)=0$ of the divisor has
$\partial g_i/\partial w\ne0$ at the contact, by simplicity.
Eliminating $w$ leaves $uv=h$ on the curve. As $h$ is a
uniformizer on the germ, the total curve is regular and every
node smooths with thickness one. Away from the seam use
smoothness of the components and properness. The smooth fibers
are connected by semicontinuity of $h^0(\calO)$. The fast
curve has loops of lengths $2(7+1)=16$ and $2(2+1)=6$,
sharing just the line component. The slow curve is a two-gon.
Their sole central intersection is the line direction on
$E_1$, away from all seam contacts. It remains transverse
on $Y$ since $G_fG_s=1$. Adjunction gives the stated genera.
In particular the bridges have degree zero for every line
in \eqref{eq:old}.

\guide{Independent extensions}
At the smooth simultaneous member $Y$, the independent
normal blocks $f_i$ still have full joint differential and
the modification is an isomorphism over the original marked
base. Infinitesimal projective changes of coordinates preserve
both classes with their sections. The joint differential therefore
has the same rank on the slice fixing a frame as in
Lemma~\ref{lem:projection}. The slice has dimension $20-8=12$.
On it the eleven entries and a single parameter along their common
zero set are coordinates. Setting that last parameter and the slow
entry equal to zero gives the asserted ten-dimensional germ.
The sequence of $G_i$ and the vanishing of
$H^1(\calO_Y),H^2(\calO_Y)$ identify each obstruction group
with $H^1(G_i,\calO_{G_i}(G_i))$. In a first-order deformation
with parameter $\epsilon$, local lifts of an equation satisfy
\[
      \widetilde x_\beta=\widetilde u_{\beta\alpha}
                   \widetilde x_\alpha+\epsilon r_{\beta\alpha}.
\]
The restricted error is the obstruction cocycle in the
corresponding frames. Modulo $(\epsilon,\widetilde x_\alpha)^2$
it is also the off-diagonal term of the conormal extension
with subline generated by $\epsilon$ and quotient $M_i$. Thus the
two blocks realize all the required extensions independently.
\end{proof}

\begin{remark}[Choice of test fields]\label{rem:fields}
The algebraic germ admits an analytic disk. For a fixed line
bundle or a fixed jet problem, the required upper bound on a
kernel dimension is open by semicontinuity or by nonvanishing
of a minor. When the test involves extensions as well, we use
the total space of their relative $H^1$ over the punctured
disk. These are vector bundles because $M_i^{-1}$ has negative
degree and the genera and degrees are constant. Their projections
are smooth, hence open. A successful open set of extension
parameters on one fiber witnesses generic nonemptiness. A rank witnessed on the disk therefore holds
at the geometric generic point. Separate tests may use finite
extensions of the completed disk, since cohomology commutes
with field extension. We can permute the last nine markings
among the two loops without changing $G_f,G_s$. For each
integral class we are free to choose a different test family.
The dimension at very general ordered points is the common
minimum for each class by upper semicontinuity and countability.
\end{remark}

\subsection{The independent deformation directions}\label{sec:deformations}
To test the same independence on other marked surfaces we
identify the joint differential in terms of the tangent sheaf.
This separates what the surface permits from what a chosen family
realizes. Write $N_i=\calO_{C_i}(C_i)$ and $M_i=N_i^{-1}$.

\begin{proposition}[Simultaneous normal directions]\label{prop:normalrank}
Let $Y$ be a blow-up of the plane at $n$ distinct ordered points
containing a projective frame. Let $C_1,\ldots,C_j$ be smooth
integral curves of negative square with simple normal crossings,
and put $A=\sum C_i$. In a smooth family of marked blow-ups through
$Y$ with base $(S,0)$, independent realization of all conormal
extension classes to first order is equivalent to surjectivity of
\begin{equation}\label{eq:KS}
 T_0 S\xrightarrow{\mathrm{KS}} H^1(Y,T_Y)
       \longrightarrow \bigoplus_i H^1(C_i,N_i).
\end{equation}
When this holds, the section tests for the curves form disjoint
blocks of a regular system of parameters, of respective sizes
$g(C_i)-1-C_i^2$. For the full marked slice obtained by fixing
the frame, surjectivity is equivalent to
\[
 H^0\bigl(Y,\Omega_Y^1(\log A)\otimes K_Y\bigr)=0.
\]
\end{proposition}
\begin{proof}
For the blow-down $\pi$ the differential gives
\[
 0\longrightarrow T_Y\longrightarrow\pi^*T_{\PP^2}
 \longrightarrow\bigoplus_\nu\calO_{E_\nu}(1)\longrightarrow0.
\]
In the chart $(x,t)\mapsto(x,xt)$ the last map is the quotient
by the direction parametrized by $E_\nu$. Taking cohomology
identifies the first cohomology of the tangent sheaf with
motions of the centers modulo projective vector fields.
The connecting homomorphism gives the Kodaira--Spencer class
by comparing translations in the local charts. A frame kills
all infinitesimal stabilizers. Thus the full slice has tangent
space $H^1(T_Y)$ of dimension $2n-8$ and $H^2(T_Y)=0$.
There is an exact sequence, with closed immersions suppressed,
\[
 0\longrightarrow T_Y(-\log A)\longrightarrow T_Y
 \longrightarrow\bigoplus_i N_i\longrightarrow0.
\]
At a crossing the two coefficients of a vector field restrict
independently to the two coordinate axes. In the associated long
exact sequence, the cokernel of $H^1(T_Y)\to\bigoplus_i H^1(N_i)$
is $H^2(T_Y(-\log A))$, since $H^2(T_Y)=0$. The logarithmic
tangent sheaf is locally free with dual $\Omega_Y^1(\log A)$.
Serre duality now gives the asserted criterion for the full slice.

For each $C_i$ the marked line bundle extends. The local
calculation at the end of the proof of Proposition~\ref{prop:pair}
identifies the restriction of the obstruction to lifting its
section with the conormal extension class in
$\operatorname{Ext}^1(M_i,\calO_{C_i})=H^1(N_i)$. To see that this
is the actual map in \eqref{eq:KS}, trivialize the first-order
deformation locally. Its transition derivations
$\theta_{\beta\alpha}$ represent the Kodaira--Spencer class.
For a local equation $x$, the change in the lifted section
modulo $x$ is $\theta_{\beta\alpha}(x)\bmod x$, up to a common
choice of sign. Changes of frame contribute multiples of $x$.
This gives the map induced by $T_Y\to N_i$.

Since $H^0(N_i)=0$, the restriction sequence and rationality give
$h^0(\calO_Y(C_i))=1$, $H^1(\calO_Y(C_i))\simeq H^1(N_i)$ and
$h^2(\calO_Y(C_i))=0$. A local perfect complex reduces to
a single column after cancellation of unit entries. If $I$ is
the ideal of its entries, then after base change to any local
test ring $S'$ the kernel is $\operatorname{Ann}_{S'}(IS')$.
A lift of the generator must be a unit, so one exists precisely
when the column vanishes. Its differential is the obstruction
just computed. Riemann--Roch on $C_i$ gives the block
size. Surjectivity completes all the entries to local parameters.
\end{proof}

\guide{The ten-dimensional family}
At the smooth member in Proposition~\ref{prop:pair}, put $C=G_f$
and $B=G_s$. The joint differential has rank eleven by the
calculation on $h=0$ and openness along the smoothing.
In the twelve-dimensional slice we can take parameters
\[
        (u,f_{f,1},\ldots,f_{f,10},f_s).
\]
Here $u$ restricts to a local parameter on the intersection $V(C)\cap V(B)$, a smooth curve.
The equation $f_s=0$ defines the eleven-dimensional germ $V(B)$.
Adding $u=0$ gives the promised ten-dimensional family.
Its differential to $H^1(N_C)$ is an isomorphism, and $C$
persists in it only at the origin locally. To prescribe both
orders of departure we retain $f_s$ as well. These conclusions
use the rank of the joint differential. The dimensions of the
two obstruction groups alone would give only the target sizes.
In particular, the slice $u=f_s=0$ tests independence of the fast
directions. In the full germ we set $u=0$ on the arc of
Section~\ref{sec:comparison}. A nonzero slow class forces
$f_s\not\equiv0$ along this arc.

For a direct calculation of the joint minor see
Section~\ref{app:minor}.

\begin{samepage}
\raystep{arc}{One arc for both restrictions}
For $D_\circ$ we take the arc with parameter $t$
\[
        u=0,\qquad \mathbf f_f=t^{q}\beta_f,\qquad
        f_s=t^{p}\beta_s ,
\]
where $\mathbf f_f$ denotes the ten fast coordinates. We can first
choose $\beta_s\ne0$, then choose $\beta_f$ for the subspace left
by the elliptic restriction. The speed $p/q$ comes from the row
for $m=2107$ in \rayref{proposal}{Section~\ref*{sec:tail-4}}.
The exponents $q,p$ measure contact with the two loci.
We next ask how much vanishing along $G_f$ and $G_s$ this
forces on a section of $D$ on $Y$ that extends along the arc.\par
\end{samepage}

\section{Two initial forms and one residual section}\label{sec:comparison}
Our aim is to bound $h^0_X(D)$ by dimensions on $Y$. We follow
a section along an arc that leaves the two cohomology jump loci
at different orders. The weighted initial forms control vanishing
along $G_f$ and $G_s$ and constrain the same residual section.
We impose the slow condition first and test the fast condition
on the subspace it leaves.

\guide{The two vanishing profiles}
Take positive integers $a,b$ and a reduced speed $z=p/q$ such that
\begin{equation}\label{eq:speed}
      1/3<z<1/2,\quad q>b,\quad a/2<zb<a-1 .
\end{equation}
The denominator condition excludes ties in the floor sums below.
We need $a-zb>1$ in the elliptic calculation and $1/z<3$
to specify the genus-two jets by a direction on $3P$.
Section~\ref{sec:residual-2} derives the limiting speed from the
number of conditions on the fast curve. It lies strictly inside
these bounds.
Set
\[
 \begin{gathered}
 T=D-aG_f-bG_s,\qquad t_i=TG_i,\qquad \delta=\chi(T)-\chi(D),\\
 e=DG_f,\qquad x=-DG_s,\qquad
        L_i=\calO_{G_i}(D),\qquad H_i=H^0(G_i,T|_{G_i}).
 \end{gathered}
\]
Thus
\[
     T|_{G_f}=L_f M_f^a(-bP),\qquad
     T|_{G_s}=L_s M_s^b(-aP).
\]
For extensions
\begin{equation}\label{eq:extensions}
  0\longrightarrow\calO_{G_i}\longrightarrow V_i
        \longrightarrow M_i\longrightarrow0
\end{equation}
use a local frame $v_0,v_1$ given by the distinguished
vector and a lift of a quotient frame. For $0\le j\le a$
on the fast curve and $0\le j\le b$ on the slow curve, let
$\mathcal W_{i,j}$ be the subsheaf of
$\Sym^j V_i\otimes L_i$ defined by requiring that the
coefficient of $v_0^{j-h}v_1^h$ vanish at $P$ to order at
least $u_{i,h}$, where
\begin{equation}\label{eq:profiles}
  u_{f,h}=[b-\lfloor(a-h)/z\rfloor]_+,\qquad
  u_{s,h}=a-\lfloor z(b-h)\rfloor .
\end{equation}
Write $W_{i,j}=H^0(G_i,\mathcal W_{i,j})$. The orders
are nondecreasing in $h$. A change of quotient lift mixes
higher exponents into lower ones and preserves the conditions.
In particular the successive quotients for the filtration by
the exponent $h$ are $L_i M_i^h(-u_{i,h}P)$ because locally one
lifts a prescribed allowable top coefficient with all lower
coefficients zero.

Let $-e_f,-e_s$ be the sheaf Euler characteristics in degrees
$a-1,b-1$. The filtrations by quotient degree give
\begin{equation}\label{eq:deficits}
\begin{aligned}
 e_f&=-a\big(e+9(a-1)/2-1\big)+\sum_{j=1}^b\lfloor zj\rfloor,\\
 e_s&=b\big(a+x-(b-1)/2\big)-\sum_{j=1}^b\lfloor zj\rfloor,\\
 e_f+e_s&=\delta.
\end{aligned}
\end{equation}
For the fast sum put $i=a-h$. Then $u_{f,h}$ counts those
$1\le j\le b$ with $i<zj$. There are no ties since $q>b$,
and $zb<a$, so summing first over $i$ gives $\sum_j\lfloor zj\rfloor$.
The slow sum is $ab-\sum_j\lfloor zj\rfloor$. Applying
Riemann--Roch to the graded pieces, of degrees
$e+9h-u_{f,h}$ and $-x+h-u_{s,h}$, gives the first two formulas.
Their sum agrees with
\[
  \chi(T)-\chi(D)=-ae+bx+ab+\tfrac12(11a-9a^2+b-b^2).
\]
In degrees $a,b$ the new top coefficients have to vanish to
orders $b,a$ at $P$, respectively. Thus their sheaves are
$T|_{G_f}$ and $T|_{G_s}$, and the Euler characteristics become
$t_f-1-e_f,t_s-e_s$. A symbol with zero top coefficient is
divisible by $v_0$. Removing this factor leaves all the other
orders unchanged. Hence the maps to $H_f,H_s$ have kernels
$W_{f,a-1}$ and $W_{s,b-1}$, without any assertion of surjectivity
on sections.

\begin{lemma}[The two initial forms]\label{lem:symbols}
Given the extensions in \eqref{eq:extensions}, take an arc with
these leading normal classes at orders $q,p$. Write $\mathcal K_r$ for the
space of sections of the marked bundle modulo $t^r$, $\mathcal K_0=0$,
and let $U_r\subseteq H^0(Y,D)$ be the image of $\mathcal K_{r+1}$ on
the central fiber. Put $N=\max(qa,pb)$ and let
\[
 \mathcal L=\{v\in H^0(Y,T): v|_{G_i}\in B_i\ (i=f,s)\},
\]
where $B_f,B_s$ are the top quotient images of $W_{f,a},W_{s,b}$
in $H_f,H_s$. Let $\tau_{a,b}$ be the canonical section of
$\calO_Y(aG_f+bG_s)$. Multiplication by $\tau_{a,b}$ embeds
$H^0(Y,T)$ in $H^0(Y,D)$. Then
\[
 \operatorname{codim}_{U_N}(U_N\cap\tau_{a,b}\mathcal L)
              \le d_f+d_s,\qquad
 d_f=\dim W_{f,a-1},\quad d_s=\dim W_{s,b-1}.
\]
In particular
\[
 h^0_X(D)\le\dim U_N=\dim\mathcal K_{N+1}-\dim\mathcal K_N
                \le\dim\mathcal L+d_f+d_s .
\]
If $d_f=d_s=0$, every $\bar s\in U_N$ has a unique expression
$\bar s=\tau_{a,b}v$ with $v\in\mathcal L$.
\end{lemma}
\begin{proof}
By Proposition~\ref{prop:pair} the entries of the two normal
blocks are part of a regular system of parameters. Over the
geometric generic field $k$ of the smoothing, set
\[
   \mathbf f_f=t^q\beta_f,\qquad f_s=t^p\beta_s,\qquad
   \nu_f=q,\quad\nu_s=p ,
\]
where $\beta_i$ represents the given extension. Set the remaining
coordinate equal to zero. A zero block realizes the split extension.
The resulting map from the completed local ring to $A=k[[t]]$
restricts to the local ring itself. Pulling back gives a proper flat
family over $\operatorname{Spec}A$.

\guide{Two consecutive thickenings}
Multiplication by $t$ and reduction give exact sequences
\[
 0\longrightarrow \mathcal K_r\xrightarrow{\ t\ }\mathcal K_{r+1}
            \longrightarrow U_r\longrightarrow0 .
\]
By flatness, a section reducing to zero has a unique local quotient
by $t$ modulo $t^r$, so these quotients glue. Since $U_{r+1}\subseteq U_r$,
the increments $\dim\mathcal K_{r+1}-\dim\mathcal K_r$ weakly decrease.

Each $U_r$ contains the reduction of the module
of sections over $A$. This module is finite by properness, free
by flatness, and its reduction injects into $H^0(Y,D)$ by the
multiplication sequence for $t$. Its rank is the dimension on the
generic fiber, at least the minimum $h^0_X(D)$ on configurations
of distinct points, by semicontinuity and field extension.
If $\dim U_N$ equals that rank, then $U_r=U_N$ for all $r\ge N$.
Every central section reaching this order then lifts over $A$,
though a specified truncated lift need not extend.

\guide{The filtration along one curve}
For the ordinary order of vanishing along a single smooth curve,
compare Petrakiev's conormal construction \cite[Lemma~2.1]{P}.
We use a weighted order for each curve.
Lift a local equation of the relative divisor over $V([G_i])$ to
a function $x_i$ on the family. On the arc any change has the form
\[
             x_i'=u x_i+t^{\nu_i}g,\qquad u\text{ a unit}.
\]
Indeed the error before pullback belongs to the ideal of its
own normal block. After division by $t^{\nu_i}$ its restriction to
$G_i$ is the linear term evaluated at $\beta_i$. Terms containing
the other block in the coefficients disappear modulo $t$.
The error therefore represents the extension \eqref{eq:extensions}.

For $w\ge0$ use the ideals
\[
       I_{i,w}=(x_i^h t^k:\ h,k\ge0,\ \nu_i h+k\ge w).
\]
Both terms of $x_i'$ have weight at least $\nu_i$. Substitution
and the inverse substitution show that these ideals are intrinsic.
For $w=\nu_i m+r$, $0\le r<\nu_i$, the quotient
$I_{i,w}/I_{i,w+1}$ is free locally over $\calO_{G_i}$ on
\[
         t^r(t^{\nu_i})^{m-h}x_i^h,\qquad 0\le h\le m .
\]
Indeed $t,x_i$ are regular parameters normal to $G_i$, and these
are exactly the monomials of weight $w$. After suppressing the
common formal factor $t^r$, the symbols of $t^{\nu_i},x_i$ transform
as $v_0,v_1$ in \eqref{eq:extensions}. Tensoring with the marked
line bundle thus gives $\Sym^m V_i\otimes L_i$ on $G_i$.
In particular a symbol zero at the generic point of $G_i$ is
zero everywhere by local freeness.

\guide{The special fiber of the intersection}
Put $\mathcal J=I_{f,qa}\cap I_{s,pb}$. A section of
$\mathcal J$ carries more information modulo $t\mathcal J$
than its reduction modulo $t\calO$. For instance, terms
divisible by $t$ can still lie exactly at a weight bound.
We retain their symbols as follows. The sheaf
$(\mathcal J/t\mathcal J)(D)$ on $Y$ embeds in the sheaf of triples
\[
 (v,\sigma_f,\sigma_s)\in
 \calO_Y(T)\oplus\mathcal W_{f,a}\oplus\mathcal W_{s,b},
 \qquad \operatorname{top}(\sigma_i)=v|_{G_i},
\]
where the sheaves on the curves are extended by zero.
For a local representative $s$ the first entry $v$ is determined
by $s\bmod t=\tau_{a,b}v$. The other two are the symbols of $s$
at weights $qa,pb$.

At $P$ use the regular parameters $x_f,x_s,t$ in the completed
local ring. A monomial $x_f^h x_s^j t^k$ belongs to $\mathcal J$ exactly when
\[
             qh+k\ge qa,\qquad pj+k\ge pb .
\]
For $k=0$ we get $h\ge a$ and $j\ge b$. Thus in a local frame
$v$ is represented by $(s\bmod t)/(x_f^a x_s^b)$.
On the fast face $k=q(a-h)$, the slow inequality becomes
\[
 j\ \ge\ \max\{0,\lceil b-q(a-h)/p\rceil\}
          =[b-\lfloor(a-h)/z\rfloor]_+=u_{f,h}.
\]
This is the vanishing order required of the coefficient of $x_f^h$
in the fast symbol, since $x_s|_{G_f}$ is a parameter at $P$.
Interchanging the curves gives $h\ge u_{s,j}$ on the slow face.
Equality in both bounds forces $q(a-h)=p(b-j)=k$.
Then $q$ divides $b-j$, which lies between $0$ and $b<q$.
The only common monomial is consequently $x_f^a x_s^b$.
After removal of $x_s^b$ and $x_f^a$, respectively, these
coefficients give the two restrictions of $v$.

If the reduction and both symbols vanish, the section has a
factor $t$ and both weight bounds increase by at least one.
Its quotient by $t$ therefore lies in $\mathcal J$. Away from
$P$ the same calculation uses just the curve present. This
proves injectivity by faithful flatness of completion.

\guide{Counting the possible exceptions}
We use $\mathcal K_{N+1}$ since its reduction is $U_N$.
As $t^N\in\mathcal J$, we have $t^{N+1}\in t\mathcal J\subseteq\mathcal J$.
Let $Q$ be the image of the $A$-linear map
$\mathcal K_{N+1}\to H^0((\calO/\mathcal J)(D))$.
Each section in the kernel lies in $(\mathcal J/t^{N+1}\calO)(D)$,
so maps to $(\mathcal J/t\mathcal J)(D)$. Its reduction therefore
lies in $\tau_{a,b}\mathcal L$.
Thus reduction modulo $\tau_{a,b}\mathcal L$ depends only
on the image in $Q$. It kills $tQ$ and is onto the indicated
quotient because the full reduction image is $U_N$. We obtain
\[
  Q/tQ\longrightarrow U_N/(U_N\cap\tau_{a,b}\mathcal L)
             \longrightarrow 0.
\]
By properness $\mathcal K_{N+1}$ and hence $Q$ are finite-dimensional
over $k$. Rank--nullity gives $\dim(Q/tQ)=\dim\ker(t:Q\to Q)$.
A class modulo $\mathcal J$ is killed by $t$ precisely when
its representative $c$ satisfies $tc\in\mathcal J$.
Consequently the kernel on $Q$ embeds in the global sections
of $((\mathcal J:t)/\mathcal J)(D)$. The sheaf map
\[
  (\mathcal J:t)/\mathcal J\longrightarrow\mathcal J/t\mathcal J,
           \qquad [c]\longmapsto[tc]
\]
is injective, since $tc\in t\mathcal J$ implies $c\in\mathcal J$
by flatness. After twisting by $D$ its image has $v=0$ in the
description by triples. Both symbols then have zero top coefficient,
so removal of the distinguished factor embeds the kernel on $Q$
in $W_{f,a-1}\oplus W_{s,b-1}$. Its dimension is at most $d_f+d_s$,
as claimed. Thus $d_f=d_s=0$ gives $U_N\subseteq\tau_{a,b}\mathcal L$.
The factorization is unique since $\tau_{a,b}$ cuts out a Cartier divisor.
\end{proof}

\guide{A shorter arc with the same tests}
The tests only depend on the floors $F_j=\lfloor jz\rfloor$,
$1\le j\le b$. Indeed the fast order is
$u_{f,h}=\#\{1\le j\le b:jz>a-h\}$ and the slow orders are
given by the floors themselves. To construct the arc we may
therefore replace $z$ by the mediant of
\[
 \frac{A}{l}=\max_{1\le j\le b}\frac{F_j}{j},\qquad
 \frac{B}{r}=\min_{1\le j\le b}\frac{F_j+1}{j}
\]
in lowest terms. These are the immediate neighbors of $z$
among fractions with denominator at most $b$. For completeness,
start at $0/1,1/1$ and bisect by mediants toward $z$ until
the denominator sum exceeds $b$. Each step preserves
$Bl-Ar=1$ and increases the sum. Every interior fraction
$c/d$ satisfies $d=l(Bd-cr)+r(cl-Ad)\ge l+r$, with equality
only at the mediant. Thus the procedure stops at the indicated
pair. The mediant $z'=(A+B)/(l+r)$ lies strictly between
the neighbors, so it preserves all $F_j$ without ties. Since
$b<l+r\le2b$ and $bz'<F_b+1\le a-1$, the new $N$ is at most $2ab$.
Also $b>a\ge3$, so $1/3$ and $1/2$ are among the fractions
tested and $1/3<z'<1/2$. The bound $bz'>a/2$ can fail for odd $a$.
The proof of Lemma~\ref{lem:symbols} uses no such lower bound.
It gives the same two profiles for the new arc, though $N$ and
$U_N$ may change. We keep $z$ for every numerical estimate.

\begin{samepage}
\raystep{division}{The residual section for $D_\circ$}
Use the entry for $m=2107$ in \texttt{parameters.tsv} from
\rayref{proposal}{Section~\ref*{sec:tail-4}}, which records the choices of powers and speeds,
\[
       (a,b)=(80,195),\qquad z=\frac pq=\frac{5\,871\,232}{15\,019\,875}.
\]
Thus $1/3<z<1/2$, $q>195$ and $40<195z<79$, as required by
\eqref{eq:speed}. The endpoints above are $34/87$ and $43/110$.
For the arc we may therefore use $77/197$, lowering $N$ from
$1\,201\,590\,000$ to $15\,760$. Once $W_{f,79}=W_{s,194}=0$
is verified, Lemma~\ref{lem:symbols} gives $\bar s=\tau_{80,195}v$
for every $\bar s\in U_N$. Here $v\in H^0(Y,T)$ with
\[
 T=D_\circ-80G_f-195G_s=D(133;72,37^9),\qquad
              (t_f,t_s)=(262,60).
\]
Both restrictions come from this same $v$, so we cannot
choose them independently.\par
\end{samepage}

\guide{The dimension after the two restrictions}
Sections vanishing on $G_f$ pass the fast test automatically.
On the restriction image the test can impose at most $e_f$ conditions
and at most the dimension of that image. This explains the maximum below.
\newpage
\begin{proposition}[Linked comparison]\label{prop:link}
Assume $t_f\ge3$ and $t_s>0$.
Suppose the following hold.
\begin{enumerate}
\item For some slow extension, $W_{s,b-1}=0$ and
$\dim W_{s,b}=t_s-e_s$.
\item For each fixed subspace of $H_f$, a general fast extension
has $W_{f,a-1}=0$, and the image of $W_{f,a}$ has codimension
$e_f$ in $H_f$ and meets that subspace in the smallest possible
dimension.
\end{enumerate}
Then
\begin{equation}\label{eq:link}
 h^0_X(D)\le
     \max\big\{h(T-G_f),\ h(T-G_s)+t_s-\delta\big\}.
\end{equation}
If also $t_s\le\delta\le t_f-1$ and both residual dimensions are the positive parts of their
Euler characteristics, then $h^0_X(D)\le[\chi(D)]_+$.
\end{proposition}

\begin{proof}
Write $\rho_i$ for restriction to $G_i$. Choose the slow
extension first. The only subspace to test on the fast curve is
\[
 H_0=\rho_f(\mathcal R),\qquad
 \mathcal R=\rho_s^{-1}(B_s)\subset H^0(Y,T).
\]
This is a space of sections on the whole fast curve, determined
before choosing the direction on $3P$ in Section~\ref{sec:fast}.
Choose the fast extension for this $H_0$. The quantifier in the
second hypothesis allows the open set of fast extensions to
depend on $H_0$.

The kernel of $\rho_s$ has dimension $h(T-G_s)$, so
$\dim\mathcal R\le h(T-G_s)+\dim B_s$. On $\mathcal R$
the remaining condition is the vanishing of the composite
$\mathcal R\twoheadrightarrow H_0\to H_f/B_f$. Thus
\[
  \dim\mathcal L
   =\dim\mathcal R-\operatorname{rank}(H_0\longrightarrow H_f/B_f).
\]
If the rank is at least $\min(\dim H_0,e_f)$, there are two cases.
For $\dim H_0\le e_f$ the map on $H_0$ is injective and
$\mathcal L=\mathcal R\cap\ker\rho_f$, of dimension at most
$h(T-G_f)$. For $\dim H_0\ge e_f$ the dimension drops by
at least $e_f$. Hence for any such pair of extensions
Lemma~\ref{lem:symbols} gives
\[
 h^0_X(D)\le d_f+d_s+
   \max\{h(T-G_f),\,h(T-G_s)+\dim B_s-e_f\}.
\]
Here $d_f=d_s=0$ and $\dim B_s=t_s-e_s$, which gives \eqref{eq:link}.
Finally
\[
 \chi(T-G_f)=\chi(D)+\delta-t_f+1,\qquad
 \chi(T-G_s)=\chi(D)+\delta-t_s .
\]
Since $\delta\le t_f-1$, the first positive part is at most
$[\chi(D)]_+$. For the other term set $c=\delta-t_s\ge0$.
Then $h(T-G_s)+t_s-\delta=[\chi(D)+c]_+-c\le[\chi(D)]_+$.
This also covers the case $\chi(T-G_s)<0$.
\end{proof}

\begin{remark}[One linear system]\label{rem:one-system}
Let $\pi_f:W_{f,a}\to H_f$ and $\pi_s:W_{s,b}\to H_s$
be the top coefficient maps. On
$E=H^0(Y,T)\oplus W_{f,a}\oplus W_{s,b}$ consider
\[
 \Phi(v,u,w)=(\rho_f v-\pi_f u,\ \rho_s v-\pi_s w).
\]
Projection to $v$ maps $\ker\Phi$ onto $\mathcal L$, with
kernel $W_{f,a-1}\oplus W_{s,b-1}$. Lemma~\ref{lem:symbols}
therefore gives
\[
  h^0_X(D)\le\dim\ker\Phi=\dim\mathcal L+d_f+d_s.
\]
Thus a single minor of size $\dim E-[\chi(D)]_+$, when this
is positive, suffices if it is nonzero. The test uses the full
coefficient spaces. It requires neither bases for their images
nor separate vanishing tests in the preceding degrees.

More generally, in the proof of Proposition~\ref{prop:link}
replace $e_f$ in the fast rank requirement by any integer $r\ge0$.
Since $\dim B_s+d_s=\dim W_{s,b}$, we obtain
\[
 h^0_X(D)\le d_f+\max\{h(T-G_f)+d_s,\,
               h(T-G_s)+\dim W_{s,b}-r\}.
\]
We will use this form to separate the costs of the two fast tests.
It also shows when the slow test in degree $b-1$ can be omitted.
Suppose $d_f=0$ and $\dim W_{s,b}\le M$. Since multiplication by
the distinguished vector embeds $W_{s,b-1}$ in $W_{s,b}$, it
suffices to have
\[
 h(T-G_f)+M\le[\chi(D)]_+,\qquad
 h(T-G_s)+M-r\le[\chi(D)]_+ .
\]
With $M=t_s-e_s$ and $r=e_f$, only the first residual bound has
changed. For $D_\circ$ we need both slow tests. For the finite list
in Section~\ref{sec:tail-4} the saving occurs frequently.
\end{remark}

\begin{samepage}
\raystep{deficits}{The ninety conditions}
For $D_\circ$ the common floor sum in \eqref{eq:deficits} is
\[
J_z=\sum_{j=1}^{195}\lfloor jz\rfloor=7372 .
\]
Substituting $e=-263$ and $x=55$ gives
\[
 e_f=J_z-7320=52,\qquad e_s=7410-J_z=38,\qquad
 \delta=90=\chi(T).
\]
Thus $60\le\delta\le261$. To make \eqref{eq:link} give zero we
need the two rank hypotheses together with $h(T-G_f)=0$ and
$h(T-G_s)\le30$. Section~\ref{sec:residual} explains the choice of $T$.\par
\end{samepage}

\section{Choosing the powers and the speed}\label{sec:residual}
Why remove $80G_f+195G_s$ in the example? The joint
differential of Section~\ref{sec:geom} lets us prescribe
the two normal directions independently. The powers $a,b$
fix $T$ and the total deficit $\delta=\chi(T)-\chi(D)$.
By \eqref{eq:deficits} the relative speed redistributes
this fixed total between the two curves. In
Section~\ref{sec:residual-3} we will choose the powers in
coordinates $s,\kappa$ that separate a change of order
$\ell$ in the deficit from the smaller corrections needed
for integrality and parity.
We seek the last conclusion of Proposition~\ref{prop:link}.
For this we aim for $t_s\le\delta\le t_f-1$ and the expected dimensions
for both $Q_i=T-G_i$. The rank tests in
Sections~\ref{sec:ell-1} and~\ref{sec:fast-1} also require
$0\le e_s\le t_s$ and $0\le e_f\le a$ in the range we use.
In particular
\[
                    0\le\delta-t_s\le e_f\le a .
\]
For fixed $a$ write $t_s=b-a-x$. Expanding \eqref{eq:deficits} gives
\begin{equation}\label{eq:slowchoice}
 \begin{aligned}
 C(a)&=(a+x)(a+x+1)+a(11-9a-2e),\\
 2(\delta-t_s)&=C(a)-t_s(t_s+1).
 \end{aligned}
\end{equation}

\begin{samepage}
\raystep{why195}{Why the slow power is $195$}
For $D_\circ$ fix the even trial $a=80$ motivated in
Section~\ref{sec:residual-1}. Then $C(a)=3720$
and $t_s=b-135$. Our requirements give
\[
  3560\le t_s(t_s+1)\le3720.
\]
Since $t_s>0$ and $59\cdot60=3540<3560<3720<3782=61\cdot62$, $t_s=60$ and $b=195$ are forced
within this test. Rounding the limiting value
$193.06\ldots$ to $193$ would leave too many conditions
for the two curves at any speed.\par
\end{samepage}

\subsection{The limiting residual at equal weights}\label{sec:residual-1}
Consider a sequence of integral classes with
\[
 m=\|\mathbf m\|_2/\sqrt{10}\longrightarrow\infty,\qquad
 m_i/m\longrightarrow1,\qquad |d-\sqrt{10}m|\le2 .
\]
Thus $D/m\to N=D(\sqrt{10};1^{10})$ and $|\chi(D)|=O(m)$.
We seek powers with positive limits
$a/m\to a_0$ and $b/m\to b_0$. What can the limit
$U=N-a_0G_f-b_0G_s$ of $T/m$ be?

The bound on $\delta$ gives $\chi(T)=O(m)$, so $U^2=0$.
There is a second consideration. For $Q=Q_f,Q_s$ put
$k=KQ$ and recall the projection $P_Q=Q+kK$. Then
\[
                   P_Q^2=2\chi(Q)-2+k(k+1).
\]
We choose $KT$ bounded. This keeps both $k$ bounded, so the
sign of a linearly growing $\chi(Q)$ determines the sign
of the projected square. In particular we seek $KU=0$.

Among classes with the last nine weights equal, the plane
orthogonal to $K$ has just two null lines. Their primitive
generators of positive degree are
\[
 F_1=E_1-K=D(3;0,1^9),\qquad F=D(15;9,4^9).
\]
Indeed the three-dimensional subspace with equal last nine
weights contains $K$, of square $-1$. The classes $F,F_1$
in its orthogonal plane have $F^2=F_1^2=0$ and $FF_1=9$.
They form a basis, and $(uF+vF_1)^2=18uv$ gives exactly
the two null lines. We have
\[
 P_{G_s}=F_1,\qquad P_{G_f}=(4F+14F_1)/3,\qquad
 KG_s=1,\quad KG_f=11 .
\]
On the $F_1$ line one has $UG_s=0$. We want the slow
restriction to have positive degree even after division by
$m$. This selects the ray of $F$. The equations $KU=FU=0$
now read
\[
 11a_0+b_0=10-3\sqrt{10},\qquad
 14a_0+3b_0=5\sqrt{10}-15 .
\]
Solving and taking $\ell_0=UF_1/3$ gives
\[
 a_0=\frac{45-14\sqrt{10}}{19},\quad
 b_0=\frac{97\sqrt{10}-305}{19},\quad
 \ell_0=\frac{3(25\sqrt{10}-79)}{19},\qquad A=\frac{a_0}{\ell_0}.
\]
All three coefficients are positive. Thus
\begin{equation}\label{eq:center}
      D(\sqrt{10};1^{10})=a_0G_f+b_0G_s+\ell_0 F/3,\qquad
      4.2623<A<4.2624.
\end{equation}
In particular $UG_s=3\ell_0$ and $UG_f=14\ell_0$.
For $D_\circ$ this gives $m_\circ a_0=80.74\ldots$.
The nearest even power is $80$, the starting choice in the
\rayref{why195}{example above}. We return to the actual
degree in the \rayref{powers}{last calculation of this section}.

\subsection{How many conditions can each curve impose?}\label{sec:residual-2}
Once $a,b$ are fixed we can vary the fast deficit through
the sum $\sum_{j=1}^b\lfloor zj\rfloor$. Its leading term
is $zb^2/2$. To leave $e_f=O(a)$, the quadratic terms in
\eqref{eq:deficits} must cancel. Thus, with $\tau_*=b_0/a_0$,
the speed must tend to
\[
 z_*=\frac{9+2NG_f/a_0}{\tau_*^2}=0.411265\ldots .
\]
The error in this cancellation matters on the scale of $a$.
To measure it, put
\begin{equation}\label{eq:nominal}
 n=a-1,\quad \tau=b/a,\quad R_z=z\tau^2,\qquad
                 \Delta^0=e+(9-R_z)n/2 .
\end{equation}
Write $\sigma=\tau-R_z$ and
$\varepsilon_b(z)=b^{-1}\sum_{j=1}^b\{jz\}-1/2$. Substituting
$zb(b+1)/2-b(1/2+\varepsilon_b(z))$ for the floor sum gives
\begin{equation}\label{eq:fastidentity}
 e_f/a=1.5-\Delta^0-\sigma(1+1/\tau)/2-\tau\varepsilon_b(z) .
\end{equation}
Increasing the target for $\Delta^0$ therefore reduces the
limiting share of the fast curve. The last term tends to zero
because $z_*$ is irrational, as we verify below.

For the two genus-two ranks we shall use the interval
$0.74\le\Delta^0\le0.84$ of \eqref{eq:fastwindow}. For any
fixed target $\Delta$ in its interior the limiting value of
$e_f/\ell$, where $\ell=TF_1/3\sim\ell_0m$, lies between
$2.69$ and $3.12$. Indeed, at the two endpoints,
\[
 A\left(1+\frac{z_*\tau_*^2}{2}
       -\frac{(1-z_*)\tau_*}{2}-\Delta\right)
  =\begin{cases}
    3.1190\ldots &(\Delta=0.74),\\
    2.6927\ldots &(\Delta=0.84).
   \end{cases}
\]
Here we take $\Delta_{\mathrm{ref}}=0.776$.
Section~\ref{sec:effective-3} will vary this target to allow for finite errors.

We can now choose the total deficit before fixing the speed.
Write $\rho=\lim e_f/\ell$. Since $t_s/\ell\to3$ and
$t_f/\ell\to14$, the two requirements $t_s<\delta<t_f-1$
and $0<\delta-e_f<t_s$ hold with linear margins if
$\delta/\ell$ stays in a compact subinterval of
\[
               \bigl(\max\{3,\rho\},\,\min\{14,3+\rho\}\bigr).
\]
For all the above values of $\rho$ we may therefore aim for
$[7/2,11/2]$. This interval has width two, giving two consecutive
lattice choices. We use this freedom to keep both residual
Euler characteristics away from zero.

\newpage
\begin{proposition}[Simultaneous parameter choice]\label{prop:params}
For every sequence with $m\to\infty$ and $D/m\to N$, at all
sufficiently large indices we can choose positive integers $a,b$
with $a$ even and a rational speed $z$ satisfying the speed conditions
of Section~\ref{sec:comparison}, with
\begin{equation}\label{eq:bothranks}
 \begin{gathered}
  t_s<\delta<t_f-1,\qquad 0<e_s<t_s<b/2,\qquad 0<e_f<a<t_f-3,\\
  h(T-G_i)=[\chi(T-G_i)]_+ \quad(i=f,s)
 \end{gathered}
\end{equation}
and with limits given by
\begin{equation}\label{eq:limits}
 \begin{gathered}
 (a/m,b/m,e_f/a)\longrightarrow (a_0,b_0,r_f),\\
 \tau\longrightarrow \tau_*=\frac{19\sqrt{10}-29}{13},\qquad
 z\longrightarrow z_*=\frac{228\sqrt{10}-575}{355},\qquad
 \Delta^0\longrightarrow 0.776,\\
 r_f=1+z_*\tau_*^2/2-(1-z_*)\tau_*/2-0.776=0.695761\ldots .
 \end{gathered}
\end{equation}
\end{proposition}

\subsection{Two adjacent choices for the powers}\label{sec:residual-3}
The strip in Section~\ref{sec:residual-1} motivated the choice
of limiting ray. The proof only needs $D/m\to N$. We separate
the eight variations among the last nine weights from the variation
of the first. Write
\[
 P_D=(\ell_D F+s_D F_1)/3+V,\quad
 \ell_D=DF_1/3,\quad s_D=DF/3,\quad
 \kappa_D=KD,\quad V\perp K,F,F_1 .
\] The perpendicular space consists exactly of the centered
variations of the last nine multiplicities. It is negative definite
of dimension eight. The first multiplicity relative to the mean
of the others gives one more direction on the weight sphere.
By \eqref{eq:center},
$\|V\|=\sqrt{-V^2}=o(m)$. As $N^2=0$, we have $\chi(D)=o(m^2)$.
In these coordinates
\begin{equation}\label{eq:coordinates}
 \begin{gathered}
 T=(\ell F+s F_1)/3+V-\kappa K,\\
 \ell=\ell_D-4a,\qquad s=s_D-14a-3b,\qquad
 \kappa=\kappa_D-11a-b,\\
 t_s=3\ell-\kappa,\qquad t_f=14\ell+4s-11\kappa,\\
 \chi(T)=1+\ell s-\|V\|^2/2-\kappa(\kappa+1)/2 .                \end{gathered}
\end{equation}
We use $s,\kappa$ in place of $a,b$. Varying $s$ by one
changes $\chi(T)$ by about $\ell$, the unit in which we
measured the deficit. A bounded change of $\kappa$ costs
$o(\ell)$ when $s=o(m)$. We can therefore use $\kappa$ to
impose integrality and parity. Solving gives
\begin{equation}\label{eq:lattice}
      a=\frac{s-s_D+3\kappa_D-3\kappa}{19},\qquad
      b=\kappa_D-11a-\kappa .
\end{equation}
The first genus-two test uses $a$ even so that $a-1$ is odd
in the choice of poles in Section~\ref{sec:fast-4}. At each
$s\in s_D+\ZZ$ this amounts to
\[
                3\kappa\equiv s-s_D+3\kappa_D\pmod{38}.
\]
Since $3$ is a unit modulo $38$, any $38$ consecutive integers
supply exactly one $\kappa$. We use $13,\ldots,50$ so that
$KQ_f=\kappa-11$ and $KQ_s=\kappa-1$ both lie in $[2,49]$.
Then $a,b$ are integral. In particular the lattice step for
$s$ is one even with the parity condition on $a$. The change
of $\kappa$ needed to pass from one admissible $s$ to the next
is bounded independently of $D$.

\guide{A real reference point}
Write $\ell(s,\kappa)$ for the value in \eqref{eq:coordinates}
after \eqref{eq:lattice}. First set $\kappa=0$ and find the real point
$s_0$ where $\chi(T)=\chi(D)$. Put
\[
 \bar\ell=\ell(0,0)=\ell_D-4(3\kappa_D-s_D)/19,\qquad
 B_D=\chi(D)-1+\|V\|^2/2 .
\]
By \eqref{eq:center}, $\bar\ell/m\to\ell_0>0$ and $B_D=o(m^2)$. We keep the variance
because $\|V\|=o(m)$ still allows $\|V\|^2/m$ to be unbounded.
At $\kappa=0$ we have $\ell=\bar\ell-4s/19$. The root near the chosen
ray is
\begin{equation}\label{eq:continuous}
 \left(\bar\ell-\frac{4s_0}{19}\right)s_0=B_D,\qquad
 s_0=\frac{2B_D}{\bar\ell+\sqrt{\bar\ell^2-16B_D/19}}=o(m).
\end{equation}
The discriminant is positive eventually since $B_D/\bar\ell^2\to0$.
The other root is asymptotic to $19\bar\ell/4$ and would give
$\ell/m\to0$.

\guide{Two lattice points}
Take the two consecutive elements of $s_D+\ZZ$ in
\[
                  s_0+[7/2,11/2).
\]
For each choose $\kappa$ as above. Then $s=o(m)$, and
\eqref{eq:lattice} gives $a/m\to a_0$ and $b/m\to b_0$, so both
powers are positive eventually. Write $\ell_* = \bar\ell-4s_0/19$.
Since $\ell=\bar\ell-4s/19+12\kappa/19=\ell_*+O(1)$, we have
\[
 \delta=\ell(s-s_0)+(\ell-\ell_*)s_0-\kappa(\kappa+1)/2 .
\]
In particular $\ell/m\to\ell_0$ and
\begin{equation}\label{eq:rounding}
   \delta/\ell=s-s_0+o(1),\qquad
   t_s/\ell\to3,\qquad t_f/\ell\to14 .
\end{equation}
Both candidates satisfy $t_s<\delta<t_f-1$ with margins
proportional to $m$.

\guide{Separating the residual Euler characteristics}
Use the same denominator for both choices. The two values of
$y=\chi(D)/(\ell_0m)+s-s_0$ differ by exactly one. Since
$\chi(Q_s)=\chi(D)+\delta-t_s$ and
$\chi(Q_f)=\chi(D)+\delta-t_f+1$, equation~\eqref{eq:rounding} gives
\[
 \frac{(\chi(Q_s),\chi(Q_f))}{\ell_0m}=(y-3,y-14)+o(1).
\]
At least one of $y,y+1$ is at distance $\ge1/2$ from both
$3$ and $14$. Indeed, the two values cannot lie in the same
open interval of radius $1/2$, and the two intervals are too
far apart for them to lie in different ones. Using $\ell_0m$
for both candidates is important here. The possibly unbounded
term $\chi(D)/(\ell_0m)$ is common to both, and only the
bounded offsets in \eqref{eq:rounding} incur an $o(1)$ error.
After selecting a candidate we may use $\ell/(\ell_0m)\to1$.
Any fixed margin less than $1/2$ works eventually. We take
\begin{equation}\label{eq:residualmargin}
                   |\chi(Q_i)|\ge 0.3\ell\qquad (i=f,s).
\end{equation}

\guide{Setting the speed}
Solve \eqref{eq:nominal} for $\Delta^0=\Delta_{\mathrm{ref}}$
using the chosen powers. The result is
\[
    \bar z=\frac{9+2(e-\Delta_{\mathrm{ref}})/(a-1)}{\tau^2}.
\]
Choose $z=p/q$ in lowest terms within $1/a^2$ of $\bar z$ with
$q>b$. This is possible since only finitely many rationals in
this interval have denominator at most $b$. The displacement
changes $\Delta^0$ by $O(1/a)$. We have $\bar z\to z_*$ and
$1/3<z_*<1/2$, $1/2<z_*\tau_*<1$, giving \eqref{eq:speed}
eventually.

Since $z_*$ is irrational, there are reduced fractions $p'/q'$
of arbitrarily large denominator with $|z_*-p'/q'|<1/(q')^2$.
For each fixed one the elementary block estimate
\eqref{eq:discrepancy} gives
$\limsup|\varepsilon_b(z)|\le1/(2q')+(q'-1)/(2(q')^2)<1/q'$.
Thus $\varepsilon_b(z)=o(1)$ even as $z$ varies, and
\eqref{eq:fastidentity} gives $e_f/a\to r_f$ as in
\eqref{eq:limits}. By \eqref{eq:rounding},
\[
             e_s/\ell=s-s_0-Ar_f+o(1),
             \qquad Ar_f=2.9655\ldots .
\]
This puts $e_s/\ell$ strictly between $0$ and $t_s/\ell$
eventually. Since $b_0/\ell_0>10$, $0<r_f<1$ and $A<5$,
all numerical assertions of Proposition~\ref{prop:params} follow.
These choices are asymptotic. Sections~\ref{sec:tail}
and~\ref{sec:effective-2} give separate bounds for the finite
thresholds at equal and unequal multiplicities.

\subsection{The two residual dimensions}\label{sec:residual-4}
The speed has no further role here. For a residual of positive
Euler characteristic we must prove that $Q-K$ is ample.
Its projection, divided by $\ell$, tends to $F/3$.
A fixed prime whose projection lies on this ray is the one
case where the leading intersection gives no information.
The following two lemmas isolate and exclude the possible
obstruction. We prove them in Section~\ref{sec:residual-5}.

\newpage
\begin{lemma}[Prime divisors with null projection]\label{lem:null-primes}
Every prime divisor $R$ on $Y$ has $P_R\ne0$. In this lemma
let $F$ denote any primitive future null class in $K^\perp$.
Then $|F|$ consists of a single integral curve and $E=F+K$
is an exceptional curve. If $P_R=qF$ for $q>0$ and $KR>0$,
then
\[
                  q=KR=1,\qquad R=F-K.
\]
In this case $|2F|$ is a free pencil with members $2F$ and $E+R$.
\end{lemma}

\begin{lemma}[Excluding the cusp partner]\label{lem:cusp}
For $F=D(15;9,4^9)$, a prime $R$ on $Y$ with $P_R$ a positive multiple of $F$ has
$KR\le0$.
\end{lemma}

\guide{A translated projection}
For a real $P\in K^\perp$ and a real $h\ge0$, we will
use the following implication on $Y$ with $F$ as in
Lemma~\ref{lem:cusp}.
\begin{equation}\label{eq:translated-projection}
 U=P-hF\ \text{future causal},\quad U^2\ge h^2
       \quad\Longrightarrow\quad P-hK\ \text{nef}.
\end{equation}
If $U^2>h^2$ the conclusion is ampleness.
Indeed, let $R$ be a prime and put $j=KR$. Its projection $P_R$
is future causal by Lemmas~\ref{lem:projection}
and~\ref{lem:null-primes}. We need $PP_R\ge hj$, since
$(P-hK)R=PP_R-hj$. For $j\le0$ this follows from
$PP_R=UP_R+hFP_R\ge0$.

Suppose $j>0$. If $FP_R=0$, the equality case for a future
null vector forces $P_R$ to lie on the ray of $F$, contrary
to Lemma~\ref{lem:cusp}. Thus $FP_R\ge1$ by integrality.
We also have $j\le1+\sqrt{P_R^2}$. For a null projection
apply Lemma~\ref{lem:null-primes} to its own primitive ray
to obtain $j=1$. Otherwise $P_R^2$ is a positive even integer
since $K$ is characteristic, which suffices for $j=1,2$.
For $j\ge3$ adjunction gives
$P_R^2=2p_a(R)-2+j^2-j\ge(j-1)^2$. Hence reverse
Cauchy--Schwarz gives
\[
  PP_R=UP_R+hFP_R\ge h\sqrt{P_R^2}+h\ge hj .
\]
If $U^2>h^2$, then $UP_R>h\sqrt{P_R^2}$ even on null rays.
Hence $(P-hK)R>0$ in all cases and
$(P-hK)^2=U^2+2hUF-h^2>0$. Apply the Nakai--Moishezon criterion for real divisor classes
of Campana and Peternell \cite[Theorem~1.3]{CP}.

\begin{proof}[Conclusion of the proof of Proposition~\ref{prop:params}]
Fix $Q=Q_i$ for the choice in \eqref{eq:residualmargin}, and $k=KQ$. We have
$2\le k\le49$ and \[
                 P_Q^2=2\chi(Q)-2+k(k+1).
\] If $\chi(Q)<0$, then $P_Q^2<0$ for large $m$ and Lemma~\ref{lem:projection} excludes effectivity.

If $\chi(Q)>0$, then $P_Q^2\ge0.6\ell$ and $P_Q/\ell\to F/3$.
In particular $FP_Q=o(\ell)$. For $h=k+1\le50$, the class
$P_Q-hF$ has positive degree and
\[
 (P_Q-hF)^2=P_Q^2-2hFP_Q\ge 0.6\ell-o(\ell)>h^2
\]
eventually. Thus $Q-K=P_Q-hK$ is ample by
\eqref{eq:translated-projection}. Kodaira vanishing gives
$h^0_Y(Q)=\chi(Q)$. Together with the negative case this proves the
two remaining assertions in \eqref{eq:bothranks}.
\end{proof}

\subsection{Primes over a null ray}\label{sec:residual-5}
For the first lemma we follow the normal bundle of an integral
curve of arithmetic genus one through the smoothing. For the
second, the position of the two contacts of $F+K$ with the
old sextic gives a test specific to our marked surface.

\begin{proof}[Proof of Lemma~\ref{lem:null-primes}]
Use the specialization to the unnodal Coble surface of Section~\ref{sec:geom},
with sextic transform $J$ of class $-2K$. The projection bound of Lemma~\ref{lem:projection} holds
both there and on $Y$. On the Coble
surface the only prime with zero projection is $J$, since any
positive multiple of $-K$ meets $J$ negatively. On the joint
surface there is no such prime. Indeed $P_R=0$ would give
$R=-jK$ with $j>0$ by plane degree and nontriviality. Such a
prime would meet both $G_f$ and $G_s$ negatively and so would
have to coincide with two distinct curves.

On either surface $F$ and $E=F+K$ are effective by Riemann--Roch,
since both Euler characteristics are one and the dual classes
$K-F,-F$ have negative plane degree. Every effective representative
of either class is integral. Indeed a sum of future causal
projections equal to a primitive null vector has just one nonzero
summand, with coefficient one. Pairing the sum with $F$ gives equality in the
Lorentz inequality. This forces each nonzero
summand to be a positive real multiple of $F$, and primitivity
makes that multiple an integer. On the Coble surface any additional
components have sum $cJ$ with $c\ge1$. Since $KJ=2$ and the
original class pairs with $K$ to give $0$ or $-1$, the remaining
prime $C$ would satisfy $KC\le-2$. But adjunction would then give
$0=P_C^2\ge(KC)^2-KC-2>0$. Thus $E$ is a smooth
rational curve of square $-1$ and $F$ is integral of arithmetic
genus one.

On the Coble surface $h^0(F)=1$. Restriction to $J$ is injective,
since no member of $|F|$ contains $J$, and the target has dimension
one. Consequently $h^1(F)=0$, and these facts persist near this
fiber. Denote the unique curve also by $F$ and put
$N_F=\calO_F(F)$. From $0\to\calO\to\calO(F)\to N_F\to0$
and rationality one gets $h^0(N_F)=0$. On the Coble surface $N_F$ has
exact order two, since $2F\sim J+2E$ and both $J,E$ are disjoint
from $F$.

Now put $\kappa_R=KR>0$. On the joint surface $q$ is an
integer by primitivity, and $R=qF-\kappa_R K=(q+\kappa_R)F-\kappa_R E$.
The three integral curves $R,E,F$ are distinct by their canonical
intersections. Since $RF=EF=0$, restriction of the displayed
relation to $F$ gives $N_F^{q+\kappa_R}\simeq\calO_F$.
This gives a bound on the order on the generic fiber. To show
that the order is exactly two, we use the following
specialization argument. Work over a complete discrete valuation
ring along the smoothing germ of Section~\ref{sec:geom}, in the original marked
surface family. If necessary pass to a finite extension for the generic divisors.
A degree-zero line which is trivial over the geometric generic
field is trivial over the generic field by base change for
sections.

The unique $F$ extends by base change to a flat relative Cartier
divisor $\mathcal F$ with integral fibers, and $N_F$ extends to its
normal line, still denoted by $N_F$. To extend the generic
trivialization of $N_F^{q+\kappa_R}$, take a primitive integral section of
this power. Its reduction is nonzero by the multiplication
sequence of the special fiber. A nonzero section of a degree-zero
line on an integral proper curve has a zero scheme of length zero,
so it generates. Properness excludes any further zero.

Set $L=N_F^2$ and $d'=q+\kappa_R$. We have trivialized $L^{d'}$ on the
family, and $L$ is trivial on the special fiber. Adjust the
trivialization by a unit of the base so that its reduction is
the $d'$th power of a chosen generator there. The scheme of
$d'$th roots in $L$ is finite \'etale over $\mathcal F$. In a
local frame its equation is $u^{d'}=c$ with $c$ a unit and
$d'$ invertible. Formal \'etaleness lifts the special section
uniquely through each successive nilpotent thickening. The
theorem on formal functions for the proper curve over the
complete base identifies
\[
  H^0(\mathcal F,L)\ \simeq\
     \varprojlim_j H^0(\mathcal F_j,L|_{\mathcal F_j}),
\]
where $\mathcal F_j$ is the reduction modulo the $(j+1)$st power
of the maximal ideal. The compatible roots thus give an actual
section of $L$, generating everywhere by properness. This proves
$N_F^2\simeq\calO_F$ on the generic fiber, while $h^0(N_F)=0$
excludes order one. The argument works even for an integral
singular fiber and requires no base-change assertion for $H^0(L)$.

On the joint surface $h^1(F)=0$ and $N_F^2$ trivial give
$h^0(2F)=2$ by restriction to $F$. A section restricting to a generator of $N_F^2$ cuts a member
disjoint from $F$, so it and $2F$ have no common point. Thus
the pencil is free. Since $2FR=0$, its morphism is constant
on $R$. Subtract one copy of $R$ from the fiber containing it.
The residual divisor has canonical intersection $-\kappa_R<0$,
so it is nonzero. Its projection $(2-q)F$ is therefore nonzero
future causal. Hence $0<q<2$, giving $q=1$. Adjunction gives
$0=P_R^2\ge\kappa_R^2-\kappa_R-2$, so $\kappa_R\le2$.
Since $N_F$ has order two and $N_F^{1+\kappa_R}$ is trivial,
$\kappa_R$ is odd. Thus $\kappa_R=1$ and $2F-R=F+K=E$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:cusp}]
If $KR>0$, Lemma~\ref{lem:null-primes} gives $R=F-K$.
We show that such a prime would force the intersection of
$E_*=F+K=D(12;8,3^9)$ with $J$ on the old surface to be a fiber of the
prescribed quadratic quotient.

The twist of $F-K$ on the balanced seam restricts to $E_*$
on the old component and $\calO_W(0,1)$ on the ruled component.
It has a nonzero matching section by semicontinuity on the
modified flat family, since the twist is trivial away from
the central fiber. Restriction from the ruled component to
the graph of the quotient is injective. Thus the old section
is nonzero. Its divisor is the unique integral member of
$|E_*|$ by Lemma~\ref{lem:null-primes}, so it cannot contain
$J$. Matching now says that its restriction to $J$ is a
nonzero quotient quadratic, as claimed.

We test this condition directly on the same incidence as in
Lemma~\ref{lem:incidence}. Write $\Phi(t)=(X_1,X_2,X_3)$ and let
$(a_i,b_i)$, $2\le i\le10$, be the nine finite node pairs. For a
form $U$ of degree twelve imposing the required multiplicities
gives $36+9\cdot6=90$ linear conditions on the $91$ coefficients.
Its pullback $\Psi(t)=U(\Phi(t))$, homogenized in degree $72$,
has order at least eight at $0,\infty$ and at least three at
each $a_i,b_i$. The remaining quadratic on the normalization is
therefore
\[
 Q_U(t)=\frac{\Psi(t)}
 {t^8\prod_{i=2}^{10}(t-a_i)^3(t-b_i)^3}.
\]
The denominator has degree $62$ in this chart, and the eight
zeros at infinity give $\deg\Psi\le64$. The denominator is monic,
so $[t^2]Q_U=[t^{64}]\Psi$. At the other end
$[t^8]\Psi=(\prod a_i b_i)^3 Q_U(0)$. Thus the condition
$Q_U\in\langle t,t^2+2\rangle$, or $Q_U(0)=2[t^2]Q_U$,
gives one more linear row
\begin{equation}\label{eq:cuspcoefficient}
 [t^8]\Psi(t)-
 2\left(\prod_{i=2}^{10}a_ib_i\right)^3
 [t^8]\bigl(t^{72}\Psi(1/t)\bigr)=0 .
\end{equation}
We evaluate this row using the lifted coordinates
modulo $13^2$ from Section~\ref{sec:geom}. For the monomial
$X_1^{12-j-k}X_2^jX_3^k$ the two coefficients in \eqref{eq:cuspcoefficient}
are obtained by multiplying the three powers of the sextics
and of their reversals, respectively, modulo $t^9$. Taylor
rows at the ten affine nodes give the other $90$ conditions.
The resulting matrix has $89$ unit pivots over the unramified
quadratic valuation ring. The remaining $2$-by-$2$ block is
divisible by $13$ and after one division is invertible modulo
$13$ as recorded in \texttt{verify-cusp.py}. Thus the determinant has
valuation exactly two. In particular the characteristic-zero
matrix has no kernel. This excludes the necessary matching
condition.
\end{proof}

\subsection{The nine weight parameters}\label{sec:weightmap}
Why can the construction vary in all nine weight directions?
We recover the residual null ray and the ratio of the two powers
by solving one quadratic equation. Its simple roots give a local
inverse for a general pair of classes.

\begin{proposition}[Local inverse for a pair]\label{prop:inverse}
Let $C,B$ be real classes with $KC=k>0$, $KB=\kappa_B>0$. For
$U$ future null in $K^\perp$ and $\tau>0$ write
\[
 Y_\tau=C+\tau B,\qquad
 a=-2UY_\tau/Y_\tau^2,\qquad
 D=U+aY_\tau .
\]
Work where $UC,UB>0$, $Y_\tau^2<0$ and $D$ has positive
degree and weights. The map $([U],\tau)\mapsto[D]$ on rays
has a smooth local inverse exactly where $\kappa_B\,UC-k\,UB\ne0$.
At the other points it fails to be locally injective.
With $KD=1$ it is obtained by solving
\begin{equation}\label{eq:weightinverse}
 \begin{gathered}
 L=C-(k/\kappa_B)B,\qquad V_0=D-B/\kappa_B,\\
 U=V_0-aL,\qquad U^2=0,\qquad \tau=(1-ka)/(\kappa_B a).
 \end{gathered}
\end{equation}
If $L^2\ne0$, the other numerical residual is
$U-2(UL)L/L^2$.
\end{proposition}
\begin{proof}
Expansion gives $D^2=0$, $KD=a(k+\kappa_B\tau)>0$, and scaling $U$
scales $D$. Write $b=a\tau$. At a solution the two equations
$K(D-aC-bB)=0$ and $(D-aC-bB)^2/2=0$ have Jacobian determinant
$k\,UB-\kappa_B\,UC$ in $(a,b)$. The implicit function theorem
applies off its zero set. In the normalization $KD=1$ the
first equation gives $b=(1-ka)/\kappa_B$. Substituting into
the second gives \eqref{eq:weightinverse}. Conversely any
nearby root satisfying the strict inequalities recovers the
construction, since $0=D^2=a(2UY_\tau+aY_\tau^2)$ and $a>0$.
Changing $a$ by $t$ changes $U$ to $U-tL$, whose square is
$t(tL^2-2UL)$. This gives the stated second root.

Suppose $UL=0$, with $KD=1$. If $L^2=0$, each nearby pair
$(U+tL,a-t)$ in \eqref{eq:weightinverse} gives the same $D$.
The ratio $\tau=(1/a-k)/\kappa_B$ changes with $a$, so these
yield distinct preimages even if $L=0$.
If $L^2\ne0$, take future null vectors $X$ in $K^\perp$
arbitrarily close to $U$ with $XL\ne0$. Such vectors exist
because the sphere of null rays has no open subset in the
proper hyperplane $L^\perp$. Keep $\tau$ fixed and form the
images of $X$, rescaling each pair to $KD=1$. The second root
is now distinct and approaches $U$ by the reflection formula.
Its $a$ and $\tau$ approach the original values as well, so all
the strict inequalities persist. Thus arbitrarily close to the
given pair there are two preimages of the same ray.
\end{proof}

At our center $C=G_f$, $B=G_s$, $U=\ell_0 F/3$ before
normalization. We have $UC/UB=14/3\ne11$. The space of null
rays of $K^\perp$ is a smooth eight-sphere, and $\tau$ accounts
for a ninth coordinate. Fixing $UC/UB$ at its minimum would
hide this freedom. Here $L=D(1;12,(-1)^9)$ and $L^2=-152$.
The reflection gives the other null line of
Section~\ref{sec:residual-1}, where the slow degree vanishes.

\guide{The inverse on the closed ball}
Normalize $d=\sqrt{10}$, $m=1$ and let $\theta=\|u-u_*\|_2\le r_{\mathrm{eff}}$.
The mean $M=1-\theta^2/2$ satisfies $|t|=|m_1-M|\le3\theta$
by projection onto the centered subspace, and $W=\|V\|^2\le10\theta^2$.
By \eqref{eq:coordinates} and \eqref{eq:lattice}, at $\kappa=0$ we have
$19\ell=19\bar\ell-4s$, where $19\bar\ell=75d-237M-t/3$.
The null equation $2\ell s=W$ becomes
$4s^2-19\bar\ell s+19W/2=0$. The branch through the center
is the smaller root in $s$, since there $s=0$ and $\bar\ell>0$.
Writing $D_0=19\bar\ell$, we obtain
\[
  11UB-UC=19\ell-4s=\sqrt{D_0^2-152W}>0.1695 .
\]
Indeed $D_0\ge75\sqrt{10}-237-\theta>0.17039$ and
$152W\le1520\theta^2$. Hence $38\ell=D_0+\sqrt{D_0^2-152W}$
gives $\ell>0.0089$ and $0\le s=W/(2\ell)<0.000102$.
Finally
\[
 19a=45M-14d+5t/3+s,\qquad
 19b=97d-305M-55t/3-11s .
\]
Substitution gives $0.038<a<0.039$ and $0.090<b<0.093$.
This controls the real inverse for every labeling.
The integral choices in Appendix~\ref{app:effective} also require
a suitable first mark.

\begin{samepage}
\raystep{powers}{The two residual classes for $D_\circ$}
By \eqref{eq:center} we have
$m_\circ(a_0,b_0)=(80.74\ldots,193.06\ldots)$. To start the
finite search, set $s=\kappa=0$ in \eqref{eq:lattice} at the
actual degree. The nearest even integer to
$(45m_\circ-14d_\circ)/19=1533/19$ is $80$.
The \rayref{why195}{slow degree calculation} then leaves only
$b=195$ under the stated requirements. Section~\ref{sec:tail-4}
verifies the \rayref{proposal}{finite choice}, including the speed.
These powers give
$T=(22F+5F_1)/3-6K$. Using
$B(L,S,k)=(LF+SF_1)/3-kK$ from Section~\ref{sec:criteria}, we obtain
\[
\begin{array}{c|c|c|r}
 &\text{plane class}&\text{residual coordinates}&\chi\\ \hline
 T-G_f &D(66;49,16^9)& B(18,-9,-5)&-171\\
 T-G_s &D(127;71,35^9)&B(22,2,5)&30
\end{array}.
\]
Since $F$ is nef by Lemma~\ref{lem:projection} and
$F(T-G_f)=-27$, restriction to $G_f$ is injective on $H^0(Y,T)$.
For the other row $(T-G_s-K)(F-K)=3\cdot2-6=0$.
Lemma~\ref{lem:cusp} excludes $F-K$ as a prime. Here even zero
intersection would suffice for nefness. We will verify $H^1$-vanishing
for this row by Lemma~\ref{lem:residual}, without a lower bound
on the scale from Proposition~\ref{prop:params}.\par
\end{samepage}

\section{The elliptic restriction and its period}\label{sec:ell}
The slow test in Proposition~\ref{prop:link} has two parts.
Vanishing in degree $b-1$ eliminates the error term $d_s$
in Lemma~\ref{lem:symbols}. The rank in degree $b$ determines
how many conditions $B_s$ imposes on the residual section.
We obtain both from a degeneration to a two-gon, using the growth
of the period. For fixed
equal multiplicities Section~\ref{sec:finiteperiod} will use its
arithmetic. For unequal multiplicities Section~\ref{sec:effective-period}
will use the freedom to interchange two marks.

Our local parameters $q,p$ in the Fourier calculation are
the Tate parameter and the coordinate of $P$. The speed enters
only through $z$. We keep the notation $G_s,G_f$ for the curves
and $t_s,e_s$ for the slow degree and deficit.

\subsection{The two ranks on the elliptic curve}\label{sec:ell-1}
We need two ranks for the same nonsplit extension. The inequalities
below will allow us to test both by square matrices.
For an integral plane class $D$ the two lines at the slow
curve are $M=\calO_{G_s}(-G_s)$ and $L=\calO_{G_s}(D)$.
Their degrees are $1$ and $-x$, with $x=-DG_s$. We use the
nonsplit extension
\[
            0\to\calO_{G_s}\to U\to M\to0 .
\]
As in Section~\ref{sec:comparison}, $a$ is the fast power and $b$ the slow one.
For this calculation it suffices that $0<z\le1/2$ and $a-zb>1$.
In degrees $n=b-1,b$ the space $W_n=W_{s,n}$ consists of the
sections of $\Sym^n U\otimes L$ whose coefficient at quotient
exponent $k$ vanishes at $P$ to order at least
\[
              u_k=a-\lfloor z(b-k)\rfloor\qquad (0\le k\le n).
\]
The numerical conditions on these two spaces are
\begin{equation}\label{eq:slowdata}
 \begin{gathered}
 t_s=b-a-x,\qquad -e_s=b((b-1)/2-x)-\sum_{k=0}^{b-1}u_k,\\
                    0\le e_s\le t_s .
 \end{gathered}
\end{equation}

\begin{proposition}[Elliptic rank]\label{prop:elliptic}
Fix $0<\beta<(73-23\sqrt{10})/2$. Suppose $D/m$ is sufficiently
close to $D(\sqrt{10};1^{10})$ in terms of $\beta$ and
\begin{equation}\label{eq:slowrange}
                 b\le\beta m \qquad\text{(for instance, $\beta=0.13$).}
\end{equation}
For all sufficiently large $m$, uniformly under these hypotheses
and \eqref{eq:slowdata},
\begin{equation}\label{eq:slowrank}
                      W_{b-1}=0,\qquad \dim W_b=t_s-e_s.
\end{equation}
The top quotient is injective into $H^0(G_s,LM^b(-aP))$ and has
codimension $e_s$ if $t_s>0$.
\end{proposition}
The kernel of the top quotient on $W_b$ is $W_{b-1}$
by factoring out the distinguished subline. The Euler characteristics of the two filtered
sheaves are $-e_s,t_s-e_s$ by their graded line bundles. In particular \eqref{eq:slowdata}
allows $e_s/b$ near $0.14$ at the center of the cap, where
$z$ is near $0.4113$ and $t_s/b$ near $0.2944$.

We prove Proposition~\ref{prop:elliptic} in
Sections~\ref{sec:ell-2}--\ref{sec:ell-6}. We first construct a square matrix
for each of the two
ranks. Its lowest term is invertible once a multiplicative
period dominates the possible endpoint corrections. The
last two subsections compute that period in the marked
degeneration.

\subsection{Symmetric square and row lengths}\label{sec:ell-2}
The ruled surface $G_s^{(2)}$ realizes the extension geometrically.
In its coordinates the conditions on a symmetric power are rows of
jets. We can shorten one list of rows and lengthen the other until
the two resulting matrices are square.

The degree-one line $M$ determines an origin on $G_s$ by
$M=\calO_{G_s}([0])$. The addition map
$\pi:G_s^{(2)}=\Sym^2 G_s\to G_s$ has a section
$Z=\{\{0,w\}:w\in G_s\}$. We claim that
$\pi_*\calO_{G_s^{(2)}}(Z)=U$, with the distinguished subline
given by the equation of $Z$.

Let $\sigma:G_s\times G_s\to G_s^{(2)}$ be the quotient.
Then $\sigma^*Z=(\{0\}\times G_s)+(G_s\times\{0\})$,
with both multiplicities one, as can be checked at the two
generic points. The first component maps isomorphically to $Z$.
Its normal line is trivial and the second component meets it
once at the origin, whence $\calO_Z(Z)=M$. Moreover the pullback
line bundle is $M\boxtimes M$, which has just one section up to
scale. Pullback is injective on sections, so $h^0(\calO(Z))=1$.
Pushing forward the sequence of $Z$ gives an extension of $M$
by the trivial line since $\pi|_Z$ is an isomorphism and the
fibers of $\pi$ are projective lines. A splitting would give
$1+h^0(M)=2$ sections, a contradiction.
Riemann--Roch gives $\dim H^1(G_s,M^{-1})=1$, so this identifies
the extension up to scalar on the two lines.

The same ruling realizes all the symmetric powers,
$\pi_*\calO_{G_s^{(2)}}(nZ)=\Sym^n U$. The
natural multiplication map
$\Sym^n(\pi_*\calO_{G_s^{(2)}}(Z))\to\pi_*\calO_{G_s^{(2)}}(nZ)$
is an isomorphism on every fiber by the complete degree-one
series of a line, and both direct images commute with base
change. In a local trivialization of $U$, take the distinguished
section as the first homogeneous coordinate. It cuts out $Z$.
The second coordinate is nonzero at $Z$. In their ratio the
quotient exponent $k$ therefore corresponds to the transverse
exponent $j=n-k$.

Fix $n=b-1$ or $b$ and put \[
          h=n-2x,\qquad N=n-x=(n+h)/2,\qquad m_j=u_{n-j}
                    \quad(0\le j\le n).
\] The required jets on $nZ+\pi^*L$ at $\{0,P\}$ have base lengths
$m_j$ at transverse exponent $j$. These lengths decrease by steps zero or one. To change fiber
coordinate and frame, replace $Y$ by $g(X,Y)$ and multiply by
$v(X,Y)$, where $X$ is a base parameter, $g(0,0)=0$ and
$v(0,0)g_Y(0,0)\ne0$. Order the tested coefficients $X^kY^i$
lexicographically by $(k,i)$. A source monomial $X^rY^j$ can
contribute only if $r\le k$ and $j\le i+k-r$. Hence
\[
       r\le k-[j-i]_+<m_i-[j-i]_+\le m_j .
\]
Thus the tested coefficients transform among themselves by a
lower triangular matrix with diagonal $v(0,0)g_Y(0,0)^i$.
Their simultaneous vanishing is unchanged. The restriction
$j\le n$ here is on the source polynomial in the original affine
fiber coordinate. Even if the new expression has terms of
transverse degree greater than $n$, the invertible triangular
matrix on the tested rows suffices to recover all the original
conditions.

\guide{A common truncation}
For both $n=b-1,b$, the first
$r_*=\max\{a,\lfloor b/2\rfloor-x+1\}$ coefficients in the base
parameter determine a section even before imposing the jets.
They include every prescribed coefficient since $u_k\le a$.
Moreover $r_*\le a+1$, since \eqref{eq:slowdata} gives
$b((b-1)/2-x)\le\sum_{k<b}u_k\le ba$.

Indeed, pull the ruling back by doubling on $G_s$. Two sections
$t\mapsto\{t+c,t-c\}$ with distinct choices of $c$ modulo
sign are disjoint. On a fiber, evaluation of a section of
$\calO_{\PP^1}(1)$ at the two distinct points is an isomorphism.
Hence the two evaluations split $[2]^*U$ as a direct sum of
the two restriction lines. Each has degree two, since the inverse
image of $Z$ on the corresponding section is $[c]+[-c]$.
Every summand of
$[2]^*(\Sym^n U\otimes L(-r_*P))$ has degree
$2n-4(x+r_*)<0$. Pullback is injective on sections, so no
nonzero section vanishes to order $r_*$ along the fiber over $P$.

\guide{Complementary jet lengths}
Our purpose is to prove injectivity in degree $b-1$ and
surjectivity in degree $b$. The first assertion becomes stronger
if we drop jet conditions, and the second becomes stronger if we
add them. We use this freedom to choose integer lengths $\ell_j$ with
\begin{equation}\label{eq:rowlengths}
  0<\ell_j<h,\qquad \ell_j+\ell_{n-j}=h,\qquad \ell_j-\ell_{j+1}\in\{0,1\}.
\end{equation}
The equality of complementary lengths makes the sum
$(n+1)h/2$, exactly the number of columns. We need
$\ell_j\le m_j$ for $n=b-1$ and $\ell_j\ge m_j$ for $n=b$.

The two floors imply that the integers $m_j+m_{n-j}$ differ
by at most one, since the arguments of the floors have constant
sum. The mean of these integers is $h+2e_s/b$ in degree $b-1$
and $h-2(t_s-e_s)/(b+1)$ in degree $b$. Thus \eqref{eq:slowdata}
gives
\[
 m_j+m_{n-j}\ge h\quad(n=b-1),\qquad
 m_j+m_{n-j}\le h\quad(n=b).
\]
Indeed if one integer lies strictly below $h$, none exceeds $h$,
and likewise with the inequalities reversed. As every $m_j\ge2$,
the upper test gives $b-2x\ge4$, so $h\ge3$ in both tests.

Use the same rule in both degrees. Put
\[
 g_j=\begin{cases}
 \lceil h/2\rceil & 2j\le n,\\
 \lfloor h/2\rfloor & 2j>n,
 \end{cases}
 \qquad
 \ell_j=\operatorname{median}\bigl(m_j,\,h-m_{n-j},\,g_j\bigr).
\]
The median lies between the first two entries, giving the
required comparison with $m_j$. Since $h\equiv n\pmod2$,
$g_{n-j}=h-g_j$. Reflection therefore complements the median.
Two entries are positive, hence $0<\ell_j<h$.

Each input list is nonincreasing and drops by at most one
in any two steps, since $2z\le1$. For example, each input
at $j+2$ lies between the same input at $j$ minus one and its
value at $j$. Taking medians preserves these inequalities by
monotonicity and invariance under common translation. The
one-step inequalities follow in the same way. This proves
\eqref{eq:rowlengths} and the stronger two-step bound.
The same truncation still suffices, since
$\ell_0\le\max\{m_0,\lceil h/2\rceil\}\le r_*$.
The integers
\[
                       r_j=N-j-\ell_j
\]
are nonincreasing, satisfy $r_{n-j}=-r_j$, and obey
$r_{j+2}<r_j$ whenever defined. Thus every constant run has length
at most two, including the central run.

By the Fourier basis below the source also has dimension
$(n+1)h/2$. Suppose the matrix for the lengths $\ell_j$ is
invertible. In degree $b-1$ the kernel for the original, longer
list is then zero. In degree $b$ the map to the original list
is onto by projection from the enlarged list. Its kernel has
dimension $(n+1)h/2-\sum m_j=t_s-e_s$. It remains to prove
invertibility of the two square matrices.

\begin{samepage}
\raystep{slow}{The elliptic count for $D_\circ$}
For the nonsplit extension we have $x=55$, $t_s=60$, $e_s=38$ and
$u_k=80-\lfloor z(195-k)\rfloor$. Thus \eqref{eq:slowdata} holds, with
$0\le38\le60$. The complementary lengths give
\[
\begin{array}{c|r|r|r|r}
 n&h&\sum_{j=0}^n m_j &(n+1)h/2 & (n+1)h/2-\sum_{j=0}^n m_j\\ \hline
 194&84&8228&8190&-38\\
 195&85&8308&8330&22
\end{array}.
\]
We drop $38$ conditions at $n=b-1$ to prove injectivity
and add $22$ at $n=b$ to prove surjectivity. The expected
dimension of $B_s$ is $22$
in a space of dimension $60$. At this scale we still have to
check the two square matrices. We will use the exponent in \eqref{eq:periodpower}
and the finite criterion in Section~\ref{sec:finiteperiod},
Proposition~\ref{prop:effective-ell}.\par
\end{samepage}

\subsection{Fourier basis and a row scaling}\label{sec:ell-3}
We construct a basis indexed by Fourier orbits. After scaling
the jet rows, each orbit contributes either one leading term or a
pair of tied endpoints. The relative coefficient of a tied pair
is the period needed for the rank test.

Here $p,q$ are elliptic data unrelated to the integers
used to write the speed $z=p/q$.
Use a Tate parameter $q\to0$ on the one-parameter smoothing, with
$G_s=\CC^*/q^{\ZZ}$. Write $p$ for the multiplicative
coordinate of $P$ and $\mu_L$ for that of $L(xP)$ in the degree-zero
Picard variety. They have finite nonzero limits $p_0,\mu_{L,0}$ on the
model of Section~\ref{sec:ell-5}, with $p_0\ne1$ by Section~\ref{sec:ell-6}. Local root choices are
harmless, after a finite base change if needed.

On the ordered square use additive coordinates $z_1,z_2$ of period
$2\pi\mathrm i$ and put \[
    z_+=z_1+z_2,\qquad \zeta=(z_1-z_2)/2,\qquad \xi=e^\zeta+e^{-\zeta}.
\] At $(0,\log p)$, $\xi$ is a valid fiber coordinate after translating
its value to zero since $p\ne1$. The symmetric descent is
\'etale there. We center $z_+$ at $\log p$ and $\xi$ at its
value at the chosen point. The preceding triangular change of
rows allows these coordinates even though the new fiber
coordinate need not vanish along the whole section $Z$.
At a fixed transverse exponent $j$, replacing
$\partial_{z_+}^k$ by $(2\partial_{z_+}-N)^k$ adds only lower
base derivatives and rescales the diagonal by $2^k$.
The row operators can be taken as \[
           (2\partial_{z_+}-N)^k\frac{\partial_\xi^j}{j!},
                      \qquad 0\le k<\ell_j .
\]

\guide{The two Fourier translations}
For a frequency $(u_1,u_2)\in\ZZ^2$ set $s=u_1+u_2$,
$d=u_1-u_2$ and $v=s-N$. Put
\begin{equation}\label{eq:tatemultiplier}
 \rho=(-1)^N\mu_L^{-1}p^x,\qquad
 \Lambda=\rho\,p^{h/2}=(-1)^N\mu_L^{-1}p^{n/2}.
\end{equation}
A basis of the symmetric sections has one member for each orbit of \[
        (s,d)\longmapsto(s+h,d\pm n),\qquad (s,d)\longmapsto(s,-d),
                       \qquad s\equiv d\pmod2.
\] Fix one representative with sum $s_*$ in each orbit.
Every $s-s_*$ is a multiple of $h$. The corresponding basis
member is the sum, counting each frequency once, of
\begin{equation}\label{eq:thetaorbit}
       \rho^{(s-s_*)/h} q^{v^2/(4h)+d^2/(4n)}
                            e^{s z_+/2+d\zeta}
\end{equation}
over that orbit. To verify the factors, let $\theta(z)$
be a theta section for the origin with
$\theta(z+\log q)=-e^{-z}\theta(z)$. The line $L$ is
$L(xP)\otimes\calO(-xP)$. A degree-zero line of multiplicative
coordinate $\mu_L$ has multiplier $\mu_L$, as one sees from
$\theta(z-\log\mu_L)/\theta(z)$. The factor for $L$ in the sum
coordinate is therefore $\mu_L(-p e^{-z_+})^{-x}$.
Multiplication by the first coordinate factor for $nZ$ gives
\[
     (-e^{-z_1})^n\mu_L(-p e^{-z_+})^{-x}
           =(-1)^N\mu_L p^{-x}e^{-Nz_1+xz_2}.
\]
The other multiplier interchanges $z_1,z_2$. Comparing the
coefficient of $e^{u_1z_1+u_2z_2}$ for the first shift gives
\[
 c_{u_1+N,u_2-x}=\rho\, q^{u_1}c_{u_1,u_2}.
\]
This translates $(s,d)$ by $(h,n)$. For
$Q(v,d)=v^2/(4h)+d^2/(4n)$ we indeed have
\[
 Q(v+h,d\pm n)-Q(v,d)=\frac{v\pm d}{2}+\frac{h+n}{4}
                   =\frac{s\pm d}{2}.
\]
The two signs give $u_1,u_2$, respectively. The interchange
acts symmetrically on the coordinate factors and fixes the sum
factor, so Fourier uniqueness gives one free coefficient per
orbit. The Gaussian series converge with all derivatives on
compact sets. We count the orbits by their minimizing representatives below.

\guide{The minimum in each column}
Group $\pm d$ by using $d\ge0$, with $T_0(\xi)=1$ and
$T_d(\xi)=e^{d\zeta}+e^{-d\zeta}$ for $d>0$. These are monic polynomials of
degree $d$. Thus the row $(j,k)$ on the grouped term is \[
           p^{s_*/2}\Lambda^{(s-s_*)/h} q^{v^2/(4h)+d^2/(4n)} v^k
           A_{jd}(\xi_P),\qquad
           A_{jd}(\xi)=\frac1{j!}\partial_\xi^j T_d(\xi),
           \quad \xi_P=p^{1/2}+p^{-1/2}.
\] In particular $A_{jd}=0$ for $j>d$ and $A_{dd}=1$.

Multiply each row $(j,k)$ by $q^{r_j/4}$. For $0\le d\le n$, the
smallest possible cost, meaning the exponent of $q$ at a nonzero entry,
is now \[
                 \Phi(v,d)=v^2/(4h)+d^2/(4n)+r_d/4.
\] Only rows with $j\le d$ and $r_j=r_d$ can occur at that
cost, and the row $(d,0)$ attains it since $A_{dd}=1$.

Adding or subtracting the two translations gives $(2h,0)$
and $(0,2n)$ in $(v,d)$. We may therefore fold $d$ modulo
$2n$ up to sign to $d_0\in[0,n]$ without changing $v$.
If $d>n$ and $d_0<n$, then $d\ge 2n-d_0$, so the increase
in the quadratic term is at least $n-d_0$. Even using the
smallest row correction $r_n/4$ saves at most $(n-d_0)/4$,
since the $r_j$ drop by at most one per step. For $d_0=n$
the quadratic increase is strict and there is no saving.
Thus $d>n$ cannot minimize.

The two translations generate just two cosets modulo
$(2h,0),(0,2n)$, according as the number of translations is
even or odd. In the first take $|v|\le h$. In the other
the folded index is $n-d$ and the closest lift satisfies
$|v'|=h-|v|$. Using $r_{n-d}=-r_d$ gives
\begin{equation}\label{eq:orbitcost}
 \Phi(v',n-d)-\Phi(v,d)
   =\tfrac{h+n}{4}-\tfrac{|v|+d+r_d}{2}
   =(\ell_d-|v|)/2 .
\end{equation}
Thus we can index and minimize in one step. Take
\begin{equation}\label{eq:minorbit}
  0\le d\le n,\qquad v\equiv d-N\pmod2,\qquad -\ell_d<v\le \ell_d .
\end{equation}
To see uniqueness and existence, split a full period at $d$ as
$(-\ell_d,\ell_d]\cup(\ell_d,2h-\ell_d]$. The remaining identification
$(v,d)\mapsto(v-h,n-d)$ carries the second interval bijectively
to the first at $n-d$, since $\ell_d+\ell_{n-d}=h$.
This also covers $d=n/2$. There are $\ell_d$ integers of
the required parity in the first interval, one per jet.
Since $\ell_d<h$, only $v=\ell_d$ gives a tie, with
$(v',d')=(-\ell_{n-d},n-d)$. It occurs precisely when $r_d$ is even.

For a small example of the indexing alone, take
$n=6$, $x=1$, so $h=4$ and $N=5$. The lists
\[
 (\ell_j)=(3,3,2,2,2,1,1),\qquad
 (r_j)=(2,1,1,0,-1,-1,-2)
\]
satisfy \eqref{eq:rowlengths}. At $d=0$ we keep
$v=-1,1,3$. The last frequency and $(v',d')=(-1,6)$
both cost $17/16$ and give one column. At $d=3$ the
two endpoints $v=2,-2$ already lie in the same block.
The half-open interval retains $2$, and the next step
restores the contribution of $-2$.

\guide{The relative coefficient at a tie}
Choose $s_*$ at the representative in \eqref{eq:minorbit}.
Divide each column by its minimal power of $q$ and by $p^{s_*/2}$. In the limit write
$\xi_0=p_0^{1/2}+p_0^{-1/2}$, $\Lambda_0=\lim\Lambda$, and define the
vector \[
    \mathbf b(d,v)_{j,k}=\begin{cases}
          v^k A_{jd}(\xi_0), & j\le d,\ r_j=r_d,\\
          0,&\text{otherwise}.
    \end{cases}
\] The limiting columns are $\mathbf b(d,v)$ for \eqref{eq:minorbit}, with
\begin{equation}\label{eq:endpoint}
                 \Lambda_0^{-1} \mathbf b(n-d,-\ell_{n-d})
\end{equation}
added to the column at $v=\ell_d$ whenever present. Indeed
the inverse translation $(s,d)\mapsto(s-h,d-n)$ sends
$v=\ell_d$ to $\ell_d-h=-\ell_{n-d}$. Grouping the two signs replaces
$d-n$ by $n-d$ without changing its coefficient. Each frequency
occurs once, with $T_0=1$ when the signs coincide. The powers
of $q$ agree by \eqref{eq:orbitcost}, so the remaining ratio is
$\Lambda^{-1}$, with no $h$th root to choose. These limits follow
term by term by Gaussian convergence. Indeed, for a fixed
integer problem the row derivatives contribute polynomial
factors in the frequencies and the units contribute at most
an exponential in their absolute values. After the finite
rescaling the positive quadratic exponent still gives a
summable majorant for sufficiently small $|q|$. Only the two
alternatives in \eqref{eq:orbitcost} can have equal minimal cost.

\subsection{An exponential period dominates the endpoint corrections}\label{sec:ell-4}

Fix an absolute value on a number field containing $\xi_0,\Lambda_0$.
We will prove invertibility if $|\Lambda_0|>1+n|\xi_0|$.
The same criterion with $\Lambda_0^{-1}$ follows by multiplying
each row $(j,k)$ by $(-1)^k$. This reverses the frequencies.
At a tie the result is
$\mathbf b(d,-\ell_d)+\Lambda_0^{-1}\mathbf b(n-d,\ell_{n-d})$.
Multiplying this column by $\Lambda_0$ and indexing it by $n-d$
restores the original convention with the period inverted.
For fixed $\xi_0$ it therefore suffices, as $n\to\infty$,
that for some fixed $\eta>0$
\begin{equation}\label{eq:exponential}
                            |\Lambda_0|\ge\exp(\eta n).
\end{equation}

Without \eqref{eq:endpoint}, the columns form an upper block triangular
matrix $\mathcal V$ with Vandermonde diagonal blocks at the distinct
frequencies in \eqref{eq:minorbit}. By a run we mean a maximal
interval on which $r_j$ is constant. The condition $r_j=r_d$
in $\mathbf b(d,v)$ separates the runs. Only runs with even
common value of $r_j$ have tied endpoints, whether their
length is one or two. In such a run let $\gamma_{jd}$ be
the coordinate of $\mathbf b(d,-\ell_d)$ on
$\mathbf b(j,\ell_j)$ in the uncorrected basis. Then
\begin{equation}\label{eq:translated}
        \gamma_{jd}=(-1)^{\ell_j+1}\binom dj \xi_0^{d-j}\quad(j\le d),
        \qquad \gamma_{jd}=0\quad(j>d).
\end{equation}

\guide{Extracting the endpoint coefficient}
Apply an arbitrary linear functional $L$ that vanishes on all
nonendpoint basis columns in this run. Write
$P_d(v)=L(\mathbf b(d,v))$ and $l=\ell_d$. Then $P_d$ vanishes
at $-l+2,-l+4,\ldots,l-2$. A polynomial $Q$ of degree $<l$
with these zeros satisfies
\[
                    Q(-l)=(-1)^{l-1}Q(l)
\]
by reflection of the product of the $l-1$ linear factors.

At the first index of the run take $Q=P_d$, since only the
$d$th group of rows occurs. At the second index, if present,
$\ell_{d-1}=l+1$. The only other group comes with coefficient
$A_{d-1,d}=d\xi_0$, since $T_d$ is monic of parity $d$. Thus
$P_d(v)-d\xi_0 P_{d-1}(v)$ has degree $<l$.
Use instead
\[
                  Q(v)=P_d(v)-d\xi_0 P_{d-1}(v+1).
\]
Indeed $\deg P_{d-1}\le l$, so translating its argument by one
changes it by a polynomial of degree $<l$. The interior zeros
of $P_{d-1}$ run from $-l+1$ to $l-1$ in steps of two.
Adding one to each interior zero of $P_d$ lands in this list.
Thus $Q$ has the required $l-1$ zeros and degree $<l$.
At $v=-l$ the correction also vanishes, whereas at $v=l$ it
samples the positive endpoint $l+1$ of the preceding block.
Consequently
\[
 P_d(-l)=(-1)^{l-1}\bigl(P_d(l)-d\xi_0 P_{d-1}(l+1)\bigr),
\]
omitting the second term at the first index. Taking $L$ to be
each endpoint coordinate proves \eqref{eq:translated}.
Each row has at most two entries and their sizes are $O(n+1)$
in any fixed absolute value.

Now let $L$ kill the limiting columns. It kills every unchanged
column. Put $x_d=P_d(\ell_d)$ at the tied endpoints. In the
reflected column the relation gives, with the same omission,
\[
 \Lambda_0 x_{n-d}=(-1)^{\ell_d}(x_d-d\xi_0 x_{d-1}).
\]
The term in $x_{d-1}$ occurs only at the second index of
a constant run, where $r_{d-1}=r_d$ is even, so that endpoint
is indeed among the unknowns. Reflection permutes the tied
indices because $r_{n-d}=-r_d$.
Hence $|\Lambda_0|B\le(1+n|\xi_0|)B$ for $B=\max|x_d|$.
Under our bound every $x_d$ vanishes, so $L=0$ by the
uncorrected basis. With no ties the conclusion is immediate.
Nonvanishing in one absolute value suffices for complex
nonvanishing, giving invertibility on the geometric generic fiber.

\subsection{The period on a two-gon}\label{sec:ell-5}

It remains to compute the limiting period in \eqref{eq:tatemultiplier}. We compare
transport through the bridge with the Tate coordinate on the
other component. The elliptic central curve consists of the old
exceptional $E_1$ and a single bridge joining
its two contacts over normalization parameters $0,\infty$. For any
marked class $D$ the twist in \eqref{eq:old} has old restriction \[
                         R_D=D+2(KD)K
\] and restriction $\calO(0,KD)$ on the balanced ruled side. The
latter is trivial along the bridge. In particular a line of total degree
zero has multidegree zero. The crossing $P$ specializes to the point cut
out on $E_1$ by $G_f$. The determinant $M$ is $K|_{G_s}$ by adjunction.
Its specialization has degree one on $E_1$ and degree zero on the
bridge. The old classes representing $G_f,K$ are respectively \[
                    H-E_1+\sum_{i>1}E_i,\qquad -K .
\]

Choose the zero $O$ of $M$ as origin. On the two-gon a line
of degrees $(1,0)$ has a one-dimensional space of sections.
A constant on the bridge determines both values of a linear
form on $E_1$, and the values of a nonzero section at the ends
cannot vanish. Its simple zero is therefore on the smooth part
of $E_1$ and lifts by base change since $H^1=0$. Applying this
also to $A(O)$ represents any of our multidegree-zero lines by
$A=[Q]-[O]$ with $Q$ specializing to the same smooth locus.

Write $y$ for a coordinate on $E_1$ taking the values $0,\infty$
at the ends in that order. Write $A=\calO([Q]-[O])$. In a
constant frame on $E_1$ its canonical rational section has
coefficient proportional to $(y-y_Q)/(y-y_O)$. On the bridge
the same section is constant in a trivialization. Transport
through the bridge must therefore carry its value $y_Q/y_O$
at zero to its value $1$ at infinity, after a common rescaling.
Thus the multiplier in the frame on $E_1$ is $\nu(A)=y_O/y_Q$.
To compare with the Tate coordinate \cite[Chapter~V]{Sil},
normalize a relative dualizing
differential to have period $2\pi\mathrm i$ around the vanishing
cycle at $0$. This normalization extends across the origin.
Indeed a nonzero central dualizing differential has simple poles
with opposite residues at the two ends, and the cycle integral
in a plumbing chart tends to $2\pi\mathrm i$ times the residue.
The limiting differential on $E_1$ is $dy/y$. With $s$
a transverse base parameter, a second cycle crosses the two
plumbing annuli. Oriented compatibly, each passage in
$uv=s$ contributes $\log s+O(1)$ to its period. Indeed the
constant Laurent coefficient multiplying $du/u$ is fixed by
the vanishing period, and the positive powers of $u$ or $v$
have bounded integrals between fixed-radius circles. A unit
in a smoothing equation changes only the bounded term.
Thus the exponential $q$ of the second period satisfies
$|q|\asymp |s|^2$.

Choose a path
from $O$ to $Q$ inside a compact subset of the smooth locus of
$E_1$ and transport it in the smooth part of the family. The
differentials converge there, so exponentiating the integral gives
the limit $y_Q/y_O=\nu(A)^{-1}$. The path crosses neither plumbing
annulus. Thus no choice of a local smoothing unit contributes to
the integral. We take the limit separately for each fixed integral
class. In particular $M-P$ represents $[O]-[P]$, whereas
$p$ is the coordinate of $[P]-[O]$. Taking this extra inversion
into account, \eqref{eq:tatemultiplier} gives
\begin{equation}\label{eq:twogon}
 p_0=\nu(M-P),\qquad \mu_{L,0}=\nu(L+xP)^{-1},\qquad
 \Lambda_0^2=\nu(L+xP)^2\nu(M-P)^n .
\end{equation}
Reversing the orientation inverts $\nu,p_0,\mu_{L,0},\Lambda_0^2$
simultaneously and preserves $\xi_0^2=p_0+2+p_0^{-1}$.

\guide{The multiplier in plane coordinates}
In the coordinate of the sextic normalization the involution is
$t\mapsto2/t$ and the quotient is $[t^2+2:t]$. Let $X(t)$ be the
plane coordinate nonzero at node one, with constant and leading
coefficients $X_0^{\mathrm{pl}},X_6^{\mathrm{pl}}$. For the other nine pairs let
$V_i$ be the product of their two affine parameters. Set \[
                    w=X_0^{\mathrm{pl}}/(8X_6^{\mathrm{pl}}).
\] For a marked class $D'$ whose restriction to $G_s$ has
degree zero, write its old restriction as
\[
 R_{D'}=D'+2(KD')K=rH-\sum_{i>1}\mu_i E_i .
\]
The coefficient of $E_1$ vanishes since $R_{D'}E_1=0$.
As $K^2=-1$, we have $KR_{D'}=-KD'$ and hence
$KD'=3r-\sum_{i>1}\mu_i$. In the orientation above the
multiplier is
\begin{equation}\label{eq:gluing}
                   w^r\prod_{i>1}(2/V_i)^{\mu_i}.
\end{equation}
Indeed a frame on $E_1$ is given by $X^r$ and inverse powers of
the exceptional sections. At the seam their evaluations use
the sextic parametrization and the monic branch quadratics, up
to constants that cancel. The frame on the bridge pulls back
from the quotient with degree $KD'$. In homogeneous coordinates
the first quotient coordinate $t^2+2$ has value $2$ at zero
and leading coefficient $1$ at infinity. The ratio of the old
frame values divided by the bridge ratio is therefore
\[
 \frac{(X_0^{\mathrm{pl}}/X_6^{\mathrm{pl}})^r
          \prod_{i>1}V_i^{-\mu_i}}{2^{KD'}}
       =w^r\prod_{i>1}(2/V_i)^{\mu_i}.
\]

There is a useful simplification \[
                       \prod_{i>1} V_i=(X_0^{\mathrm{pl}}/X_6^{\mathrm{pl}})^3 .
\] Choose a nonzero plane cubic through the other nine nodes,
as in Section~\ref{sec:small-3}. Its pullback to the normalization
is a nonzero binary form of degree $18$, since the sextic is integral.
The eighteen distinct branch parameters above the nine nodes exhaust
its zeros. Thus the ratio of its values at $0,\infty$ is the
product of those parameters. The two lifts of the remaining node
are proportional, with ratio $X_0^{\mathrm{pl}}/X_6^{\mathrm{pl}}$,
so the cubic gives the claimed cube. In particular
$\prod_{i>1}(2/V_i)=w^{-3}$ and the old class for $M-P$ is
$2H-2\sum_{i>1}E_i$, so
\begin{equation}\label{eq:slowperiod}
                            \nu(M-P)=w^{-4}.
\end{equation}

\subsection{Nonresonance at the Nagata direction}\label{sec:ell-6}

To finish the elliptic rank calculation, we show that the
algebraic number $w$ supplied by Section~\ref{sec:geom} is not a root of
unity and compute its exponent at equal weights. The first
check uses one more digit than the
unnodality test. In the notation of its direct incidence certificate,
$X_6^{\mathrm{pl}}=1$ and $X_0^{\mathrm{pl}}\equiv7\pmod{13^3}$. The script
\texttt{verify-center-effective-elliptic.py} supplies a solution of the same $22$
equations modulo $13^3$ by substitution, in the prescribed residue
classes. Uniqueness follows from the Jacobian unit of Section~\ref{sec:geom}. Thus
the reduction of $w$ is $9$, of order three modulo $13$, and
\[
             w^3\equiv 1+5\cdot13^2\pmod {13^3}.
\]
This suffices to exclude torsion. Indeed, in any integral domain
$R$ in which the rational prime $p$ is a nonunit, the only root of
unity in $1+p^2R$ is $1$. For $p=0$ in $R$ this is immediate.
Otherwise a counterexample would have a power $v$ of prime order
$\ell$ in the same set. Cancelling $v-1$ gives
$0=1+v+\cdots+v^{\ell-1}\equiv\ell\pmod {p^2R}$.
B\'ezout forces $\ell=p$, and $p\in p^2R$ would make $p$ a unit.
Apply this to $w^3$ in the local ring of integers at the chosen
place above $13$. Thus $w$ has infinite order, and
$p_0\ne1$ by \eqref{eq:slowperiod}.

\begin{proof}[Conclusion of the proof of Proposition~\ref{prop:elliptic}]
Choose one absolute value of the number field of the lift with $|w|>1$.
Otherwise $w$ would be an algebraic integer with all conjugates in
the closed unit disk, hence a root of unity. Since $p_0=w^{-4}$,
we can take $p_0^{1/2}=w^{-2}$. Thus $\xi_0$ and $\Lambda_0$
already lie in the same field by \eqref{eq:twogon}--\eqref{eq:slowperiod}. Write $\kappa=KD$ and $c_i=2/V_i$. For $L(xP)$ use $D'=D+xG_f$
in \eqref{eq:gluing}. The old degree is $d-6\kappa+x$, the
first multiplicity is $m_1-2\kappa+x=0$, and the others are
$m_i-2\kappa-x$. Indeed $G_s=E_1-2K$ and the old class
of $G_f$ is $H-E_1+\sum_{i>1}E_i$. Using
$\prod_{i>1}c_i=w^{-3}$ and $p_0^{1/2}=w^{-2}$, the contributions
to the exponent of $w$ from the plane degree, the common
exceptional exponent and the Tate coordinate are
\[
   (d-6\kappa+x)-3(t-2\kappa-x)-2n=d+4x-3t-2n .
\]
Thus for any integer $t$,
\[
 \Lambda_{0,n}=\pm w^{\,d+4x-3t-2n}\prod_{i>1} c_i^{m_i-t}.
\]
In particular $t=m_1$ leaves only differences of multiplicities.
At equal weights, with $r=19d-60m$ and $\mu=6d-19m=-x$, this reads
\begin{equation}\label{eq:periodpower}
            \Lambda_{0,n}^2=w^{2(73m-23d-2n)}=w^{2(r-7\mu-2n)}.
\end{equation}
At $n=0$ the linear form $\log|\Lambda_{0,0}|/(m\log|w|)$
on normalized classes is $c=73-23\sqrt{10}$ at the central
direction. Put $\gamma=(c-2\beta)/2>0$. The form stays above
$2\beta+\gamma$ nearby for all the finitely many labelings.
Thus for either test
\[
        \log|\Lambda_{0,n}|>((2\beta+\gamma)m-2n)\log|w|
             \ge\gamma m\log|w|.
\]
This dominates the linear endpoint bound uniformly by
\eqref{eq:slowrange}. The two squares give \eqref{eq:slowrank}.
\end{proof}

\section{A moving zero on the genus-two curve}\label{sec:fast}
The elliptic restriction has left us a specific subspace
$H_0\subset H_f$. Computing the codimension of $B_f$ in $H_f$
would still allow $B_f$ to contain all of $H_0$. We want to
move $B_f$ to a position in which we can read off its intersection
with $H_0$ from vanishing orders at a general point $Q$.

Why will we also need a rank after adding $Q$? When the section
defining the quotient acquires a simple zero at $Q$, its image
drops in dimension. Dividing out the vanishing factor allows a
simple pole at $Q$. A second calculation, with that pole allowed,
tells us how many dimensions to recover in the limit of the images.

\subsection{The prescribed subspace and the two rank tests}\label{sec:fast-1}
We first specify a common numerical range. Both tests use a
bundle of fixed determinant with a prescribed line direction on
the length-three neighborhood of $P$.

Write $G=G_f$, $M=M_f$ and $L=L_f$, so $\deg M=9$ and
$\deg L=e=DG_f$. For the fast and slow powers $a,b$ put
$n=a-1$, $T_z=1/z$ and \[
 \tau_0=b/a,\quad R_z=\tau_0^2/T_z,\quad
 \sigma_0=\tau_0-R_z,\quad \lambda_0=(\tau_0+\sigma_0-1)/2,
 \qquad \Delta^0=e+(9-R_z)n/2 .
\] Let $a\ge2$ be even and $b\ge2$. We use the following common
range for the two tests,
\begin{equation}\label{eq:fastwindow}
 \begin{gathered}
   \tau_0\ge2.37,\qquad 0<\sigma_0\le1/15,\qquad
   \tau_0+\sigma_0\le2.472,\\
                   0.74\le\Delta^0\le 0.84.
 \end{gathered}
\end{equation}
Here $n$ is odd and $T_z=\tau_0+\sigma_0+\sigma_0^2/R_z<2.5$.
We prove the assertion for all even $a\ge2$ in this range.
For equal weights Section~\ref{sec:dual-4} gives a direct test
outside this range.
In Figure~\ref{fig:loops}, slot $j$ on the long loop lies at distance
$2j$ from the line vertex ($1\le j\le7$). The two marks on the
short loop may be prescribed in either order.
The subscript $0$ denotes the nominal slopes before perturbation.
The quantity $\Delta^0$ is computed with $R_z=z(b/a)^2$.
A direction on $3P$ means a
rank-one direct summand over $\calO_{G,P}/\mathfrak m_P^3$.

For a bundle $V$ of rank two and determinant $M$ with a chosen line
direction along $3P$, let $W_\epsilon(L)$ be the subspace of
$H^0(G,\Sym^{a-\epsilon}V\otimes L)$ with the fast-curve jets,
for $\epsilon=0,1$. In a frame whose first vector spans the direction
modulo $\mathfrak m_P^3$, the coefficient with $\ell$ distinguished factors must vanish at $P$ to
order at least \[
                 q_{\epsilon,\ell}=[b-\lfloor T_z(\ell+\epsilon)\rfloor]_+.
\]
In the range \eqref{eq:fastwindow}, either local jet condition
determines the direction on $3P$.
Write $N=a-\epsilon$, let $t$ be a local parameter and represent a
frame change by
$(Y,Z)\mapsto(A Y+B Z,C Y+D Z)$, with $Y$ distinguished.
If $t^3\mid B$, losing $i$ distinguished factors costs at least
$3i$ in base order, enough since $T_z<3$. The inverse has the same
property. Conversely, suppose the change carries the allowed local
forms into themselves. Write $q_j=q_{\epsilon,j}$. We have $a\ge4$
since $2.37\le b/a<2.5$ excludes $a=2$. For $j=2-\epsilon$,
\[
 q_j=b-4,\qquad q_{j+1}=b-7,
\]
as $7/3<T_z<5/2$. Testing $t^{q_N}Y^N$ at $Z^N$ gives
$t\mid B$ since $q_0>q_N$. Thus $A,D$ are units. In the transform
of $Y^{j+1}Z^{N-j-1}$ the coefficient of $Y^jZ^{N-j}$ is
$B((j+1)A^jD^{N-j-1}+B\,u)$ for some regular $u$.
The factor in parentheses is a unit. Multiplying the input by
$t^{q_{j+1}}$ now forces $t^3\mid B$.
Put \[
 H=H^0(G,LM^a(-bP)),\qquad
 e_f=\sum_{\ell=0}^{n}q_{1,\ell}-a(e+9n/2-1)
.
\]
Two bounds used below are automatic in \eqref{eq:fastwindow}. First,
\[
 \deg LM^a(-bP)=\Delta^0+\tfrac12(9-\tau_0-\sigma_0)(a+1)+\sigma_0
                  >3.264a+4.004>a+3 .
\]
Second, the ordering in Lemma~\ref{lem:dual} gives $0\le e_f\le a$:
$e_f$ counts the unit gaps among $a$ columns, as shown in
Section~\ref{sec:dual-1}. Outside the window check $0\le e_f\le a$,
$\deg LM^a(-bP)\ge a+3$ and the speeds in Section~\ref{sec:comparison}. With an actual
extension and $\epsilon=0,1$, the change of variable $h=a-\epsilon-\ell$
identifies these spaces with $W_{f,a-\epsilon}$ of Section~\ref{sec:comparison} since
$q_{\epsilon,\ell}=u_{f,h}$. For an arbitrary bundle and a direction
the imposed jet lengths are still the same. In particular
the filtered sheaf defining $W_1(L)$ has Euler characteristic
$-e_f$. Replacing $L$ by $L(Q)$ adds its rank $a$.

\newpage
\begin{proposition}[Fast rank and transversality]\label{prop:fast}
Use the marked curve $(G_f,P)$ and $L,M$ above. Take $a\ge2$
even and $b\ge2$ integral, with the parameters in
\eqref{eq:fastwindow}. Label the seven long-loop slots
so that $\sum_{j=1}^7 j\mu'_j\equiv0\pmod4$, where
$\mu'_j=m_{i(j)}-2KD$ and $i(j)$ labels the mark in slot $j$.
Section~\ref{sec:fast-3} constructs this labeling for any choice
of the two short slots. Fix any subspace $H_0\subset H$.
For a general extension \[
                0\longrightarrow\calO_G\longrightarrow V
                         \longrightarrow M\longrightarrow 0
\] with its distinguished direction, $W_1(L)=0$. Projection to the last
quotient identifies $W_0(L)$ with a subspace of codimension $e_f$ in
$H$ whose intersection with $H_0$ has dimension $[\dim H_0-e_f]_+$.
The open set of extensions can depend on $H_0$.
\end{proposition}
In the linked comparison we also impose the speed conditions
\eqref{eq:speed}. Section~\ref{sec:dual-4} treats fixed powers
outside \eqref{eq:fastwindow} by a separate check.

We will use two dimension tests, first $W_1(L)=0$, and then the
following one. For general $Q\in G$, general $V$ of the specified
determinant, and general direction at $3P$, one has
\begin{equation}\label{eq:fasttarget}
                         \dim W_1(L(Q))=a-e_f.
\end{equation}
For the reduction we need only one example for each rank, possibly
with different bundles. In Sections~\ref{sec:root-1} and~\ref{sec:root-2}
we show how these two tests imply Proposition~\ref{prop:fast}.
Sections~\ref{sec:first-rank} and~\ref{sec:dual} verify the tests
in \eqref{eq:fastwindow}.

\subsection{Realizing both ranks on one bundle}\label{sec:root-1}
We realize both rank conditions in one irreducible family by
presenting each bundle as an extension of the same two lines.
Keep the smooth marked curves, $P$, the line bundles and the
slow extension fixed. In particular $H_0$ is fixed before $Q$
is chosen. The open set sought here may depend on $H_0$.

The vanishing $W_1(L)=0$ and the equality
$\dim W_1(L(Q))=a-e_f$ are separate open conditions on the
auxiliary data. For now suppose each is attained on the smooth
curve $G$, over the algebraic closure of the generic field of
our smoothing. The two examples may arise after different
finite extensions. We put them in a common parameter space.

For each condition choose a bundle where it holds. Include also
the split bundle used in the proof of Lemma~\ref{lem:zero} below.
There are only finitely many bundles $V$ on this list, so one
sufficiently positive line $A_0$ makes all $V\otimes A_0$ globally
generated. For each such bundle, vanishing at a given point imposes
two independent linear conditions. Letting that point vary on a
curve still gives a proper closed subset of the section space.
A section outside it, after untwisting, gives
\[
          0\longrightarrow A_0^{-1}\longrightarrow V
             \longrightarrow M A_0\longrightarrow0 .
\]
The determinant fixes the quotient. Thus all the chosen bundles
occur in the single affine space $\operatorname{Ext}^1(MA_0,A_0^{-1})$.

Over this space we also choose $Q\in G\setminus\{P\}$ and a direction
along $3P$. In a frame for the universal bundle on $3P$ the direction
is a free rank-one summand of a free rank-two module over $k[u]/(u^3)$,
where $k$ is the ground field.
Its two ratio charts are affine three-spaces with dense overlap.
Such frames exist locally on the extension space, so the enlarged
space is irreducible and dominates the curve of choices of $Q$.
For each rank test the sheaf of allowable sections varies
flatly. Indeed in an adapted frame the quotient by this sheaf
at $P$ is the direct sum, over $\ell$, of the truncated local
rings of lengths $q_{1,\ell}$, free over the parameter base.
The additional twist by $Q$ is disjoint from $P$. Thus
semicontinuity applies to both tests. Their lower bounds
$0$ and $a-e_f$ follow from nonnegativity and Euler characteristic,
respectively. Each is attained somewhere, so the two nonempty
opens meet by irreducibility.
We may intersect it with any finite list of further nonempty
opens, in particular those of the next lemma and the condition
on $Q$ imposed by the fixed space $H_0$ in Section~\ref{sec:root-2}.

\newpage
\begin{lemma}[A section with a moving zero]\label{lem:zero}
For the chosen direction let $\mathcal J$ denote the rank-one quotient of
$V|_{3P}$ by that direction. Write $B_0$ and $B_Q$ for the kernels
of the projected jets \[
 H^0(V)\longrightarrow H^0(\mathcal J),\qquad
 H^0(V(-Q))\longrightarrow H^0(\mathcal J),
\] using the natural identification away from $Q$. Generically the
following statements hold.
\begin{equation}\label{eq:movingzero}
 \begin{gathered}
 \dim B_0=4,\qquad \dim B_Q=2,\\
 B_0\longrightarrow V_Q\ \text{is onto},\qquad
 B_Q\longrightarrow V(-Q)_Q\ \text{is an isomorphism}.
 \end{gathered}
\end{equation}
A general element of $B_Q$ is nowhere zero as a section of $V(-Q)$.
\end{lemma}

\begin{proof}
Where $h^0(V)=7$ and $h^0(V(-Q))=5$, the four ranks in
\eqref{eq:movingzero} amount to invertibility of one map
\[
 H^0(V(-Q))\longrightarrow H^0(\mathcal J)\oplus V(-Q)_Q
\]
given by the projected jet and evaluation. Both sides have dimension five.
Its kernel is the kernel of evaluation on $B_Q$. If the map
is invertible, the projected jet on $H^0(V(-Q))$ is onto,
and hence so is the jet on $H^0(V)$. Their kernels have
dimensions $2$ and $4$. The latter kernel is $B_0$, and the
kernel of $B_0\to V_Q$ is exactly $B_Q$, giving rank two.
Conversely injectivity on $B_Q$ suffices for invertibility
of the displayed map. We check this
and the nonvanishing assertion on one example.

Take $V=A_4\oplus B_5$ with
$A_4$ a general line of degree four and $B_5=M A_4^{-1}$. At a fixed
ordinary $Q\ne P$, $A_4(-Q)$ and $B_5(-Q)$ are general lines of
degrees three and four, with two and three sections, respectively.
Although they are related by the determinant, each varies over
its entire Picard variety as $A_4$ varies. Finitely many nonempty
open conditions on the individual lines can therefore be imposed
together. Both are globally generated. For the degree-three line
the only possible base
points would give a line of the form $K_G(x)$, avoided by generality.
The degree-four line evaluates isomorphically on $3P$ since subtracting
$3P$ leaves a general line of degree one.

Write $A=A_4(-Q)$, $B=B_5(-Q)$, and identify the jets at $P$
with $J=k[u]/(u^3)$ in local frames. Let $j_A,j_B$ be the jet
maps. For any direction $(1,r)$ with $r\in J$, the space $B_Q$
is the graph of
\[
             s\longmapsto j_B^{-1}(rj_A(s)),\qquad s\in H^0(A).
\]
It has dimension two and no common zero since $A$ is generated.

In fact, for any fixed constant and linear terms of $r$ there is
exactly one bad quadratic coefficient for evaluation on $B_Q$.
Take $s_*$ spanning $H^0(A(-Q))$ and put
$\lambda=\mathrm{ev}_Q\circ j_B^{-1}$. Evaluation is invertible
exactly when $\lambda(rj_A(s_*))\ne0$. The coefficient of $r_2$
in this test is $s_*(P)\lambda(u^2)$. The factor $s_*(P)$ is
nonzero because $A(-Q)$ is a general line of degree two and
$A(-Q-P)$ has no section. If $\lambda(u^2)=0$, the nonzero
section $j_B^{-1}(u^2)$ would vanish at $Q$ and to order two
at $P$. This would give a section of $B(-Q-2P)$, a general
degree-one line on a genus-two curve. Thus the coefficient is
nonzero.

For a good direction the wedge of a basis of $B_Q$ is nonzero
at $Q$. It has degree seven and vanishes along $3P$, so its
zero set consists of at most five points, including $P$.
Away from these points the two sections are linearly independent
in the fiber. At a zero of the wedge the evaluation has rank
one, since the pencil has no common zero. Only the corresponding
kernel line then gives a member vanishing there. Removing these
finitely many members leaves the desired nowhere zero sections.

The dimensions $7,5$ for $V,V(-Q)$ equal their Euler
characteristics, so they persist on an open neighborhood.
The rank conditions are open there. A common zero of the
pencil is a closed condition by properness of the curve,
so after shrinking, the same five-point bound holds throughout.
\end{proof}

\subsection{The limit of the moving images}\label{sec:root-2}
The essential case is $\dim H_0=e_f$. At a general point $Q$,
the space $H(-e_fQ)$ is then complementary to $H_0$. We will
obtain $H(-e_fQ)$ as the limit of the images of the top
quotient by examining their Taylor coefficients at $Q$.

\begin{lemma}[Reduction to two ranks]\leavevmode\label{lem:two-ranks}%
Keep the jet orders of Section~\ref{sec:fast-1} with $1<T_z<3$,
$0\le e_f\le a$ and $\deg LM^a(-bP)\ge a+3$.
If $W_1(L)=0$ and \eqref{eq:fasttarget} are each attained for
auxiliary data on $G$, the conclusion of Proposition~\ref{prop:fast}
holds for every prescribed $H_0$.
\end{lemma}
\begin{proof}
We may reduce to $\dim H_0=e_f$. A smaller prescribed
space is contained in one of dimension $e_f$, so disjointness
for the latter implies disjointness for the former. If $H_0$
is larger, surjectivity from an $e_f$-plane in $H_0$ to the
quotient of dimension $e_f$ implies surjectivity from $H_0$.

A general point $Q$ separates $H_0$ by the jets of orders
$0,\ldots,e_f-1$, by the ordinary Wronskian in characteristic
zero. To see this, choose
a local frame at a point and a basis with distinct increasing
vanishing orders. The lowest coefficient of their Wronskian
is a product of leading coefficients and a Vandermonde
determinant in the vanishing orders, hence nonzero. This also applies
to the binary forms below. The zero vector space needs no test.
Thus $H_0$ is
complementary to the subspace $H(-e_f Q)$ of sections vanishing to order
at least $e_f$ at $Q$. All the pure rank conditions and \eqref{eq:movingzero} are now
fixed.

\guide{The binary Wronskian}
Put $K_0=a-e_f=\dim W_1(L(Q))$. Evaluation at $Q\ne P$ maps
this space injectively into $\Sym^{a-1}V_Q\otimes L(Q)_Q$,
since its kernel is $W_1(L)=0$. Trivializing $L(Q)_Q$ gives
binary forms of degree $n=a-1$ on $V_Q^\vee$. A choice of
volume form identifies $V_Q$ with $V_Q^\vee$ by
$v\mapsto v\wedge(-)$. Applying this functional in each factor
gives a binary polynomial in $v$. By the Wronskian test its
first $K_0$ Taylor coefficients at a general point of the
projective line give independent functionals on the space of forms.

\guide{Keeping the direction on $3P$}
Choose $\bar\eta\in B_Q$ nowhere zero in $V(-Q)$, with its direction
at $Q$ general for this Wronskian test. This is possible by \eqref{eq:movingzero}. Its
image $\eta_0$ in $B_0$ has a single simple zero at $Q$. Choose
$\eta_1\in B_0$ whose value there is transverse to the line of
$\bar\eta$. Locally $\eta_0=u\bar\eta$ for a parameter $u$ at
$Q$, so $\eta_0\wedge\eta_1$ has a simple zero there and is
not identically zero. A zero of $\eta_t=\eta_0+t\eta_1$ can
occur only at one of the finitely many zeros of this wedge.
At each, at most one value of $t$ is excluded since the two
sections have no common zero. Hence $\eta_t$ is nowhere zero
for general $t$. Since $Q\ne P$
and $\bar\eta$ never vanishes in $V(-Q)$, we have $\eta_0(P)\ne0$.
Both $\eta_0$ and $\eta_1$ belong to $B_0$, so their restrictions
to $3P$ lie in the same free rank-one summand. For general $t$
the coefficient of $\eta_t$ in a generator is still nonzero
modulo the maximal ideal, hence a unit on $3P$. Thus $\eta_t$
spans exactly the prescribed direction.

The quotient by wedging with $\eta_t$ in each factor gives \[
                \pi_t:W_0(L)\longrightarrow H.
\] At $t=0$ the nowhere zero section $\bar\eta$ of $V(-Q)$
defines a subbundle $\calO(Q)\subset V$ with quotient
$M(-Q)$. Wedging with $\eta_0$ is projection onto this
quotient followed by $M(-Q)\hookrightarrow M$. Thus on
symmetric powers the image has a factor vanishing to order
$a$ at $Q$, and the kernel sheaf before imposing jets is
\[
 \calO(Q)\otimes\Sym^{a-1}V\otimes L
               \ \subset\ \Sym^a V\otimes L .
\]
Indeed, in a local splitting of $V$ the kernel consists exactly
of the terms with at least one subbundle factor. At $P$ the
factor is a generator of the prescribed direction, and
$q_{0,\ell+1}=q_{1,\ell}$. Removing it therefore gives
$\ker\pi_0=\bar\eta W_1(L(Q))$, of dimension $K_0$.

The line $LM^a(-bP-aQ)$ has degree at least three, so it has
no $H^1$ on $G$ of genus two. Hence $\dim H(-aQ)=\dim H-a$
and the image containment just proved gives
\[
       \dim W_0(L)\le K_0+\dim H-a=\dim H-e_f .
\]
For the reverse inequality, the unfiltered Euler characteristic
in degree $N$ is $(N+1)(e+9N/2-1)$. Passing from $N=a-1$
to $N=a$ adds $e+9a-1$ before imposing jets and adds just
the top jet length $b$ to the conditions. Thus the filtered
Euler characteristic increases from $-e_f$ to
$-e_f+e+9a-1-b=\dim H-e_f$. This forces equality.
In particular $\operatorname{im}\pi_0=H(-aQ)$.

\guide{Reading the divided rows}
Use a parameter $u$ at $Q$ and the frame
$(-\bar\eta,\eta_1)$ with $\eta_0=u\bar\eta$.
Write $w=\sum_{j=0}^a p_j(u)(-\bar\eta)^j\eta_1^{a-j}$,
suppressing the line factor. In the determinant frame
$\bar\eta\wedge\eta_1$ the two vectors project to $t,u$, so
\[
 \pi_t(w)=\sum_{j=0}^a p_j(u)t^j u^{a-j},\qquad
 \left.t^{-k}[u^{a-k}]\pi_t(w)\right|_{t=0}=p_k(0)
                  \quad(1\le k\le a).
\]
Indeed the coefficient before division is
$\sum_{j=k}^a t^j[u^{j-k}]p_j(u)$. On $\ker\pi_0$ we have
$p_0=0$. Remove the factor $-\bar\eta$ and evaluate at $Q$.
In the slope coordinate $v=\bar\eta(Q)+Z\eta_1(Q)$ the
functional $v\wedge(-)$ takes the values $Z,1$ on the two
frame vectors, after trivializing the determinant as above.
The resulting binary polynomial is
$\sum_{j=1}^a p_j(0)Z^{j-1}$. Thus the first $K_0$ divided
rows are precisely the binary jet test and are independent on
$\ker\pi_0$.
Split $H$ using the first $a$ Taylor coefficients and their
common kernel $H(-aQ)$, of codimension $a$ as computed above.

Put $U=H(-e_fQ)$. In this splitting $U$ has the rows of
$H(-aQ)$ and the $K_0$ Taylor rows of orders
$a-1,a-2,\ldots,e_f$. The remaining rows have orders
$0,\ldots,e_f-1$ and restrict to an isomorphism on $H_0$.
Projection onto $U$ along $H_0$ therefore adds fixed linear
combinations of these remaining rows to the retained ones.
Each added row is divisible by $t^{K_0+1}$, so it disappears
at zero even after division of the retained Taylor rows by
$t,t^2,\ldots,t^{K_0}$.

At zero the undivided $H(-aQ)$ block maps a complement of
$\ker\pi_0$ isomorphically onto $H(-aQ)$ and kills the kernel.
The divided rows are an isomorphism on that kernel. The resulting
block triangular matrix is invertible. Restoring the row factors
gives, also for $K_0=0$ and $K_0=a$,
\[
 \operatorname{ord}_{t=0}\det(W_0(L)\xrightarrow{\pi_t} H
             \longrightarrow H/H_0)=\binom{K_0+1}{2}.
\]
In the unprojected matrix the same order occurs for the minor
using all the rows of $U$. Any other maximal minor replaces
at least one of these rows by a row divisible by $t^{K_0+1}$,
so the sum of its row orders is strictly larger. Thus after
removing the common power of $t$ from the Pl\"ucker coordinates,
only the coordinate of $U$ survives. This proves
$\lim_{t\to0}\operatorname{im}\pi_t=U$, which can strictly
contain $\operatorname{im}\pi_0$.

Consequently for general $t$ the image is complementary to $H_0$. The
nowhere zero $\eta_t$ gives the required extension of $M$ by the
trivial line. The map $v\mapsto\eta_t\wedge v$ is onto
$\det V=M$ and its kernel is the subline generated by
$\eta_t$. Its jet direction remains the one used in the two
rank tests, so these are indeed the filtered spaces for this
extension.

It remains to pass from this extension to a
general one. On the affine space of extensions of $M$ by
$\calO_G$ the kernels defining the jet conditions are flat.
In an adapted frame the jet quotient is a sum of truncated
parameter modules of fixed lengths $q_{\epsilon,\ell}$, hence
locally free over the base. At the extension just constructed,
$W_1(L)=0$ and $\dim W_0(L)=\dim H-e_f$ is its Euler
characteristic. Thus $H^1$ of the latter filtered sheaf is
zero. On a neighborhood the first vanishing persists and
the spaces $W_0(L)$ form a vector bundle by cohomology and
base change. For the fixed $e_f$-plane chosen at the start,
the map from this bundle to the constant quotient $H/H_0$
is square. Its determinant is nonzero there, so
it is invertible on a nonempty open set. The initial reduction
now gives the asserted intersection dimension for the
original prescribed space.
\end{proof}

\guide{What each rank test costs}
Keep the pencil and its direction, but allow both rank tests to
have errors. Put
\[
 d_f=\dim W_1(L),\qquad b_Q=\dim W_1(L(Q)),\qquad
 r=b_Q-d_f,\qquad E=a-r.
\]
Here $r\le a$ is the rank of pole evaluation. Choose the
direction at $Q$ ordinary for its \emph{image}. For any fixed
$H_0$ and general $t$ one has
\[
 \dim(\operatorname{im}\pi_t\cap H_0)\le
                 \dim(H_0\cap H(-EQ)).
\]
Indeed, in the variables $w\in W_0(L)$ and $h\in H_0$ write
$\pi_t w+t^{r+1}h=0$. Keep this equation and adjoin its
Taylor rows of orders $a-j$, $1\le j\le a$, divided by
$t^{\min(j,r+1)}$. They are polynomial in $t$.
At zero, $w$ lies in $\ker\pi_0$ and the first $r$ divided
rows cut this kernel down to dimension $d_f$ by the binary
test. For $j>r$, the divided row contains $[u^{a-j}]h$
with coefficient one. Thus the remaining rows
prescribe precisely the first $E=a-r$ coefficients of $h$ for
each such $w$. The special nullity is consequently at most
$d_f+\dim(H_0\cap H(-EQ))$. For $t\ne0$ the adjoined equations
are consequences of the original one, and $h$ is determined by
$w$. For general $t$ we have $\ker\pi_t\simeq W_1(L)$, so the
nullity is $d_f+\dim(\operatorname{im}\pi_t\cap H_0)$. Upper
semicontinuity of nullity proves the bound.

Take $Q$ ordinary also for the fixed $H_0$ of the linked
comparison. With $d_s=\dim W_{s,b-1}$ and $h=h^0_Y$,
Remark~\ref{rem:one-system} applied to $E$ conditions gives
\[
 h^0_X(D)\le\max\{h(T-G_f)+d_s+d_f,\,
             h(T-G_s)+\dim W_{s,b}+b_Q-a\}.
\]
In particular the first branch is independent of the pole test
and the second is independent of the untwisted test. Either
bound on a dimension can be used without attaining equality.

\begin{samepage}
\raystep{zero}{Why the last $52$ sections disappear}
For $D_\circ$ we have $t_f=262\ge a+3$ and $0\le e_f=52\le80$.
Section~\ref{sec:dual-4} will verify the two ranks, and
Section~\ref{sec:root-1} puts them on a common parameter space.
For this example assume the two calculations of
Sections~\ref{sec:finiteperiod} and~\ref{sec:criteria},
\[
              \dim B_s=22,\qquad H^1(Y,T-G_s)=0 ,
\]
where $T=D_\circ-80G_f-195G_s$ as in Section~\ref{sec:comparison}.
Restriction to $G_s$ is onto with kernel of dimension $30$, so
$\dim\mathcal R=30+22=52$. Its image $H_0$ in $H=H_f$ still has
dimension $52$ by injectivity on the fast curve. A subspace of
codimension $52$ in this $261$-dimensional space could contain
all of $H_0$. Why does $B_f$ miss it?

Choose $Q$ after fixing $H_0$. At a general $Q$ the first Wronskian
gives vanishing sequence $0,\ldots,51$ on $H_0$, so $H(-52Q)$ is
complementary to $H_0$. For the section with a simple zero
in Lemma~\ref{lem:zero}, the image drops in dimension at $t=0$.
\[
 \underbrace{\operatorname{im}\pi_0}_{\dim=181}=H(-80Q)
 \ \subsetneq\
 \underbrace{\lim_{t\to0}\operatorname{im}\pi_t}_{\dim=209}=H(-52Q).
\]
Here the limit is taken in the Grassmannian of $209$-planes in $H$.
After division by $\bar\eta$, evaluation embeds the $28$-dimensional
kernel of $\pi_0$ in the binary forms of degree $79$. The second
Wronskian recovers the coefficients of orders $79$ down to $52$
in the limit (Figure~\ref{fig:jets}). Complementarity is open, so
$B_f\cap H_0=0$ for a general fast extension.\par
\end{samepage}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.32mm,y=7.1mm,font=\small,
    band/.style={line width=.55pt,draw=EPIblue,fill=EPIblue!75},
    key/.style={font=\footnotesize\itshape,inner sep=0pt}]
\node[key] at (130.5,3.65) {Order of vanishing at $Q$};
\node[key,anchor=east] at (-8,3) {Subspace of $H$};
\node[key,anchor=west] at (268,3) {Dimension};
\foreach \x/\lab in {26/{0\text{--}51},66/{52\text{--}79},170.5/{\ge80}}
  \node[font=\footnotesize,inner sep=0pt] at (\x,3) {$\lab$};
\foreach \x in {0,52,80,261}
  \draw[black!38,densely dotted,line width=.45pt] (\x,-.43)--(\x,2.63);
\foreach \y/\name/\size in {
  2/{H_0}/52,
  1/{\operatorname{im}\pi_0=H(-80Q)}/181,
  0/{\lim_{t\to0}\operatorname{im}\pi_t=H(-52Q)}/209}{
  \node[anchor=east,inner sep=0pt] at (-8,\y) {$\name$};
  \draw[black!23] (0,\y)--(261,\y);
  \node[inner sep=0pt] at (291,\y) {$\size$};}
\filldraw[fill=EPIgreen!19,draw=EPIgreen,line width=.6pt]
    (0,1.78) rectangle (52,2.22);
\foreach \y in {0,1} \draw[band] (80,\y-.22) rectangle (261,\y+.22);
\filldraw[draw=EPIochre,fill=EPIochre!10,line width=.65pt]
    (52,-.22) rectangle (80,.22);
\foreach \x in {53,57,...,77} \draw[EPIochre] (\x,-.22)--(\x+2.5,.22);
\end{tikzpicture}
\caption{Vanishing filtration at a general $Q$ for $D_\circ$.
The bars count independent initial terms, grouped by order.
The hatched block is $H(-52Q)/H(-80Q)$, recovered in orders
$79$ down to $52$. The limiting image complements $H_0$.}
\label{fig:jets}
\end{figure}

\clearpage
\section{The first rank estimate on the genus-two curve}\label{sec:first-rank}
We now verify the first hypothesis of Lemma~\ref{lem:two-ranks},
the vanishing of $W_1(L)$. Both tests use upper bounds
on the space obtained by dropping the gluing equations on
a singular fiber. For the second test we will compare this
bound with the Euler characteristic on the smooth fiber.

We contract both chains of the special fiber, keeping the characters of the lines
at the nodes. On the normalization the jets become equations on
rational functions with four pole bounds. Filtering by the pole
at the fourth branch bounds both the kernel and the cokernel
of the jet map (Proposition~\ref{prop:sorted}). We first apply the
kernel bound. Section~\ref{sec:dual} will use both bounds together.

\subsection{Twisted nodes and four pole orders}\label{sec:fast-2}
Contracting the chains creates two nodes. We use cyclic charts
there to retain the degrees along the chains as fractional
characters. This determines when a coefficient on the normalization
must vanish at a branch and when a gluing equation remains.

We spell out the contraction. In the curve calculation write $X$
for the regular family of fast curves before contraction,
$X_{\rm sp}$ for its special fiber, $P$ for the marked section
and $\pi$ for a uniformizer of the base. On the special fiber
$\calO(nP)$ is trivial on the two chains. Each chain has
$H^1(\calO)=0$ by removing one end at a time. The remaining line
can interpolate the four attaching values for $n\ge3$, since
$n-4\ge-1$. Thus the map to the four attaching fibers in
the union sequence is onto, giving $H^1(X_{\rm sp},\calO(nP))=0$.
The sequence for multiplication by $\pi$ now shows that
$\pi H^1(X,\calO(nP))=H^1(X,\calO(nP))$. This module is finite
by properness, hence zero by Nakayama. The same sequence gives
the lifting of all special sections.

The canonical section of $\calO(4P)$ and a section generating
along $P$, available by the vanishing for $3P$, give a map $h$
to the relative projective line. Take its Stein factorization.
The intermediate curve is flat, since $h_*\calO_X$ is torsion
free over the base. Its generic fiber is unchanged, as the
generic map is finite.

Here the Stein factorization commutes with reduction directly.
Let $s$ be one of the two pencil sections. On the inverse image
of its affine chart a function on the special fiber may have
poles along $s=0$. Multiplication by a sufficiently high power
$s^n$ clears them, giving a section of $\calO(4nP)$ on the whole
special fiber. Lift that section and divide by $s^n$ on the
chart. This proves surjectivity of reduction there. Its kernel
consists of multiples of $\pi$ by flatness. Each chain lies in the chart
away from $P$ and has only constant functions. Thus on the remaining
line a function descends precisely when it agrees at each pair of
ends. Interpolating the values $0,0,1,1$ separates the pairs.
At either image the completed ring consists of two series with
equal constant terms, giving an ordinary node.

To see the thickness of each contracted node, consider a chain
of $r-1$ internal components on the fast curve of Section~\ref{sec:geom}.
It joins two branches of the component coming from the line.
All $r$ nodes along it have thickness one. In the plumbing
equations $u_jv_j=\pi$ we identify $v_j$ with the reciprocal
of $u_{j+1}$ on the intervening two-pointed line. The product
of the smoothing parameters gives $\pi^r$ up to a unit,
absorbed into an end coordinate. Equivalently this is the
chain resolving $uv=\pi^r$. On the component in position
$i$ the orders of $u,v$ are $i,r-i$, up to reversing the
chain. To locate the section $u=\pi^j$, $v=\pi^{r-j}$
of Section~\ref{sec:fast-7}, lift its generic point to $X$ and
extend by properness. It cannot pass through a crossing, where two
nonunits would multiply to $\pi$. If it meets component $i$, the
two orders give $i\le j$ and $r-i\le r-j$, hence $i=j$.
The section is transverse there. These comparisons only require
local representatives of $u,v$ modulo the $(r+1)$st power of
the maximal ideal.

After a finite base change, each
node has a local coarse equation
$uv=\pi^m$ over the completed base, where $m$ is a multiple
of the original thickness, respectively $16$ and $6$.

\guide{Remembering the characters}
We use the following regular twisted chart,
\[
       xw=\pi,\qquad u=x^m,\quad v=w^m,\qquad
                  (x,w)\longmapsto(\xi x,\xi^{-1}w),\quad \xi^m=1.
\] Equivariant bundles here glue to ordinary bundles on the
complement because the cyclic action is free off the closed node.
This is the twisted model of
\cite[Remarks~2.6.2--2.6.3]{Chiodo} and
\cite[Definition~2.1(v)]{AOVtw}. Its pushforward to the
coarse curve takes invariants of the equivariant module on
each chart. Averaging in characteristic zero splits this
operation, which is exact and commutes with base change
\cite[Theorem~3.2 and Corollary~3.3]{AOV}. Thus a flat family
of bundles here gives a flat coherent sheaf on the proper
coarse family with the same cohomology.

For a direct local description write $S_j$ for the series in
$x,w$ of character $j$ and $S_0$ for the completed coarse ring.
For $0<j<m$,
\[
 S_j=S_0 x^j+S_0 w^{m-j},\qquad x^{m-j}S_j=(u,\pi^{m-j}).
\]
Indeed, after removing powers of $xw$ each monomial has only
one variable left. Its remaining exponent is $j$ modulo $m$
for $x$ and $m-j$ modulo $m$ for $w$.

The line on the generic curve extends by taking the closure
of a divisor in the regular charts. Since the special fiber is
irreducible, different such extensions differ at most by a multiple
of the principal
special fiber. A further base change replacing $m$ by $km$ pulls back
by raising both new chart coordinates to power $k$.

\guide{Weights and gluing at a branch}
The central normalization is a projective line with four cyclic points.
Write $X_1,X_2$ for one pair and $X_3,X_4$ for the other. Use a
rational frame and record weight $\alpha$ at a point of index $m$ if
$x^{-m\alpha}$ times that frame is a regular generator, where $x^m$ is
a coarse parameter. Thus $m\alpha$ is integral. A coefficient in that
frame is allowed pole $\lfloor\alpha\rfloor$ in the coarse variable. Its
value in the regular frame vanishes automatically unless $\alpha$ is
integral, in which case the term at this pole gives its value. Indeed,
if the coarse coefficient has order $k$, the order in the
regular frame is $m(k+\alpha)$, which is nonnegative and
can equal zero only at $k=-\alpha$. Weights
have opposite fractional characters at paired ends, meaning their sum is
integral. Their fractional parts remain unchanged on further base change.
The degree is the sum of the weights plus any ordinary divisor degree, by
taking a power with trivial characters. Two lines on the normalization
with the same degree and characters are isomorphic by descent of their
quotient to the projective line.

For either scalar line $L$ or $L(Q)$ use a divisor of its degree
$E=e$ or $E=e+1$ off the ends and $P$, with weights $\nu_i$
summing to zero in each pair. For the determinant $M$ choose rational
weights $\mu_i$ summing to zero in the first pair and to nine in the
second pair. This is possible by shifting by integers. Retain the actual
gluing identifications of the scalar line and $M$. These choices impose
no independence condition on the periods or positions.

\guide{A bundle with the prescribed determinant}
We construct a rank-two bundle $U_0$ of determinant $M$ on the central
curve. We first describe the construction with rational slopes
$0<\lambda,\sigma<1$ close to $\lambda_0,\sigma_0$ and then make an
arbitrarily small rational perturbation of both, enlarging the chart
indices by base change. In a rational basis $e_0,e_1$ of the
normalization use the following weights for the generators.
\begin{equation}\label{eq:characters}
 \begin{array}{c|cc}
       & e_0&e_1\\ \hline
  i=1,2 &(\mu_i-\lambda)/2&(\mu_i+\lambda)/2\\
  i=3 &(\mu_3-1+\sigma)/2&(\mu_3+1-\sigma)/2\\
  i=4 &(\mu_4+\sigma)/2&(\mu_4-\sigma)/2
 \end{array}
\end{equation}
Each row has the prescribed determinant weight. At a node
the generators must be paired so that their characters agree under
the opposite actions on the two branches. Exchanging the two
generators works because the paired weights sum to zero on the
first pair of ends and to four and five on the second. Of the
two nonzero gluing scalars we may choose one freely and use the
other to obtain precisely the prescribed determinant gluing.

On $3P$ the direction is the constant linear form $e_1-e_0$.
In the fiber
coordinate $y=e_1/e_0$ the local distinguished equation is $y-1$. The
direction will later be realized by a genuine nowhere zero section on a
smooth fiber.

For $0\le j\le n$ consider the coefficient of $y^j$ in homogeneous
degree $n$. Its four real pole bounds on the normalization, before
taking floors, are
\begin{equation}\label{eq:poles}
 \begin{aligned}
     p_i(j)&=\nu_i+n\mu_i/2+\lambda(j-n/2) &&(i=1,2),\\
     p_3(j)&=\nu_3+n\mu_3/2+(1-\sigma)(j-n/2),\\
     p_4(j)&=\nu_4+n\mu_4/2-\sigma(j-n/2).
 \end{aligned}
\end{equation}
For example the exponent at $X_3$ is the scalar weight $\nu_3$
plus $n-j$ copies of the first weight and $j$ copies of the
second weight in row three of \eqref{eq:characters}. Thus a
negative floor imposes a zero of the corresponding positive
order. It must be retained when computing degrees.
Set $P_i(j)=\lfloor p_i(j)\rfloor$ and
$P_{\le3}(j)=P_1(j)+P_2(j)+P_3(j)$. The first three bounds
are nondecreasing and the fourth is nonincreasing, with consecutive
differences at most one in absolute value. The total real slope on
the first three is
$\tau=2\lambda+1-\sigma$ and on all four is $R=\tau-\sigma$.

\guide{Matching at a node}
In paired regular frames the two branch coefficients are
$x^rF(x^m),w^sG(w^m)$ with $0\le r,s<m$ and $m\mid r+s$.
The normalization of $k[[x,w]]/(xw)$ embeds this ring into
$k[[x]]\oplus k[[w]]$ as the pairs with equal constant terms.
Use frames matched by the gluing isomorphism at the node.
If one residue is zero then so is the other, since $m\mid r+s$.
Otherwise the constants on both sides vanish automatically.
Only $r=s=0$ therefore requires an equation, $F(0)=G(0)$.
For a vector to generate a subline it suffices that one such
common value be nonzero, since that coordinate is then a unit.

For both uniform tests we avoid integral $p_i(j)$. Each excluded
equality is a genuine restriction since $n$ is odd. All coefficients
then vanish at the node in the regular frames, so the columns can
be counted separately for arbitrary gluing scalars.

\subsection{Ordering the markings}\label{sec:fast-3}
We now choose the order of the marks so that the first two
fractional parts differ by one half in every column. The short
loop will supply a separate choice of phase.

The first pair of ends corresponds to the long loop, the second to the
short loop. The extra point $Q$ for the second test specializes to a
smooth point on the main component, away from the other marks. It has no
effect on the fractional characters.

Read the positions on the long loop in Figure~\ref{fig:loops}.
The determinant has degree one at each of the seven old exceptional
components and zero at the bridges. Its character is therefore
\[
             \frac{2+4+\cdots+14}{16}=\frac72
                           \equiv\frac12\pmod{1}.
\]
For the scalar
line write $\mu'_j$ for the old multiplicity in slot $j$, that is,
on the component at distance $2j$ along the oriented loop.
On a loop of length $r$ a horizontal section in position $i$
contributes $i/r$ modulo one, by the graph calculation in
Section~\ref{sec:fast-7}. Reversing the orientation changes all the signs at
once. Thus the long scalar character is
$\sum_{j=1}^7 j\mu'_j/8$ up to this common sign.

\guide{Why the component degrees suffice}
For each internal component subtract its degree times the
corresponding horizontal section. The residual line $A$ is
trivial on the union $Z$ of both chains. Indeed, its degree
on every component is zero, and the frames can be matched
successively at the attaching points of each tree.

Write $d$ for the degree of $A$ on the remaining line and
put $n=\max(0,3-d)$. A frame on $Z$ extends to a section of
$A(nP)$ on the special fiber by interpolation at the four
ends. The same union sequence as in Section~\ref{sec:fast-2}
gives $H^1(X_{\rm sp},A(nP)|_{X_{\rm sp}})=0$, so this section lifts to $X$.
Off $P$ its nonvanishing locus trivializes $A$ around all of $Z$.

Let $f$ be the contraction. By properness this open set contains
the inverse image of a neighborhood of both nodes. All other
fibers are singletons, so the same neighborhood argument applies
there using any local frame. On these neighborhoods
$f_*\calO_X=\calO$ shows that $f_*A$ is invertible and that
evaluation $f^*f_*A\to A$ is an isomorphism. The pullback of
$f_*A$ to the twisted model contributes zero character.

\guide{Choosing the two short slots}
The weighted sum of component degrees on a loop is unchanged
modulo its length $r$ by a vertical twist. For the twist by
an internal component $i$ the change is
$(i-1)-2i+(i+1)=0$, reading the main component as $0$ or $r$.
For a twist by the main component the two neighboring terms
give $1+(r-1)=r$ on each loop. At the old
exceptional curves the degrees of the scalar line are $\mu'_j$,
and those of $M$ are one since
$R_{G_f}$ contains each of these disjoint exceptions once.
If the $j$th slot is assigned to mark $i$, then
$\mu'_j=m_i-2KD$ by \eqref{eq:old}, the same shift in every slot.
Number the two short slots $8,9$, at distances $2,4$ in the short
loop. Its scalar character is $(\mu'_8+2\mu'_9)/3$ modulo one and the
determinant character is zero modulo one. One can always
make the scalar character zero by choosing two equal residues
modulo three. For a prescribed pair we keep the actual character.
Section~\ref{sec:dual} will treat it without any lower bound on
$n\sigma_0$ other than positivity.
\guide{Half spacing on the long loop}
Among the remaining seven labels choose two
disjoint pairs congruent modulo four, using the pigeonhole
principle first with seven entries and then with five.
Place them at slots $1,7$ and $3,5$. Of the last three choose
two congruent modulo two for slots $2,6$ and put the last
one in slot $4$. Then $\sum_{j=1}^7 j \mu'_j$ is divisible by
four, giving $2\nu_1\equiv0\bmod1$. The choices only permute
the nine labels of the original configuration.

In particular, $\nu_1+\nu_2=\mu_1+\mu_2=0$ and $n$ odd give
\begin{equation}\label{eq:complementary}
 \begin{gathered}
       p_1(j)-p_2(j)=2\nu_1+n\mu_1\equiv1/2\pmod1,\\
 \phi(j)=\{p_1(j)\}+\{p_2(j)\}=1/2+\{2p_1(j)\},\qquad
                    \phi(j)+\phi(n-j)=2.                         \end{gathered}
\end{equation}
Indeed two fractional parts separated by $1/2$ have sum
$1/2$ plus twice the smaller one. Moreover $p_1(j)+p_2(n-j)=0$,
so their fractional parts at exchanged ends sum to one when
the bounds are nonintegral. Applying this at both ends gives
the last identity. For the other pair
$p_3(j)+p_4(n-j)=4n+j$ is integral as well.

We may therefore take
\[
  (\mu_i)=(1/2,-1/2,9-\mu_4,\mu_4),\qquad
  (\nu_i)=(b'/2,-b'/2,-\nu_4,\nu_4),
\]
where $\mu_4=0$ or $1$ at our choice, $b'\in\{0,1\}$,
and $\nu_4$ represents the fourth character. Opposite lifts
of the short characters preserve $p_3(j)+p_4(n-j)\in\ZZ$
and the identity $p_3(h)+p_4(n)=4n+(1-\sigma)h$.
For odd $n$ switching $b'$ just interchanges the first two
fractional parts, leaving the sum of the two floors unchanged.
For homogeneous weights the common old multiplicity is
$\mu=6d-19m$, so $7\mu/2\equiv m/2\bmod1$ and
$b'\equiv m\bmod 2$.

\subsection{A choice of slopes}\label{sec:fast-4}
We first prove a lower estimate on a wider range. Moving
along a rational graph lets us put the last fourth pole just
below a half-integer. Most levels do not need this choice.
Keeping track of those levels will allow us to use the same
poles for both ranks in Section~\ref{sec:dual}.

For the lower test we can use the wider hypotheses
\begin{equation}\label{eq:slopebox}
  \tau_0\ge2.37,\quad T_z\le2.5,\quad 0<\sigma_0\le1/15,\quad
             \Delta^0\le 0.84.
\end{equation}
Use $\tau_0<\tau<T_z$, $R=\tau^2/T_z$ and $\sigma=\tau-R$.
For $\nu_4\ne0$ assume $n\sigma_0>1$. Both cases have the same
choice of phase. Set
\[
 j_*=\lceil n\sigma_0-2\nu_4\rceil-1,\qquad u_*=2\nu_4+j_* .
\]
Then $0\le u_*<n\sigma_0\le u_*+1$. Choose $\tau$ rational with
\[
 u_*< n\sigma<\min(n\sigma_0,u_*+0.02).
\]
This is possible since $\sigma$ decreases continuously to zero and
$-d\sigma/d\tau=2\tau/T_z-1\ge1-2\sigma_0/\tau_0>0.94$.
In particular $n(\tau-\tau_0)<1/0.94$. Both $\sigma,\lambda$
are in the required range. As $n$ is odd we can choose
$\mu_4\in\{0,1\}$ so that $n\mu_4-j_*$ is odd. Indeed
$2p_4(n)=n\mu_4-j_*-(n\sigma-u_*)$, and the last parenthesis
lies strictly between zero and $0.02$. Hence
\begin{equation}\label{eq:betawindow}
 0.49<\beta=\{p_4(n)\}
      =\{\nu_4+n(\mu_4-\sigma)/2\}<0.5.
\end{equation}

Write $\Delta_L$ for the perturbed quantity for the line $L$.
The upper test in Section~\ref{sec:dual} will use $\Delta_Q$ for $L(Q)$,
which contributes one more to the scalar degree. Put
\[
 R=\tau-\sigma,\quad \Delta_L=e+(9-R)n/2,\quad
 S=\tau n-b+T_z+(T_z/\tau)\Delta_L-1/2,\quad
 \omega=\tau+\sigma-2.
\]
We need only
\begin{equation}\label{eq:lowermargin}
 S<0.434,\qquad S+\sigma<1/2,\qquad S<\omega\le1/2.
\end{equation}
Indeed $\tau+\sigma=2\tau-\tau^2/T_z$ is increasing up to
$T_z\le2.5$. For an upper bound on $S$ replace $\Delta^0$ by $0.84$
in $\Delta_L=\Delta^0-(\tau^2-\tau_0^2)n/(2T_z)$. After this
replacement, the change in $S$ from $\tau_0$ to $\tau$ is
\[
 \frac{\tau-\tau_0}{\tau}
       \left(\frac{n(\tau-\tau_0)}{2}-\frac{0.84T_z}{\tau_0}\right)<0 .
\]
Thus $S+1/2\le (0.84+\sigma_0)/(1-\sigma_0/\tau_0)<0.933$,
by the corner $\tau_0=2.37$, $\sigma_0=1/15$. This gives the first
two inequalities. For the last one, at that same corner
\[
 (\tau_0-\sigma_0)(\tau_0+\sigma_0-1.5)
                     -\tau_0(0.84+\sigma_0)>0.008 .
\]
The left side increases with $\tau_0$ and decreases with $\sigma_0$
throughout \eqref{eq:slopebox}. Hence $S<\tau_0+\sigma_0-2\le\omega$.

We can in addition avoid the finite list of integral pole bounds.
Indeed $j-n/2$ is always nonzero, and the slopes are nonconstant
functions of $\tau$ on the open interval of choices.
This leaves all floors locally constant. The pairing argument
below also works in the presence of integral pole bounds.
The margins \eqref{eq:lowermargin} also hold for any sufficiently
small increase of $\tau$ along the same graph, irrespective
of the phase.

\subsection{A rank bound from the fourth pole}\label{sec:fast-5}
The same elimination will give both rank estimates. At a fixed
pole order the possible leading coefficients occupy an initial
segment of the columns. We count the moments that vanish
by degree at that level, starting with the value at $y=1$.

Over a field of characteristic zero let $\mathcal A$ be a
line bundle of degree $e$ on $\PP^1$ and let
$B_0\le\cdots\le B_n$ be divisors supported away from two distinct
rational points $P,X_4$. Put $L_i=\deg B_i$. Take integers
$R_0\ge\cdots\ge R_n$ and $q_0\ge\cdots\ge q_n\ge0$.
For $F(y)=\sum_{i=0}^n f_i y^i$ let
\[
 \Phi\colon\bigoplus_{i=0}^n H^0(\mathcal A(B_i+R_i X_4))
   \longrightarrow\bigoplus_{k=0}^n H^0(\mathcal A|_{q_kP})
\]
send $F$ to the coefficients of $(y-1)^k$ restricted to $q_kP$.
We use a common rational frame regular and nonvanishing at $P$
and $X_4$. A summand of length zero is zero. In our application
$B_i=\sum_{j=1}^3 P_j(i)X_j$, $R_i=P_4(i)$ and $q_k=q_{1,k}$.

\begin{proposition}[Rank bounds for polynomial jets]\label{prop:sorted}
Use a down arrow for decreasing rearrangement, with repetitions. Set
\[
  T_k=q_k-e-L_{n-k}-1,\qquad
  d_i=R_i^\downarrow-T_i^\downarrow,\qquad
  \eta_0=\sum_{i=0}^n[-e-L_i-R_i-1]_+ .
\]
The two bounds have the same nonnegative difference from the
actual dimensions, with the correction $\eta_0$ on the cokernel side.
Precisely,
\[
 0\le \sum_i[d_i]_+-\dim\ker\Phi
   =\sum_i[-d_i]_+-\eta_0-\dim\operatorname{coker}\Phi .
\]
Thus either bound is attained exactly when the other is.
In particular $d_i\le0$ for every $i$ gives injectivity.
If $d_i\ge0$ for every $i$, the map is surjective and
all column degrees are at least $-1$.
\end{proposition}
\begin{proof}
Filter the kernel by the common pole bound $p\in\ZZ$ at $X_4$,
writing $V_p$ for the subspace where every $f_i$ has order
at least $-p$. For $F\in V_p$ use the moments
\[
 \mathcal M_k=\sum_{i=0}^n\binom{n-i}{k}f_i
     =[(Z-1)^k]\,Z^n F(Z^{-1})\qquad(0\le k\le n).
\]
The change of coefficients is triangular since
$Z^n(Z^{-1}-1)^j=(-1)^j Z^{n-j}(Z-1)^j$. In the coefficient
of $(Z-1)^k$ only the old coefficients with $j\le k$ occur,
and each vanishes at least to order $q_j\ge q_k$. Thus
$\mathcal M_k$ still has the required zero at $P$.
The advantage of reversing the polynomial is that
$\binom{n-i}{k}=0$ for $i>n-k$. All remaining poles away
from $X_4$ are bounded by the single divisor $B_{n-k}$, so
\[
 \mathcal M_k\in H^0(\mathcal A(B_{n-k}+pX_4-q_kP)).
\]
This line has degree $p-T_k-1$. Hence the moment is identically
zero if $T_k\ge p$.

Put $c_p=\#\{i:R_i\ge p\}$ and $b_p=\#\{k:T_k\ge p\}$.
Taking the coefficients of order $-p$ in a common frame has
kernel $V_{p-1}$ on $V_p$. Only the first $c_p$ entries can
survive, because $R_i$ is nonincreasing. Taking the same
coefficient in each of the $b_p$ identically zero moments
gives $b_p$ equations on these entries. To see their rank,
choose any $m\le\min(b_p,c_p)$ of the rows. On the first $m$
columns use
\[
 \binom{n-i}{k}=\binom nk
 \frac{(n-k)(n-k-1)\cdots(n-k-i+1)}{n(n-1)\cdots(n-i+1)} .
\]
After scaling, the columns evaluate polynomials of successive
degrees $0,\ldots,m-1$ at distinct $k$. The Vandermonde
determinant is nonzero. Thus
$\dim(V_p/V_{p-1})\le[c_p-b_p]_+$.

The filtration starts at zero by negative degree and exhausts
the kernel at $p=R_0$. To sum the bounds, sort the thresholds
$T_k$ independently of the columns. In the two decreasing lists
the entries at least $p$ occupy initial segments of lengths
$b_p,c_p$. The excess of the second segment over the first
consists exactly of the indices with
$T_i^\downarrow<p\le R_i^\downarrow$. Each such index $i$
is counted at $[d_i]_+$ levels. This gives the kernel bound.
Finally the source dimension minus the target dimension is
\[
 \sum_i[e+L_i+R_i+1]_+-\sum_k q_k=\sum_i d_i+\eta_0 .
\]
As $d_i=[d_i]_+-[-d_i]_+$, rank--nullity gives the asserted
identity. The common difference is the sum over $p$ of the
codimensions of $V_p/V_{p-1}$ in the spaces of leading
coefficients satisfying the $b_p$ moment equations.
\end{proof}

In fact the coefficients of order $-p$ of $f_i$ at $X_4$
for $T_i^\downarrow<p\le R_i$ determine a kernel element.
Indeed at the largest pole of a nonzero element whose listed
coefficients vanish, only the first $\min(b_p,c_p)$ entries
could survive. The same minor rules this out.

In particular $c_p\le b_p$ at every level is equivalent to
$R_i^\downarrow\le T_i^\downarrow$ for every $i$. This is Hall's
condition for the nested choices $R_i\le T_k$. Pairing the
sorted entries suffices. The rank assertion itself uses the
minors above. Only the thresholds are reordered.

If the $R_i$ are arbitrary, the proposition still holds with
$d_i=R_i-T_i^\downarrow$ in the original column order.
Indeed the first $b_p$ columns form an invertible minor on the
$b_p$ vanishing moments. Thus only the leading entries with
$i\ge b_p$ and $R_i\ge p$ need be recorded. Their total number
over all $p$ is $\sum_i[R_i-T_i^\downarrow]_+$. The index
calculation is unchanged. We return to decreasing $R_i$.

\guide{The kernel bundle}
The same minors give a geometric interpretation of the difference.
On a smooth projective curve in characteristic zero let
$\mathcal E$ be the kernel
of the sheaf map defining $\Phi$. The map is onto as a map of
sheaves, by the triangular change of basis at $P$. Order the
moments by $T_{k_i}=T_i^\downarrow$ and let $\mathcal E_i$ be
the subsheaf where the first $i$ moments vanish identically.
Then $\mathcal E_0=\mathcal E$, $\mathcal E_{n+1}=0$ and
\[
 \mathcal E_i/\mathcal E_{i+1}\simeq
 \mathcal L_i:=\mathcal A(B_{n-k_i}+R_i X_4-q_{k_i}P).
\]
Indeed away from $X_4$ the moments give independent coordinates
with these divisors. The triangular transformation and its inverse
respect the nested $B_j$, and the jet conditions are precisely
divisibility of the moments at $P$. At $X_4$, eliminate the first
$i$ columns in the first $i$ rows. The next row then has a nonzero
pivot in column $i$ by the same minor calculation. Its image has
pole bound exactly $R_i$, since the later columns have bounds at
most $R_i$ and any entry in column $i$ can be lifted using the
earlier columns.

On $\PP^1$ the quotients have degrees $d_i-1$.
The cohomology sequence of the jet map gives
$h^0(\mathcal E)=\dim\ker\Phi$ and
$h^1(\mathcal E)=\dim\operatorname{coker}\Phi+\eta_0$,
since the target has finite support. The common
difference is therefore also the sum of the ranks of
the connecting maps $H^0(\mathcal L_i)\to H^1(\mathcal E_{i+1})$.
The bounds are sharp for every common twist exactly when the
filtration splits. Indeed, after twisting by $\mathcal L_i^{-1}$
the image of $1$ under the connecting map is the extension class.
If the $d_i$ differ by at most one, splitting follows by descending
induction from $H^1(\PP^1,\calO(t))=0$ for $t\ge-1$.
On a curve of genus $g$ over $\CC$ the numerical identity and
inequality hold for general $\mathcal A\in\operatorname{Pic}^e$
with $e$ replaced by $e-g$ in the formulas. Indeed a general
line of degree $d<g$ has no sections, since the degree-$d$
effective locus has dimension at most $d$ for $d\ge0$.
For $d\ge g$ use Serre duality on the residual line of degree
$2g-2-d<g$. Each source line and each $\mathcal L_i$ is a
fixed translate of $\mathcal A$, so the finitely many required
open conditions hold simultaneously. The filtration then gives
$h^0(\mathcal E)\le\sum_i h^0(\mathcal L_i)=\sum_i[d_i]_+$,
and the same index calculation gives the cokernel bound.

\guide{The uniform lower estimate}
We prove these inequalities without sorting. A deficit at
one level would constrain the fractional parts so tightly that
each of a sequence of disjoint pairs supplies a further moment.

\begin{lemma}[Lower test]\label{lem:lower}
For the choices in Sections~\ref{sec:fast-3} and~\ref{sec:fast-4} under
\eqref{eq:slopebox}, no nonzero section on the normalization
satisfies the required vanishing conditions in degree $n=a-1$.
More generally, for any phase with \eqref{eq:lowermargin} on
this graph, $c_p\le b_p$ at every integer level satisfying
$p-p_4(n)\ge1/2$.
\end{lemma}
\begin{proof}
Suppose $b_p<c_p$. Call $i$ a miss if $T_i<p$ and
let $\ell,u$ be the first and last misses. Set
\[
 y=p-p_4(n),\quad h=n+1-c_p,\quad J=u+1-\ell-h .
\]
There are $n+1-(u+1-\ell)$ indices outside $[\ell,u]$,
all contributing to $b_p$. Subtracting this number from
$b_p<c_p=n+1-h$ leaves fewer than $J$ contributing indices
inside, so $J>0$. Since $c_p>0$, column $c_p-1=n-h$
is present at level $p$. Thus $p\le P_4(n-h)\le p_4(n)+\sigma h$,
or $y\le\sigma h$.

\guide{Combining two misses}
Put $A_i=\{p_3(n-i)\}$ and let $s_i$ be twice the smaller
fractional part at the first two poles of column $n-i$.
The half spacing gives
\[
 \begin{aligned}
 e+P_{\le3}(n-i)+p &= D-\tau i-s_i-A_i,\qquad
   D=\Delta_L+Rn+y-1/2,\\
 s_{i+1}&=\{s_i-\omega\},\qquad A_{i+1}=\{A_i+\sigma\}.
 \end{aligned}
\]
The recurrence for $s_i$ uses $2\lambda=1+\omega$, and the
one for $A_i$ uses the step $-(1-\sigma)$ modulo one.
At a miss, integrality of $T_i$ gives
$e+P_{\le3}(n-i)+p\ge q_i$. Applying this at $i$ and at
the last miss $u$ gives
\[
 s_i+A_i\le D-b+T_z+(T_z-\tau)i,\qquad
 s_u+A_u\le D-\tau u .
\]
Multiply by $R$ and $\sigma$, respectively, and add.
Since $R+\sigma=\tau$ and $R(T_z-\tau)=\sigma\tau$,
the index terms combine to $-\sigma\tau(u-i)$.
Writing $\theta_i=\sigma(u-i)-y$ we obtain
\[
 R(s_i+A_i+\theta_i-S)
       \le -\sigma(1/2+\theta_i+s_u+A_u).
\]
Indeed the terms independent of the two indices reduce to
$\tau(D-y)-Rb+RT_z=RS-\sigma/2$. Thus at every miss
\begin{equation}\label{eq:lowlevel}
 \theta_i\ge-1/2\quad\Longrightarrow\quad
                     s_i+A_i+\theta_i\le S .
\end{equation}

\guide{Pairing consecutive indices}
Write $\theta=\theta_\ell$. Since $\theta\ge\sigma(J-1)\ge0$,
we have $\theta\le S$ and $y\ge-S$. For the phase
\eqref{eq:betawindow} this forces $y\ge1-\beta>1/2$,
as $-\beta<-S$. For a general phase we assume $y\ge1/2$.
Now
\[
 \sigma J\le\theta+\sigma\le S+\sigma<1/2\le y\le\sigma h .
\]
Hence $J<h$, so the first $2J$ indices fit inside $[\ell,u]$.

For $0\le k<2J$ we have $\sigma k\le2\theta+\sigma$,
so $\theta_{\ell+k}\ge-\theta-\sigma>-1/2$ and
\[
 A_\ell+\sigma k\le S+\theta+\sigma<1 .
\]
Consequently $A_{\ell+k}+\theta_{\ell+k}=A_\ell+\theta\ge0$.
By \eqref{eq:lowlevel} every miss in this block has $s_i\le S$.
If $s_i\le S$, then $s_i<\omega$ and
$s_{i+1}=1+s_i-\omega\ge1-\omega\ge1/2>S$.
Thus two consecutive indices in the block cannot both be
misses. The $J$ disjoint consecutive pairs contribute at
least $J$ indices,
a contradiction. Proposition~\ref{prop:sorted} proves the lemma.
\end{proof}

\subsection{Lifting both tests}\label{sec:fast-7}
To transfer the rank bounds to $G$, we lift the determinant,
the bundle and the direction on $3P$. We realize the bundle as
an extension of lines and lift its transition on a single affine
intersection.

Construct a line $A$ with arbitrary node characters. For
$0<h<m$, evaluation at $u=\pi^h$, $v=\pi^{m-h}$ in the completed
chart gives a section over the complete base. For $g=x^{m-h}-w^h$
the two generators in Section~\ref{sec:fast-2} give
\[
             gS_h=(u-\pi^h,\,\pi^{m-h}-v).
\]
Indeed the two products are $gx^h=u-\pi^h$ and
$gw^{m-h}=\pi^{m-h}-v$. On the generic fiber the quotient
chart is free and this is the ideal of the indicated section.
Neither $x$ nor $w$ divides $g$, so no vertical component is
added. Its ideal line has generator of character $-h$ here
and is trivial at the other node. For the divisor line the
generator is $g^{-1}$, restricting up to sign to $x^{-(m-h)}$
and $w^{-h}$ on the normalized branches. Its weights modulo
one are therefore $-h/m$ and $h/m$, explaining the orientation
choice in Section~\ref{sec:fast-3}. Omit the graph for
character zero.

\par\penalty-600\relax
\guide{One polynomial for the subline}
Reserve the free gluing scalar at each node until the subline
has been chosen. Take $A$ to cancel the character of $e_0$ at
$X_1,X_3$, hence that of $e_1$ at $X_2,X_4$. The other character is
nonzero by \eqref{eq:characters}. Twist $A$ by a multiple of $P$
so that the coarse summands of $U_0\otimes A$ on the normalization
are $\calO(d_0),\calO(d_1)$ with $d_0\ge0$, $d_1\ge4$.

Take $P=0$, $X_4=\infty$ and $b_2=t(X_2)\ne0$. In the standard affine
frames the prescribed direction on $3P$ has the form $(1,r)$
modulo $t^3$, with $\deg r<3$, since its first entry is a unit.
Use the section
\[
 (1,g),\qquad g(t)=r(t)+ct^3+t^{d_1},\qquad
 c=\frac{1-r(b_2)-b_2^{d_1}}{b_2^3}.
\]
It is nonzero at every ordinary finite point. At the four cyclic
points only the invariant entry contributes. This entry is $1$
at $X_1,X_3$, is $g(b_2)=1$ at $X_2$ and is the leading coefficient
$1$ at $X_4$. At each node use one gluing scalar to match the two
nonzero values and the other to realize the given determinant.
The section descends and generates everywhere. It gives
$A^{-1}\hookrightarrow U_0$ with quotient $MA$ and the required
direction on $3P$.

\guide{Lifting on one overlap}
Write $\mathcal R$ for the base DVR, $\pi$ for its uniformizer
and $F$ for its fraction field. The complement $V$ of $P$ in the
coarse family is affine. Indeed it is the inverse image of the
first affine chart under the finite map of Section~\ref{sec:fast-2},
also after base change. Take a smooth affine neighborhood $U$ of
$P$. By separatedness $W=U\cap V$ is affine.

The special extension splits over both opens. On each, the
obstruction lies in $H^1(M^{-1}A^{-2})$, which vanishes by exact
pushforward to the affine coarse open. The splittings differ on
$W_0$ by a section of $M^{-1}A^{-2}$. Lift it to a section $c$
on $W$ by affineness. Glue the two copies of $A^{-1}\oplus MA$
by $(s,t)\mapsto(s+ct,t)$. The inverse uses $-c$, so this lifts
the given extension with both end lines and determinant fixed.

\guide{One lift for both tests}
Use the lifted subline at $3P$. Let $\mathcal V$ be the coarse pushforward of
$\Sym^{a-\epsilon}\mathcal U\otimes\mathcal L$.
Only injectivity of $\pi$ on $\mathcal V$ is needed at the nodes.
By properness and localization, $\Lambda=H^0(\mathcal V)$ is
a finite free $\mathcal R$-module with generic fiber
$H^0(\mathcal V_F)$. Let $W$ be the subspace satisfying the
jets and set $N=\Lambda\cap W$. Any vector of $W$ lies in
$N$ after clearing denominators, so $N$ has rank $\dim_F W$.
Also $\pi c\in N$ for $c\in\Lambda$ forces $c\in W$ since
$W$ is a vector space over $F$. This saturation gives the
first injection in
\[
 N/\pi N\ \lhook\joinrel\longrightarrow\
 \Lambda/\pi\Lambda\ \lhook\joinrel\longrightarrow\
 H^0(\mathcal V_0).
\]
The second injection follows by multiplication by $\pi$.
In the lifted frame at $P$, divisibility by $x^{q_{\epsilon,\ell}}$
over $F[[x]]$ implies the same divisibility over $\mathcal R[[x]]$.
The image therefore satisfies the special jets. Restriction to
the two branches is injective by Section~\ref{sec:fast-2}, so
the normalized kernel bounds $\dim W$ from above.

Take $\epsilon=1$ and lift a smooth point $Q_0$ away from the
marks to a section $Q$ by smoothness over the complete base.
Tensor $\mathcal V$ by $\calO(Q)$. Multiplication by $\pi$
remains injective, so the lattice argument applies anew.
On the normalization take $P=0$, $X_4=\infty$ and write
$Q_0=q$ in the affine coordinate $t$. Multiplying the columns
by $t-q$ clears the extra pole. This is a common unit at $P$
and at the three finite ends, and costs one power at infinity.
The comparison on the smooth open extends to the branch
expansions by clearing local equations of $Q_0$, which are
units at the nodes. Thus the jets are unchanged and each pole
allowance at $X_4$ increases by one, including negative bounds.
With the same slopes and direction, the
vanishing just proved and the upper bound $a-e_f$ in
Section~\ref{sec:dual} give both ranks on one geometric generic
bundle. Indeed the upper bound equals the Euler characteristic,
so equality follows on the smooth curve.

\section{The second rank estimate after adding a point}\label{sec:dual}
We turn to the second hypothesis of Lemma~\ref{lem:two-ranks}.
Adding $Q$ increases each column degree by one. In
Proposition~\ref{prop:sorted} this translates the sorted list of
thresholds by one. We count the thresholds below an integer
level by a rotation on the circle. This works for either
lift of the short determinant character. A single lower
level then decides which lift gives both ranks.

\subsection{Surjectivity from the same comparison}\label{sec:dual-1}
We identify the inequality for surjectivity and compute the
resulting dimension. We need only an upper bound on the
normalization, since the smooth curve supplies the opposite
inequality by Riemann--Roch.

\begin{lemma}[One choice of poles for both ranks]\label{lem:dual}
For $a\ge2$ even and $b\ge2$ in \eqref{eq:fastwindow} one can choose
$\mu_4\in\{0,1\}$ and $\eta_*>0$ so that throughout
\[
       0<\lambda-\lambda_0<\eta_*,\qquad
       0<\sigma_0-\sigma<\eta_*
\]
the poles are nonintegral with fixed floors and
$R_i\le T_i^\downarrow\le R_i+1$ for every $i$.
In particular \eqref{eq:fasttarget} holds. The upper
inequality alone holds for either lift and allows
$\Delta^0\le0.90$ in place of the upper endpoint in
\eqref{eq:fastwindow}.
\end{lemma}

Specialize $Q$ away from the four ends and $P$ and put $E=e+1$.
Take rational $\tau$ sufficiently close to $\tau_0$ from above on
the graph of Section~\ref{sec:fast-4}. Write
\[
 \sigma=\tau-\tau^2/T_z,\qquad 2\lambda=\tau+\sigma-1,\qquad
 \epsilon=a\tau-b,\qquad \Delta_Q=\Delta_L+1 .
\]
Here $\lambda$ increases and $\sigma$ decreases. Each bound in
\eqref{eq:poles} varies in just one of these two slopes, with
nonzero coefficient. Thus a small open rectangle as stated
works for all floors and both lifts. We need only check the
inequalities at this point of the graph.

Compute $R_i,T_k$ for these slopes and the original degree $e$.
For $L(Q)$ we may either move the extra pole to $X_4$ as in
Section~\ref{sec:fast-7}, increasing each $R_i$ by one, or keep
the pole bounds and use degree $E=e+1$. The latter replaces each
$T_k$ by $T_k-1$. We use just this second convention.
By Proposition~\ref{prop:sorted}, $T_i^\downarrow-1\le R_i$
for every $i$ implies surjectivity and gives column degrees
at least $-1$.

To compute the source dimension, pair columns $h,n-h$.
The four sums of real pole bounds at exchanged ends are integers,
with total $9n$. Each pair of fractional parts sums to one
since the poles are nonintegral. Taking floors therefore
leaves $9n-4$ for the pair of columns. Adding the two scalar
degrees and the two Riemann--Roch constants gives $2E+9n-2$
sections. There are $a/2$ pairs since $n=a-1$ is odd.
Subtracting $\sum_k q_k$ from $a(E+9n/2-1)$ gives $a-e_f$.

When the same nonintegral bounds are used for both ranks, the
joint sufficient condition is simply
\[
             R_i\le T_i^\downarrow\le R_i+1
                         \qquad(0\le i\le n).
\]
The number of unit gaps is
\[
 \sum_i(T_i^\downarrow-R_i)
       =\sum_k q_k-a(2e+9a-11)/2=e_f .
\]
Thus the upper kernel has dimension equal to the number of
zero gaps, even if a lower column has nonzero first cohomology.
In fact the kernel bundle of Section~\ref{sec:fast-5} for the
lower test on the normalization is
\[
 \mathcal E\simeq\calO_{\PP^1}(-1)^{\oplus(a-e_f)}
                 \oplus\calO_{\PP^1}(-2)^{\oplus e_f}.
\]
This determines the cohomology of every common twist there.
The passage to the smooth genus-two curve uses only the two
ranks, as in Section~\ref{sec:fast-7}.

\guide{Counting at one level}
For an integer $k$ put $r=P_4(n)+k$. Write $M_k$ for the number
of $R_i\le r$ and $N_k^-,N_k$ for the numbers of $T_i\le r$
and $T_i\le r+1$, respectively. We have
\begin{equation}\label{eq:dualdata}
 \begin{gathered}
 \beta=\{p_4(n)\},\qquad \eta=\{\beta+\sigma n\},\qquad
 k_{\max}=P_4(0)-P_4(n)=\lfloor\beta+\sigma n\rfloor,\\
 j=k+1,\qquad A=j-\beta,\qquad
 v=1/\sigma,\qquad W=Av,\qquad M_k=\min(a,[\lceil W\rceil]_+),\\
 g(h)=E+1+P_{\le3}(h)+P_4(n)-q_{1,n-h},\qquad
 N_k=\#\{0\le h\le n:g(h)+k\ge0\}.
 \end{gathered}
\end{equation}
Indeed $R_{n-h}=\lfloor p_4(n)+\sigma h\rfloor$, so
$R_{n-h}\le r$ is the strict inequality $\beta+\sigma h<k+1$,
or $h<W$. This explains the ceiling even when $W$ is an
integer. Also $g(h)+k=r+1-T_{n-h}$. For two lists of the
same length, the entrywise smaller sorted list has at least
as many entries below every weak threshold, and conversely.
Applying this first to $R_i,T_i^\downarrow$ and then to
$T_i^\downarrow-1,R_i$ gives the goal
\begin{equation}\label{eq:count}
                 N_k^-\le M_k\le N_k\qquad(k\in\ZZ).
\end{equation}
For the upper test $M_k\le N_k$ it suffices to use
$0\le k\le k_{\max}$. Below this range $M_k=0$, and above
it $M_k=a$ while $N_k$ is nondecreasing.

Put $\rho=T_z-\tau$, $\omega=\tau+\sigma-2$, $d_*=a-b/T_z$ and
\[
 \begin{gathered}
 L_*=d_*-A/\tau,\qquad U_*=d_*+A/\rho,\qquad
 D_*=\Delta_L-1/2-\sigma n+\tau d_*,\qquad \Theta=D_*+3/2,\\
 v=1/\tau+1/\rho,\qquad U_*-L_*=W,\qquad
 \tau d_*=\sigma a+\tau\epsilon/T_z,\quad
 \rho(a-d_*)=\sigma a-\rho\epsilon/T_z .
 \end{gathered}
\]
In particular
\[
 D_*=\Delta_L-1/2+\sigma+\tau\epsilon/T_z
 =\Delta^0-1/2+\sigma+
       (\tau-\tau_0)\bigl(\tau+n(\tau-\tau_0)/2\bigr)/T_z .
\]
We take $0<\epsilon<10^{-5}$ and $0.37+\sigma<\omega<17/36$.
The phases $\psi_h=\{2p_1(h)\}=\{1/2+2\lambda(h-n/2)\}$
form a rotation of step $\omega$. For $l=0,1$ the test
$T_{n-h}\le r+l$ is exactly
\begin{equation}\label{eq:interior}
 \psi_h\le D_*-1+l+A+\{\beta+\sigma h\}-G(h),\qquad
 G(h)=\max\{\tau(d_*-h),\rho(h-d_*)\}.
\end{equation}
Indeed the first two fractional parts sum to $1/2+\psi_h$,
while $P_3(h)+R_{n-h}=4n+h-1$. Substituting and collecting
terms gives the integer
\[
 \begin{aligned}
 e+P_{\le3}(h)+r+l+1
  &=D_*-1+l+A+\{\beta+\sigma h\}\\
  &\hspace{12mm}{}-\tau(d_*-h)-\psi_h .
 \end{aligned}
\]
The condition on $T_{n-h}$ is that this integer be at least
$q_{1,n-h}=[\lceil T_z(h-d_*)\rceil]_+$. It must therefore
be nonnegative and at least $T_z(h-d_*)$. In the second
inequality moving that last term to the right replaces
$\tau(d_*-h)$ by $(T_z-\tau)(h-d_*)=\rho(h-d_*)$.
Taking the stronger of the two requirements gives \eqref{eq:interior}.

\guide{Choosing one lift for all levels}
We choose one lift for both ranks. The choice has to work
simultaneously at every level of each test.
\par\smallskip
{\small\noindent\begin{tabular}{@{}p{.15\linewidth}p{.26\linewidth}p{.52\linewidth}@{}}
\toprule
Section & Test & Choice or estimate\\
\midrule
\ref{sec:dual-2} & Upper, $l=1$ & Either lift works at all levels.\\
\ref{sec:dual-3} & Lower, $l=0$ & Start with $0<\beta<1/2$.
A hit at $j=0$ forces a switch and a check at $j=1$.\\
\bottomrule
\end{tabular}\par}\smallskip

\subsection{The upper count for either lift}\label{sec:dual-2}
For $l=1$ call the two bounds for $\psi_h$ in
\eqref{eq:interior} the left and right thresholds, using
$\tau(d_*-h)$ and $\rho(h-d_*)$, respectively. The left
threshold minus $\psi_h$ is an integer. If the threshold is
nonnegative this integer is strictly greater than $-1$,
so the left test passes. For the right test we will count a
full interval followed by a fraction of a rotation.

\guide{A rotation estimate}
For a step $\omega$, sort $\{i\omega\}$, $0\le i<m$, as
$y_0\le\cdots\le y_{m-1}$. Put
\[
 \mathcal D_m(\omega)=
       (1+\max_i(my_i-i)-\min_i(my_i-i))/m .
\]
Any translate has at least $m(\theta-\mathcal D_m)$ points
in any closed arc of length $\theta\in[0,1]$, with repetitions.
Indeed extend by $y_{i+m}=y_i+1$. For $\theta<1$ lift the arc
to a closed interval on the real line and let $y_i,y_j$ be the
last point strictly before and the first point strictly after
it. If the count is $N$, then $j-i=N+1$ and
\[
 m\theta\le m(y_j-y_i)
     =N+1+(my_j-j)-(my_i-i)\le N+m\mathcal D_m .
\]
This counts repeated points at an endpoint with their full
multiplicity. A full circle is immediate.

Let $N_m(J)$ count $m$ consecutive steps in a closed
arc $J$ of length $\theta$, at any initial phase.
With $c=0.24$ we claim
\begin{equation}\label{eq:rotations}
 N_m(J)>m(\theta-c)+1/\tau
       \qquad(m=\lfloor v\rfloor,\lceil v\rceil).
\end{equation}
Here $m\ge15$ and $\omega>0.37+1/(m+1)$. Only lengths $15$
through $29$ need checking. On $[0.37,17/36]$ the minimum
of $m(c-\mathcal D_m)$ for $m=15$ is $3/5$ at $\omega=2/5$.
Over all fifteen lengths the minimum is $-4/25$ at
$(m,\omega)=(16,2/5)$. This pair is excluded since
$2/5<0.37+1/17$. With the restriction
$\omega\ge0.37+1/(m+1)$ the minimum is $89/175$ at
$(17,3/7)$.
For these three minima test the interval endpoints and every
fraction of denominator below $m$ inside. Between consecutive
tests the order is fixed and $\mathcal D_m$ is convex as a
maximum of affine functions. At a tie, even through zero,
cyclic reindexing preserves the range. The program
\texttt{verify-center-effective-upper.py} checks these bounds
and the spacing inequalities in Section~\ref{sec:dual-3}.
For $m\ge30$ split off blocks of length $15$ until $15$ to
$29$ points remain. The lower bounds on counts add, with
a new translate for each block. This gives a surplus of at
least $3/5-4/25=11/25>1/\tau$ above $m(\theta-c)$.

\guide{Counting from both ends}
Fix $0\le k\le k_{\max}$ and write $d_0=D_*+j-\tau d_*$.
In the left and right tests the respective thresholds for
$\psi_h$ simplify to
\begin{equation}\label{eq:lastlevel}
 \begin{aligned}
 &d_0+\tau h-\beta+\{\beta+\sigma h\},\\
 &D_*+j-\lfloor\beta+\sigma h\rfloor+
           \rho\epsilon/T_z+(\rho-\sigma)(a-h).
 \end{aligned}
\end{equation}
For $h<W$ we have $\lfloor\beta+\sigma h\rfloor\le j-1$,
so the right threshold exceeds one. On the left, $h=0$ gives
$d_0$ and $h\ge1$ gives at least $d_0+\tau-\beta$.
Thus $d_0\ge0$ suffices for all required indices.

Suppose $\beta-\tau\le d_0<0$. All $h\ge1$ pass on the left.
We replace the possible loss at zero by a pass in
$[W,\min(a,W+v))$. Indeed
\begin{equation}\label{eq:lastbound}
 C=\sigma(a-W)=\Delta_L-1/2+\sigma+\beta-d_0>0 .
\end{equation}
Throughout that interval the right threshold is at least
$D_*+\rho\epsilon/T_z=\Delta_L-1/2+\sigma+\epsilon$.
For $C\ge1$ there are at least $\lfloor v\rfloor$ consecutive
integers in the interval. Apply \eqref{eq:rotations} with
$\theta=D_*>c+\sigma$ to get at least one hit.
For $C<1$ put $r_0=\tau-\Delta_L-\epsilon-3/2$. We have
$d_0-r_0=2e+9n+1+j-b\in\ZZ$. The bounds on $\tau$ and
$\Delta^0$ and a sufficiently small perturbation give
$-0.04<r_0<0.24$. Equation~\eqref{eq:lastbound} gives
$-0.76<d_0<0$, so the congruence forces $d_0=r_0$.
The right threshold is then at least $\omega-d_0>\omega$.
Also $Cv>1+0.24v>3$, so we have three consecutive phases.
Their circular gaps are $\omega,\omega,1-2\omega$, all
at most $\omega$ since $1/3<\omega<1/2$. At least one
phase therefore passes the right test.

\guide{A full and a partial interval}
It remains to consider $d_0<\beta-\tau$. Set
\[
 X=L_*-D_*/\tau,\qquad Y=U_*+(D_*+1)/\rho .
\]
Then $\tau X=\beta-d_0>0$ and
$\rho(Y-a)=d_0+1+\epsilon-\beta<0$. All $h\ge X$ pass
the left test. Let $H$ be the largest real number at most
$Y-v$ with $\beta+\sigma H\in\ZZ$, and write
$H=Y-(1+\theta)v$, $0\le\theta<1$. The right threshold is
\[
 \theta\rho v+(\rho-\sigma)(H+v-h)-\lfloor\sigma(h-H)\rfloor .
\]
It exceeds one before $H$ and is at least $\theta$ on
$[H,H+v)$. Let $N$ count the integer indices there with
$\psi_h\le\theta$, extending the rotation to all integers.
Put $y=\lceil H\rceil-H$. Then
\[
        N+y\ge v(\theta-c)+1/\tau .
\]
Indeed the interval always contains $\lfloor v\rfloor$
consecutive integers. If $\theta\le c$, using this length in
\eqref{eq:rotations} only improves the required lower bound.
If $\theta>c$, take $\lceil v\rceil$ integers when possible.
Otherwise $y\ge v-\lfloor v\rfloor$ and $y$ compensates
for the missing fraction of the block since $\theta-c<1$.

The full part $[X,H)$ and the passing indices in $[H,H+v)$
both lie below $Y<a$. If $H<X$, discard all indices before
$X$, losing at most $\lceil X\rceil-\lceil H\rceil$.
Since $X>0$, in either case we obtain
\[
 \begin{aligned}
  N_k&\ge\lceil H\rceil-\lceil X\rceil+N
        >H-X-1+y+N\\
     &\ge W+(D_*-c)v-1>W .
 \end{aligned}
\]
Here $H-X=W+(D_*-\theta)v-1/\tau$ and
$(D_*-c)v>\sigma v=1$. Thus $N_k\ge\lceil W\rceil$
as required.

\subsection{Choosing the lift at one lower level}\label{sec:dual-3}
For $l=0$ the required count holds whenever $A\ge1/2$ by
Lemma~\ref{lem:lower} with $p=r+1$. Indeed $p-p_4(n)=A$,
and complementation of the two counts gives
$c_p=a-M_k$, $b_p=a-N_k^-$. The two lifts of $\mu_4$ change
$p_4(n)$ by $n/2$, hence change $\beta$ by $1/2$ modulo one.
Start with the lift for which $0<\beta<1/2$. All $j\ge1$
are then covered. For $j\le0$ we have $W=(j-\beta)v<0$
and $M_k=0$. Thus we must exclude every hit, meaning an
index satisfying \eqref{eq:interior} with $l=0$. Monotonicity
in $j$ reduces this to $j=0$.

If there is a hit $h_0$ at $j=0$, put
\[
 g_*=D_*-\beta,\quad
 u=\beta+\sigma d_*-\lfloor\beta+\sigma h_0\rfloor-1,\quad
 f=g_*+u,\quad \gamma_*=\tau/(\tau+\sigma).
\]
Write $x=h_0-d_*$ and $c_0=1-\{\beta+\sigma h_0\}>0$.
The hit implies $c_0+G(h_0)\le g_*$, so $g_*>0$.
Since $u=-c_0-\sigma x$ and $G(h_0)\ge\sigma x$,
we have $u\ge-g_*$. The other bound
$G(h_0)\ge-\tau x$ gives $u<\sigma g_*/\tau$.
Consequently $0\le f<g_*/\gamma_*$.

Switch to the other lift, with fractional part $\beta+1/2$.
We keep $\beta$ for the original value. When $j\le0$ the
right side of \eqref{eq:interior} is now strictly below
$D_*-1/2<0$. For $j\ge2$ the lower lemma still applies.
Only $j=1$ remains, with $A=1/2-\beta$. Every hit satisfies
$G(h)<1/2+g_*$. Hence
$1/2+u+\sigma(h-d_*)>0$, since
$g_*<0.407$ and $\sigma/\tau<0.03$. Its fractional part
is the new short phase. If it is at least one before reduction,
\eqref{eq:interior} would give $\psi_h\le f-1<0$.
Consequently every hit lies in
\[
 \left[d_*-\frac{f}{\tau+\sigma},\ d_*+(1/2-u)v\right),
 \qquad \psi_h\le f+\sigma(h-d_*)-G(h)\le f .
\]
Put $B=D_*-\gamma_* f$. Subtracting the two endpoints gives
$(1/2-u)v+f/(\tau+\sigma)=(A+B)v$. Since
$\gamma_* f<g_*=D_*-\beta$, we have $B>\beta$, or
$A>1/2-B$. We have
\[
 0<B,\qquad B<0.4068-0.972 f,\qquad
 f<D_*/\gamma_*<0.37+\sigma<\omega .
\]
Here we used $D_*<0.34001+\sigma$, $\gamma_*>0.972$.

\guide{Spacing the hits}
Let $m=\lceil Av\rceil$. Since $A>1/2-B>0.0932$ and
$v\ge15$, we have $m\ge2$. If $m\ge a$, the bound is automatic. Otherwise $M_k=m$.
If there were $m+1$ hits, the span of their $m$ successive
gaps would be strictly less than
\[
 (A+B)v=Av(1+B/A)\le m/(1-2B),
\]
where we used $A>1/2-B$. Any two hits have phases in $[0,f]$.
Thus a distance $q$ between them requires
$\operatorname{dist}(q\omega,\ZZ)\le f$. This applies also to
a sum of consecutive gaps. Since $f<\omega<1/2$, every gap
is at least two, enough when $B\le1/4$.

Suppose $B>1/4$, so $f<0.162$. If no gap is two, gaps of
at least three suffice for $B\le1/3$. For $B>1/3$ we have
$f<0.076$, excluding distances three and four, so gaps of at
least five suffice up to $B=0.4$. Above this $f<0.008$ and
$\omega>0.429$ since $D_*>0.4$. This also excludes five,
and six suffices since $B<0.4068$.

If a gap is two, then $f\ge1-2\omega>1/18$, so $B<0.354$
and $\omega>0.419$. For $B>0.30$ we have $f<0.11$ and
$\omega>0.445$. Distances three through six are impossible,
so gaps of two cannot be consecutive and every other gap is
at least seven. There are at most $\lceil m/2\rceil$ gaps of
two. Thus the mean is at least
$7-5\lceil m/2\rceil/m\ge11/3>1/(1-2B)$ for $m\ge2$.

For $B\le0.30$ we have $A>0.20$, hence $m\ge4$.
Distances three, six and eight are impossible for
$0.419<\omega<17/36$ and $f<0.162$. Three successive gaps
have sum at least six. Sums six and eight are excluded as
distances, and seven would require a gap of three. Thus the
sum is at least nine. Writing $m=3s+r$ with $0\le r<3$,
the mean is at least $(9s+2r)/(3s+r)\ge5/2\ge1/(1-2B)$.
In every case the required span is impossible. This proves
$N_k^-\le M_k$ and finishes the choice of lift.

\begin{proof}[Conclusion of the proof of Lemma~\ref{lem:dual}]
The two counts give the claimed inequalities. By
Proposition~\ref{prop:sorted} the jet equations for $L(Q)$
are independent. The dimension on the normalization
is therefore $a-e_f$ as computed in Section~\ref{sec:dual-1}.
The lifting of Section~\ref{sec:fast-7} gives this upper bound on the smooth
fiber, and the sheaf Euler characteristic gives the opposite
bound. This proves \eqref{eq:fasttarget}.
\end{proof}

\guide{Varying the direction on a fixed bundle}
Keep the smooth bundle and $Q$ fixed. If $Y$ spans the lifted
direction and $Z$ completes the frame, a nearby direction on $3P$
is spanned by $Y+rZ$, with $r=r_0+r_1t+r_2t^2$. Rewriting a section
in this frame substitutes $Y-rZ$ for $Y$. Thus the jet matrices
are polynomial in the three coefficients of $r$. Different lifts
of $r$ give the same kernels by the frame calculation in
Section~\ref{sec:fast-1}. At $r=0$ the two kernel dimensions attain
their lower bounds $0$ and $a-e_f$. By upper semicontinuity they
retain these values on a common dense open of the chart.
Section~\ref{sec:root-1} explains how to combine open conditions
when the bundle varies as well.

\begin{proof}[Conclusion of the proof of Proposition~\ref{prop:fast}]
In \eqref{eq:fastwindow}, Lemma~\ref{lem:dual} gives both
sorted inequalities. The first gives $W_1(L)=0$ by
Proposition~\ref{prop:sorted} and the lifting of
Section~\ref{sec:fast-7}. The second gives \eqref{eq:fasttarget}.
Lemma~\ref{lem:two-ranks} now gives transversality to the
prescribed $H_0$.
\end{proof}

\subsection{A direct test for fixed homogeneous powers}\label{sec:dual-4}\label{sec:fast-6}
For the finite range in Section~\ref{sec:tail}, the slopes may
fall outside \eqref{eq:fastwindow}. We can still check both
inequalities by sorting one list. For the lower test alone
use $a\ge2$ even, $1<T_z<3$ and
arbitrary rational slopes with $0<\lambda,\sigma<1$.
Take $\nu_4=0$ and $\mu_4=0$ or $1$ as in
Section~\ref{sec:fast-3}. Keep the $q_k$ fixed. Compute
\[
 R_i=P_4(i),\qquad T_k=q_k-e-P_{\le3}(n-k)-1 .
\]
The test $R_i\le T_i^\downarrow$ for all $i$ proves vanishing
even if some pole bounds are integral. Indeed discarding
gluing equations only enlarges the kernel.

For the upper test we use Section~\ref{sec:dual-1}.
Discarding gluing equations could give spurious surjectivity. For the finite
table we perturb $\sigma_0$ in the opposite direction to that
of Lemma~\ref{lem:dual}. We resolve
every integral pole bound by increasing $\lambda_0,\sigma_0$ by
the same sufficiently small positive rational amount, keeping
the jets fixed. Assume $0<\lambda_0,\sigma_0<1$.

Take $\mu_4=\mu\in\{0,1\}$ and $\nu_4=0$ as above.
Since $n$ is odd,
the first two offsets in \eqref{eq:poles} are opposite odd
quarters. Interchanging them and adding opposite integers
leaves their floor sum unchanged. For $x=i-n/2$ the four bounds
can thus be computed from
\[
      \pm1/4+\lambda x,\qquad (9-\mu)n/2+(1-\sigma)x,\qquad
                 \mu n/2-\sigma x .
\]
Let $D$ clear the denominators of $\tau_0,\sigma_0$.
Increasing both $\lambda_0,\sigma_0$ by $1/(2aD)$ changes each
numerator over $4D$ by $\pm2x/a$, with $0<|2x|/a<1$.
Thus no bound is integral. Equivalently subtract one unit from
each nominal numerator that moves down before taking floors.
It remains to sort the $T_k$ once and check
$T_i^\downarrow-R_i\in\{0,1\}$.
Section~\ref{app:run} gives an integer formula for this test.

\begin{samepage}
\raystep{lower}{The first genus-two test for $D_\circ$}
At $(a,b,e,T_z)=(80,195,-263,1/z)$, using the speed of
\rayref{division}{Section~\ref*{sec:comparison}}, we have $n=79$ and
\[
      \tau_0=39/16,\qquad \sigma_0=18\,173/158\,000,\qquad
      \lambda_0=122\,649/158\,000 .
\]
Since $\sigma_0>1/15$, \eqref{eq:fastwindow} does not apply. With $\mu_4=1$
the fourth bounds decrease from $44$ to $34$. The source has
dimension $7320$ and the target $7372$. Sorting the $80$
thresholds gives
\[
 \begin{array}{c|rr}
 R_i-T_i^\downarrow &-1&0\\ \hline
 \text{number of indices}&52&28
 \end{array},
\]
so the kernel on the normalization is zero.
After the lifting of Section~\ref{sec:fast-7} this gives $W_1(L)=0$ for
general data.\par
\end{samepage}

\begin{samepage}
\raystep{upper}{Allowing one pole for $D_\circ$}
Use the \rayref{lower}{same $80$ sorted differences}. No
nominal bound is integral here, so the perturbation changes
no floor. Replacing $e=-263$ by $E=-262$ adds one to each
difference $R_i-T_i^\downarrow$. There are now $52$ zeros
and $28$ ones. Proposition~\ref{prop:sorted} gives surjectivity
and kernel dimension $28$ by the dimension formula. Indeed the
column dimensions sum to $7400$ and the jet lengths to $7372$.
Equivalently the lower kernel bundle on $\PP^1$ has $28$ summands
of degree $-1$ and $52$ of degree $-2$.
Thus $\dim W_1(L(Q))=28=a-e_f$ for general data after lifting.
These are the ranks used in
\rayref{zero}{Section~\ref*{sec:root-2}}. In particular the
$28$ recovered dimensions there are exactly the $28$ zeros
in the first sorted comparison.\par
\end{samepage}

\section{Exactness near the Nagata direction at large scales}\label{sec:large}
We combine the two restriction estimates to obtain exactness
in a whole neighborhood of the Nagata direction at large norm.
Two adjacent degrees suffice, both in a bounded strip. We then deduce nefness by counting
sections on multiples and use it to return to small equal multiplicities.
This argument is independent of the finite period tests and
the quantitative estimates in Appendix~\ref{app:effective}. Recall that $m=R/\sqrt{10}$ and $u=\mathbf m/R$.

\begin{proposition}\label{prop:asymptotic}
There are $\epsilon_0>0$ and $M_0$ such that
\eqref{eq:expected} holds for every integer $d\ge0$ whenever
$m\ge M_0$ and $\|u-u_*\|_2<\epsilon_0$.
\end{proposition}
\begin{proof}
It suffices to treat at most two degrees per nonzero vector of
multiplicities, with no angular or size restriction on this reduction.
Choose $k$ by
\[
  k(k+1)\le 2\sum_i\mathsf{j}(m_i)=R^2+\sum_i m_i < (k+1)(k+2).
\]
The two source dimensions of the affine jet map in degrees
$k-1,k$ are $k(k+1)/2$ and $(k+1)(k+2)/2$. They bracket
the fixed target dimension $\sum_i\mathsf{j}(m_i)$ as above.
In a common affine chart all these maps are restrictions of
the same evaluation map to polynomials of bounded total degree.
Thus injectivity at $k-1$ descends to every lower degree, and
surjectivity at $k$ persists in every higher degree. In case of
equality on the left, injectivity at $k-1$ is already bijectivity,
so this one test suffices.
Moreover $R\le\sum_i m_i\le\sqrt{10}\,R$ gives
\[
     R-1<k\le R+(\sqrt{10}-1)/2.
\]
Indeed $(k+1)(k+2)>R(R+1)$, while substituting the upper
bound for $k$ in $k(k+1)$ gives $R^2+\sqrt{10}\,R+9/4$.
Both test degrees thus satisfy $|d-R|<2$.

If the proposition failed, taking radii tending to zero and
thresholds tending to infinity would give a sequence of failures
in these test degrees, with $m_i/m\to1$ and $m\to\infty$.
The strip bound gives $d/m\to\sqrt{10}$, so $D/m\to N$.
For each vector first make the permutation of Section~\ref{sec:fast-3}.
It preserves the limit because every limiting multiplicity
is the same. Relabeling also preserves the dimension at very
general ordered points by Remark~\ref{rem:fields}.
Proposition~\ref{prop:params} supplies the powers and speed along this sequence.

For the elliptic test we have $a-zb>1$ and
$0<e_s<t_s<b/2$. Moreover,
\[
    b_0=\frac{10-3\sqrt{10}}{11c+1},\qquad
    c=a_0/b_0=0.418231\ldots,\qquad b_0<0.095.
\]
Thus Proposition~\ref{prop:elliptic} gives the first hypothesis on extensions in
Proposition~\ref{prop:link}. For the other hypothesis, the limits
of the parameters $\tau_0,T_z,\sigma_0,\lambda_0$ of Section~\ref{sec:fast} are
\[
 2.391021\ldots,\qquad 2.431518\ldots,\qquad
 0.0398227\ldots,\qquad 0.7154219\ldots ,
\]
respectively, by \eqref{eq:limits}. They satisfy the strict inequalities
in Section~\ref{sec:fast-1}. Also $\Delta^0\to0.776$, $a$ is even and
$e_f/a\to 0.695761\ldots$. Proposition~\ref{prop:fast} applies.
Together with \eqref{eq:bothranks}, Proposition~\ref{prop:link} now gives
$h^0_X(D)\le[\chi(D)]_+$. Since $K-D$ has negative plane
degree, $h^2_X(D)=0$ and Riemann--Roch gives the opposite bound.
This contradicts the choice of the sequence.

Thus both tests hold throughout one neighborhood above a common
threshold, proving the assertion in every degree.
\end{proof}

\subsection{From interpolation to nefness}\label{sec:large-1}
A single sequence tending to a null ray detects nefness.
The argument works on an arbitrary smooth projective surface.
We give it in this form for use in Part~V.

\begin{samepage}
\begin{proposition}[A test on one sequence]\label{prop:nefbridge}
Let $P$ be a real numerical class on a smooth projective surface,
with $P^2=0$ and $PA>0$ for some ample $A$. The following
conditions are equivalent.
\begin{enumerate}
\item $P$ is nef.
\item For some sequence $t_j\to+\infty$ and integral divisors $B_j$
with $B_j/t_j\to P$, one has $h^0(B_j)=o(t_j^2)$.
\item The estimate in (2) holds for every such sequence.
\end{enumerate}
When $P$ is nef and $B_j-t_jP$ is numerically bounded, one has
$h^0(B_j)=O(t_j)$. When $P$ is not nef, every sequence as in~(2)
has $\liminf h^0(B_j)/t_j^2>0$.

On the blow-up of any $n$ distinct plane points, for $P=D_w=D(1;w)$
with $w$ a nonnegative unit vector, a fourth equivalent condition is
\begin{enumerate}\setcounter{enumi}{3}
\item For arbitrarily large positive integers $t$,
$h^0(D(t;\mathbf m(t)))=0$, where $m_i(t)=\lfloor tw_i\rfloor+2$.
\end{enumerate}
In particular, if the uncorrected dimension formula holds for
all degrees at large norms, locally uniformly on an open set
$U$ of positive unit vectors, then $D_w$ is nef for every
$w\in U$ and strictly nef wherever $\sum w_i>3$ in $U$.
\end{proposition}
\end{samepage}
\begin{proof}
Choose a very ample integral $A$ with $PA>0$, by rational
approximation and scaling in the ample cone, and take a smooth
integral $G\in|A|$. Assume (1). Since $PB_j/t_j\to P^2=0$,
the integer
\[
 a_j=\max\{0,1+\lfloor PB_j/(PA)\rfloor\}
\]
is $o(t_j)$ and $P(B_j-a_jG)<0$. Hence $B_j-a_jG$ has no
sections. For $0\le i<a_j$ the restriction sequence gives
\[
 h^0(B_j-iG)-h^0(B_j-(i+1)G)
 \le h^0(G,\calO_G(B_j-iG))\le [1+B_jG-iG^2]_+ .
\]
The last bound follows by removing one point at a time on
$G$ until the degree is negative. Since $G^2>0$ and
$B_jG/t_j\to PA>0$, each term costs $O(t_j)$ uniformly in $i$.
Summing $o(t_j)$ terms gives~(3). Bounded numerical errors
give bounded $a_j$ and hence the linear estimate. To deduce~(2),
round $jP$ in an integral basis of the numerical lattice and
take $t_j=j$.

Conversely, if $PC<0$ for an integral curve $C$, then $P-\delta C$
has square $-2\delta PC+\delta^2 C^2>0$ and still has
positive intersection with $A$ for all sufficiently small
$\delta>0$. Fix one such $\delta$ and put
$k_j=\lfloor\delta t_j\rfloor$. Then
$(K-B_j+k_jC)A/t_j\to-(P-\delta C)A<0$, so Serre duality
gives $H^2(B_j-k_jC)=0$ eventually. Multiplication by the
canonical section of $k_jC$ embeds sections of $B_j-k_jC$
into those of $B_j$. Riemann--Roch gives
\[
 h^0(B_j)\ge h^0(B_j-k_jC)
 \ge \tfrac12(P-\delta C)^2 t_j^2+o(t_j^2),
\]
as asserted.

For $P=D_w$ take $A$ near the pullback of a line. The class
in (4) meets $D_w$ negatively. Indeed $0\le w_i\le1$
gives $m_i(t)\ge tw_i+1\ge(t+1)w_i$, so
$t-\sum_i w_i m_i(t)\le-1$. Thus (1) implies (4), and
(4) gives a sequence as in (2) since $\mathbf m(t)/t\to w$.
Moreover $m_i(t)+1\ge(t+2)w_i$, so
\[
  2\sum_i\mathsf j(m_i(t))
    \ge(t+1)(t+2)\sum_i w_i^2=(t+1)(t+2).
\]
For $w\in U$ the normalized directions eventually lie in a
compact neighborhood of $w$ in $U$ and the norms tend to
infinity. Thus the assumed dimension formula gives (4).

Finally suppose $w\in U$ and $\sum w_i>3$. The exceptional
curves have positive intersection with $D_w$. An orthogonal
integral curve $C$ of class $D(e;\mathbf b)$ with $e>0$
would make $e-\langle\mathbf b,v\rangle$ attain a local minimum
of zero at $v=w$ on the sphere, since every nearby $D_v$ is
nef by the preceding argument. Differentiating along each
tangent direction shows that $\mathbf b$ annihilates $w^\perp$.
Hence $\mathbf b$ is proportional to $w$, and
$\langle\mathbf b,w\rangle=e$ fixes the factor as $e$.
In particular $C^2=0$ and $KC=e(\sum w_i-3)>0$. All multiples
$kC$ are effective, yet $\chi(kC)=1-kKC/2<0$ for large $k$,
contrary to the formula on this ray.
\end{proof}

\begin{remark}\label{rem:pell-nef}
At $u_*$ even the empty systems with $\chi=0$ in the Pell
sequence of Section~\ref{sec:intro-1} would suffice. Indeed their
ratios $d/m$ tend to $\sqrt{10}$, so they give a sequence as
in (2). We use Proposition~\ref{prop:asymptotic} here to avoid
any dependence on the small multiplicities.
\end{remark}

\begin{corollary}\label{cor:nef}
The real class $N=D(\sqrt{10};1^{10})$ is nef.
\end{corollary}
\begin{proof}
Apply Propositions~\ref{prop:asymptotic} and~\ref{prop:nefbridge}
at $u_*$. Alternatively, the equal multiplicities alone suffice by
symmetry. If a curve of degree $d$ and total multiplicity $S$ had
$10d<\sqrt{10}S$, adding its ten cyclic relabelings on the very
general blow-up would give an effective $D(10d;S^{10})$ of
negative square. Its large multiples have negative Euler
characteristic, contradicting Proposition~\ref{prop:asymptotic}.
\end{proof}

\subsection{The nef boundary}\label{sec:large-2}
We extend nefness to the closed cap by continuity and prove
strictness in its interior. A curve orthogonal to an interior
class would have the very same direction, so its multiples would
contradict the large-scale formula.

\begin{corollary}[An isotropic cap]\label{cor:boundary}
There exists $\epsilon_0>0$ as in
Proposition~\ref{prop:asymptotic} such that, for $\|u\|_2=1$,
\[
 \begin{array}{ll}
   \|u-u_*\|_2\le\epsilon_0 &\Longrightarrow\
         D_u\in\partial\operatorname{Nef}(X),\quad D_u^2=0,\\
   \|u-u_*\|_2<\epsilon_0 &\Longrightarrow\
         D_u\ \text{is strictly nef}.
 \end{array}
\]
In particular every smaller closed cap of radius
$0<\rho<\epsilon_0$ consists of strictly nef classes.
\end{corollary}
\begin{proof}
Shrink $\epsilon_0$ so that all coordinates are positive and
$\sum u_i>3$ on the closed cap. Proposition~\ref{prop:nefbridge}
applied to Proposition~\ref{prop:asymptotic} gives strict nefness
in the interior relative to the unit sphere. The nef cone is closed,
so nefness extends to the rim. Each class has square zero,
whereas $(D_u-\eta H)^2=\eta^2-2\eta<0$ for $0<\eta<2$.
A nef class on a projective surface has nonnegative square,
so each $D_u$ is a boundary point.

\end{proof}

\begin{remark}\label{rem:null-cone}
The patch has dimension nine in the degree-one section of the
isotropic cone. It is not open in the nef cone, since the segment
from each $D_u$ towards $H$ is nef and has positive square
off $D_u$. These strictly nef classes are not ample, and
the argument by closure asserts only nefness on the rim.
This proof requires no computations for small multiplicities.
For the particular radius in Theorem~\ref{thm:open}, a separate
argument in Section~\ref{sec:effective-5} will exclude orthogonal
curves on the rim using the arithmetic of its latitude.
\end{remark}

\subsection{The remaining strip}\label{sec:strip}
Nefness excludes degrees below the Nagata slope. Above it
we test the adjoint by vanishing. For a homogeneous class
$D=D(d;m^{10})$ with $m>0$ this leaves just the strip
\begin{equation}\label{eq:strip}
                 0<d-\sqrt{10}m<\sqrt{10}-3 .
\end{equation}
Indeed below the strip $ND<0$, so the system is empty
and $[\chi(D)]_+=0$ by $h^2(D)=0$. Above it,
\[
 D-K=(m+1)N+\bigl(d-\sqrt{10}m-(\sqrt{10}-3)\bigr)H
\]
is nef with positive square, hence big. Kawamata--Viehweg vanishing \cite{Kaw,Vie} gives
$h^1(D)=0$. Neither endpoint is integral.
Since the width is less than one, the only possible degree
in the strip is $d=\lceil\sqrt{10}\,m\rceil$. The case $m=0$
is immediate.

Why does the same vanishing argument stop here? In the strip,
$\epsilon=d-\sqrt{10}\,m>0$. Since $N$ is strictly nef by
Corollary~\ref{cor:boundary}, the class $D=mN+\epsilon H$ has
positive intersection with every curve. Its square is positive,
so it is ample by Nakai--Moishezon. The adjoint in the vanishing
argument, however, has square $(d+3)^2-10(m+1)^2<0$.

\begin{samepage}
\raystep{strip}{Two multiples in the strip}
Put $\eta=d_\circ-\sqrt{10}m_\circ=0.0809700\ldots$.
Thus $D_\circ$ is ample on $X$. Its specialization on $Y$
has fixed curves as we saw in Section~\ref{sec:geom}.
To locate its multiples, write
\[
 kD_\circ-K=(km_\circ+1)N+(k\eta-\sqrt{10}+3)H,\qquad
 2\eta<\sqrt{10}-3<3\eta .
\]
Consequently Section~\ref{sec:strip} gives exactness for $k\ge3$.
Precisely $D_\circ$ and $2D_\circ$ lie in \eqref{eq:strip}.
Their adjoints have squares $-1084$ and $-9$, respectively.\par
\end{samepage}

\section{An effective period criterion for equal weights}\label{sec:finiteperiod}
We return to the two elliptic ranks of Section~\ref{sec:ell}.
In the strip of Section~\ref{sec:strip} we need them for specified
integers $b-1,b$. Exponential growth of the period gives no
cutoff for those integers. We reduce a failure to an equality
involving one integer exponent. A congruence rules out small
exponents, and an algebraic norm separates any two large
exceptional ones.

\subsection{One choice of powers or two}\label{sec:finiteperiod-1}
We state the test for a single choice of powers and for two
nearby choices. The second form lets us use the separation
argument without locating an exceptional exponent.

As in Section~\ref{sec:comparison}, $a$ is the fast power and $b$ the slow power. Write
$D=D(d;m^{10})$, $x=19m-6d$, and assume
\begin{equation}\label{eq:finiteinput}
\begin{gathered}
a,b\in\ZZ_{>0},\qquad b\ge2,\qquad
       0<z\le1/2,\qquad a-zb>1,\\
u_k=a-\lfloor z(b-k)\rfloor,\qquad
t_s=b-a-x,\qquad e_s=\sum_{k=0}^{b-1}u_k-b((b-1)/2-x),\\
                  0\le e_s\le t_s .
\end{gathered}
\end{equation}
For each $n=b-1,b$ put \[
             J_n=73m-23d-2n,\qquad j_n=|J_n|.
\]
\begin{proposition}[Effective elliptic criterion]\label{prop:effective-ell}
Use either pair of bounds
\[
 (N_0,B_{\max})=(17\,000,99)\quad\text{or}\quad(10^6,4\,999).
\]
The first suffices for the homogeneous theorem. Either of the
following tests gives $W_{b-1}=0$ and $\dim W_b=t_s-e_s$.

\begin{itemize}
\item
  If both exponents satisfy $3\le j_n\le N_0$ and $n\le10j_n$, both
  ranks hold for that choice of $(a,b,z)$.
\item
  Suppose two choices $(a,b,z)$ and $(a',b',z')$ satisfy \eqref{eq:finiteinput} for
  the same $D$, with $2\le |b-b'|\le B_{\max}$. Require $J_n\ge3$ and
  $J_n/10\le n\le10J_n$ for $n=b-1,b,b'-1,b'$. Then at least one
  choice gives both ranks.
\end{itemize}
\end{proposition}

In this section $W_n$ has the meaning of Section~\ref{sec:ell}, at slow degree
$n$. The small-exponent bound can be checked by
\texttt{verify-center-effective-elliptic.py} with standard Python and
integer arithmetic. The second assertion uses this finite check and a norm
argument. It uses no estimate for the degree or height of the incidence
sample.

\subsection{The two possible run lengths}\label{sec:finiteperiod-2}
Use the median in Section~\ref{sec:ell-2} for both degrees.
The conditions \eqref{eq:finiteinput} give the required comparisons
with the original rows, including when $e_s=0$ or $e_s=t_s$.
Since $r_{i+2}<r_i$, a tied endpoint lies either in a singleton
or in an adjacent pair. Reflection sends a pair starting at $i$
to one starting at $n-i-1$, possibly the same pair. These are
all the cases needed for Proposition~\ref{prop:effective-ell}.

\subsection{The only possible remaining equality}\label{sec:finiteperiod-3}
We compute the trace on a pair of reflected runs. This
eliminates the choice of a square root in the Fourier basis
and leaves an equality in $w$ alone.

By Sections~\ref{sec:ell-5}--\ref{sec:ell-6}, for the algebraic parameter $w$ of the sample of
Section~\ref{sec:geom}, \[
               \xi_0^2=(w^2+w^{-2})^2,\qquad
               \Lambda_0^2=w^{2J_n}
\] up to inversion of $\Lambda_0^2$. Also $w$ is not a root of unity.
Put $\Xi=w^2+w^{-2}$, $j=j_n$. Only $\xi_0^2=\Xi^2$ enters the
trace, so neither sign of $\xi_0$ needs to be chosen.
After expressing the limiting matrix in
the basis of positive representatives, all nonendpoint columns are
identity columns. The endpoint correction is $\Lambda_0^{-1}$ times
\eqref{eq:translated}, composed with reflection $i\mapsto n-i$. Hence different pairs
of reflected runs contribute independently. Runs of length one could give
singularity only for $\Lambda_0^2=\pm1$, impossible for $j>0$.

A length-two run starting at $i$ has reflected run starting at
$i'=n-i-1$. In increasing order within each run the reflection
interchanges the two coordinates. The block of
\eqref{eq:translated} for the target run has diagonal signs
opposite to one another, since $\ell_{i+1}=\ell_i-1$.
Interchange its columns and omit the factor $\Lambda_0^{-1}$.
The correction from the reflected run into the run at $i$ is
\[
 U_i=(-1)^{\ell_i-1}
           \begin{pmatrix} (i+1)\xi_0&1\\ -1&0\end{pmatrix}.
\] If the endpoint matrix is singular, a nonzero component
$x_i$ in a singular pair satisfies
$\Lambda_0 x_i=-U_i x_{i'}$ and
$\Lambda_0 x_{i'}=-U_{i'}x_i$. Substitution gives
$U_iU_{i'}x_i=\Lambda_0^2x_i$. This argument includes
$i=i'$ by squaring the single equation. The product has
determinant one, and $\ell_i+\ell_{i'}=h+1$ by
$\ell_{i+1}+\ell_{i'}=h$.
Taking its trace gives the necessary equality
\begin{equation}\label{eq:resonance}
              2+(-1)^{n-1}(w^{2j}+w^{-2j})=A \Xi^2,
       \qquad A=(i+1)(n-i),\qquad n\le A\le(n+1)^2/4 .
\end{equation}
Indeed the trace is $(-1)^{h+1}(A\xi_0^2-2)$ and
$h\equiv n\pmod 2$. The eigenvalues are reciprocal, so their
sum is $\Lambda_0^2+\Lambda_0^{-2}$ in the singular case.
This calculation needs only the lengths and frequencies of the square
jet matrix. If \eqref{eq:resonance} fails, that matrix is invertible and Section~\ref{sec:ell-2}
gives the corresponding lower or upper rank.

\subsection{The finite test}\label{sec:finiteperiod-4}
For the bounded exponents we compute the only possible values
of $A$ modulo $13^{20}$. Their least residues already exceed the
upper bound in \eqref{eq:resonance}.

The direct sample has \[
       w\equiv 4\,127\,729\,643\,472\,177\,390\,293\pmod{13^{20}} .
\] The verification script checks the coefficient and orbit
representatives modulo $13^2$ against the direct incidence certificate,
and verifies all 22 equations modulo $13^{20}$ by substitution in the
quadratic unramified extension. The unit Jacobian from Section~\ref{sec:geom}
identifies this solution with the specified lift. It also verifies
$w\equiv9\pmod {13}$ and $w^3\equiv846\pmod {13^3}$.
The first congruence gives $\Xi\equiv-1\pmod {13}$, so division by
$\Xi^2$ is legitimate here. The second excludes roots of unity by
Section~\ref{sec:ell-6}.

For $j=3,\ldots,N_0$ the script iterates the two powers
$w^{2j},w^{-2j}$ and checks that the least nonnegative residue of each
of \[
             (2\pm(w^{2j}+w^{-2j}))\Xi^{-2}
\] modulo $13^{20}$ exceeds $(5j+1)^2$. An equality in
\eqref{eq:resonance} would give an integer
$0<A\le(n+1)^2/4\le(5j+1)^2$. Its least nonnegative residue
cannot exceed $A$, contradicting either sign of the test.
The option \texttt{-{}-extended} includes the larger pair of bounds.

\subsection{Separation of larger exceptional exponents}\label{sec:finiteperiod-5}
Beyond the finite range two nearby equalities would produce
a nonzero algebraic integer with all conjugates inside the open
unit disk. We derive the contradiction uniformly over the
conjugates of the incidence parameter.

\begin{proof}[Conclusion of the proof of Proposition~\ref{prop:effective-ell}]
Suppose \eqref{eq:resonance} holds for two exponents
$N_0<j<j'$ in the second test. Write $s=(-1)^{n-1}$ and use
primes for the second equality. Multiplying the first by $s w^{2j}$
and collecting terms gives
\[
  w^{4j}+1+2sw^{2j}-sA(w^{2j+4}+2w^{2j}+w^{2j-4})=0 .
\]
Since $2j>4$, this equation is monic with constant term one.
Thus both $w$ and $w^{-1}$ are algebraic integers. Set
\[
 k=2(j'-j),\qquad Z(u)=s's\,u^k,\qquad \Xi_u=u^2+u^{-2}.
\]
We bound the conjugates of the algebraic integer
$\Xi^2(Z(w)+Z(w)^{-1}-2)$. Its invariance under inversion lets
us take $\varrho=|u|\ge1$ at each conjugate $u$ of $w$.

First, $\varrho^{2j}\le A|\Xi_u|^2+3\le121j^2\varrho^4$,
so $\varrho^{j-2}\le11j$. As $j'-j=2|n'-n|$, we have
$4\le k\le4(B_{\max}+1)$. Put $h=\lfloor(j-2)/(2k)\rfloor$.
In the two ranges respectively $k\le400$, $h\ge21$ and
$k\le20\,000$, $h\ge24$. In each,
$2^h>11(2k(h+1)+1)\ge11j$, as one sees at the smallest $h$
and then by doubling. It follows that
$M^{2h}=\varrho^{2kh}\le\varrho^{j-2}\le11j<2^h$.
Since $\sqrt2<3/2$ and $k\ge4$, this gives
\[
 M=|Z(u)|=\varrho^k<3/2,\qquad
 |\Xi_u|\le\varrho^2+1<9/4.
\]

To control the argument of $Z=Z(u)$, keep the common factor
$\Xi_u^2$ in the two trace equations. Write
$A\Xi_u^2=s u^{2j}+E$ with $E=2+s u^{-2j}$, and likewise
for $A'$. Subtracting $Z$ times the first equality from the
second gives, for $c=A'/A>0$,
\[
      A\Xi_u^2(c-Z)=E'-ZE,\qquad |E'-ZE|\le3(1+M).
\]
Now $M-\Re Z\le |M-c|+|c-Z|\le2|c-Z|$, since $c>0$.
Also $(M-1)^2/M\le1/6$ for $1\le M\le3/2$.
Using $Z+Z^{-1}-2=(Z-1)^2/Z$, the angular term is bounded
by $4|\Xi_u|^2|c-Z|/M\le12(1+M)/(AM)\le24/A$. Hence
\[
 \begin{aligned}
 \bigl|\Xi_u^2(Z+Z^{-1}-2)\bigr|
 &=|\Xi_u|^2\frac{(M-1)^2+2(M-\Re Z)}{M}\\
 &\le \left(\frac94\right)^2\frac16+\frac{24}{A}<1 ,
 \end{aligned}
\]
since $A\ge n\ge j/10>1700$. Neither factor of the algebraic
integer can vanish. The first would give $w^4=-1$, and the
second would give $Z(w)=1$ and hence $w^{2k}=1$, both excluded
by Section~\ref{sec:ell-6}. The absolute value of the norm
is therefore a positive integer, yet it is a product of factors
strictly less than one. This is a contradiction.

If both choices failed, select one failing degree from each
of the disjoint sets $\{b-1,b\}$ and $\{b'-1,b'\}$.
Their positive exponents differ by $2|n-n'|$, between
$2$ and $2(B_{\max}+1)$. Section~\ref{sec:finiteperiod-4} excludes an exponent at
most $N_0$, and the norm excludes a pair above $N_0$.
\end{proof}

\begin{samepage}
\raystep{period}{The elliptic ranks for $D_\circ$}
Use the first test of Proposition~\ref{prop:effective-ell} with
$N_0=17\,000$. The data of \rayref{slow}{Section~\ref*{sec:ell-2}} satisfy
\eqref{eq:finiteinput}. In \eqref{eq:periodpower} we have $(r,\mu)=(177,-55)$, hence
$r-7\mu-2n=562-2n$. The two square matrices have data
\[
\begin{array}{c|r|r|r}
 n&(n+1)h/2&J_n=73m_\circ-23d_\circ-2n&10J_n\\ \hline
 194&8190&174&1740\\
 195&8330&172&1720
\end{array}.
\]
Both rows meet $3\le J_n\le N_0$ and $n\le10J_n$. Thus
$W_{s,194}=0$ and $\dim W_{s,195}=60-38=22$. By the kernel
description in Section~\ref{sec:comparison} the allowed slow image $B_s$ has
dimension $22$, as used in \rayref{zero}{Section~\ref*{sec:root-2}}.\par
\end{samepage}

\section{The comparison in the critical degree}\label{sec:criteria}
Section~\ref{sec:strip} leaves at most one degree for each positive common
multiplicity. We collect the period and genus-two tests in that degree
and express the two remaining section bounds in the coordinates
of Section~\ref{sec:residual}. This gives a criterion that can be used for a
single pair $(d,m)$.

For this section and the next write $r=\sqrt{10}$. In the strip
\eqref{eq:strip} we have
\begin{equation}\label{eq:criticaldegree}
          0<\eta=d-rm<r-3,\qquad
          d=\lfloor rm\rfloor+1.
\end{equation}
Here and below $m>0$. The case $m=0$ is the ordinary dimension of
plane forms.

\subsection{Exact sufficient conditions}\label{sec:criteria-1}
We choose powers and a speed, check the two restriction ranks,
and finally bound each term of \eqref{eq:link}. The two terms
need only meet their respective upper bounds.

Let $a$ be even, $a\ge2$, and $b\ge2$ the fast and slow powers,
respectively. Use a rational speed $z=p/q$ in lowest terms satisfying \[
             1/3<z<1/2,\quad a/2<zb<a-1,\quad q>b.
\] Write \[
 \begin{gathered}
 [G_f]=D(67;23,21^9),\quad [G_s]=D(6;1,2^9),\qquad T=D-aG_f-bG_s,\\
 e=67d-212m,\quad x=19m-6d,\quad
 t_f=e+9a-b,\quad t_s=b-a-x,\\
 J_z=\sum_{j=1}^b\lfloor zj\rfloor,\qquad
 e_f=J_z-a(2e+9a-11)/2,\quad e_s=b(2a+2x-b+1)/2-J_z,\\
 \delta=e_f+e_s=\chi(T)-\chi(D),\qquad H_D=[\chi(D)]_+ .
 \end{gathered}
\] Require
\begin{equation}\label{eq:sufficient}
 \begin{gathered}
 t_f\ge a+3,\qquad t_s>0,\qquad 0\le e_f\le a,\\
              0\le e_s\le t_s .
 \end{gathered}
\end{equation}
The elliptic criterion is applied with $J_n=73m-23d-2n$ for
$n=b-1,b$. Use $(N_0,B_{\max})$ from Proposition~\ref{prop:effective-ell}.
One choice suffices if $3\le J_n\le N_0$ and $n\le10J_n$ for each $n$.
Alternatively use two choices for the same class with
$2\le|b-b'|\le B_{\max}$, $J_n\ge3$ and $J_n/10\le n\le10J_n$ for all four
exponents. In that case the ranks hold for at least one of the two
choices. All the other requirements below must be checked
for \emph{both} choices, so that no identification of the
successful elliptic test is required.

Apply the lower and upper rank tests to $(a,b,e,T_z)$ with
$T_z=1/z$. There is no perturbation in the following numerical
window, so $\tau,\sigma$ here are $\tau_0,\sigma_0$ of Section~\ref{sec:fast}.
With \[
 \tau=b/a,\qquad R_z=z\tau^2,\qquad \sigma=\tau-R_z,\qquad
                 \Delta^0=e+(9-R_z)(a-1)/2,
\] a common sufficient window is
\begin{equation}\label{eq:uniformwindow}
 \tau\ge2.37,\quad 0<\sigma\le1/15,\quad
          \tau+\sigma\le2.472,\qquad 0.74\le\Delta^0\le0.84 .
\end{equation}
Indeed $1/z=\tau+\sigma+\sigma^2/R_z<2.5$ there.
Lemma~\ref{lem:dual} gives both comparisons for one choice
of poles. Outside the window the finite search uses the
direct test of Section~\ref{sec:dual-4}.

Lemma~\ref{lem:two-ranks} uses the two dimension tests,
$t_f\ge a+3$ and $0\le e_f\le a$. In \eqref{eq:uniformwindow} both
numerical bounds follow from Section~\ref{sec:fast-1}.

Fix a choice for which the elliptic criterion succeeds. The
slow extension gives $W_{s,b-1}=0$ and an image of dimension
$t_s-e_s$. It determines $\mathcal R$ and $H_0=\rho_f(\mathcal R)$
as in Proposition~\ref{prop:link}. For this particular $H_0$,
Lemma~\ref{lem:two-ranks} now gives a fast extension with
$W_{f,a-1}=0$ and the required intersection dimension.
On the corresponding arc, each $\bar s\in U_N$ has the form
$\tau_{a,b}v$ by Lemma~\ref{lem:symbols}. Imposing both
restrictions on the unique residual section $v$ gives
\begin{equation}\label{eq:residualbound}
 h^0_X(D)\le\max\{h^0_Y(T-G_f),\,h^0_Y(T-G_s)+t_s-\delta\}.
\end{equation}
Thus for $H_D=[\chi(D)]_+$ it suffices to prove
\[
  h^0_Y(T-G_f)\le H_D,\qquad
  h^0_Y(T-G_s)\le H_D+\delta-t_s .
\]
These bounds allow slack on either residual class. We need no
ordering of $\delta,t_s,t_f$ in \eqref{eq:residualbound}. Put \[
 \ell=d-3m-4a,\quad s=5d-15m-14a-3b,\quad \kappa=10m-3d-11a-b.
\] With $F=D(15;9,4^9)$, $F_1=D(3;0,1^9)$ and
$B(L,S,k)=(LF+SF_1)/3-kK$, the two residual classes in \eqref{eq:residualbound} are \[
          B(\ell-4,s-14,\kappa-11),\qquad B(\ell,s-3,\kappa-1).
\] We use the following elementary tests for each, rejecting
a negative required bound immediately.

\begin{itemize}
\item
  For $S<0$ nefness of $F$ gives vanishing. For $S=0$, $k>0$ also
  gives vanishing by the ray exclusion. Otherwise it suffices to use
  $1+\lfloor L/3\rfloor$ as an upper bound if $L\ge0$. In fact
  $3\mid L$ here by primitivity of $F$, since $k$ is integral.
  Restriction of $B-jF$ to $F$ costs at most one section for
  each $j\ge0$. The restriction has degree zero, so a nonzero
  section trivializes it by the length argument in
  Lemma~\ref{lem:null-primes}, even if $F$ is singular. After
  $1+L/3$ steps the
  remaining class intersects $F_1$ negatively, since
  $(B-jF)F_1=3L-9j$ and $F_1$ is nef. If $L<0$, the same
  argument gives vanishing without any subtraction.
\item
  For $L,S>0$, put $h=k+1$. Require
\begin{equation}\label{eq:adjoint}
   \begin{gathered}
   L\ge3|h|,\qquad h\ge-3S,\qquad 2LS>h^2,\\
     h\le0\quad\text{or}\quad 8LS\ge9h^2\quad\text{or}\quad
                         2LS\ge h^2+6Sh .
   \end{gathered}
\end{equation}
Then the residual estimate below gives $h^0_Y(B)=1+LS-k(k+1)/2$.
  Compare that integer directly with the required bound.
\end{itemize}

To justify the ray exclusion when $S=0$ and $k>0$, suppose
$B$ is effective. We have $FB=0$, so every prime summand $R$
satisfies $FP_R=FR=0$ by nefness. Each $P_R$ is nonzero future
causal, hence proportional to $F$. Lemma~\ref{lem:cusp}
gives $KR\le0$ for all the summands, contradicting $KB=k>0$.

These are the residual tests in the finite verifier. The bounds
in \eqref{eq:residualbound} suffice even when a residual system is special.
In the uniform tail, Section~\ref{sec:tail-2} bounds the fast residual for
$S=s-14>0$ by restriction to $F$, without requiring \eqref{eq:adjoint}.

\subsection{Positive residual coordinates}\label{sec:criteria-2}
The translation in \eqref{eq:translated-projection} is useful
when $L$ is large compared with $h$. We supplement it with
a direct test on prime curves to cover the smaller degrees.

\begin{lemma}[The residual dimension]\label{lem:residual}
Let $L,S,k$ be integers with $L,S>0$ and $B=B(L,S,k)$
an integral class. Put $h=k+1$.
If \eqref{eq:adjoint} holds, then $B-K$ is nef and big, and
$h^0_Y(B)=1+LS-k(k+1)/2$.
\end{lemma}
\begin{proof}
We have $B-K=P_B-hK$, with $P_B=(LF+SF_1)/3$ and
$(B-K)^2=2LS-h^2>0$. If $h\ge0$ and $2LS\ge h^2+6Sh$,
then $(P_B-hF)^2=2LS-6Sh\ge h^2$. Moreover
$P_B-hF=((L-3h)F+SF_1)/3$ is future causal because
$L-3h\ge0$ and $S>0$. Apply \eqref{eq:translated-projection}.

In the remaining cases let $R$ be a prime and put
$\kappa_R=KR$, $p_R=FR$, $q_R=F_1R$. Its projection $P_R$
is future causal. Thus $p_R,q_R$ are nonnegative integers and
$3P_BP_R=L p_R+S q_R$. We need $P_BP_R\ge h\kappa_R$.

If $P_R$ is null and $\kappa_R>0$, then $\kappa_R=1$ and
$p_R\ge1$ by Lemmas~\ref{lem:null-primes} and~\ref{lem:cusp}.
Thus $P_BP_R\ge L/3\ge h$. Still in the null case,
if $\kappa_R<0$ then $\kappa_R=-1$
by adjunction. For $p_R>0$ use $L/3\ge-h$, and for $p_R=0$
use that $P_R$ is an integral positive multiple of $F$, giving
$P_BP_R\ge3S\ge-h$.

If $P_R^2>0$, reverse Cauchy--Schwarz gives
$P_BP_R\ge\sqrt{2LS}\sqrt{P_R^2}$. We need only consider
$h\kappa_R>0$. By adjunction
$P_R^2\ge\kappa_R^2-\kappa_R-2$, and $P_R^2\ge2$ by parity.
If $\kappa_R<0$, the adjunction bound is at least
$\kappa_R^2$ for $\kappa_R\le-2$, and parity suffices
for $\kappa_R=-1$. Then $2LS>h^2$ gives the claim.

For $\kappa_R>0$ we have $h>0$ in the case under consideration.
We have already treated $2LS\ge h^2+6Sh$, so
\eqref{eq:adjoint} now requires $8LS\ge9h^2$. To use it,
observe that $4\kappa_R^2\le9P_R^2$ by parity for
$\kappa_R=1,2$ and by adjunction for $\kappa_R\ge3$, since
\[
 9(\kappa_R^2-\kappa_R-2)-4\kappa_R^2
               =(\kappa_R-3)(5\kappa_R+6)\ge0 .
\]
Thus $2LS\,P_R^2\ge h^2\kappa_R^2$, as required.

We have proved nefness of $B-K$, and its positive square gives
bigness. Kawamata--Viehweg vanishing gives $H^i(Y,B)=0$ for
$i>0$. Substituting $B^2=2LS-k^2$ and $KB=k$ in Riemann--Roch
gives the stated dimension.
\end{proof}

\begin{samepage}
\raystep{residual}{Completing the comparison for $D_\circ$}
For $T-G_s=B(22,2,5)$ we have $h=6$. The four tests in \eqref{eq:adjoint}
read $22\ge18$, $6\ge-6$, $88>36$ and $352\ge324$. By
Lemma~\ref{lem:residual} and its proof,
\[
       H^1(Y,T-G_s)=0,\qquad h(T-G_s)=1+44-15=30 .
\]
The restriction to $G_s$ is onto, so $h(T)=30+60=90$.
Multiplication by the equations of $80G_f+195G_s$ gives at
least $90$ sections of $D_\circ$ on $Y$.
\par\nopagebreak[4]
The inequalities \eqref{eq:sufficient} hold with $(t_f,t_s,e_f,e_s)=(262,60,52,38)$.
The \rayref{lower}{lower} and \rayref{upper}{upper} tests of
Section~\ref{sec:dual-4} give the two ranks used in Lemma~\ref{lem:two-ranks}.
Thus a general fast extension has $W_{f,79}=0$.
\rayref{period}{Section~\ref*{sec:finiteperiod}} gives $W_{s,194}=0$ and the slow
image of dimension $22$, while
\rayref{powers}{Section~\ref*{sec:residual}} gives $h(T-G_f)=0$. The subspace left
after the slow restriction therefore maps injectively to $H_f$.
The \rayref{zero}{moving-zero argument} applies to this very image.
In Proposition~\ref{prop:link} the successive dimensions are
\[
\begin{array}{ccccc}
 H^0(Y,T)&\supset&\mathcal R&\supset&
                 \{v\in\mathcal R:v|_{G_f}\in B_f\}\\
 90&\xrightarrow{\ -38\ }&52&\xrightarrow{\ -52\ }&0 .
\end{array}
\]
Equivalently, \eqref{eq:residualbound} gives $h^0_X(D_\circ)\le\max\{0,30+60-90\}=0$.
This proves injectivity in the opening question. Since the map is
square it also proves surjectivity.\par
\end{samepage}

\section{Uniform bounds and the remaining finite range}\label{sec:tail}
In the equal case the variance in \eqref{eq:continuous} vanishes.
We can replace the asymptotic error in \eqref{eq:rounding} by an
explicit bound. Completing the square in the canonical coordinate
controls the rounding error for all $m\ge60\,000$. For smaller
multiplicities \eqref{eq:slowchoice} guides a finite search.

\subsection{Two adjacent choices}\label{sec:tail-1}
The key is to round one coordinate while keeping the other
in a fixed interval of length two. A congruence then gives even
$a$ and leaves just enough freedom to separate the two elliptic
exponents.

\begin{proposition}[Uniform tail]\label{prop:tail}
If $m\ge60\,000$ and $(d,m)$ satisfies \eqref{eq:criticaldegree}, then
$h^0_X(d;m^{10})=[\chi(D)]_+$.
\end{proposition}
We begin the proof of Proposition~\ref{prop:tail} with the choice
of powers. The continuous solution in \eqref{eq:center} determines the
leading terms. With $\alpha=a_0$, $\beta=b_0$, $L=\ell_0m$ and
$c=\chi(D)/L$ we have
\[
 \chi(D)=1+\bigl(r\eta-(10-3r)/2\bigr)m+(\eta^2+3\eta)/2.
\]
In this strip the reference point $s_0$ of \eqref{eq:continuous}
is $c+O(1/m)$. Indeed $\|V\|=0$,
$B_D=\chi(D)-1=O(m)$ and $\bar\ell=L+75\eta/19$,
so $s_0=O(1)$ and $\ell(s_0,0)=L+O(1)$. Thus $s-c$
gives the leading term of $\delta/L$. We move the interval $[3.5,5.5)$ of
Section~\ref{sec:residual-3} up by $0.04$ to accommodate the
finite errors in \eqref{eq:cancellation} and \eqref{eq:fastbounds}.
Taking $3.54\le\omega=s-c<5.54$ leaves exactly two consecutive
integers $s$. For each, the congruence below enforces parity
and the half-open interval picks a unique representative
$\kappa$, since $3$ is invertible modulo $38$.
\begin{equation}\label{eq:twopowers}
 \begin{gathered}
 3\kappa\equiv s+45m-14d\pmod{38},\qquad
 -19\le t=\kappa+\tfrac12-12s/19<19,\\
 a=(s+45m-14d-3\kappa)/19,\qquad b=10m-3d-11a-\kappa .
 \end{gathered}
\end{equation}
Thus $a$ is even and $s,\kappa$ have precisely the meanings
of Section~\ref{sec:criteria}. Call a choice admissible if $s\le3$ or
$\kappa\ge-3(s-3)$. This is precisely the condition
$h\ge-3S$ for the slow residual when $S=s-3>0$.
At least one choice is admissible. Indeed, if the first
fails then $s\ge4$ and $-16\le\kappa\le-4$, using $t\ge-19$
for the lower bound. Passing to $s+1$ changes $\kappa$ by
$13$ modulo $38$ since $3\cdot13\equiv1\pmod{38}$.
As $t$ changes by this difference minus $12/19$, the
only possibilities are $13$ and $-25$ for the change of
$\kappa$. The decrease would take $t$ below $-19$, since
the failed choice has $t<-6$. The increase gives
$\kappa\ge-3$ for the next choice, which is admissible.

For $m<200\,000$ keep one admissible choice. For $m\ge200\,000$
keep both, adding $38$ to any inadmissible $\kappa$ and recomputing
$t,a,b$. Such a choice had $t\le-4+1/2-48/19<-6$, hence
$-19\le t<32$ after correction. Write $\Delta\kappa$ for the
difference of the two final values. It is congruent to $13$
modulo $38$, and $|\Delta\kappa-12/19|<51$, leaving only
$-25,13,51$. From \eqref{eq:twopowers} we obtain
\[
  \Delta a=(1-3\Delta\kappa)/19,\qquad
  \Delta b=(14\Delta\kappa-11)/19 .
\]
The slow powers therefore differ by $-19,9$ or $37$,
respectively, before taking absolute values.

Write $u=a-\alpha m$, $v=b-\beta m$, $w=\ell-L$. Then
\begin{equation}\label{eq:errors}
 u=(s-14\eta-3\kappa)/19,\quad v=(97\eta-11s+14\kappa)/19,\quad
 w=\eta-4u .
\end{equation}
In particular $t_s=3\ell-\kappa$ and $t_f=14\ell+4s-11\kappa$.
The cancellation which controls the rounding error is
\begin{equation}\label{eq:cancellation}
 \begin{aligned}
 \delta&=\omega L+1+sw-\kappa(\kappa+1)/2\\
       &=\omega L+9/8+sg-t^2/2,\qquad
           g=(75\eta-6)/19-4s/361 .
 \end{aligned}
\end{equation}
This explains the centering of the interval for $\kappa$.
Indeed $19w=75\eta-4s+12\kappa$, so the part of
$1+sw-\kappa(\kappa+1)/2$ involving $\kappa$ is
$-\kappa^2/2+(12s/19-1/2)\kappa$. Completing that square
leaves $-t^2/2$ plus a term independent of $\kappa$.
The rounding error is thus controlled by the length of the
chosen interval for $t$.

\subsection{The speed and the residual bounds}\label{sec:tail-2}
The total deficit $\delta$ is fixed once the powers are chosen.
Varying the speed divides it between the two curves. We aim for
a smaller fast deficit when $\delta$ is small, to keep a positive
slow deficit. When $\delta$ is larger we need more conditions
on the fast side to keep the slow deficit below $t_s$. Accordingly
we take $\Delta_{\mathrm{ref}}=0.838$ for $\delta<4L$ and $0.762$
otherwise. Section~\ref{sec:tail-3} verifies both choices. We first control
the rounding errors and the two residual dimensions.

The limiting values come from
\[
 \tau_*=\beta/\alpha,\quad G=(67r-212)/\alpha,\quad
 R_*=9+2G,\quad z_*=R_*/\tau_*^2 .
\]
Squaring the endpoints of $3.16227766016<r<3.16227766017$ gives
\begin{equation}\label{eq:tailconstants}
 \begin{gathered}
 0.00899076<\ell_0<0.00899077,\qquad 2.391021<\tau_*<2.391022,\\
 4.2623<\alpha/\ell_0<4.2624,\qquad 10.1913<\beta/\ell_0<10.1914,\\
 0.039822<\tau_*-R_*<0.039824,\qquad 0.41126565<z_*<0.41126566 .
 \end{gathered}
\end{equation}
The speed $\bar z$ giving $\Delta^0=\Delta_{\mathrm{ref}}$
need not have the required denominator. We move slightly to its
right, choosing a rational speed of reduced denominator greater
than $b$ in
\begin{equation}\label{eq:speedchoice}
 \bar z<z<\bar z+10^{-9}/a,\qquad
 \bar z=\frac{9+2(e-\Delta_{\mathrm{ref}})/(a-1)}{\tau^2},\qquad \tau=b/a .
\end{equation}
This is possible because only finitely many rationals in the
interval have denominator at most $b$. We verify positivity of
the proposed powers and the effect of this displacement together.
The error terms to control are
\[
 E_\tau=v-\tau_*u,\quad E_R=2(67\eta-\Delta_{\mathrm{ref}}-G(u-1)),\quad
 E_z=E_R-2z_*\tau_*E_\tau,\quad \nu=3w-\kappa .
\]
For clarity, all the endpoint estimates needed here are listed
together. The two rows use $-19\le t\le t_{\max}$ and the indicated
lower bounds on $L$. The entries after the first two columns
bound absolute values from above.
\[
\begin{array}{cc|rrrrrrrr}
 t_{\max}&L>&u&v&w&E_\tau&E_R&E_\tau-E_R&E_z&\nu\\ \hline
 19&539&4.7&18&19&22&23.3&44&64&18.3\\
 32&1798&6.8&27&27&36.3&34.3&70&104&30
\end{array}
\]
These are affine bounds. To reproduce them, substitute
\[
 s=\frac{r\eta-(10-3r)/2}{\ell_0}+\omega+\epsilon_\chi,\qquad
 \epsilon_\chi=\frac{1+(\eta^2+3\eta)/2}{L}\in[0,0.003]
\]
and $\kappa=t-1/2+12s/19$ in \eqref{eq:errors}.
After substitution each of the eight entries is affine in
$\eta,\omega+\epsilon_\chi,t,\Delta_{\mathrm{ref}}$.
We may bound them on the larger box in which these four
quantities vary independently over
$[0,r-3]$, $[3.54,5.543]$, $[-19,t_{\max}]$, $[0.761,0.84]$.
For example, $19u=-17s/19-14\eta-3t+3/2$, so the upper
bound uses the lower endpoints for the first three coordinates.
For the differences $E_\tau-E_R$ and $E_z$ we combine terms
before taking endpoints, retaining their cancellation.
This also gives $-25\le s\le34$ by integrality,
$-0.062<g<-0.030$ and hence $-1<9/8+sg<2.68$.

In particular $4.252<a/L<4.272$ and $10<b/L<10.3$, with
$a>2290$, $b>5400$. For $n=b-1,b$,
\[
 |J_n-(73-23r-2\beta)m|<60,\qquad |n-\beta m|\le28 .
\]
Since $0.08435<73-23r-2\beta<0.08436$ and $0.09162<\beta<0.09163$,
we have $J_n\ge3$ and $J_n/10\le n\le10J_n$. Below $200\,000$
the additional bound $J_n<17\,000$ lets us use the first test
in Proposition~\ref{prop:effective-ell}. From $200\,000$ on we
have kept both choices of powers. Their slow powers differ
by $9,19$ or $37$ in absolute value, within the
separation range of the second test. We need only one of
them to succeed, so we check the other conditions for both.

For the speed bounds first use $\tau-\tau_*=E_\tau/a$
and the row-specific lower bound
$a>4.2623L-|u|$ to obtain $2.381<\tau<2.402$.
Thus $\epsilon_z=a\tau^2(z-\bar z)$ satisfies
$0<\epsilon_z<6\cdot10^{-9}$. We have the exact identities
\[
 \begin{aligned}
 a(\tau-\tau_*)&=E_\tau,\\
 a(R_z-R_*)&=E_R+E_R/(a-1)+\epsilon_z,\\
 a\tau^2(z-z_*)&=E_z+E_R/(a-1)-z_*E_\tau^2/a+\epsilon_z
 \end{aligned}
\]
To see the last two identities, substitute
$e=G(a-u)+67\eta$ in \eqref{eq:speedchoice} and use
$R_z=z\tau^2$. Expanding $\tau^2-\tau_*^2$ leaves the
quadratic error $E_\tau^2/a$ after multiplication by $a$.
In particular one may bound the displacement directly by
\[
 |z-z_*|\le
 \frac{|E_z|+|E_R|/(a-1)+0.412 E_\tau^2/a+\epsilon_z}
      {a(2.381)^2}.
\]
Using the two rows separately, together with \eqref{eq:cancellation}
and the formulas for $t_s,t_f$, gives
\begin{equation}\label{eq:tailwindow}
 \begin{gathered}
 2.381<\tau<2.402,\qquad 0.020<\sigma<0.060,\\
 0.4063<z<0.41624,\qquad
 \Delta_{\mathrm{ref}}-10^{-8}<\Delta^0<\Delta_{\mathrm{ref}},\\
 3.20<\delta/L<5.545,\quad 2.964<t_s/L<3.036,\quad t_f/L>12 .
 \end{gathered}
\end{equation}
For instance $|\sigma-(\tau_*-R_*)|$ is at most
$(|E_\tau-E_R|+|E_R|/(a-1)+\epsilon_z)/a$, and the first lower
bound for $\delta/L$ uses $3.54-181.5/539>3.20$.
The choice of speed gives
\[
  \Delta_{\mathrm{ref}}-\Delta^0
   =\frac{a-1}{2a}\epsilon_z\in(0,3\cdot10^{-9}).
\]
Also $t_f-14L=14w+4s-11\kappa$. In the two rows of the
table, $|\kappa|\le40,53$ respectively by \eqref{eq:twopowers}. Thus
$14|w|+4|s|+11|\kappa|<2L$ in each row, proving $t_f/L>12$.
Together these bounds give \eqref{eq:uniformwindow} and
$1<a-zb=a\sigma/\tau<a/2$.

\guide{Bounding the residuals}
For the fast term of \eqref{eq:residualbound} the coordinate $S=s-14$ determines
how much we have to prove. If $S<0$ there are no sections by
nefness of $F$. If $S=0$ the elementary degree-zero bound
$1+\lfloor(\ell-4)/3\rfloor$ is less than $H_D$, since
$c>8.46$ and $\ell\le L+27$. For $S>0$ subtract $F$
until the intersection with $F_1$ becomes negative.
Each restriction has degree $3S$, independent of the step
since $F^2=0$. The integral Cartier curve $F$ has arithmetic
genus one, so the Serre dual of a positive-degree line has
negative degree. Thus each restriction contributes at most
$3S$ sections by Riemann--Roch. There are at most
$1+\lfloor(\ell-4)/3\rfloor$ steps. The total cost is at most
$S(\ell-1)\le S(L+26)<H_D$, since $S\le20$, $L>539$ and
$c=s-\omega>S+8.46$.

For the slow residual put $S=s-3$. If $S<0$, nefness of $F$
gives vanishing and the allowance $H_D+\delta-t_s$ is positive
by \eqref{eq:tailwindow}. Otherwise $0\le S\le31$. Take $C=20$
in the first row of the table and $C=33$ in the second.
By \eqref{eq:twopowers}, including the correction in the second row,
\[
 -19\le\kappa+\tfrac12-12(S+3)/19<C-1,
 \qquad\text{hence}\qquad -17\le\kappa\le C+S
\]
by integrality. For $S\ge1$ the same estimate works in both rows,
even at $s=4$. Indeed
\[
 \kappa^2\le(C+S)^2=(C+1)^2S-(S-1)(C^2-S)\le(C+1)^2S.
\]
Since $\ell>520$ or $\ell>1771$ respectively,
$9(C+1)^2<8\ell$. Thus $9\kappa^2<8\ell S$,
$3|\kappa|\le192<\ell$ and $\kappa\ge-3S$ by admissibility.
Lemma~\ref{lem:residual} applies with $(L,h)=(\ell,\kappa)$
and gives the dimension $\chi(D)+\delta-t_s$.

At $S=0$ we have $\chi(D)=(3-\omega)L\le-0.54L$.
Computing $\chi(T-G_s)$ in the two ways gives
\[
 \delta-t_s=1-\chi(D)-\tfrac12\kappa(\kappa-1)
 \ge1+0.54L-\tfrac12 C(C-1)>1+\ell/6 .
\]
For the last inequality use $\ell<L+27$ and $L>539$ or
$L>1798$, respectively. As in Section~\ref{sec:criteria}, subtract
$F$ successively. A degree-zero restriction has a section
only when it is trivial, and then contributes just one.
Consecutive restrictions differ by $\calO_F(-F)$, which
is nontrivial by Lemma~\ref{lem:null-primes} and its proof.
At most one of each consecutive pair can therefore contribute.
Here $\ell/3$ is integral, so the $1+\ell/3$ restrictions
cost at most $\lceil(1+\ell/3)/2\rceil=1+\lfloor\ell/6\rfloor$
sections. This is within the preceding allowance.

\subsection{One floor-sum estimate}\label{sec:tail-3}
It remains to split the total deficit between the two curves.
We approximate $z$ by one of eight rationals and compare
fractional parts in blocks of the corresponding denominator.

\begin{proof}[Conclusion of the proof of Proposition~\ref{prop:tail}]
For $q'>1$, $\gcd(p',q')=1$ and any real $z$ let
$\varepsilon_b(z)=b^{-1}\sum_{j=1}^b\{jz\}-1/2$. Then
\begin{equation}\label{eq:discrepancy}
 |\varepsilon_b(z)|\le
 \frac{1}{2q'}+\frac{q'-1}{2}\left(|z-p'/q'|+\frac1b\right).
\end{equation}
To see this, start a block of length $q'$ at any phase.
With step $p'/q'$ its fractional parts are a translate of
the grid of spacing $1/q'$, so their mean is within $1/(2q')$
of $1/2$. For $z\ge p'/q'$, align the two grids at the
first index to get an upper bound from $\{x+y\}\le\{x\}+y$
for $y\ge0$. Align them at the last index to get a lower
bound from $\{x-y\}\ge\{x\}-y$. Reverse the endpoints for
$z<p'/q'$. In either case the mean displacement is bounded by
\[
  \frac{|z-p'/q'|}{q'}\sum_{i=0}^{q'-1}i
          =\frac{q'-1}{2}|z-p'/q'|.
\]
The last incomplete block has fewer than $q'$ terms, each
within $1/2$ of the target mean. It contributes at most
$(q'-1)/(2b)$ to the total error.

On the range of $z$ in \eqref{eq:tailwindow} we have $|\varepsilon_b(z)|\le0.035$.
Indeed the intervals of radii
$(0.070-1/q')/(q'-1)-1/5400$ about the successive centers
\[
 \frac{24}{59},\quad\frac{20}{49},\quad\frac9{22},\quad
 \frac{23}{56},\quad\frac7{17},\quad\frac{19}{46},\quad
 \frac{17}{41},\quad\frac{47}{113}
\]
overlap and cover $[0.4063,0.41624]$ by comparing endpoints.
For either choice of $\Delta_{\mathrm{ref}}$, put
$c_0=1.5-\Delta_{\mathrm{ref}}$ and $E_0=2.402\cdot0.035$.
The deficit identity \eqref{eq:fastidentity} gives
\[
 c_0-\tfrac{0.060}{2}(1+1/2.381)-E_0
       <e_f/a<c_0+10^{-8}+E_0 .
\]
Here the term involving $\sigma$ is nonpositive, so it can
be omitted for the upper bound. Multiplying by $a/L$ gives
\begin{equation}\label{eq:fastbounds}
 \begin{array}{c|cc}
 &\delta<4L&\delta\ge4L\\ \hline
 e_f/L &(2.27,3.19)&(2.59,3.52)
 \end{array}
\end{equation}
by \eqref{eq:tailwindow} and $4.252<a/L<4.272$. Both columns give $0<e_f<a$
and $e_f<\delta$. To see the effect of choosing two targets,
the upper bounds on $e_s/L=(\delta-e_f)/L$ are respectively
$4-2.27$ and $5.545-2.59$. Both are below $2.964<t_s/L$.
Consequently $0<e_s<t_s<b/2$ and \eqref{eq:sufficient} holds. Combining these
estimates with the elliptic choice of Section~\ref{sec:tail-2} proves the
required comparison.
\end{proof}

\begin{samepage}
\raystep{tail}{The next map in the same Pell sequence}
The next step from $D_\circ$ in the recurrence of Section~\ref{sec:intro-1}
gives $(d,m)=(253\,074,80\,029)$. Here $d^2>10m^2$ and
$(d+3)^2<10(m+1)^2$, so the pair lies in the strip. Since
$m\ge60\,000$, Proposition~\ref{prop:tail} proves the new map
is an isomorphism.\par
\end{samepage}

\subsection{Finite proposals and their verification}\label{sec:tail-4}
Below the uniform threshold we generate at most twenty-four
triples for each pair in the strip. A separate pass checks
the recorded choices against Section~\ref{sec:criteria}. All unassigned pairs
go to the sextic calculation in Section~\ref{sec:small}.

\begin{proposition}[Intermediate multiplicities]\label{prop:middle}
Of the $9\,736$ pairs satisfying \eqref{eq:criticaldegree} with $1\le m<60\,000$,
the rule below certifies $9\,237$ by Section~\ref{sec:criteria}. These include
all $8\,408$ pairs with $8184\le m<60\,000$. They have
$h^0_X(d;m^{10})=[\chi(D)]_+$.
\end{proposition}
\begin{proof}
For each $m$ put $d=\lfloor\sqrt{10m^2}\rfloor+1$, retaining it
exactly when $(d+3)^2<10(m+1)^2$. There are at most twenty-four trials
per retained pair. Use
\[
 \begin{gathered}
 a=2\lfloor(45m-14d+19)/38\rfloor+2j,\quad -2\le j\le1,\\
 C=(a+x)(a+x+1)+a(11-9a-2e),\\
 b=a+x+\left\lfloor\sqrt{[C-\lfloor7a/5\rfloor]_+}\right\rfloor+i,\quad
 i=0,1 .
 \end{gathered}
\]
Skip $a<2$ or $b<2$. At $j=0$ we start with the nearest
even integer to the value at $s=\kappa=0$ in \eqref{eq:lattice}.
To see the choice of $b$, write \eqref{eq:slowchoice} as
$2\delta=C-t_s(t_s-1)$. The limit $e_f/a\to0.6957\ldots$
in \eqref{eq:limits} suggests trying $2\delta$ near $7a/5$
at the low end of the possible deficits. The two trials for
$t_s$ allow for rounding the square root and for the linear
term in $t_s(t_s-1)$. This is a search rule only. Take
$\bar z$ in \eqref{eq:speedchoice} for
$\Delta_{\mathrm{ref}}=0.762,0.620,0.880$. The three values only propose speeds.
Section~\ref{sec:criteria} checks the actual reduced fraction in each case. Write it as $P/Q$ with
$Q=1000(a-1)b^2$ before reduction. Use $z=\bar z$ if its
reduced denominator exceeds $b$. Otherwise add $1/(Q(b+1))$.
For $1\le i\le b$ this increases $i\bar z$ by strictly
less than $1/Q$. Its fractional part before the change is
a multiple of $1/Q$, so no floor changes and all ties are
removed. A reduced denominator at most $b$ would give a tie
at the index equal to that denominator. This proves the
denominator condition for the displaced speed.

The program \texttt{verify-center-effective-parameters.py} first
gives priority at $0.762$ to trials in \eqref{eq:uniformwindow}
with $\tau\le2.412$ and $\sigma\ge0.01$, then tries the rest.
These last two cutoffs only specify the order of search.
It checks each accepted triple as in Section~\ref{sec:criteria}, using
$N_0=17\,000$ for both exponents. Of the $9\,237$ accepted
triples, $8\,528$ lie in \eqref{eq:uniformwindow}. The other $709$
pass the single sorted comparison of Section~\ref{sec:dual-4}
with $\mu_4=1$.

For $4\,219$ of the accepted triples the separate slow test
in degree $b-1$ is unnecessary. Indeed the residual test still
passes with the bound on $h(T-G_f)$ reduced from $[\chi]_+$
to $[\chi]_+-(t_s-e_s)$. Apply the estimate following
Proposition~\ref{prop:link}. The replay records the count.
The common exponent check already gives both slow ranks
throughout, so this observation requires no case distinction
in the proof.

One can also check all $9\,237$ recorded triples by the sorted
comparison alone. Use $\mu_4=1$ except at
$m=13\,945,14\,093,14\,216,28\,938,29\,924$, where $\mu_4=0$
works. In $22$ cases the lower source dimension exceeds the
sum of the column Euler characteristics. The correction
$\eta_0$ in Proposition~\ref{prop:sorted} accounts for this.
All operations are integral or rational. For example to sum
$\lfloor(Pj+R)/Q\rfloor$ over $0\le j<n$, first divide
$P,R$ by $Q$ and sum the integral linear part. For the
remainders $0\le P,R<Q$ write $Pn+R=Qn'+R'$, $0\le R'<Q$.
Count the pairs with $0\le j<n$ and $1\le i\le(Pj+R)/Q$.
When $n'=0$ there are none. Otherwise $P>0$, and for
$1\le i\le n'$ the number of allowed $j$ is
\[
 n-\left\lceil\frac{Qi-R}{P}\right\rceil
   =\left\lfloor\frac{Q(n'-i)+R'}{P}\right\rfloor .
\]
Summing reduces the denominator from $Q$ to $P$, as in
the Euclidean algorithm. The file \texttt{parameters.tsv}
records the chosen triples for a second pass that omits the search.
The program regenerates the file without taking it as input. For the counts
above the order of $j$ is $0,1,-1,-2$, that of $i$ is $1,0$,
and $\Delta_{\mathrm{ref}}$ is the outer loop, subject to the
priority just specified. The $499$ unassigned pairs all have $m\le8183$.
They are treated next.
\end{proof}

\begin{samepage}
\raystep{proposal}{Recovering the powers and speed for $D_\circ$}
Choosing $i=j=0$ gives
\[
    a=2\lfloor1552/38\rfloor=80,\quad C=3720,\quad
    b=135+\lfloor\sqrt{3720-112}\rfloor=195 .
\]
The proposal $\Delta_{\mathrm{ref}}=0.762$ gives $z=5\,871\,232/15\,019\,875$
in \eqref{eq:speedchoice}.
This is the entry in \texttt{parameters.tsv} used from Section~\ref{sec:comparison}
onwards. It is one of the $709$ direct comparisons. Thus $D_\circ$ is one of the $829$ small pairs already
settled by Proposition~\ref{prop:middle}. For $2D_\circ$ the row
$(4214,13\,326,0,0,0,0)$ records no choice. It passes to Section~\ref{sec:small}
among the remaining $499$.\par
\end{samepage}

\section{The remaining multiplicities and the proof for equal weights}\label{sec:small}
Of the $9\,736$ pairs below the uniform threshold,
Proposition~\ref{prop:middle} treats $9\,237$, including $829$
of the $1\,328$ pairs with $m\le8183$. For the remaining $499$
pairs we change the degeneration. We return to the ten
nodes of a rational sextic. A twist on the ruled component
records the leading terms at the nodes. An elementary change
of the ruling then lowers the base degree, leaving a matrix
small enough for exact elimination.

Work in characteristic zero at ten very general points. Write \[
 D=D(d;m^{10}),\quad \chi=\binom{d+2}2-10\binom{m+1}2,
 \quad \alpha=\sqrt{10},\quad K=D(-3;-1^{10}).
\]
We derive the matrix once. A cyclic symmetry handles $495$
pairs and a translation of the parameter handles the other four.
In this section $X$ in a polynomial is an affine
coordinate on the normalization, while $h^0_X(D)$ still refers
to the very general surface.

\subsection{Two changes of variables}\label{sec:small-1}

In the strip of Section~\ref{sec:strip} two integral changes of coordinates
isolate the numbers that control the size of the matrix. The first
records the old restriction from Section~\ref{sec:ell-6}. The second gives
its reduced base degree. Set \[
 \begin{gathered}
  r=19d-60m,\qquad x=19m-6d,\\
  r_2=19r-60x=721d-2280m,\quad x_2=19x-6r=721m-228d .
 \end{gathered}
\] The inverse gives $d=19r+60x,\ m=6r+19x$, the canonical intersection
is $\kappa=10m-3d=3r+10x$, and \[
 \alpha x<r<\alpha x+\alpha+3,\qquad
             \chi=1+r(r-3)/2-5x(x+1).
\] Indeed $r-\alpha x=(19+6\alpha)(d-\alpha m)$ and
$(19+6\alpha)(\alpha-3)=\alpha+3$. In particular $x\ge0$, since
$x=(19-6\alpha)m-6(d-\alpha m)>-1$. Also $r>0$ and
$r_2=19r-60x>0$ since $19\alpha>60$. Define
\begin{equation}\label{eq:sexticdata}
 \begin{gathered}
 s=\lfloor r/6\rfloor,\quad \varpi=r-6s,\quad h=2s,\quad
 q=\kappa+s=\lfloor d/6\rfloor,\\
 t=x+h=2q-m,\qquad u=h-x=2h-t,\qquad
 p=q-20x=\lfloor r_2/6\rfloor .
 \end{gathered}
\end{equation}
All of $d,r,r_2$ have residue $\varpi \in\{0,\ldots,5\}$ modulo six. In
particular \[
                 h+2p-20u=6\varpi ,\qquad u-2p=x_2.
\] The remaining test uses a marked surface independent of the paired
curves of Section~\ref{sec:geom}.

\subsection{The small matrix}\label{sec:small-2}
We state the matrix before deriving it. Its columns come from
an expansion along a graph. One group of rows enforces a degree
bound and the other matches leading terms on the two branches
of each node.

Choose a rational plane sextic with ten ordinary nodes, given by three
polynomials $\Phi=(\Phi_0,\Phi_1,\Phi_2)$ of homogeneous degree six on
the normalization. Use an affine normalization coordinate $X$ in which
the twenty preimages $a$ of nodes are finite and nonzero with distinct
squares. Assume $\Phi_0(a)\ne0$ throughout. For the monic product and
the twenty constants put \[
                  P(X)=\prod_a(X-a),\qquad
                 c_a=\left(\frac{P(-a)}{2aP'(a)}\right)^2 .
\] Use unknown polynomials $U_j(X)$, $0\le j\le p$, with \[
 \deg U_j\le \min(6\varpi +38j,\ h+2(p-j)),\qquad
                          v_j=[u-2j]_+ .
\] Form
\begin{equation}\label{eq:sexticmatrix}
              \mathcal F'(X,z)=\sum_{j=0}^p P(-X)^{v_j} U_j(X)(z-X^2)^j .
\end{equation}
Impose the following homogeneous linear equations.

\begin{itemize}
\item
  Require $\deg_X \mathcal F'\le h$. For the coefficient of $z^i$ the only
  excessive degrees to test are $h+1,\ldots,h+2(p-i)$.
\item
  For each of the ten pairs $a,b$ require equality $J_a(\vartheta)=J_b(\vartheta)$,
  where
\begin{equation}\label{eq:sexticjets}
   J_a(\vartheta)=\frac{(1+c_a \vartheta)^h}{P(-a)^u\Phi_0(a)^\varpi}\,
          \mathcal F'\left(a\frac{1-c_a \vartheta}{1+c_a \vartheta},a^2\right).
\end{equation}
It suffices to compare coefficients
  $0,\ldots,\min(h,\lfloor t/2\rfloor)$. Formula \eqref{eq:sexticjets} can be computed
  modulo the next power of $\vartheta$ before imposing the degree equations.
\end{itemize}

\begin{proposition}[The sextic matrix]\label{prop:small} The dimension of the solution space of
\eqref{eq:sexticmatrix}--\eqref{eq:sexticjets} is an upper bound on $h^0_X(D)$. Consequently a
nullity at most $[\chi]_+$ proves exact interpolation. The total number
of rows is at most \[
        p(p+1)+10(1+\min(h,\lfloor t/2\rfloor)).
\] The number of columns is at most $(p+1)(6\varpi +1+19p)$. For example,
throughout the strip with $m\le25\,000$, $p\le28$ since
$6p\le(721\alpha-2280)m+721(\alpha-3)$. No test of the plane matrix of
order $5m(m+1)$ is needed when this certificate succeeds.
\end{proposition}

\subsection{One twist in the Coble family}\label{sec:small-3}

We begin the proof of Proposition~\ref{prop:small} by showing
that one twist makes the restriction to the ruled component
injective on extending sections. We then compute the weighted
conditions imposed there by the exceptional curves.

Let $X_0$ be the blow-up of the ten nodes and $\Gamma$ the strict transform
of the sextic, of class $-2K$. Apply Lemma~\ref{lem:normal} to the base-point-free
pencil $(y^2,1)$ on its normalization, with quotient $(1,-y^2)$.
The central components are $X_0$ and
$W=\PP^1_y\times\PP^1_z$ with seam $z=y^2$.

Twist the marked bundle by $-qW$ for the \emph{single fixed}
$q$ in \eqref{eq:sexticdata}. On the old component this
subtracts $q\Gamma$, leaving plane degree $d-6q=\varpi$
and exceptional coefficients $2q-m=t$. On the ruled component
the pullback has bidegree $(D\Gamma,0)=(-2\kappa,0)$ and
$\calO_W(-W)=\calO_W(2,1)$. Thus the two restrictions are
\[
     \calO_{X_0}\left(\varpi H+t\sum E_i\right),\qquad
                         \calO_W(h,q),
\]
since $2(q-\kappa)=2s=h$. This choice of $q$ is the largest
one leaving nonnegative plane degree on $X_0$. It will ensure
that the ruled restriction detects the entire reduction.

Take the module of global sections of this twisted bundle
over the DVR. It is free of generic rank, and reduction modulo the
uniformizer injects into the central global sections by the exact sequence
of the principal special fiber. The generic rank is at least the very
general rank, even if our chosen motion has special generic point. No
normalization requiring both central restrictions to be nonzero is used
here.

The restriction of this reduction to $W$ alone is injective. Indeed if
the section is zero there, its restriction to $X_0$ vanishes on $\Gamma$,
and the remaining plane degree is $\varpi -6<0$. Denote the ruled restriction
by $\mathcal F(y,z)$, of bidegree at most $(h,q)$.

\guide{Weighted coefficients and their frames}
At each of the twenty contacts $(a,a^2)$ we have, for an indeterminate
$\vartheta$,
\begin{equation}\label{eq:weightedframe}
  \mathcal F(a+w,(a+w)^2+\vartheta w^2)=w^t A_a(\vartheta)+O(w^{t+1}),\qquad
  \frac{A_a(\vartheta)}{P'(a)^t\Phi_0(a)^\varpi}
      =\frac{A_b(\vartheta)}{P'(b)^t\Phi_0(b)^\varpi}
\end{equation}
for the two contacts of the same exceptional curve. The first equality
expresses order at least $t$ in weights $(1,2)$ on $(y-a,z-y^2)$, so
$\deg A_a\le\lfloor t/2\rfloor$.

Here is a verification including the comparison of frames. In the total
space let $U$ lift a local equation for $E_i$ on $X_0$ and let $V$
cut out $X_0$. Give $U,V$ weights one and two, respectively.
An admissible change replaces $U$ by $cU+gV$ and $V$ by $dV$
with $c,d$ units. Each use of $gV$ in place of $U$ raises
the weight. Consequently, once all smaller weights vanish,
the coefficients at a fixed weight transform separately, by
the appropriate powers of the two units restricted to $E_i$.
At weight $\ell$ the coefficient of $U^{\ell-2k}V^k$ is
therefore a section on $E_i$ of the line
\[
     \left(\varpi H+t\sum_j E_j-(\ell-2k)E_i+k\Gamma\right)|_{E_i}.
\] Here $\calO(-X_0)|_{X_0}=\calO(\Gamma)$ because the
special fiber $X_0+W$ is principal. Since $E_i^2=-1$ and
$\Gamma E_i=2$, the degree is $-t+(\ell-2k)+2k=\ell-t$,
independent of $k$. Starting at weight zero, each coefficient
with $\ell<t$ is thus a section of a negative-degree line on
$E_i\simeq\PP^1$ and vanishes. At $\ell=t$ each coefficient
is constant in a global trivialization. The induction takes
place on a section of the total family before reduction.
It therefore applies even if one central restriction vanishes.

Write $Q_i(y)=(y-a)(y-b)$. On $\Gamma$ use the standard affine frames of
$\calO(2)$ with canonical sections $Q_j$ for the exceptional line
bundles and of $\calO(6)$ for $H$ with the first coordinate
section $\Phi_0$. On $W$ the linear part of $V$ at the graph in the
induced frame of $\calO_\Gamma(\Gamma)$ is $z-y^2$ up to one common scalar.
In fact, with normal coordinates $(w_0,w_1)$ of $\calO(-2)^2$,
the parameter has first normal term $w_0-y^2w_1$. In the blow-up chart
$w_0=zw_1$, division by $w_1$ gives this graph equation. On the
subline $w_1$ is the chosen normal coordinate of $\Gamma$ in $X_0$. All
the graph identifications of line bundles of equal degree in these frames
are up to scalars independent of the point of $\Gamma$.

At weight $t$ the coefficient line is the restriction to $E_i$ of \[
                  \varpi H+t\sum_{j\ne i}E_j+k(2E_i+\Gamma).
\] To compare values at the two ends we need one
trivialization of $2E_i+\Gamma$ on $E_i\cup\Gamma$.
The ten-dimensional vector space of cubics has a nonzero
member through the other nine nodes. The sextic is integral,
so B\'ezout gives total intersection $3\cdot6=18$. Each of
the nine nodes contributes at least two, exhausting the
intersection. The cubic misses the tenth node, has multiplicity
one at each of the nine and meets neither branch there
tangentially. Its strict transform, of class $E_i-K$, therefore
misses both $\Gamma$ and $E_i$. Squaring its section gives the
required trivialization since $2(E_i-K)=2E_i+\Gamma$. This
uses only the nodal sextic hypothesis. On $\Gamma$ the product
frame for $2E_i+\Gamma$ has degree $2\cdot2-4=0$, so the
squared section is a nonzero constant in this frame. The
remaining factors on $E_i$ are trivialized by the indicated
line and exceptional sections, which do not vanish there.

At the end $a$, write $y=a+w$. The equation of $E_i$
on $\Gamma$ has linear term $Q_i'(a)w$ in the chosen frame.
The graph equation on $W$ becomes $\vartheta w^2$ up to the
common scalar above. Thus $U^{t-2k}V^k$ contributes to
$w^t\vartheta^k$ with factor $Q_i'(a)^{t-2k}$ up to a
constant independent of the end. Including the other
trivializations, the coefficient of $\vartheta^k$ in
$A_a(\vartheta)$ is a common scalar times
\[
          Q_i'(a)^{t-2k}\Phi_0(a)^\varpi
                             \prod_{j\ne i} Q_j(a)^t .
\]
The scalar may depend on $i,k$, but is common to $a,b$. Division
by the denominator in \eqref{eq:weightedframe} leaves precisely the frame factor
\[
 \frac{Q_i'(a)^{t-2k}\prod_{j\ne i}Q_j(a)^t}{P'(a)^t}
 =Q_i'(a)^{-2k}=Q_i'(b)^{-2k}
\]
because $P=\prod_jQ_j$ and $Q_i'(b)=-Q_i'(a)$. This gives
\eqref{eq:weightedframe} coefficient by coefficient. For
$k=0$ this is exactly the matching to the plane. Indeed the weighted
order first lets one divide $\mathcal F(y,y^2)$ by $P(y)^t$. Its degree is at
most $h+2q-20t=6\varpi$ after division. The indicated ten value comparisons
say that the resulting section descends to the nodal sextic in degree
$\varpi$. All such sections come from plane forms by
$H^1(\PP^2,\calO(\varpi -6))=0$, with no kernel since $\varpi <6$. In
particular one should not count the ten equations at $k=0$ as
independent for small $\varpi$.

\subsection{The second degree reduction}\label{sec:small-4}
\begin{proof}[Conclusion of the proof of Proposition~\ref{prop:small}]
We transfer the weighted condition at $y=a$ to the opposite
point $X=-a$ of the same fiber. At each of the twenty fibers
the substitution changes the required order from $t$ to
$[2h-t]_+$. At the same time it replaces the base degree $q$
by $p=q-20x$. This explains why the smaller degree in \eqref{eq:sexticdata}
occurs in the matrix.

Split the monic polynomial by parity and put \[
 \begin{gathered}
 P(y)^2=A(y^2)+yB_1(y^2),\quad
 S_0=A(z)+y B_1(z),\quad S_1=z B_1(z)+y A(z),\\
                       P_2(z)=\prod_a(z-a^2).
 \end{gathered}
\] Both $S_i$ have bidegree $(1,20)$ in homogeneous coordinates. Their
coefficient matrix on the first ruling has determinant \[
       A(z)^2-zB_1(z)^2=P_2(z)^2,\qquad
                        P_2(y^2)=P(y)P(-y).
\] On the graph $(S_0,S_1)=P(y)^2(1,y)$. Regarding a polynomial in $X$
of degree at most $h$ as a homogeneous form $\mathcal F'_{\mathrm{hom}}(1,X,z)$ of
degree $h$, use the change
\begin{equation}\label{eq:transform}
       \mathcal F(y,z)=P_2(z)^{-u}\mathcal F'_{\mathrm{hom}}(S_0,S_1,z).
\end{equation}
Over the generic point of the $z$-line this is invertible. Its degree
in the base gives $q=p+20h-20u$. Away from the twenty fibers of the
determinant it therefore identifies regular sections of bidegrees
$(h,q)$ and $(h,p)$, including at infinity by homogenization.

\guide{The local orders at opposite points}
At $z=a^2$, write $\zeta=z-a^2$ and take the root $\psi^2=z$,
$\psi(0)=a$ in the completed local ring. In the homogeneous linear bases
corresponding to $e=y-\psi,\ f=y+\psi$ and $e'=X-\psi,\ f'=X+\psi$,
substitution of $(S_0,S_1)$ gives \[
          e'\longmapsto P(-\psi)^2 e,\qquad
          f'\longmapsto P(\psi)^2 f .
\] For example,
$S_1-\psi S_0=(A(z)-\psi B_1(z))(y-\psi)=P(-\psi)^2 e$.
These bases are invertible since $2a\ne0$. Moreover
$\psi-a=\zeta/(\psi+a)$ has order one, so $P(\psi)$ has
order one while $P(-\psi)$ is a unit. The factor $P_2(z)$
also has order one since the squared contacts are distinct.
Write $b_j,d_j$ for the local coefficients of $e^jf^{h-j}$
in $\mathcal F$ and $(e')^j(f')^{h-j}$ in $\mathcal F'$,
respectively. The diagonal substitution gives \[
       \operatorname{ord}_\zeta b_j
          =\operatorname{ord}_\zeta d_j+2(h-j)-u
          =\operatorname{ord}_\zeta d_j+t-2j.
\] At the old point $a$ the weights are one on $\zeta$ and two on
$e/f$. This follows since $e=-(z-y^2)/(y+\psi)$, while $\zeta$ has
nonzero linear term in $y-a$ along the graph. Hence regularity and
weighted vanishing on the old side mean precisely \[
 \operatorname{ord}_\zeta b_j\ge\max(0,t-2j)
 \quad\Longleftrightarrow\quad
 \operatorname{ord}_\zeta d_j\ge\max(0,u-2(h-j)).
\] Indeed the transformed bound on $d_j$ is
$\max(0,t-2j)-(t-2j)=\max(0,2j-t)$, and $2j-t=u-2(h-j)$.
At $X=-a$ it is $f'$ that vanishes, with $e'$ a unit.
The exponent in the local variable $f'/e'$ is therefore
$h-j$. This is regularity and weighted order at least
$[u]_+$ at the \emph{opposite} point $X=-a,z=a^2$, with
weights one and two on $X+a,z-X^2$. The calculation also
covers $u\le0$, when regularity alone remains.

Expand a section of bidegree $(h,p)$ uniquely in $z-X^2$.
Replacing $z$ by $(z-X^2)+X^2$ shows that its coefficient
at exponent $j$ has degree at most $h+2(p-j)$ in $X$.
At $X=-a$ this coefficient must vanish to order
$v_j=[u-2j]_+$. The twenty factors $X+a$ are pairwise
coprime, so the full condition on that coefficient is
divisibility by $P(-X)^{v_j}$. Using $h+2p-20u=6\varpi$
gives the remaining degree bound
\[
 h+2(p-j)-20v_j=\min(h+2(p-j),6\varpi +38j).
\] Conversely these divisibilities impose the required local
orders. After reassembly, a term of exponent $j\ge i$ contributes
to $z^i$ with $X$-degree at most $h+2(p-j)+2(j-i)=h+2(p-i)$.
Thus the first group of rows removes exactly the excess over
$h$ and restores the bidegree bound. The expansion is unique,
so the correspondence with \eqref{eq:sexticmatrix} has no kernel.

\guide{Recovery of the matching rows}
Finally at $y=a+w,\ z=(a+w)^2+\vartheta w^2$, one has \[
 \begin{aligned}
 P_2(z)&=w P'(a)P(-a)+O(w^2),\\
 S_0&=w^2P'(a)^2(1+c_a \vartheta)+O(w^3),\\
 S_1&=a w^2P'(a)^2(1-c_a \vartheta)+O(w^3).
 \end{aligned}
\] For example, substitute
$\psi=a+w+\vartheta w^2/(2a)+O(w^3)$ into
$S_1\pm\psi S_0$ and solve for $S_0,S_1$. In
\eqref{eq:transform} the two arguments of the homogeneous
form both supply a factor $w^2P'(a)^2$. Its degree $h$
therefore gives $w^{2h}P'(a)^{2h}$. The prefactor contributes
$w^{-u}P'(a)^{-u}P(-a)^{-u}$ to leading order. Since $2h-u=t$,
we obtain
\[
 \begin{aligned}
 A_a(\vartheta)
    &=\frac{P'(a)^t}{P(-a)^u}
        \mathcal F'_{\mathrm{hom}}(1+c_a\vartheta,a(1-c_a\vartheta),a^2)\\
    &=P'(a)^t\Phi_0(a)^\varpi J_a(\vartheta).
 \end{aligned}
\]
This proves \eqref{eq:sexticjets} and the asserted coefficient cutoff, since $J_a$
has degree at most $h$ by homogeneity and
$\deg A_a\le\lfloor t/2\rfloor$ by \eqref{eq:weightedframe}. We have identified exactly
the ruled system with the weighted orders and paired leading terms. Its
dimension is the required upper bound. Reduction is injective
on the quotient of the section lattice by the uniformizer,
its ruled restriction is injective, and \eqref{eq:transform} is invertible
over the generic point of the $z$-line. Only necessity of
the weighted conditions for a lift enters this upper bound. The opposite lower bound
$[\chi]_+$ on the very general dimension is the ordinary count of plane
unknowns and equations.
\end{proof}

\subsection{A modular certificate format}\label{sec:small-5}
For a sample over a number field with integral matrix entries
at a prime of good reduction, each nonzero minor after reduction
lifts to a nonzero minor in characteristic zero. Thus it suffices
to exhibit rank at least the number of columns minus $[\chi]_+$
over the residue field. We will check good reduction for the
cyclic sample in Section~\ref{sec:small-6}. A second sample
appears in Section~\ref{app:chebyshev}.

For computations with many polynomials one may also use the monomial
rectangle $0\le i\le h,0\le j\le p$ for $X^i z^j$. The rows are the
coefficients of weighted degree below $[u]_+$ at the twenty opposite points and the ten
sets of equalities \eqref{eq:sexticjets}. This form avoids the degree-cancellation rows
in \eqref{eq:sexticmatrix}. When $\Phi_0=1$ the row conditions
for fixed $(x,h)$ are independent of $p$. Ordering the columns
by increasing $z$-degree permits one echelon calculation
preserving column prefixes. In the cyclic sample we achieve
the same independence by shifting the exponents.

\subsection{Five character blocks and four translated cases}\label{sec:small-6}
A cyclic symmetry now separates the equations into five
blocks. We verify the nodal configuration after reduction and
then describe the rows in each character.

We take the normalization \[
                   \Phi(X)=(X^2,X^6+X,89X^5+1)
\] in characteristic zero. Here and below the entries are homogenized to
degree six. At the prime 1021 the two representative pairs are \[
                   (966,832),\qquad (949,163).
\] The other pairs are their simultaneous multiples by fifth roots of
unity. For completeness the roots are $1,589,676,802,995$ modulo 1021.
In the plane chart with denominator $X^2$ the coordinate functions are
$f=X^4+X^{-1}$ and $g=89X^3+X^{-2}$. At the two pairs their respective
common values are $(720,591)$ and $(980,16)$. The determinants
$g'(a)f'(b)-f'(a)g'(b)$ are 978 and 714. Under multiplication by a fifth
root $\rho$ the affine values are multiplied by $\rho^4,\rho^3$, and
the determinants remain unchanged. The ten images are distinct and the
twenty squared preimages are distinct and nonzero, by the displayed
residues. Hensel's lemma therefore lifts all pairs to transverse double
branches in characteristic zero. The map is base point free. Its integral
image has degree at most six and at least ten distinct singular points, so
the plane genus formula forces degree six and precisely ten ordinary
nodes. Thus the lifted data furnish the required rational sextic. The
lifted roots and branch values are algebraic since these isolated simple
solutions satisfy polynomial equations over the rationals.

Use the monomial rectangle in Section~\ref{sec:small-5} and replace $\mathcal F'$ by
$\widetilde{\mathcal F}=z^{-\varpi}\mathcal F'$. This only shifts the allowed exponents of $z$
to $-\varpi \le j\le p-\varpi$, since $z$ is a unit at every tested point. In
\eqref{eq:sexticjets} it absorbs the denominator $\Phi_0(a)^\varpi=a^{2\varpi}$. Now
$P(\rho X)=P(X)$ and $c_{\rho a}=c_a$. A monomial $X^i z^j$ has
weight $\omega=i+2j$ and character $\omega\bmod 5$.
Under $(X,z)\mapsto(\rho X,\rho^2 z)$ a local monomial
$(X+a)^\ell(z-X^2)^\nu$ at the corresponding translated
point acquires a factor $\rho^{\ell+2\nu}$. Thus its
coefficient acquires $\rho^{\omega-\ell-2\nu}$.
Multiplying the translated equation by $\rho^{\ell+2\nu}$
leaves just $\rho^\omega$ on each column. For the matching
rows the factor is already $\rho^\omega$, since $c_a$ and
$P(-a)$ are unchanged. For each representative equation the
five translates are therefore the Fourier transform of its
five character parts. The transform is invertible since the
fifth roots are distinct. It suffices to impose the weighted
tests at the four representative opposite points and
\eqref{eq:sexticjets} at the two representative pairs in
each character block. The final dimension bound uses the sum of
their nullities. A block can have surplus rows while another has surplus
columns, so the total rank still needs verification.

For a fixed $x,h$ the allowed exponent interval is nested as $\varpi$
increases, since $p=3r+s-10x=19s+3\varpi -10x$. A single computation per block
can check these nested column subsets.

\begin{proposition}[Small multiplicities]\label{prop:finite}
Every pair in the strip \eqref{eq:criticaldegree} with $1\le m\le8183$ is exact.
\end{proposition}
\begin{proof}
Section~\ref{sec:tail} already covers $829$ of the $1328$ pairs in this
range. The remaining $499$ require $223$ distinct pairs $(x,h)$.
The verifier \texttt{verify-center-five.py} uses five character
blocks for $495$ of them. It also admits a full run on all
$1328$ pairs, using $404$ pairs $(x,h)$. At $m=6,12,18,24$,
use the same sextic with translated normalization
coordinate $X'=X+1$, where $X$ is the parameter in
$\Phi(X)=(X^2,X^6+X,89X^5+1)$. The translated coordinates
have twenty distinct nonzero squares modulo $1021$. Here
$x=h=u=0$ and $p=3\varpi$. For the original pair $a,b$
the ten-row matrix has entries \[
             (a+1)^{2j}a^{-2\varpi}-(b+1)^{2j}b^{-2\varpi},
                       \qquad 0\le j\le3\varpi .
\] Its ranks are $4,7,9,10$ respectively. Indeed the four
values of $\varpi$ are $1,2,3,4$, so the column counts
are $4,7,10,13$. This leaves nullities $0,0,1,3$, equal
to $[\chi]_+$ in the four cases.

For the main test on a column $X^i z^j$ of $\widetilde{\mathcal F}$,
retain $\omega=i+2j$. Expand first in $z-X^2$. The coefficient
of $(z-X^2)^\nu$ is $\binom j\nu X^{i+2(j-\nu)}$. This
expansion is valid also for negative $j$ since $X=-a$ is a
unit at the opposite point. Expanding the remaining power
of $X$ at $-a$ gives the jet of index $(\ell,\nu)$
\[
         \binom j\nu\binom{\omega-2\nu}{\ell}(-a)^{\omega-2\nu-\ell}.
\] These are ordinary generalized binomial coefficients, also for negative
exponents. The entry of row $k$ in the comparison of $a,b$ is \[
  [\vartheta^k](1-\vartheta)^i(1+\vartheta)^{h-i}
       \left(\frac{a^\omega c_a^k}{P(-a)^u}-\frac{b^\omega c_b^k}{P(-b)^u}\right).
\] The recurrence in the code is obtained by multiplying the polynomial in
the preceding $i$-row by $(1-\vartheta)/(1+\vartheta)$. All binomial denominators used
are units by the index checks. In modular elimination, reducing each pivot
row first and reducing the remaining matrix every 512 pivots bounds every
entry by $1020+512\cdot1020^2<2^{31}$. Every update uses a nonnegative
residue. The strip is enumerated by integer square comparisons. The
verifier checks equality of the summed nullity to $[\chi]_+$
individually for every pair.
\end{proof}

\begin{samepage}
\raystep{matrix}{The matrix for $2D_\circ$}
At $(d,m)=(13\,326,4214)$ formula \eqref{eq:sexticdata} gives
\[
       (r,x)=(354,110),\qquad (h,p,u,\varpi)=(118,21,8,0).
\]
This is one of the $495$ five-character cases of
Proposition~\ref{prop:finite}. In each character the four opposite
points give $4(8+6+4+2)$ rows and the two pairs give $2(114+1)$
matching rows. The block dimensions and ranks modulo $1021$ are
\[
\begin{array}{c|rrrrr|r}
 \text{character}&0&1&2&3&4&\text{total}\\ \hline
 \text{rows}&310&310&310&310&310&1550\\
 \text{columns}&524&523&524&524&523&2618\\
 \text{rank}&308&308&308&308&308&1540\\
 \text{nullity}&216&215&216&216&215&1078
\end{array}.
\]
In each block there are two independent relations among the rows. The sum of the nullities is
$2618-1540=1078=\chi(2D_\circ)$, exactly the criterion in
Proposition~\ref{prop:small}. Thus $h^0_X(2D_\circ)=1078$.
Together with \rayref{residual}{Section~\ref*{sec:criteria}} for $D_\circ$ and
\rayref{strip}{Section~\ref*{sec:strip}} for $k\ge3$, this accounts for every
multiple in the formula of Section~\ref{sec:intro-1}.\par
\end{samepage}

\subsection{Completion of the equal-weight proof}\label{sec:small-7}
The two methods overlap for $829$ pairs. Only the complement
of the first calculation is required here.
Section~\ref{app:chebyshev} gives an independent check of
the entire short range.

\begin{proof}[Proof of Theorem~\ref{thm:all}]
Off the strip \eqref{eq:strip}, the assertion follows from
Corollary~\ref{cor:nef} and the adjoint vanishing of Section~\ref{sec:large}.
Inside it, Propositions~\ref{prop:finite}, \ref{prop:middle}
and~\ref{prop:tail} cover all positive integral multiplicities.
More explicitly, below $60\,000$ the $9\,237$ assigned pairs
are certified by Proposition~\ref{prop:middle}. Every unassigned
pair has $m\le8183$, hence falls under Proposition~\ref{prop:finite}.
From $60\,000$ onward the uniform estimate applies. The case
$m=0$ is the dimension count for plane forms.
\end{proof}

\appendix
\section{Reproducing the finite checks}\label{app:replay}
This appendix explains how to reproduce the incidence, rank
and parameter checks. We separate the choice of powers from
the verification of the recorded choices, so the latter can
be checked without repeating the search.

\subsection{Replaying the certificates}\label{app:run}
\raystep{replay}{Locating the two multiples}
In \texttt{parameters.tsv} the rows for $D_\circ$ and $2D_\circ$
are indexed by $m=2107$ and $m=4214$. On the first row
\texttt{replay.py} checks the sorted differences and the residual
bounds. It sends the second row to \texttt{verify-center-five.py}.
The verification of the recorded choices includes both rows.

The Hexagon source package places \texttt{verify.py} and
\texttt{certificates/} in \texttt{anc/}. From their common directory
run \texttt{python3 -I verify.py} with Python~3.10 or later and
with NumPy and Numba installed. This checks both bounds
of Proposition~\ref{prop:effective-ell} in one pass and the estimates
in Appendix~\ref{app:effective}. To run the steps individually,
use the following commands in \texttt{certificates}, with Python
assertions enabled.
\begin{verbatim}
python3 verify-ten-incidence.py
python3 check_fast_directions.py
python3 verify-cusp.py
python3 verify-center-effective-elliptic.py --extended
python3 verify-center-effective-lower.py
python3 verify-center-effective-upper.py
python3 uniform_tail.py
python3 check_period.py
python3 quantitative.py
python3 replay.py parameters.tsv --remaining remaining.txt
python3 verify-center-five.py --remaining remaining.txt
\end{verbatim}
The first three scripts test the marked configuration, the
differential on the boundary and the cusp exclusion at $13$.
The incidence tests include the $22$ first-order equations,
the tangent conditions, the two loop lengths and $451$
interpolation minors. The elliptic test checks the period data
and the small-exponent obstruction in Section~\ref{sec:finiteperiod}.
The lower and upper scripts check the rational inequalities in
Sections~\ref{sec:fast-4} and~\ref{sec:dual-2}--\ref{sec:dual-3}.
For the optional direct check on
all assigned rows add \texttt{-{}-all-sorted} to the
\texttt{replay.py} command. The script \texttt{uniform\_tail.py} checks the
arithmetic bounds in \eqref{eq:cancellation}--\eqref{eq:fastbounds} with exact quadratic and
rational arithmetic, including the two last estimates for the
speed and fast degree in \eqref{eq:tailwindow}. The replay counts both finite intervals.
In \texttt{parameters.tsv} each row is $(m,d,a,b,p,q)$ with
$z=p/q$, using four final zeros for an unassigned pair.
The replay validates the $9237$
arithmetic certificates and reconstructs the exact complement
against the whole strip without repeating the search. The
final program checks that complement against its own integer
enumeration and verifies all $495$ cyclic and four shifted
cases. The four shifted ranks are $4,7,9,10$. Running
\texttt{verify-center-five.py} without arguments tests all $1328$ short-range
pairs. The optional \texttt{python3 -I verify.py -{}-extended}
runs this larger test in place of the $499$-case test, adds the
direct sorted comparison and regenerates both tables. To regenerate
the parameter file alone, run
\begin{verbatim}
python3 verify-center-effective-parameters.py --witnesses trials.tsv
cmp trials.tsv parameters.tsv
\end{verbatim}

The program below gives a second check for the short interval.
The two \texttt{cmp} commands assume the same line endings in
both files. The program \texttt{verify.py} compares the bytes
after normalizing CRLF to LF, preserving all other whitespace.
\begin{verbatim}
python3 verify-center-ten.py > ranks.tsv
cmp ranks.tsv verified.tsv
python3 check-coverage.py
\end{verbatim}
The two verifiers for small multiplicities use different sextics. The second
also uses the full plane evaluation map at two multiplicities.
A successful verification of either suffices for
Proposition~\ref{prop:finite}. The rank implications use
nonvanishing of minors in characteristic zero, as explained
in Section~\ref{sec:small}. The uniform estimate in
Proposition~\ref{prop:tail} does not use a truncation in $m$.

\guide{Evaluating the sorted test}
Use $n=a-1$, $\mu=\mu_4$, the fixed jets $q_k$ and the perturbed
bounds of Section~\ref{sec:dual-4}.
The routine \texttt{joint} in
\texttt{verify-center-effective-parameters.py} sorts the
$T_k$ once and checks $T_i^\downarrow-R_i\in\{0,1\}$.

For the recorded speeds $z=P/Q$ in lowest terms one may
take $D=Qa^2$. Put $S=Qab-Pb^2$, $U=Qab+S-D$,
$j=2i-n$ and $\eta_j=\one_{j<0}$. An alternative calculation
uses only two floors besides the jets,
\[
\begin{aligned}
 R_{n-i}&=\left\lfloor\frac{\mu nD+Sj-\eta_j}{2D}\right\rfloor,\\
 T_{n-i}-R_{n-i}
  &=q_{n-i}-e+1-4n-i-
           \left\lfloor\frac{Uj+D-\eta_j}{2D}\right\rfloor.
\end{aligned}
\]
Indeed the third bound at $i$ and fourth at $n-i$ add to
$4n+i$ before taking floors and are nonintegral after
perturbation. Their floors sum to $4n+i-1$. For the first
two bounds use
\[
 \lfloor x+1/4\rfloor+\lfloor x-1/4\rfloor
                 =\lfloor2x+1/2\rfloor-1
\]
with $x=\lambda j/2$. The perturbation moves both combined
numerators in the displayed test in the direction of $j$
by less than one numerator unit. Thus subtracting $\eta_j$
before integer division handles the negative displacement,
including an exact tie at the nominal slope. The last floor
changes sign under $i\mapsto n-i$, since the two perturbed
arguments are nonintegral and sum to one.
Also $\sum q_k=\sum_{t=1}^b\lfloor Pt/Q\rfloor$ by counting
the pairs with $Q(k+1)<Pt$, since $b<Q$ and $Pb/Q<a-1$
in the table.

\subsection{A direct minor on the boundary}\label{app:minor}
Return to the boundary of the marked smoothing in
Section~\ref{sec:geom-4}, with the coordinates of
Lemma~\ref{lem:incidence} over $\FF_{169}=\FF_{13}[\theta]$, $\theta^2=2$.
One can check the rank without differentiating a preassigned
pairing of the contacts. The file \texttt{check\_fast\_directions.py}
differentiates the two branch equations at each moving node
and the four line contacts, and only then takes the differences
of quotient values. In the finite coordinate $t+2/t$ and the
reciprocal coordinate on the slow pair, the old line variation
$X_2+\epsilon X_3=0$ has column
\[
 c=(8+4\theta,\,1+11\theta,\,1+2\theta,\,8+9\theta,\,0^7).
\]
The fast target is $\FF_{169}^{11}/\langle c\rangle$.
Eliminate the first row using $c$ and omit $v_4$ in the
zero-based notation of Lemma~\ref{lem:incidence}. The ten remaining
coefficient variations have zero slow difference and determinant
$6+10\theta$ on the quotient. The pencil variation
$[t^2+2:t+\epsilon]$ has slow derivative $1/2$.
Thus the ten coefficient columns and the pencil column form
a block triangular minor. The fast entries of the last column
do not affect its determinant, $(6+10\theta)/2=3+5\theta$.
All eleven variations are tangent to the exceptional base
divisor. The seam parameter
provides the remaining direction in the proof of
Proposition~\ref{prop:pair}.

\subsection{An independent check with a Chebyshev sextic}\label{app:chebyshev}
We use the notation of Sections~\ref{sec:small-4} and~\ref{sec:small-5}.
The goal is to verify Proposition~\ref{prop:finite} independently
of the cyclic sample and the short-range entries of the parameter
table.

One simple choice of sextic in characteristic zero is the homogenization
of \[
                  t_0\longmapsto (1,\mathsf C_5(t_0),\mathsf C_6(t_0)),
\] where $\mathsf C_j(\cos\theta)=\cos(j\theta)$. The parametrization is
birational since its generic degree divides both 5 and 6. It has degree
six, by the base point free homogeneous sixth-degree forms. For a
primitive sixtieth root $\omega$, take the twenty parameters \[
      t_k=(\omega^k+\omega^{-k})/2,
       \qquad 1\le k<30,\quad 5\nmid k,\quad6\nmid k .
\] Equal values of $\mathsf C_5$ and $\mathsf C_6$ mean that
the indices agree up to independent signs modulo $12$ and
$10$, respectively. The two congruences are compatible since
the signs agree modulo two, and they specify a unique class
modulo $60$. Neither sign is redundant in its own congruence,
because $6\nmid k$ and $5\nmid k$. Simultaneous sign reversal
fixes $t_k$, so the four sign choices give exactly two distinct
parameters for each image. The ten resulting singular points
exhaust the arithmetic genus ten. Each has two distinct
branches and genus defect one, hence is an ordinary node,
and there are no other singularities.

Take $X=t_0+7$, so $\Phi_0=1$ and the twenty coordinates are nonzero
with distinct squares. For exact computation use the prime $65\,521$ and the
reduction $\omega=17^{(65\,521-1)/60}$ after checking its order. All
twenty squared coordinates remain distinct and nonzero, as can also be
checked directly. The formulas involve only operations in the cyclotomic
field, with denominators that are units at the indicated reduction.
Consequently the rank over the number field is \emph{at least}
the rank after reduction, because each nonzero residue minor
lifts to a nonzero determinant. It is enough to exhibit rank at
least the number of columns minus $[\chi]_+$.

The program \texttt{verify-center-ten.py} checks the full range
$1\le m\le8183$. For $1326$ pairs it uses this sextic with the
unshifted monomial rectangle of Section~\ref{sec:small-5}.
Here $j$ runs from zero to $p$. The matching formula in
Section~\ref{sec:small-6} has the same form since
$\Phi_0=1$. The case $m=6$ and the case $m=12$ have a constant
section in that particular degeneration. Instead, for these two cases the
script forms the original plane matrix, using affine coordinates
$(i,y_i)$ for $i=0,\ldots,9$ with \[
                 (y_i)=(17,2,91,46,3,12,120,56,198,8).
\] The Hasse row of index $(k,\ell)$ with $k+\ell<m$ on
a monomial $x^A y^B$ is
$\binom Ak\binom B\ell i^{A-k}y_i^{B-\ell}$, taken as zero for
$A<k$ or $B<\ell$. The matrices have ranks $210$ and $780$ modulo
$65\,521$, respectively, so both systems are empty at very general points.
The unsigned modular updates obey $(65\,521-1)^2+(65\,521-1)<2^{32}$. Square
roots used in proposing degrees are always checked by both integer
inequalities.

\section{Two effective neighborhoods at unequal multiplicities}\label{app:effective}
To prove Theorem~\ref{thm:open} we need just one ordering of the
marks that works on both curves. We can interchange two marks on
the short loop without disturbing the fast test. This leaves at
most one exceptional index in the slow test. At moderate scales
one congruence excludes it. At larger scales we construct two
disjoint pairs of indices.

On the marked surface $Y$ write $C=G_f$, $B=G_s$,
$F=D(15;9,4^9)$, $F_1=B+K=D(3;0,1^9)$ and $P_Z=Z+(KZ)K$.
Write $(d;\mathbf m)$ for $D(d;\mathbf m)$.

\begin{theorem}[Effective unequal multiplicities]\label{eff:core}
Let $\mathbf m$ be a nonconstant positive integral vector of
length ten. Put $R=\|\mathbf m\|_2$, $\theta=\|\mathbf m/R-u_*\|_2$
and $M=\sum m_i/10$. Exactness holds in every degree under
either of the conditions
\[
 \begin{array}{lll}
 \mathrm{I}&\theta\le3\cdot10^{-6} &\text{at every norm},\\
 \mathrm{II}&\theta\le4.25\cdot10^{-4}& M\ge500\,000 .
 \end{array}
\]
In the second row the bound on the mean holds if
$R\ge1\,581\,139$. The proof uses no homogeneous evaluation matrices.
\end{theorem}

Together with Theorem~\ref{thm:all} this gives
Proposition~\ref{prop:asymptotic} on the closed ball of radius
$r_{\mathrm{eff}}$ with $m=R/\sqrt{10}\ge500\,001$.

\raystep{effective}{Two transfers at the same scale}
In the \rayref{transfer}{transfer of one unit} take the same
$k=1078$ and $v=2107k$, but now move $1000$ units. The mean is
still $v=2\,271\,346$ and
\[
  \theta^2=2-2\sqrt{10}\,v/\sqrt{10v^2+2\cdot10^6}.
\]
Thus $r_{\mathrm{all}}<\theta<r_{\mathrm{eff}}$. Row~II applies.
The number of sections drops by $10^6$, the increase in the
length of the prescribed jets, since $\chi(kD_\circ)>10^6$.

\subsection{Separation, centering and the critical strip}\label{sec:effective-1}
A nonconstant integral list cannot approach the Nagata direction
at bounded norm. We quantify this separation by the variance,
then choose a first mark close to the mean.

Write $W_0=\sum_i(m_i-M)^2$. Then
\[
 M=R(1-\theta^2/2)/\sqrt{10},\qquad
 W_0=R^2\theta^2(1-\theta^2/4),\qquad
 10W_0=\sum_{i<j}(m_i-m_j)^2\ge9 .
\]
Indeed if the smallest entry occurs $j$ times, its pairs
with the remaining entries alone contribute at least
$j(10-j)\ge9$. In I we therefore have
$R\ge\sqrt{0.9}/(3\cdot10^{-6})$, giving $M\ge99\,999$.
For II the stated sufficient norm follows from
$1\,581\,139(1-r_{\mathrm{eff}}^2/2)>500\,000\sqrt{10}$.
In either case
\[
  W_0/M^2=\frac{10\theta^2(1-\theta^2/4)}{(1-\theta^2/2)^2}.
\]
Use the following bounds $M\ge m_0$, $W_0\le v M^2$,
$v<2(0.0089)B_{\mathrm{var}}$. The column $L$ gives a
lower bound for $0.0089M$ used in the lattice estimates.
\[
\begin{array}{c|rccccc}
 &m_0&v&B_{\mathrm{var}}&L&\alpha&\beta\\ \hline
 \mathrm{I}&99\,999&9.001\cdot10^{-11}&5.06\cdot10^{-9}&889
 &0.000003001&0.000003001\\
 \mathrm{II}&500\,000&1.807\cdot10^{-6}&0.000102&4450
 &0.000426&0.000348
\end{array}
\]
Choose $m_1$ to minimize $\max(-t/\alpha,t/\beta)$, where $t=m_1-M$.
Then $-\alpha M\le t\le\beta M$. Otherwise
write $x_i=m_i-M$ and, for this argument, $a=\alpha M$, $b=\beta M$.
At least five $x_i$ are below $-a$ or at least six are
above $b$. In the respective cases
\[
 \begin{aligned}
 W_0+10a^2&=\textstyle\sum_i(x_i-a)^2>5(2a)^2,\\
 W_0+10(3b/2)^2&=\textstyle\sum_i(x_i+3b/2)^2>6(5b/2)^2.
 \end{aligned}
\]
Thus $W_0>10a^2$ or $W_0>15b^2$, contradicting the table.
The remaining nine entries are nonconstant. Otherwise their
common deviation would be $-t/9$ and $t\ne0$. Since
$\max(\alpha/\beta,\beta/\alpha)<9$ in both rows, choosing
any of them as the first entry would strictly improve the
quantity minimized above. We need this freedom when interchanging
the two short slots in Section~\ref{sec:effective-period}.

Let $W$ be the sum of squared deviations of the other nine
multiplicities from their own mean $M-t/9$. Expanding the
squares gives $W=W_0-10t^2/9$, in particular $0\le W\le W_0$.
We first prove exactness for
\begin{equation}\label{eff:strip}
                       0\le d-R\le\sqrt{10}-3 .
\end{equation}
Write $\eta=d-\sqrt{10}M$ and $\chi=\chi(D)$ for $D=(d;\mathbf m)$.
We have
\[
 0\le\eta\le 0.163+vM/(2\sqrt{10}),\qquad
               |\chi-1|\le 0.258 M .
\]
Indeed $R^2=10M^2+W_0$ and $2(\chi-1)=d^2-R^2+3d-10M$.
For the latter expression use the two endpoints of
\eqref{eff:strip} and $\sqrt{10}\le R/M\le\sqrt{10+v}$.

\subsection{Crossing a level on the lattice}\label{sec:effective-2}
The residual calculation fixes the sum of the two deficits before
we choose the speed. We control that sum by bounding upward jumps
of a function on a shifted unit lattice.

In the coordinates of \eqref{eq:coordinates} put $N_D=KD=10M-3d$.
For $T=D-aC-bB$ write
\[
 P_T=T+\kappa K=(\ell F+s F_1)/3+V,\quad
 \kappa=KT=N_D-11a-b,\quad V\perp K,F,F_1,\quad -V^2=W.
\]
In terms of the mean and the distinguished displacement,
\begin{equation}\label{eff:coords}
\begin{aligned}
 s&=14d-45M-5t/3+19a+3\kappa,\\
 a&=(s+45M-14d+5t/3-3\kappa)/19,\\
 b&=(97d-305M-11s-55t/3+14\kappa)/19,\\
 \ell&=(75d-237M-4s-t/3+12\kappa)/19 .
\end{aligned}
\end{equation}
Each $s\in14d-45M-5t/3+\ZZ$ gives exactly one
$\kappa\in\{0,\ldots,37\}$ making $a$ even and integral,
since $3$ is a unit modulo $38$. Then $b$ is integral.
The remaining quantities are
\[
\begin{aligned}
 e&=DC=67d-212M-2t,& x&=-DB=19M-6d-t,\\
 t_f&=14\ell+4s-11\kappa,& t_s&=3\ell-\kappa,\\
 \delta&=\chi(T)-\chi=\ell s-A-\mathsf{j}(\kappa),&
 A&=\chi-1+W/2,\qquad \mathsf{j}(k)=k(k+1)/2 .
\end{aligned}
\]

\begin{lemma}[Choice of powers]\label{eff:step}
Write $k=\kappa$, $J(k)=\mathsf j(k)$ and $f=\delta/\ell$.
We can take positive integers $a,b$ with $a$ even in the range
$-28\le s\le37+B_{\mathrm{var}}M$, $0\le k\le37$ with
\[
 \begin{array}{c|cc}
    &\text{all }s&s\ge3\\ \hline
 \mathrm{I}&f>3.13&f>3.93\\
 \mathrm{II}&f>4.30&f>4.47
 \end{array}
 \qquad\qquad f\le U=\begin{cases}
 5.63&\mathrm{II},\\
 5.56&\mathrm{I},\ k\ge13,\\
 5.65&\mathrm{I},\ k\le12,\ s<0,\\
 5.70&\mathrm{I},\ k\le12,\ s\ge0.
 \end{cases}
\]
In I we exclude $s<0$, $k\ge30$.
For $M>2\,000\,000$ use II even on the smaller cap. We can then
find two choices with $4.46<f\le5.63$ and $|b'-b|\ge2$, allowing
$-38\le k\le75$ in the second choice. In that choice $k<0$ requires
$s\ge16$, and $k>37$ requires $s<16$.
\end{lemma}
\begin{proof}
Write $B_0=B_{\mathrm{var}}$ and
$q=s-f=(A+J(k))/\ell$. The affine bounds in
Section~\ref{sec:effective-3} hold for every retained lattice
point, independently of the choice we are about to make.
In particular $\ell>0.0089M\ge L$, and $a,b$ are positive.
Since $W\le vM^2$ and $0\le J(k)\le703$,
\[
 -29<-\frac{0.258}{0.0089}\le q
 \le\frac{0.258}{0.0089}+\frac{703}{L}
                  +\frac{vM}{2(0.0089)}<30+B_0M .
\]

Keep the points of the stated interval in increasing order of
$s$, with the exclusions indicated in I. At a unit step $k$
increases by $13$ modulo $38$. Thus an omitted residue in
$[30,37]$ is followed by one in $[5,12]$, so omissions are
isolated. The first retained point has $s<-26$, hence $f<3$.
At the upper end there are no omissions and the last point
has $s>36+B_0M$, hence $f>6$. Take the predecessor of the
first retained point at which $f$ exceeds its own upper
bound $U$. The predecessor satisfies its own bound $f\le U$.
We need a lower bound for its $f$.

\guide{Only upward jumps matter}
Primes denote the next retained point, so $f'>U'$ at the
crossing we chose. Subtracting the equations for $q\ell$
and $q'\ell'$ cancels $A$, which depends only on the original
data. Consequently
\[
 f'-f=s'-s+\{q(\ell'-\ell)+J(k)-J(k')\}/\ell'.
\]
Here $-29<q<30+B_0M$ and
$19(\ell'-\ell)=-4(s'-s)+12(k'-k)$.
For a unit step $(k'-k,\ell'-\ell)$ is $(13,8)$ or $(-25,-16)$.
The respective upper bounds on $f'-f$ are
$1+8(30/L+B_0/0.0089)$ and $1+1089/L$, since
$J(k)-J(k-25)=25k-300\le625$ and $16\cdot29+625=1089$.
In II no point is omitted. With $L=4450$ the first bound is
below $1.146$ and the second is larger. Thus $f'>5.63$ gives
$f>5.63-1-1089/4450>4.385>4.30$.

In I the first bound is below $1.28$, so either unit step gives
$f>5.56-1-1089/889>3.13$.
Across an omission the pair is $(-12,-8)$, with $17\le k\le24$,
$k'\le12$ and $J(k)-J(k')\le222$. Thus $f'-f\le2+454/L$.
Here $U'\ge5.65$, so $f>5.65-2-454/889>3.13$.

If $s\ge3$, there is no omission and $q\ge3-U$. The $-25$
step then costs at most $1+(625+16(U-3))/L$, with $k'\le12$.
In I this gives $f>5.70-1-668.2/889>3.93$ for this step,
and the $+13$ step gives $f>5.56-1.28>3.93$.
In II both costs are below $1.16$, so $f>5.63-1.16=4.47$.
Only the predecessor and successor enter these comparisons.
No monotonicity of $f$ is needed.

\guide{A second choice at large scales}
Here $\ell>17\,800$. For each lattice point use first the
representative $k_1\in[0,37]$, then in a separate run
$k_2=k_1+38$ for $s<16$ and $k_2=k_1-38$ otherwise. Use the
same rule with $U=5.63$ in each run. Now $0\le J(k)\le2850$,
so the same endpoint argument works with $2850/17\,800$
in place of $703/L$. In ordinary steps the excess
of $f'-f$ over one is at most
\[
 \max\left\{
 8\left(\frac{30}{17\,800}+\frac{B_0}{0.0089}\right)
   +\frac{403}{17\,800},\
 \frac{16\cdot29+1575}{17\,800}\right\}<0.17 .
\]
Indeed $J(k)-J(k')\le403$ for a step of $13$ and at most $1575$
for a step of $-25$. At the switch $\ell'-\ell=-40$ or $-64$,
but $q=s-f\ge15-5.63>0$ at the chosen predecessor if it
straddles the switch. The excess is at most $2850/17\,800<0.17$.
Hence $4.46<f\le5.63$ for both choices.

The two crossings need not have the same $s$. Write $\Delta$
for the second selected value minus the first. The two ranges
of representatives are disjoint, so $0<|\Delta k|\le75$.
By \eqref{eff:coords}, $19\Delta\ell=-4\Delta s+12\Delta k$,
and the bound on $q$ gives
$|q_1|/\ell_2\le30/17\,800+B_0/0.0089<0.014$.
Subtracting $q_i\ell_i=A+J(k_i)$ gives
$\ell_2\Delta q=J(k_2)-J(k_1)-q_1\Delta\ell$.
Since $s_i=f_i+q_i$ and $|\Delta f|\le1.17$,
\[
 |\Delta s|\le1.17+|\Delta q|
 <1.17+\frac{2850}{17\,800}+0.014\,\frac{4|\Delta s|+900}{19}.
\]
Moving the term $0.014\cdot4|\Delta s|/19$ to the left
gives $|\Delta s|<3$. Write $\Delta a=2u$ with $u$ integral.
Then $\Delta k=-22u-\Delta b$ and $\Delta s=-28u-3\Delta b$.
If $|\Delta b|\le1$, we would have $28|u|<6$, hence $u=0$.
Now $3|\Delta b|<3$ gives $\Delta b=0$, contradicting
$\Delta k\ne0$. Thus the two pairs of slow degrees are disjoint.
\end{proof}

\subsection{Choosing the speed and splitting the deficits}\label{sec:effective-3}
Put $\tau=b/a$. In I take target $\Theta=0.838$ when $f\le4$. In all other
cases take $\Theta=0.741$. Choose rational $z$ of reduced
denominator greater than $b$ with
\[
 0<z-\{9+2(e-\Theta)/(a-1)\}/\tau^2<10^{-9}/a .
\]
Thus $\Theta-10^{-8}<\Delta^0<\Theta$ once $\tau=b/a<2.412$.
The first two lines below are independent of the speed and can
be checked before choosing the lattice point. Throughout the
retained boxes we have
\[
\begin{gathered}
 0.0089<\ell/M<0.0093,\quad |s|<0.045\ell,\quad t_f>13\ell,\\
 0.038<a/M<0.039,\quad 0.0905<b/M<0.093,\quad
 9.7<b/\ell<10.6,\quad a/\ell<4.31,\\
 2.37<\tau<2.412,\quad \tau+\sigma<2.472,\quad
 0.404<z<0.4151 .
\end{gathered}
\]
Throughout this section $\sigma=\tau-z\tau^2$.
Use the indicated additional bounds.
\[
\renewcommand{\arraystretch}{1.18}\begin{array}{l|cc}
 &a/\ell>&\text{range of }\sigma\\\hline
 \mathrm{I}&4.13&(0.025,1/15)\\
 \mathrm{I},\ k\le12&4.19&(0.025,0.057)\\
 \mathrm{I},\ k\le12,\ s\ge0&4.22&(0.025,0.049)\\
 \mathrm{II}&4.22&(0.008,1/15)
\end{array}
\]

\guide{Eliminate the ratios before taking bounds}
First use the affine formulas in \eqref{eff:coords} to
bound $\ell,a,b,t_f$ and their ratios, including $\tau=b/a$.
Their denominators are positive by the lower bounds, so each
comparison is affine after clearing denominators. We may now
choose $z$ as above, fixing the interval for $\Delta^0$.
For a bound $u$ on $\sigma$, and a bound $c$ on $z$, use
$p=2.391$ and
\[
\begin{aligned}
 (a-1)(\sigma-u)&=b-(9+u)a-2e+9+2\Delta^0-\tau+u,\\
 a(\tau+\sigma)&=2b-9a-2e+9+2\Delta^0-\tau+\sigma,\\
 a\tau^2(c-z)&=2cpb-(9+cp^2)a-2e\\
 &\quad+9+2\Delta^0-\tau+\sigma+ca(\tau-p)^2 .
\end{aligned}
\]
The first identity follows from
$(a-1)z\tau^2=9(a-1)+2e-2\Delta^0$ and $a\tau=b$.
It bounds $\sigma$ using only the previously bounded $\tau$
in the correction. Use that result for the next two identities.
In the last, expand $c\tau^2$ at $p$, bounding
$(\tau-p)^2$ between zero and $0.021^2$.
Thus only affine expressions in the original coordinates
remain after bounding the correction terms.

Divide the affine inequalities by $M$ and set $h=1/M$, $m=m_0$, $B_0=B_{\mathrm{var}}$.
Use $0\le h\le1/m$ and \eqref{eff:coords} with
\[
\begin{gathered}
 -\alpha\le t/M\le\beta,\quad 0\le k/M\le37h,\quad
 -28h\le s/M\le37h+B_0,\\
 0\le d/M-\sqrt{10}\le 0.163h+v/(2\cdot3.16227766016).
\end{gathered}
\]
Enclose $\sqrt{10}$ between $3.16227766016$ and $3.16227766017$.
For row I take the union of the boxes with $k/M\le29h$
or $s/M\ge0$. Use $k/M\le12h$ for the finer checks.
After substituting endpoints the expressions are affine in
$h$, so only its two endpoints remain. For the second run in II take $h\le1/2\,000\,000$ and
$-38h\le k/M\le75h$ instead. The file
\texttt{quantitative.py} gives the rational comparisons.

\begin{lemma}[Short rational blocks]\label{eff:fractions}
If $0.404\le z\le0.4151$ and $b\ge9\,000$, then
$|\varepsilon_b(z)|\le0.0325$.
\end{lemma}
\begin{proof}
By \eqref{eq:discrepancy} it suffices that intervals of radii
$(0.065-1/q)/(q-1)-1/9000$ about $p/q$ cover this segment.
Direct comparison of endpoints gives successive overlaps and
coverage for
\[
 \frac{17}{42},\ \frac{13}{32},\ \frac{11}{27},\ \frac9{22},\
 \frac{16}{39},\ \frac{44}{107},\ \frac7{17},\
 \frac{26}{63},\ \frac{12}{29},\ \frac{27}{65}.
\]
\end{proof}

Here $a>3700$, $b>9000$, $a-zb=a\sigma/\tau>1$ and $zb>a/2$.
Write $g=e_f/\ell$ and $h_s=(e_f+t_s)/\ell$.
For a row whose bounds on $\sigma$ are $\sigma_-<\sigma<\sigma_+$,
Lemma~\ref{eff:fractions} and \eqref{eq:fastidentity} give
\[
 \begin{aligned}
 e_f/a&>1.5-\Theta-2.412\cdot0.0325
                          -\tfrac{\sigma_+}{2}(1+1/2.37),\\
 e_f/a&<1.5-\Theta+10^{-8}+2.412\cdot0.0325
                          -\tfrac{\sigma_-}{2}(1+1/2.412).
 \end{aligned}
\]
Both bounds lie strictly between zero and one. Multiply by
the corresponding bounds for $a/\ell$ and use
$h_s=g+3-\kappa/\ell$ to obtain
\[
\renewcommand{\arraystretch}{1.18}\begin{array}{l|ccc}
 &\Theta&g<&h_s>\\\hline
 \mathrm{I},\ f\le4&0.838&3.115&5.17\\
 \mathrm{I},\ f>4&0.741&3.533&5.57\\
 \mathrm{I},\ f>4,\ k\le12&0.741&3.533&5.66\\
 \mathrm{I},\ f>4,\ k\le12,\ s\ge0&0.741&3.533&5.71\\
 \mathrm{II}&0.741&3.585&5.66
\end{array}.
\]
For example, in the last row use
\[
 \frac{e_f+t_s}{\ell}>
 4.22\left(1.5-0.741-\frac{1+1/2.37}{30}
                  -2.412\cdot0.0325\right)+3-\frac{37}{4450}.
\]
This exceeds $5.66$ even in the second run since $75/17\,800<37/4450$.
Compare each row with Lemma~\ref{eff:step}. For instance
in I with $f>4$ the upper bound on $f$ is $5.56$, $5.65$
or $5.70$ according to the three cases, and the matching
lower bound for $h_s$ is $5.57$, $5.66$ or $5.71$.
Thus $g<f<h_s$ in every case. Since $e_s/\ell=f-g$, we have
$0<e_s<t_s$. Also $t_s/\ell=3-\kappa/\ell<3.01$ and
$b/\ell>9.7$, giving $t_s<b/2$. Finally $t_f>a+3$ follows
from $t_f>13\ell$ and $a<4.31\ell$.
\subsection{One marking for both curves}\label{sec:effective-period}
In the numbering of Lemma~\ref{lem:incidence} the loop orders are
$(7,2,0,8,3,1,6)$ and $(5,4)$. Write $m'_i$ for the multiplicity
at node $i$ and $c_i$ for twice the reciprocal of its branch product.
Thus node $8$ is midway along the long loop. Put distinct multiplicities
in the short slots and arrange the rest as in Section~\ref{sec:fast-3}.
Either assignment works for both choices of powers in
Proposition~\ref{prop:fast}. The slow curve will decide between them.

\guide{A single possible obstruction}
Let $\vartheta$ lift the element $\theta$ of Lemma~\ref{lem:incidence}
with $\vartheta^2=2$. Recall $w=X_0^{\mathrm{pl}}/(8X_6^{\mathrm{pl}})$
from Section~\ref{sec:ell-5}. Local conjugation $\sigma_{13}$
sends $\vartheta$ to $-\vartheta$, fixes $w$ and permutes the
nodes by $(0\ 3)(1\ 2)(4\ 5)(6\ 7)$. The eleven sample coefficients
in Lemma~\ref{lem:incidence} lie in $\FF_{13}$. Thus conjugating the
residue pairs and the four line contacts gives this permutation and
commutes with taking partners $t\mapsto2/t$. It persists on the
lift by uniqueness for the unit Jacobian. By
Section~\ref{sec:ell-6}, up to simultaneous inversion,
\[
 Z_n=\Lambda_{0,n}^2=w^{2(d+4x-3m'_8-2n)}
        \prod_{i=0}^8 c_i^{2(m'_i-m'_8)} .
\]
For $n=b-1,b$ the median and trace calculations of
Sections~\ref{sec:finiteperiod-2}--\ref{sec:finiteperiod-3}
apply before setting all multiplicities equal. A singular square
requires $Z_n=\pm1$ or
\[
 2+(-1)^{n-1}(Z_n+Z_n^{-1})=(i+1)(n-i)(w^2+w^{-2})^2
\]
for some $i$. In either case $Z_n+Z_n^{-1}$ is fixed by
$\sigma_{13}$. The quadratic polynomial with this sum of
roots and constant term one is therefore fixed, so
$\sigma_{13}(Z_n)$ equals $Z_n$ or $Z_n^{-1}$.

Interchanging the two short slots multiplies $Z_n$ by
$(c_4/c_5)^{2(m'_5-m'_4)}$. Conjugation inverts this factor.
It has infinite order, since
$(c_4/c_5)^{2184}\equiv1+7\cdot13^2\vartheta\bmod13^3$
by lifting the sample, and the torsion argument of
Section~\ref{sec:ell-6} applies. Write $c$ for this interchange
factor. If both orderings gave a fixed value at $n=0$, their
ratio $c$ would be fixed as well, forcing $c=c^{-1}$, a
contradiction. Choose an ordering with $\sigma_{13}(Z_0)\ne Z_0$.
Since $Z_n/Z_0=w^{-4n}$ is fixed, this eliminates the first
possibility for every $n$ at once. The second requires
\[
                 Z_0\sigma_{13}(Z_0)=w^{8n}.
\]
Since $w$ has infinite order, at most one index can be bad
for fixed $D$. Above $M=2\,000\,000$ the two pairs from
Lemma~\ref{eff:step} are disjoint, so one pair works.

\guide{One congruence for $M\le2\,000\,000$}
For $\mathcal I=((7,6),(2,1),(0,3),(5,4))$ put
\[
 j=2(d+4x-3m'_8-2n),\qquad
 A_{ih}=m'_i+m'_h-2m'_8,\qquad
 u=(w,(c_ic_h)_{(i,h)\in\mathcal I}).
\]
Write $\mathbf A=(A_{ih})_{\mathcal I}$. If
$Z_n\sigma_{13}(Z_n)=1$, then
$(w^j\prod_{\mathcal I}(c_ic_h)^{A_{ih}})^2=1$.
Modulo $13^{20}$ use $H=13^{19}$ and $g=7062000085815481439790$.
Direct powering gives $g^H=1$, $g^{H/13}=1+H$ and
$u_i^{168}=g^{v_i}$ with $(v_0,\ldots,v_4)=(r,\mathbf S)$, where
\[
\begin{aligned}
 r&=1835160555500454,\\
 \mathbf S&=(-6423400482679836,\ 104372007062617883,\\
 &\hspace{17mm}-46690638096078372,\ -23644147602504066).
\end{aligned}
\]
The program \texttt{check\_period.py} lifts the incidence equations
one digit at a time, including the eleven partner equations, and
checks these powers and the short-slot congruence.
Because $H$ is a power of $13$ and $g^{H/13}\ne1$, the
order of $g$ is exactly $H$. Raising
$w^j\prod_{\mathcal I}(c_ic_h)^{A_{ih}}=\pm1$ to the even
power $168$ kills the sign. The verified powers would then give
$g^{rj+\mathbf S\cdot\mathbf A}=1$, or
$rj+\mathbf S\cdot\mathbf A\equiv0\bmod H$.

In fact $0.15M<j<0.19M$. Substitute $x=19M-6d-t$ and use
$3.16227<d/M<3.16230$, $0.0905<b/M<0.093$,
$M\ge99\,999$, $|t|\le0.000426M$ and $|m_i-M|\le\sqrt{W_0}<0.001345M$.
For the other term, expand each $A_{ih}$ as
$(m'_i-M)+(m'_h-M)-2(m'_8-M)$. The coefficient vector on the
nine deviations has each $S_i$ twice and a last entry
$-2\sum S_i$. Its squared norm gives the factor in
Cauchy--Schwarz,
\[
 |\mathbf S\cdot\mathbf A|
 \le\sqrt{W_0\bigl(2\textstyle\sum S_i^2+4(\sum S_i)^2\bigr)}
 <96r\sqrt{W_0}<0.13rM,
\]
since $96^2\cdot1.807\cdot10^{-6}<0.13^2$.
Consequently $0<rj+\mathbf S\cdot\mathbf A<0.32rM<H$,
a contradiction. In both ranges we obtain $W_{s,b-1}=0$ and
$\dim W_{s,b}=t_s-e_s$ on the same marking as the fast test.

\subsection{Residual estimates}\label{sec:effective-4}
We now apply Proposition~\ref{prop:link} with the chosen powers
and marking. For $Q_f=T-C$ and $Q_s=T-B$, \eqref{eq:link} reads
\[
 h^0_X(D)\le\max\{h^0_Y(Q_f),\,h^0_Y(Q_s)+t_s-\delta\}.
\]
Writing $Q=(L F+S F_1)/3+V-kK$, the two triples $(L,S,k)$
are $(\ell-4,s-14,\kappa-11)$ and $(\ell,s-3,\kappa-1)$.

\begin{lemma}[Moving systems]\label{eff:moving}
For either residual, if $Q$ is effective then $P_Q^2\ge0$ and
\[
      h^0_Y(Q)\le\max\big\{2+P_Q^2/2,\ 1+\ell/3,\ 1+3s\big\}.
\]
\end{lemma}
\begin{proof}
Write $|Q|=D_{\rm fix}+|M'|$, where $D_{\rm fix}$ is
the fixed divisor, so $h^0(Q)=h^0(M')$. Every nonzero
effective divisor has nonzero projection in the closed
future cone by Lemmas~\ref{lem:projection} and~\ref{lem:null-primes}.
The two summands of $P_Q=P_{D_{\rm fix}}+P_{M'}$ therefore
have nonnegative squares and nonnegative mutual intersection,
including when one is zero. Hence $P_{M'}^2\le P_Q^2$.
If there is no moving part then $h^0(Q)=1$ and we are done.

Suppose a general member $A'$ of $|M'|$ is integral. It is
Cartier on the smooth surface $Y$, hence Gorenstein, even if
singular. For $L'=\calO_{A'}(M')$ restriction gives
$h^0_Y(M')\le 1+h^0(A',L')$. In the nonspecial case
Riemann--Roch and adjunction give
$h^0(A',L')=((M')^2-KM')/2$. In the special case the
dual line $\omega_{A'}\otimes(L')^{-1}$ has a section,
and another member of the moving system restricts to a
nonzero section of $L'$. Multiplication into
$H^0(A',\omega_{A'})$ gives
\[
 h^0(A',L')+h^1(A',L')-1\le p_a(A').
\]
Indeed, take bases of increasing order at a smooth point.
Multiply the first basis by the first element of the second,
then the last element of the first by the remaining elements
of the second. All the orders are distinct, and integrality
ensures that the products are nonzero. Adding
$h^0(L')-h^1(L')=(M')^2+1-p_a(A')$ to the bound on
$h^0(L')+h^1(L')$ gives $2h^0(A',L')\le(M')^2+2$.
In either case
\[
 h^0_Y(M')\le 1+\max\{((M')^2-KM')/2,1+(M')^2/2\}
            \le2+P_Q^2/2,
\]
since $KM'$ is integral and $P_{M'}^2=(M')^2+(KM')^2$.

In the remaining case resolve the base points of $|M'|$.
If the image of the resulting free system were a surface,
Bertini irreducibility would give an integral general member,
also after pushforward. Thus the image is a curve. After Stein
factorization the base is a smooth curve of genus zero since
its $H^1(\calO)$ injects into that of the resolved rational
surface. The free system comes from a line of degree $j>0$
on this $\PP^1$. Connected fibers give the bound
$h^0_Y(M')\le j+1$ by the projection formula. Pushing down
a general fiber gives a moving curve $Z$ with $M'\sim jZ$,
and $Z^2\ge0$ by intersecting two distinct general members.
If $P_Z^2>0$, then $P_Q^2\ge j^2 P_Z^2\ge j^2$ and
$j+1\le2+j^2/2$. Otherwise $Z^2+(KZ)^2=0$ forces
$KZ=0$ and $Z=P_Z$. If $FZ>0$, integrality gives
$j\le FQ=3S\le3s$. If $FZ=0$, the primitive null class $F$
generates the ray of $Z$, so $9j\le F_1Q=3L\le3\ell$.
\end{proof}

If $Q_f$ is effective, then
\[
 0\le P_{Q_f}^2/2=\chi+\delta-t_f+(\kappa-11)(\kappa-10)/2
 \le\chi-7.30\ell+D_0 ,
\]
where $D_0=351$ for $0\le\kappa\le37$ and $D_0=2080$ in the
second run ($\ell>17\,800$). Thus $\chi\ge7.30\ell-D_0>\ell$,
so $1+\ell/3$ and $1+3s$ are both less than $\chi$ by
$|s|<0.045\ell$. Also $2+P_{Q_f}^2/2\le\chi$ since
$7.30\ell>D_0+2$. Lemma~\ref{eff:moving} gives
$h^0_Y(Q_f)\le\chi$. If $Q_f$ is empty, the bound
$[\chi]_+$ holds at once.

\guide{The slow residual}
Assume $Q_s$ effective, since otherwise $\delta>t_s$ suffices.
Put $P=P_{Q_s}$, $h=|\kappa|$, $p=FP=3(s-3)\ge0$ and $U=P^2$.
Thus $s\ge3$ and $U+W=2\ell p/3$.

First suppose $U\le h^2+2hp$. We show that the three terms of
Lemma~\ref{eff:moving} are smaller than $\delta-t_s$.
The last two are below $0.34\ell$ by the bounds on $s$ and
$\ell$. For the first, substitute $p=3(U+W)/(2\ell)$ into
$U\le h^2+2hp$ to get
$(1-3h/\ell)U\le h^2+3hW/\ell$. In the ranges below
$1-3h/\ell>0$ and $W/\ell^2\le v/0.0089^2$.
Thus if $h\le h_0$ and $\ell>L_0$,
\[
 \frac{2+U/2}{\ell}\le
 \frac2{L_0}+\frac{h_0^2/L_0+3h_0v/0.0089^2}{2(1-3h_0/L_0)}.
\]
The table compares this bound with $f-3+\kappa/\ell$ using
Lemma~\ref{eff:step}.
\[
\begin{array}{l|rrcc}
 &h_0&L_0&(2+U/2)/\ell<&(\delta-t_s)/\ell>\\\hline
 \mathrm{I}&37&889&0.883&0.93\\
 \mathrm{II},\ \text{first choice}&37&4450&1.457&1.47\\
 \mathrm{II},\ \text{second choice},\ h\le38&38&17\,800&1.350&1.45
\end{array}
\]
If $h>38$ we are in the second run with $\kappa>37$.
Then $s<16$, hence $p<39$, and
$2+U/2\le2+75^2/2+75\cdot39<\ell/3$.
In all these cases $h^0_Y(Q_s)+t_s-\delta<0$, which
suffices even when $\chi<0$.

Now suppose $U>h^2+2hp$. Since $U+W=2\ell p/3$ we have $p>0$.
The class $P-hF$ has square $U-2hp>h^2$ and pairs positively
with the future null vector $F$, so it is future timelike.
For $\kappa\ge0$ this proves ampleness of $Q_s-K=P-\kappa K$
by \eqref{eq:translated-projection}. For $\kappa<0$ we have
$PF=3(s-3)\ge39>h$. Given a prime $Z$, let $V'=P_Z$, $j=KZ$.
Then $(P+hK)Z=(P-hF)V'+h(FV'+j)$ is positive for $j\ge0$.
For $j<0$, adjunction gives
$(V')^2\ge j^2-j-2\ge(-j-1)^2$, so $(P-hF)V'>h(-j-1)$ by
reverse Cauchy--Schwarz, also for nonzero null $V'$.
If $FV'\ge1$, adding $h(FV'+j)\ge h(1+j)$ proves strict
positivity. Otherwise $V'$ is a positive integral multiple
of the primitive class $F$, and adjunction gives $j=-1$.
In this case $(P+hK)Z=PV'-h\ge PF-h>0$.
This proves ampleness by Nakai--Moishezon since
$(P+hK)^2=P^2-h^2>0$. In either sign Kodaira vanishing gives
$h^0_Y(Q_s)=\chi+\delta-t_s$. The second entry of the linked
maximum is then exactly $\chi$, while the first is at most
$[\chi]_+$. The opposite inequality follows from Riemann--Roch
and $H^2(X,D)=0$. This proves exactness in \eqref{eff:strip}.

\subsection{Passage to all degrees}\label{sec:effective-5}
Emptiness along multiples in the critical strip gives nefness on
the boundary. Applying this to $\mathbf m+\one$ gives the upper
degrees by adjoint vanishing.

\begin{proof}[Proof of Theorem~\ref{eff:core}]
Fix a nonconstant list in the stated range. Choose integers $d_j$
with $0\le d_j-jR<0.01$ for arbitrarily large integers $j$,
using multiples of a denominator for rational $R$ and density
modulo one otherwise. Scaling the multiplicities by $j$ leaves
the direction unchanged and multiplies the mean by $j$, so
the strip calculation applies to $D_j=(d_j;j\mathbf m)$.
Write $\epsilon_j=d_j-jR$. Since
$\sum_i m_i/R=\sqrt{10}(1-\theta^2/2)>3.1$, we have
\[
  2(\chi(D_j)-1)
  =jR\left(2\epsilon_j+3-\frac{\sum_i m_i}{R}\right)
                       +\epsilon_j^2+3\epsilon_j .
\]
The coefficient of $jR$ is below $-0.08$, so $|D_j|$ is
empty for large $j$. Proposition~\ref{prop:nefbridge} with
$t_j=jR$ gives nefness of $D(1;\mathbf m/R)$, hence of
$A=(R;\mathbf m)$.

If $d<R$, then $AD=R(d-R)<0$, so $D$ is not effective.
For $d>R+\sqrt{10}-3$ apply the nefness just proved to
$\mathbf m+\one$. It is still nonconstant. Its centered part
is unchanged and the component parallel to $\one$ increases,
so its direction is closer to $u_*$ and the mean bound persists.
Put $R'=\|\mathbf m+\one\|_2\le R+\sqrt{10}$. Then
\[
 D-K=(R';\mathbf m+\one)+(d+3-R')H
\]
is a sum of nef classes with positive coefficient of $H$.
Its square $(d+3)^2-(R')^2$ is positive, so it is big.
Kawamata--Viehweg vanishing gives the formula.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:open}]
Theorems~\ref{thm:all} and~\ref{eff:core} give both rows.
On the open ball of radius $r_{\mathrm{eff}}$, exactness holds
uniformly for $R\ge1\,581\,139$ and
$\sum_i u_i=\sqrt{10}(1-\|u-u_*\|_2^2/2)>3$.
Proposition~\ref{prop:nefbridge} gives strict nefness there,
hence nefness on the boundary by closure.

\guide{Strictness at the specified latitude}
Here is an observation valid for any nonsquare $n$. Suppose the
classes $D(1;v)$ are nef along an entire latitude
\[
  \|v\|_2=1,\qquad v\cdot\one/\sqrt n=c,\qquad
  c\in\mathbb Q,\quad 0<c<1,
\]
contained in the positive orthant. If a curve of degree $e>0$
and multiplicities $\mathbf b$ were orthogonal at one point,
nefness would give $\max_v\mathbf b\cdot v=e$ on this latitude.
Thus $S=\sum b_i>0$. Write
$v=c\,\one/\sqrt n+\sqrt{1-c^2}\,w$ with $w$ a unit
vector perpendicular to $\one$. The component of $\mathbf b$
in that hyperplane is $\mathbf b-(S/n)\one$. The entire unit
sphere in the hyperplane is available, so Cauchy--Schwarz
is attained, also when this component is zero. It follows that
\[
 e=\max_v \mathbf b\cdot v
   =\frac{cS}{\sqrt n}
      +\sqrt{(1-c^2)\bigl(\|\mathbf b\|_2^2-S^2/n\bigr)} .
\]
The cross term $-2ecS/\sqrt n$ makes $(e-cS/\sqrt n)^2$
irrational since $e,c,S$ are positive rationals and $n$ is
nonsquare. The radicand is rational, a contradiction.
The exceptional curves have positive intersection as well.
Taking $n=10$ and
$c=1-r_{\mathrm{eff}}^2/2$ proves strictness on our rim.

\guide{Integral norm}
For a list in the larger ball put $D=D(d;\mathbf m)$. If
$0\le d\le R$, then $D(1;u)\cdot D=d-R\le0$, so strict nefness
excludes effectivity. Since $h^2(D)=0$, this gives
$\chi(D)=-h^1(D)\le0$ and $h^0(D)=[\chi(D)]_+$ even at $d=R$.
Adding $\one$ moves the direction toward $u_*$, so $D-K$ is nef and big whenever
$d+3>\|\mathbf m+\one\|_2$. This holds for $d\ge R+1$,
since $\sqrt{10}<4$. Adjoint vanishing gives exactness there.
For integral $R$ these ranges exhaust the degrees.
\end{proof}

\section*{Lean formalization}
The \href{https://github.com/hanz-g/Exact-Plane-Interpolation}{Lean~4
formalization} treats Parts~I and~II together. The first three
conjuncts of the joint theorem
\href{https://github.com/hanz-g/Exact-Plane-Interpolation/blob/d897ab1ce6d4f49fa41952c74706946e41776b4e/results/epi-i-ii/Lean/EPI/I_II/Explicit.lean}{\texttt{EPI.I\_II.simultaneous\_explicit}}
concern this paper.

For an ordered tuple $P=(p_1,\ldots,p_{10})$ of distinct points of
$\PP^2_{\CC}$, let
\[
 H_P(d,\mathbf m)=
 \dim_{\CC}\Bigl(\bigcap_{i=1}^{10} I(p_i)^{m_i}\Bigr)_d ,
\]
where $I(p_i)$ is the homogeneous ideal of $p_i$. Thus $H_P(d,\mathbf m)$
is $h^0_X(d;\mathbf m)$ on the blow-up $X$ at $P$.
The first conjunct proves Theorems~\ref{thm:all} and~\ref{thm:open}
for every $P$ satisfying
\[
 H_P(d,\mathbf m)\le H_Q(d,\mathbf m)
\]
for all $d\in\ZZ_{\ge0}$, all $\mathbf m\in\ZZ_{\ge0}^{10}$ and all
ordered tuples $Q$ of ten distinct points, including tuples meeting
the line at infinity. The second proves that such a $P$ exists.
In particular, the same ten points work for the square map in
degree $6663$ and for every multiplicity vector in
Theorem~\ref{thm:open}. The proof gives the jet maps explicitly in
every affine chart of the form $X_0+aX_1+bX_2=1$ containing
all ten points.

The third conjunct constructs the curves $G_f,G_s$ of
Proposition~\ref{prop:pair} on one marked surface $Y$ and proves
the estimates for the two initial forms in Lemma~\ref{lem:symbols}
for this same pair.

The \href{https://github.com/hanz-g/Exact-Plane-Interpolation/blob/d897ab1ce6d4f49fa41952c74706946e41776b4e/results/epi-i-ii/Statements.md\#paper-i}{index of formalized results}
links the numbered results of this paper to their Lean declarations.
For example, it separates
the calculation of normal directions in a given family
(Proposition~\ref{prop:normalrank}) from the construction of the
full slice obtained by fixing four marks as a projective frame.

The joint statement uses only constants from Lean and Mathlib.
Its proof also uses the auxiliary library TauCeti.

\clearpage
\section*{Acknowledgements, project timeline and AI disclosure}

\guide{Acknowledgements}
\pdfbookmark[2]{Acknowledgements}{project-thanks}%
For me, these five papers bring six years of work to a close.
I am deeply grateful to my primary advisor, Mihai Fulger, and my
co-advisor, Liang Xiao, for their guidance and support during
my doctoral studies. In 2020 Mihai Fulger introduced me to the nef cone of
blow-ups of $\PP^2$ through Lesieutre's work on diminished base loci
\cite{Les}. Approaching the subject by this route, so different
from the classical one through plane interpolation, shaped my
perspective from the outset.

I owe special thanks to Liang Xiao for hosting me at Peking University
in the summer of 2021 during the pandemic and for introducing me to
colleagues who helped sharpen my questions.
In particular, I thank Wenyuan Yang for clarifying the connection
between my constructions and limit sets in hyperbolic dynamics, and
Junyi Xie for drawing my attention to the related work of Cantat and
Dolgachev \cite{CD}.

\guide{Origins and project timeline}
\pdfbookmark[2]{Origins and project timeline}{project-origins}%
The framework for this project gradually took shape in 2021--2022
as I studied the works mentioned above.
Through these discussions I came to see the sphere $S^8$ of null
rays in $K^\perp$ as the boundary at infinity of hyperbolic
nine-space. Every ray on this sphere is nef both on the blow-up
of $\PP^2$ at ten very general points
\cite[Corollary~4.3 and its proof]{dF} and on an unnodal Coble
surface. It was this dynamical viewpoint that led me to reformulate
Biran's gluing theorem \cite[Theorem~2.A]{Bir} on the weight
sphere.\footnote{See the \hyperlink{coble-limit}{limit-set argument}
after Lemma~\ref{lem:projection} and the
\hyperlink{series-replace}{gluing map} after
\cite[Proposition~2.1]{II}. Cf.\ the later account in my
2025 dissertation \cite[Theorems~4.1.2(1) and~4.2.2]{Zth}.}

The paper of Ciliberto, Miranda and Ro\'e on irrational nef rays
\cite{CMRirr} made me realize that I could study all values of $n$
together.

In 2022 I saw a possible route to de Fernex's strong
$\Delta$-conjecture for large $n$. I hoped to start with an open set
of nef directions at ten points and use gluing to pass to more points.
Mihai Fulger and I discussed whether my approach could be extended
to blow-ups of arbitrary projective surfaces. We saw how gluing might
produce open balls of nef directions in the weight sphere for a fixed
polarization. The idea of constructing open balls in the full null
sphere came much later.

From 2023 through 2025 and into 2026, I tried to overcome two
obstacles to this approach.

The first was to find even one open set. At ten points the positive
part of $S^8$ has codimension one in the weight sphere. Gluing adds
codimensions, so gluing copies of this locus only increased the
codimension. Moving the ten points among very general configurations
left $S^8$ fixed in the marked lattice. This was why it mattered
to me that the same sphere was nef on certain special surfaces.
There I could study deformations in which extra curves disappeared.
I hoped to use such deformations to reflect $S^8$ and thereby
obtain nef directions outside $K^\perp$ at very general points.

The second obstacle was the size of the region. Even assuming the
full conjectural description of the nef cone at ten points, I could
not reach the entire de Fernex cap \cite{CHMR,dF} for large $n$
by gluing and the degenerations I knew. Upper semicontinuity at a
single twist gave an upper bound that counted even those sections
of the special fiber that could never lift. To determine exactly
which sections could lift, I wanted to track the cohomology
through the degeneration, keeping the conditions from all Taylor
degrees together. This was the idea behind exact degeneration.

By the time OpenAI released its proof of Nagata's conjecture in
October 2026 \cite{OA}, I had made some progress on both problems.
I had constructed positive-dimensional families of nef null rays
at ten points and subsequently found a possible way to reflect the
whole eight-sphere. The loci I had obtained lay in the open half-space
$K^+$, far from the Nagata direction. Their closures were still
tangent to $K^\perp$.
I had also sketched a few baby cases of exact degeneration.

\newpage
I discussed OpenAI's proof with AI systems but saw no immediate
way to adapt it to unequal weights. I continued along my own route,
now using AI to help with calculations and the search for examples.
By the time GPT Astra~6.3 was released, I had found isolated examples
and constructed several towers, each consisting of countably many
reflected eight-spheres. I had also worked out further cases of
exact degeneration and sketched some possible conditions for
raising the dimension.
Still, after years of work, I was one~dimension~short.

The turning point came when GPT Astra~6.3, drawing on my examples
and these tentative ideas, found a way to raise the dimension from
eight to nine. Its first example lay away from the Nagata direction.
The precise conditions emerged from a further generalization of my
initial suggestions, and the resulting construction yielded an open
ball centered at the Nagata direction (Theorem~\ref{thm:open}).
On 13~December 2026, work along the lines I had proposed led to
open sets of nef directions for every $n\ge10$ \cite[Theorem~B]{III}
and to a proof of de Fernex's strong $\Delta$-conjecture for all
sufficiently large $n$ \cite[Theorem~A and Corollary~8.2]{IV}.

GPT Astra~6.3 had also strengthened my degeneration argument.
As I worked through the details, I began to see how the same ideas
might lead from nefness to SHGH. With my guidance, the model
developed a Biran-type gluing theorem for exact interpolation and
extended the transversality argument of Buckley and Zompatori
\cite[Theorems~B and~3.1]{II}. At that point I felt that the
asymptotic SHGH result was within reach. It was first formulated
on 15~December 2026 \cite[Theorem~D]{IV}.

To better understand this stronger form of exact degeneration,
I directed GPT Astra~6.3 to test it on homogeneous systems.
I chose this case so that the argument could also be checked
independently in Lean~4. A byproduct of this test was a proof
of homogeneous SHGH for $n\ge36$.
On \mbox{17~December~2026} I released my paper \cite{Z36},
which also describes an independent algebraic proof formalized
in Lean~4.

The extension to arbitrary polarized surfaces
\cite[Theorems~A and~B]{V} and the homogeneous cases
$14\le n\le35$ followed soon afterwards. I then turned to
formalizing the results of this series and editing the manuscripts.
The remaining cases of homogeneous SHGH
were settled around 27~December. By \mbox{31~December~2026}, the Lean~4
formalization of all the results in Parts~I and~II was
substantially~complete.

\guide{Use of AI and verification}
\pdfbookmark[2]{Use of AI and verification}{project-ai}%
I used AI systems extensively in the research, formalization and
preparation of Parts~I--V. I developed the framework and
directed the research throughout. GPT Astra~6.3 carried out most
of the detailed proof development and Lean~4 formalization in the
final phase of the project. I reviewed and partly revised its
contributions and the manuscripts. I also guided the AI systems in
making further revisions. Claude and Gemini assisted with auditing
and editing the manuscripts.
I estimate that the project used the equivalent of about eight
weeks of the Pro~200 usage allowance, including roughly six weeks'
worth for Lean~4 formalization and revision.

The accompanying programs check the finite calculations specified in
each paper. I take full responsibility for the mathematical correctness
and final content of all five papers.

\end{document}